\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathrsfs}
\usepackage[letterpaper,margin=1.05in]{geometry}
\usepackage[colorlinks=true,linkcolor=black,citecolor=blue,urlcolor=blue,bookmarksnumbered]{hyperref}
\usepackage{microtype}
\allowdisplaybreaks
\hypersetup{pdftitle={Undecidable connectivity by rational curves on a fixed smooth projective variety},pdfsubject={Integer arithmetic in a single Manin R-equivalence class},pdfauthor={David Ganz}}
\title{Undecidable connectivity by rational curves\\on a fixed smooth projective variety\\[4pt]\large Integer arithmetic in a single Manin \(R\)-equivalence class}
\author{David Ganz}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
From a program and its input we compute two rational points on a fixed smooth projective variety over \(\mathbb Q\). A chain of rational curves joins them if and only if the program halts. This remains true of the same points over every field extension, including \(\mathbb C\). More generally, Manin \(R\)-equivalence on the marked points realizes every computably enumerable equivalence relation.

On this geometrically simply connected variety, a single \(R\)-equivalence class defines a copy of the integers with addition and multiplication in the ambient field. Naming this class in the real field takes its first-order theory from decidable to the degree of full second-order arithmetic truth, with quantification over arbitrary sets of natural numbers. Each finite extension of \(\mathbb Q_p\) with this predicate has the same degree. The theory common to all characteristic-zero fields with the predicate is \(\Pi^1_1\)-complete.

On a second fixed variety, four lines suffice to join every marked pair over every completion of \(\mathbb Q\). Globally, no algorithm decides whether the coarse stable-map evaluation fibre has a rational point in some degree. In every degree at least four these fibres have adelic points surviving \'{e}tale Brauer--Manin descent and zero-cycles of degree one. Universality in degree four uses the Bhargava--Burungale Diophantine definition of the integers in the rationals.

Finally, a recursive tree has an infinite branch exactly when its associated two-block sentence holds in the expanded real field. The same test governs sphere extension on a fixed cyclic cover, recurrence on a marked section of an area-preserving square map, and lifting a binary observation by one integer register. The recurrent witnesses and the lifts each recover the entire branch space up to computable homeomorphism.
\end{abstract}
\clearpage
\tableofcontents
\clearpage

\section{Introduction}\label{sec:intro}

A finite chain of rational curves can be certified by finitely many equations. Asking whether every statement about such chains holds over a field extension introduces a different kind of witness. A subset of the natural numbers can occur as the digits of a single field element. One can see the same distinction in topology: solutions on every finite segment of an infinite cover need not give a solution on the cover. This paper constructs examples where the difference has an exact computability-theoretic degree.

Our earlier paper \cite{Ganz} treated Fedor Manin's bilinear conjecture. The rational-curve equivalence studied here is due to Yuri Manin. There, systems of values of a nonzero integral bilinear map were shown to have a computably enumerable complete decision problem. For simply connected finite targets that paper also identified the first undecidable dimension of extension from finite simplicial pairs in terms of a rational cohomology relation. Here the passage from multiplication to geometry starts with the elementary identity
\[
  (m+n)^2-m^2-n^2=2mn.
\]
An elliptic translation records its square term on a rational-chain orbit. On a smooth manifold a cup square records its product term in an obstruction to extending a map to a sphere. The first construction yields an arithmetic interpretation over every characteristic-zero extension. The second can be repeated along a cyclic cover, where compatibility becomes an infinite-branch problem.

\textbf{Field comparison (Sections~\ref{sec:prefix} and~\ref{sec:other}).} Fix the variety and rational anchor of Theorem A. In the language of rings name the one predicate \(U_a\) on normalized projective coordinates. For a fixed prime \(p\), the theory of each finite extension of \(\mathbb Q_p\) so expanded, and their common theory, have the many-one degree of full standard second-order truth. Across all characteristic-zero fields, the common theory is \(\Pi^1_1\)-complete. Over the real and complex fields even the finite quantifier levels can be calculated:
\[
\begin{array}{c|cc}
  \text{existential-first blocks} & \mathbb C & \mathbb R \\ \hline
  1 & \Sigma^0_2 & \Sigma^0_2\\
  s\ge2 & \Sigma^0_{s+1} & \Sigma^1_{s-1}.
\end{array}
\]
Each entry denotes completeness under total computable many-one reductions and allows negated atomic predicates. Over \(\mathbb C\) one uses a computable countable elementary substructure. Over \(\mathbb R\), the class is an effective union of algebraic sets. The identity theorem and Baire category control a single quantifier block, whereas a second block already tests a tree for an infinite branch.

The interpretation of arithmetic in one class and the four-line local construction are unconditional. The assertions that require rational integrality are identified at their statements, beginning with the fixed-degree stable-map and embedded-curve results in Sections~\ref{sec:stable} and~\ref{sec:onecurve}.

\textbf{Two geometric distinctions.} The points coding word equality in Theorem A retain their distinctions over every characteristic-zero extension, including completions. Section~\ref{sec:local} constructs a different variety on which \emph{all} marked pairs are joined by at most four lines at every completion, while global equivalence is universal over number fields of specified degrees. Sections~\ref{sec:category} and~\ref{sec:motivic} examine which distinctions survive birational localisation and stabilisation. In particular the two categories in Questions 8.8(1) and (2) of Kahn and Sujatha have markedly different Hom sets \cite{KS}.

\textbf{From finite to infinite witnesses.} For even \(d\ge2\), the sharp undecidable dimension for extension to \(S^d\) from codimension-zero markings in closed smooth manifolds is \(2d+1\). For \(d=2\) a fixed infinite cyclic cover of a closed five-manifold supports a \(\Sigma^1_1\)-complete extension problem even when every compact restriction extends. In planar dynamics one conservative square map realizes every effective \(G_\delta\) relation on two marked Cantor coordinates as infinite return to a fixed slab. Section~\ref{sec:compare} makes the connection explicit: the same tree determines the truth of a two-block sentence over \(\mathbb R\), the existence of a sphere-map extension and the nonemptiness of one recurrent fibre.

\textbf{What survives local tests?} The geometrically simply connected variety of Theorem A and the variety with four local lines answer different questions. The former retains integer multiplication after arbitrary field extension. On the latter, four lines over each completion coexist with unbounded global chain length. In Section~\ref{sec:stable} one can arrange that the coarse two-point evaluation fibres in every degree at least four also have an adelic point surviving \'{e}tale Brauer--Manin descent and a zero-cycle of degree one. Rational points in some degree still realize every c.e. equivalence relation on the marks. The fixed-degree-four strengthening uses Theorem~A of the Bhargava--Burungale preprint \cite{BB}. Section~\ref{sec:metrics} gives a metric refinement on another choice of target: as the target varies, the maximum of the finite shortest-chain lengths on marks of bounded ambient word length realizes each Dehn function of a finitely presented group up to coarse equivalence.

\textbf{Where algorithms survive.} For the two-output problem asked in Section 3 of the earlier paper, we give a decision algorithm on a single pair of integer vectors with two prescribed output values, including input congruences. It yields a single-equation algorithm for finitely generated class-two nilpotent groups with commutator subgroup of free rank at most two (Section~\ref{sec:alg}). In dimension three a single marked solid torus in a closed hyperbolic manifold already suffices for complete c.e. extension spectra into a Nil manifold (Section~\ref{sec:nil}). Appendix~\ref{sec:fibres} treats one marked sphere, mixed odd spheres and the topology of extension spaces. Appendices~\ref{sec:orbits}--\ref{sec:distances} give the corresponding proofs for observation, low-rank pencils, descent, and rational-chain distance.

\textbf{Named questions and their scope.} Section~\ref{sec:category} determines the Hom sets in Kahn and Sujatha's Questions 8.8(1) and (2), in all characteristics for (1) and in characteristic zero for (2). The dimension-filtration question in 8.8(3) was treated by Kumallagov \cite{Kum}. Section~\ref{sec:metrics} produces a counterexample to extending Manin's finite-cover question from cubic surfaces to all smooth projective varieties. The construction there has ample canonical bundle. Manin poses Problem~46.3 for cubic surfaces \cite{Src30}. For a different finiteness result, Koll\'ar proves finiteness over a local field under a geometric finiteness hypothesis \cite{KolLocal}. The field classifications concern a language naming a rational-chain class. For example, quantifier elimination still decides the pure real closed field, whereas its expansion here has the degree of full standard second-order arithmetic.

\textbf{Conventions.} We use ordinary classical truth in the indicated structures. A computably enumerable (c.e.) set has an algorithm listing its members. A ceer is a c.e. equivalence relation on the natural numbers. A reduction of equivalence relations uses one computable map on their domains preserving and reflecting equivalence. At a finite level \(\Sigma^0_s\) counts alternating blocks of number quantifiers over a computable predicate, starting existentially. At level \(\Sigma^1_s\) it counts alternating blocks of set or Baire-function quantifiers over an arithmetic predicate. The corresponding \(\Pi\)-classes are the complements. Effective open sets in a space of sequences are effective unions of basic cylinders, and effective \(G_\delta\) sets are intersections of uniformly effective open sets. All trees are closed under initial segments. We use \(\mathbb N=\{0,1,\ldots\}\).

\section{A rational-chain class carrying integer arithmetic}\label{sec:geometry}

A single variety will serve for the field interpretations and motivic applications. Write \(E\) for the elliptic curve \(y^2=x^3-2\), \(O\) for its origin and \(P=(3,5)\). A pair of points is directly \(R\)-equivalent over \(K\) if a map \(\mathbb P^1_K\to Y_K\) joins them at two \(K\)-points of its domain. Manin equivalence is the equivalence relation generated by these steps. We denote the class of a rational anchor \(a\) by \(U_a\).

\textbf{Theorem A (uniform arithmetic).} There exist a smooth projective geometrically simply connected variety \(Y/\mathbb Q\) with ample canonical bundle, a rational point \(a\), and embeddings \(i:E^2\to Y\), \(j:E^8\to Y\) defined over \(\mathbb Q\), with the following properties over every \(K/\mathbb Q\). On the first embedding, \(U_a\) cuts out precisely the pairs \((nP,n^2P)\), \(n\in\mathbb Z\). On computable rational markings of the second embedding, \(R\)-equivalence realizes every computably enumerable equivalence relation under computable reductions. The same \(Y\) is a fibre in a smooth projective deformation whose general complex fibre is Brody hyperbolic.

A field variable for a projective point is a tuple in a normalized affine chart. In the field language \(U_a\) is false on invalid point codes. A positive existential formula is built from atomic formulas by conjunction, disjunction and existential quantification.

The two embeddings encode different integer relations. On the first, the orbit of a single affine automorphism computes a square. On the second, the word problem survives projection to a finitely presented quotient. Their product permits a single rational anchor to test both computations.

\subsection{Realising graph orbits by rational chains}

Start with an abelian variety \(B/\mathbb Q\) and a finite nonempty list \(S\) of algebraic self-maps that are automorphisms or the isogenies specified below. We construct a graph variety \(Z\) with vertex subvariety \(B\). Fix a very ample line bundle \(L\) and embed \(B\) in a projective block by \(L^2\). For each \(s\in S\) add a private block dual to the sections of the very ample \(L\otimes s^*L\). Indeed \(s^*L\) is globally generated. Over \(x\in B\) take the projective line of pairs \([u:v]\) in \(L_x^\vee\oplus L_{sx}^\vee\). The coordinates in the common block and the \(s\)-block are respectively the functionals
\[
 a\longmapsto u^{\otimes2}a(x)+v^{\otimes2}a(sx),\qquad
 b\longmapsto (u\otimes v)b(x).
\]
All other blocks vanish. The endpoint system and the mixed system are basepoint-free on the loci where they are used. The formulas are homogeneous of degree two and define a morphism on the projective bundle. Let \(Z\subset\mathbb P^m\) be the reduced union of the proper images. Off the vertices the unique nonzero private block recovers \(s\), and its projective direction recovers \(x\) by a closed embedding. Points in the common block are exactly the vertices, by properness and the formulas. For distinct endpoints the fibre image is an embedded conic. At a fixed point it is a line meeting the vertices only at that point.

Every nonconstant \(\mathbb P^1_K\to Z_K\) stays in a single edge image. Its image belongs to one irreducible piece. If it meets a private block, the decoded map to \(B\) extends across the finitely many missing points by properness and is constant, since an abelian variety contains no rational curves. Closedness of that fibre image proves the claim. A curve wholly in \(B\) is constant. Distinct edge interiors are disjoint because of the decoding map. Moving between vertices by a chain is therefore precisely walking the undirected graph of these maps, including any field-rational backwards choices. Every graph edge can be traversed over \(K\) using its two rational sections. On the whole fibre the class of a rational vertex is the union of vertices in its connected graph component and the points on incident conics or lines. A smooth conic with a rational endpoint is a projective line over the field, as is the line image of a loop.

\subsection{A simply connected target and its deformation}

Choose \(a_1>m+1\) large enough that degree-\(a_1\) forms \(f_1,\ldots,f_c\) generate the ideal sheaf of \(Z\). Choose \(N>c+m+5\). There exists a smooth projective hypersurface \(D\subset\mathbb P^{N+1}\) over \(\mathbb Q\), of general type, with a rational point \(p\) and no nonconstant rational curves through \(p\) over any extension of \(\mathbb Q\). Here is an explicit choice. Put \(r=N+2\) and take degree \(d>r(r-2)\) and equation
\[
 X_1^d+\cdots+X_{r-1}^d=(r-1)X_r^d,\qquad p=(1:\cdots:1).
\]
Smoothness follows from the partial derivatives. For the curve assertion work over an algebraically closed field of characteristic zero, write a proposed projective-line map by homogeneous coordinate forms of equal degree, and dehomogenize in a chart containing the parameter of \(p\). All forms \(g_i\) are nonzero. Powers of pairwise nonproportional such polynomials are linearly independent when \(d>r(r-2)\). To see this, take a minimal dependence with \(s\le r\) terms, divide their underlying forms by their common gcd, and let \(D_0\) be the maximum remaining degree. The case \(s=2\) would mean proportionality. For \(s\ge3\) the Wronskians formed by omitting one term are nonzero scalar multiples. Nonvanishing follows by passing to a basis of distinct polynomial degrees and taking its leading Vandermonde determinant in characteristic zero. At a finite root omit a polynomial nonvanishing there. Differentiation of order at most \(s-2\) lowers each positive vanishing order by at most \(s-2\). Summing the resulting lower bound at all finite roots gives
\[
 \deg W\ \ge\ d\sum_i\deg g_i-(s-2)\sum_i\deg\operatorname{rad}g_i .
\]
Omitting a maximal-degree term bounds \(\deg W\) above by \(d(\sum_i\deg g_i-D_0)-(s-1)(s-2)/2\). Since \(D_0>0\), the bounds contradict \(d>s(s-2)\). Grouping proportional coordinates in the diagonal equation now gives a vanishing sum for each group separately. At \(p\) each such group contributes a subsum of \(1,\ldots,1,-(r-1)\), with a common nonzero factor. Only the full sum vanishes, so all coordinates are proportional and the map is constant. This is an instance of the polynomial Fermat decomposition. \cite{Bondt}

Write \(V=\mathbb P^m\times D\) and \(F=\mathbb P^m\times\{p\}\). Lift the \(f_i\) to sections of \(M=\mathcal O(a_1)\boxtimes H\), with \(H\) a sufficiently high very ample power on \(D\). All initial partial intersections can be required smooth. Indeed, on \(F\) at a common zero of the first \(j\) forms, the \(j\)-by-\(N\) transverse derivative matrix varies freely, by generation of the spatial forms and separation of first jets on the base. Rank failure has codimension \(N-j+1>m\). Off \(F\) variations vanishing twice on \(F\) prescribe arbitrary first jets: multiply the square of a base section vanishing at \(p\) but nonzero at the specified base point by a jet-separating system. At any such point, vanishing of all \(j\) sections and derivative rank failure have total codimension \(\dim V+1\). Incidence dimension counts for the finitely many \(j\) leave a nonempty parameter open with rational choices. Call the final smooth intersection \(W\). Its scheme-theoretic fibre over \(p\) is \(Z\). The successive ample smooth sections are connected and preserve the fundamental group by Lefschetz. The hypersurface \(D\) itself is simply connected by the same theorem. \cite{SGA}

Fix a very ample line bundle \(A=\mathcal O(1)\boxtimes H_0\) on \(V\). Take a further divisor on \(W\) from \(A^\ell\), with \(\ell\) arbitrarily large, whose defining section on \(V\) vanishes identically on \(F\). At a point of \(Z\) its \(N\) normal derivatives vary freely. Require independence of this additional row from the preceding \(c\) rows (choose the earlier rows full rank in the transverse directions as above). Failure has codimension \(N-c>\dim Z\). Off \(F\) the same jet argument works. Thus the special cut \(Y\) is smooth, contains \(Z\) as its fibre over \(p\), and is a connected smooth ample divisor of \(W\). Its canonical bundle is ample by adjunction, increasing \(\ell\) as necessary. It is geometrically simply connected by Lefschetz. A chain starting at a vertex never leaves \(Z\): its projection to \(D\) either is constant at \(p\) or gives a forbidden rational curve through \(p\). This proves the vertex orbit assertion inside \(Y\).

Choose \(\ell\) sufficiently large also for Brotbek's theorem on general members of \(|(A|_W)^\ell|\). A nonempty Zariski open consists of smooth Brody hyperbolic divisors. Rational points of this projective parameter space are Zariski dense even after base change to \(\mathbb C\). Choose such a rational member and form its pencil with the special cut. Remove the singular parameters, retaining the special parameter and the hyperbolic member, and use an affine coordinate with the special member at zero. The universal divisors on this open give a smooth proper family. The hyperbolic open misses at most finitely many parameters of the pencil. Ehresmann's theorem gives diffeomorphic complex fibres on this connected smooth base. A Brody hyperbolic fibre admits only constant projective-line maps, so its binary \(R\)-relation is equality. For rational parameters of this kind the field expansion is a definitional expansion of the algebraically closed or real closed field, with decidability by quantifier elimination. \cite{Brotbek}

One can also read off \(\operatorname{Br}(Y_{\overline{\mathbb Q}})=0\) and \(\operatorname{Br}(Y)=\operatorname{Br}(\mathbb Q)\). Indeed take all dimensions above at least four and \(m\ge 4\). Weak Lefschetz, first for \(D\) and then for the ample flag, gives \(H^1(Y_\mathbb C,\mathbb Z)=0\) and \(H^2(Y_\mathbb C,\mathbb Z/n)=(\mathbb Z/n)^2\) generated by the two restricted hyperplane classes for all \(n\). The integral statement in degree two also holds, with both generators of Hodge type \((1,1)\). The exponential sequence and comparison give geometric Picard group \(\mathbb Z^2\) on these rational generators, and Kummer gives the geometric Brauer assertion. Hochschild--Serre now gives the assertion over \(\mathbb Q\), since \(H^1(\mathbb Q,\mathbb Z^2)=0\) for this trivial action and \(Y\) has a rational vertex.

\subsection{The coupled group and arithmetic actions}

Choose a finitely presented group \(G\) containing copies of all finitely presented groups. Higman's embedding theorem also says that the finitely generated subgroups of this one group, up to isomorphism, are exactly the finitely generated recursively presentable groups. Its word equality is a universal computably enumerable equivalence relation: \(G\) contains a finitely presented group with universal word equality, and substituting fixed generator words for an embedded copy is a computable reduction. Word equality in every fixed finite presentation is computably enumerable. \cite{Higman} \cite{NS}

Write \(q:F_r\to G\) for the quotient of a finite presentation, with \(r\ge2\), and put
\[
 D_0=F_r\times F_r,\qquad H=\{(u,v):q(u)=q(v)\}.
\]
This subgroup is generated by the diagonal generator pairs and \((r_j,1)\) for the finitely many relators. Indeed conjugating the latter elements by diagonal words supplies every \((n,1)\) for \(n\in\ker q\), and a diagonal factor then gives all of \(H\). \cite{Mih}

Let \(E\) be \(y^2=x^3-2\), with origin \(O\) and \(P=(3,5)\) of infinite order by Nagell--Lutz. Use the abelian variety \(B_0=E^8\), viewing its coordinates as two pairs of two-component columns. Embed \(F_r\) in \(\mathrm{SL}_2(\mathbb Z)\). For example the matrices \(U=\left(\begin{smallmatrix}1&2\\0&1\end{smallmatrix}\right)\) and \(V_1=\left(\begin{smallmatrix}1&0\\2&1\end{smallmatrix}\right)\) generate a free group by ping-pong on the regions \(|t|<1\) and \(|t|>1\) of the real projective line. The \(r\) conjugates \(V_1^i U V_1^{-i}\) freely generate a rank-\(r\) subgroup by the reduced-word normal form. Let each factor of \(D_0\) act on its own pair of columns by matrix multiplication. The rational point \(b\) whose two pairs are both \(((P,O),(O,P))\) records the full matrices faithfully. Write \(A_w\) for the action of \((w,1)\) on \(B_0\).

Now take \(B=B_0\times E^2\). On \(B_0\) use the generators of \(H\), and also the two scalar edges \([2]\) and \([M_0]\), where
\[
 M_0=8!\prod_{i=1}^8(2^i-1).
\]
Each of these acts as the identity on \(E^2\). On \(E^2\) use the single automorphism \(T(x,y)=(x+P,y+2x+P)\) acting trivially on \(B_0\). Apply the construction of the preceding sections to this list. Let \(i:E^2\to Y\) be the vertex embedding at \(b\in B_0\). Let \(a=(b,O,O)\) denote its image in \(Y\), and let \(j:B_0\to Y\) be the embedding with both arithmetic coordinates zero.

The scalar edges add no identifications between the points \(j(A_u b)\). On any finite graph walk from \(A_u b\) to \(A_v b\) in the first factor, there are positive integers \(l,m'\) and an \(h\in H\) with \(l h A_u b=m'A_v b\). Induct along the walk, commuting the scalars across all matrices and multiplying the appropriate side when a scalar edge is traversed backwards. This argument uses no cancellation of isogenies on field points. The infinite-order coordinate \(P\) and the two identity columns recover the resulting equality of integer matrices. Determinants in one two-by-two block give \(l^2=(m')^2\), hence \(l=m'\). Thus \(h=(vu^{-1},1)\), which requires \(q(u)=q(v)\). Conversely this particular \(h\) supplies a path whenever \(q(u)=q(v)\). The argument works over every extension \(K/\mathbb Q\). It also works with the generic point of \(B_0\) replacing \(b\): equality at that point is equality of morphisms, hence of the scalar matrices and their products. This generic version will control equality of maps.

\subsection{Interpreting arithmetic with one class}

In the slice with \(B_0\)-coordinate \(b\), the trace \(S(x,y)=U_a(b,x,y)\) is exactly
\[
 S(x,y)\ \Longleftrightarrow\ \exists n\in\mathbb Z\quad x=nP,\quad y=n^2P .
\]
Indeed the other edges leave \(E^2\) unchanged, and \(T^n(O,O)=(nP,n^2P)\) for all signed integers. The recurrence follows from \((n+1)^2=n^2+2n+1\) and invertibility of \(T\). Thus \(D(x)\equiv\exists y\,S(x,y)\) picks out a copy of the standard integers, unchanged by field extension. Zero and one are \(O,P\), and addition is the elliptic group law. For \(x,y,z\in D\), multiplication is
\[
 \exists u,v,w\quad S(x,u)\ \land\ S(y,v)\ \land\ S(x+y,w)\
                         \land\ w=u+v+2z.
\]
If \(x=a'P,\ y=b'P,\ z=c'P\), this says \((a'+b')^2=(a')^2+(b')^2+2c'\) in \(\mathbb Z\), equivalent to \(c'=a'b'\). Typing \(z\) in \(D\) matters here, since the ambient elliptic curve can have 2-torsion. Projective points are encoded by finitely many normalized affine charts. Polynomial equations and inverse witnesses for nonvanishing give positive existential descriptions of these charts and of the elliptic addition graph. Rational constants have fixed defining equations. Lagrange's four-square theorem defines the nonnegative codes. By the Davis--Putnam--Robinson--Matiyasevich theorem every computably enumerable relation on them is consequently positive existential in the expanded field. \cite{Mat}

\section{Incidence in a smooth family of abelian translates}\label{sec:incidence}

\textbf{Incidence theorem.} Fix a standard effective enumeration \((W_e)_{e\ge0}\) of all c.e. subsets of \(\mathbb N\). There are fixed integers \(d,N\) and a closed family \(L\subset Y^N\times E^2\), smooth and proper over \(E^2\), with the following property over \emph{every} \(K/\mathbb Q\):
\[
 L_{eP,nP}(K)\cap [a^N]_{R,Y^N(K)}\ne\varnothing
 \quad\Longleftrightarrow\quad n\in W_e\qquad(e,n\in\mathbb N).
\]
The family is isomorphic over the base to \(E^{2d}\times E^2\). In the vertex copy of \((E^2)^N\) its fibres are translates of one fixed connected abelian subvariety. Every positive instance has a rational witness over \(\mathbb Q\).

\textbf{Proof.} Use the Davis--Putnam--Robinson--Matiyasevich representation of the c.e. set of pairs \((e,n)\) by one integer polynomial with existential natural-number variables. Require nonnegativity also for both input variables. Replace every nonnegativity condition by an equation expressing that variable as a sum of four integer squares. Write all polynomial computations as a fixed finite system of additions, multiplications and affine-linear equalities over the integers. This uses variables for both inputs, intermediate values and all witnesses. Let \(d\) be their number. This compilation allows repeated wires and signed constants. \cite{Mat}

Take independent pairs \((z_h,w_h)\in E^2\) for all \(d\) variables. Form a list of \(E^2\)-valued slots as follows. First include each \((z_h,w_h)\) itself. For each multiplication \(k=i\cdot j\) include
\[
       (z_i+z_j,\ w_i+w_j+2z_k).
\]
For an affine-linear equation \(\lambda=0\) include \((O,\lambda(\mathbf z))\), interpreting its integer constant \(c\) as \(cP\) and its integer coefficients as elliptic multiplication maps. Use the latter type of slot also to identify the two input variables with the parameters \(t,s\in E\). Apply \(i\) to each slot, and include \((t,s)\) as the base coordinate. This is a closed immersion: on the vertex copy its image is a graph over the first \(d\) slots and the base, and the vertex copy embeds as a closed subvariety of \(Y^N\). All displayed slot maps are homomorphisms plus translations, so over the base the image has the claimed product and translate descriptions.

Manin equivalence in a finite product is coordinatewise. Projection proves necessity. To lift chains in the separate factors one concatenates them, holding the other coordinates fixed. Accordingly membership in the product anchor class is precisely the conjunction of the individual \(S\)-tests. The first \(d\) tests force \(z_h=m_hP,\ w_h=m_h^2P\) for unique integers \(m_h\). For each multiplication slot the test says \(2(m_i m_j-m_k)P=O\), equivalent to \(m_k=m_i m_j\) because \(P\) has infinite order. The linear slots impose exactly their stated equations since \(S(O,v)\) is equivalent to \(v=O\). At \(t=eP,s=nP\), all tests hold exactly for an integer solution of the fixed system. Conversely such a solution gives an explicit tuple of rational points. For arbitrary base points a hit forces the two parameters to be the encoded nonnegative inputs. Thus the entire parameter image, as a set of points over any characteristic-zero extension, consists exactly of these accepted pairs.

\subsection{Commuting actions on elliptic powers and their congruences}

\textbf{Theorem.} Let \(E/\mathbb Q\) be an elliptic curve and let \(I+N_i\) be commuting unipotent integer matrices acting as group automorphisms of \(E^d\). Decide whether some element of the generated group takes an input rational point \(P\) to a specified fiber of an integer-matrix homomorphism \(E^d\to E^s\). This problem is decidable uniformly when every \(N_i\) has rational matrix rank at most one. Within the class with all displacements of rank at most two there is a c.e.-complete example, even with one fixed abelian variety, one fixed group, one fixed starting point, one fixed split surjective homomorphism, and targets varying through integer multiples of one point of its codomain. The hard matrices satisfy \(N_i^2=0\) and \(N_iN_jN_k=0\) for every triple. On every hard instance the marked target belongs to the closure of the projected orbit in the profinite topology on the cyclic coefficient subgroup to the appropriate power.

On any elliptic curve supplied with a rational point of infinite order, the same construction gives an exact algebraic representation of every fixed integral quadratic system in a single such group action. The parameter may occur as an independently varying additive right-hand side in any row.

\subsubsection{Rank-one generators}

For commuting \(N_i,N_j\) of rank at most one the product is zero. Indeed a nonzero product in both orders would force their image lines to coincide. Each rank-one nilpotent kills its own image, and consequently kills that common image, a contradiction. Hence
\[
\prod_i (I+N_i)^{n_i}=I+\sum_i n_iN_i
\qquad(n_i\in\mathbb Z).
\]
The readout problem for any input homomorphism \(\Lambda\) given by an integer matrix is therefore a linear relation in rational points:
\[
\sum_i [n_i]\,\Lambda N_i P = Q-\Lambda P .
\]

This relation has a uniform decision procedure even if generators of \(E(\mathbb Q)\) are absent from the input. For a finite list \(A_1,\ldots,A_k\) in a power of \(E(\mathbb Q)\), including the right-hand side, compute the rank of their image modulo torsion by two simultaneous searches. Enumerate exact integral relations to certify lower bounds on the relation-space dimension. Approximate all entries of the N\'{e}ron--Tate Gram matrix, summed over the product factors, with certified errors. Nonzero principal minors certify lower bounds on its rank. The canonical height pairing is positive definite modulo torsion, so the two bounds eventually add to \(k\). Exact relations of the complementary rank have rational span equal to the kernel modulo torsion, since multiplying any torsion relation by its finite order gives an exact relation. Compute a basis of the saturated relation lattice in that rational span by Smith normal form.

The image of every basis vector of the saturated lattice is a torsion point. Compute its order by enumeration of multiples, which terminates. Let \(M\) be the least common multiple of the resulting orders. Enumerate coefficient vectors of the saturated relation basis modulo \(M\), retaining those whose product-point sum is zero. Together with \(M\) times that lattice, these give the exact relation lattice. Finally decide whether a relation has coefficient \(-1\) on the right-hand-side point by an integer linear equation. Effective approximation of canonical heights is classical, including for arbitrary input elliptic curves over \(\mathbb Q\). \cite{Height}

\subsubsection{Rank two represents quadratic equations exactly}

On a four-dimensional free coordinate block with basis \(1,X,Y,XY\), let \(N_X,N_Y\) be multiplication by \(X,Y\) in \(\mathbb Z[X,Y]/(X^2,Y^2)\). Each has rank two, square zero, and the two commute. All products of three vanish. Their generators act on the start in that block by
\[
(I+N_X)^a(I+N_Y)^b\,1=1+aX+bY+ab\,XY .
\]
Use one such block with its own two generators for each required quadratic monomial. For a square, the two exponents will be equated. Linear quantities can be read directly from the same blocks, or generated by a two-dimensional block \(1,X\) for a variable without a quadratic occurrence. Use a fresh block for each occurrence, so each generator has global rank at most two. Equality of the linear exponent readings for copies of each variable is imposed by additional linear readout coordinates with target zero. The monomial readings now give exactly the original quadratic system by integer linear combinations of the constant, linear and product coordinates. Conversely, a solution specifies every occurrence exponent, including those in square blocks, so there are no extra exponential witnesses.

On \(E^d\), start at the point with a fixed nontorsion \(P_0\in E(\mathbb Q)\) in the leading coordinate of each block and zero in the other coordinates. An output integer \(c\) is represented by \([c]P_0\), with exact equality because \(P_0\) has infinite order. To make the readout split surjective, append one fixed coordinate factor per output, initialized at zero and fixed by the group. Add the corresponding new factor identically to each output. Thus every output fiber is a translate of one connected abelian subvariety.

\subsubsection{A fixed hard action with every congruence test positive}

Fix one polynomial existential presentation \(f(n,\mathbf x)=0\) of a c.e.-complete integer set. Presenting a c.e. set on the nonnegative integers suffices, with nonnegativity handled by four squares if needed. Let
\[
g(z)=(z^2-13)(z^2-17)(z^2-221).
\]
It has no integer root and has a root in every \(\mathbb Z_p\). At odd primes away from \(13,17\), either \(13\) or \(17\) is a square unit or their product is; at \(13\) the residue \(17\) is a square, at \(17\) the residue \(13\) is a square, and \(17\equiv1\bmod8\) gives the \(2\)-adic case. Thus
\[
f(n,\mathbf x)g(z)=0
\]
has integral solutions at exactly the original integer parameters and has a solution over every \(\mathbb Z_p\) at every integer \(n\). Compile evaluation of this fixed product into quadratic gates using additions and multiplications. Use one additional linear readout row for the input \(n\), and set all other rows to the fixed gate right-hand sides (which can be absorbed using the leading constant coordinate). Applying the block construction gives the fixed start, group and readout. Only the target in the input row varies, as \([n]P_0\). The encoding works over the residue rings as well, with the same equalities and polynomial gates. For every \(M\), choose local solutions at the primes dividing \(M\) and use CRT on the exponents, including all copied exponents. This gives a genuine group element with the readout congruent to the target modulo \(M\) in the product of the cyclic subgroups generated by \(P_0\). Exhaustive enumeration of the integer exponent tuples semidecides equality, proving c.e.-completeness. \cite{Mat}

\subsection{A rank cutoff for commuting unipotent actions}

Use the fixed arithmetic circuit and family \(L\) from the Manin-incidence theorem. There exist a finite-dimensional rational vector space, an integral vector \(b\), fixed pairwise commuting integral matrices \(U_i=I+N_i\), a fixed rational subspace \(V\), and fixed rational vectors \(v_0,v_1,v_2\), such that for every \(e,n\in \mathbb N\) and every \(K/\mathbb Q\)
\[
\begin{aligned}
  \bigl\{U_1^{a_1}\cdots U_r^{a_r}b:a_i\in\mathbb N\bigr\}
       \cap(v_0+ev_1+nv_2+V)\ne\varnothing
  &\quad\Longleftrightarrow\quad
     L_{eP,nP}(K)\cap[a^N]_{R,Y^N(K)}\ne\varnothing\\
  &\quad\Longleftrightarrow\quad n\in W_e .
\end{aligned}
\]
Every \(N_i\) has square zero and rank at most two. The very same system and target translates give the same answers with signed exponents. For pairwise commuting rational \(N_i\) of square zero and rank at most one, intersection of the corresponding orbit with any specified rational affine subspace is uniformly decidable for either exponent domain. This is an exact rank cutoff, with a fixed system and one translated direction space in the hard case. Enumerating exponent tuples and checking linear equations gives the computably enumerable upper bound.

For the rank-one assertion, write two nonzero rank-one maps as \(A=u\otimes\phi\) and \(B=v\otimes\psi\). If \(AB=BA\) is nonzero, the images of the two products imply \(\mathbb Q u=\mathbb Q v\). Since \(A^2=0\), \(A\) kills that line, which contradicts \(AB\ne0\). Thus \(N_iN_j=0\) for all \(i,j\), including when an operator vanishes. It follows that
\[
   U_1^{a_1}\cdots U_r^{a_r}b=b+\sum_i a_iN_i b.
\]
Testing membership in the target gives a finite system of integer linear equations after clearing denominators. Its solvability over nonnegative or signed integers is decidable by Presburger arithmetic.

For the hard case, use independent exponents on separate coordinate blocks. On a two-dimensional block \(e_0,e_1\) take \(Ne_0=e_1,\ Ne_1=0\), with initial vector \(e_0\). Its second coordinate after \(a\) iterates is \(a\). On a four-dimensional block \(e_0,e_1,e_2,e_{12}\) put
\[
\begin{array}{c|cccc}
 & e_0&e_1&e_2&e_{12}\\ \hline
N_a & e_1&0&e_{12}&0\\
N_b & e_2&e_{12}&0&0 .
\end{array}
\]
The two maps commute, have square zero, and have rank two. For initial vector \(e_0\), the orbit point at exponents \(a,b\) is
\[
                  e_0+a e_1+b e_2+ab e_{12}.
\]
Each operator is zero on every other block. The full starting vector is the sum of the initial basis vectors of the blocks. All these formulas hold for signed exponents, since \((I+N)^{-1}=I-N\).

We impose the exact system of integer gate equations used to define \(L\). For every one of its \(d\) integer variables use two of the two-dimensional blocks, with second coordinates \(p_h,q_h\). The represented value is \(m_h=p_h-q_h\). Every signed integer is represented using nonnegative exponents, by taking its positive and negative parts. Set the two input differences to \(e,n\). For each multiplication \(m_k=m_i m_j\), use four fresh four-dimensional blocks. Set their input coordinate pairs, by linear equalities, to
\[
 (p_i,p_j),\quad (p_i,q_j),\quad (q_i,p_j),\quad (q_i,q_j).
\]
Require the difference \(p_k-q_k\) to equal the first product coordinate minus the second and third plus the fourth. On the orbit the product formulas give exactly \(m_i m_j\), including for repeated input variables. For each remaining affine-linear equation of the circuit, including the addition equations, use a fresh four-dimensional block with both input coordinates constrained to zero. Equate its product coordinate to the left-hand side of that equation. On the orbit this product is zero. The circuit already contains the four-square equations that impose any required nonnegativity.

These linear constraints define a nonempty affine target for every \(e,n\). In the ambient vector space the product coordinate on a block is an independent coordinate. First solve the two input-difference equations for their \(p\) coordinates. Solve each fresh block's input equations for its two input coordinates. For a multiplication constraint solve for its first product coordinate, and for an affine constraint solve for the assigned product coordinate. Every pivot has coefficient one. All other coordinates are free. Setting them to zero gives a target point \(v_0+ev_1+nv_2\), and the space of free differences is a fixed \(V\). These elimination steps concern the target equations on ambient coordinates, so they do not require an integer solution of the circuit.

An orbit hit supplies the \(m_h\) satisfying the very equations used to make the slots of \(L\). Conversely, take an integer solution, choose the nonnegative positive and negative parts on the two-dimensional blocks, and choose the forced input exponents on the four-dimensional blocks. This produces an orbit hit with nonnegative exponents. The same argument interpreting signed exponents proves the converse for that domain. The Manin-incidence theorem now gives the displayed equality of decision predicates. A circuit value used many times affects only the linear target equations, so repeated use does not increase the rank of any generator.

The same blocks also define a projective orbit problem. Interpret each integral matrix as an endomorphism of the corresponding power of \(E\), and replace each integer coordinate \(m\) of the start vector by \(mP\). Every \(U_i\) is an automorphism, and the block formulas hold in \(\mathbb Z P\). The pivot equations still solve over \(E\) as morphisms when the two input parameters are arbitrary \(t,s\in E\). Thus the target translates in this projective orbit problem form a fixed family of closed smooth geometrically integral subvarieties isomorphic over \(E^2\) to \(E^{d'}\times E^2\) for some \(d'\). These are translates of one connected abelian subvariety, with exactly the stated orbit incidence at \((eP,nP)\).

The cutoff concerns a family of commuting generators and translated subspace targets. \cite{SY} establish exponential-polynomial return-set realization and undecidability for commuting torus endomorphisms. \cite{GTZ} ask for finite-union structure of return sets and give counterexamples, including variants for powers of an elliptic curve. For a single square-zero generator the linear decision proof above applies at any rank.

\subsection{Uncountable closures of real parameter sets}

Let \(L_{(eP,nP)}\) be the fixed smooth family of translates in \(Y^N\), indexed here by \(e,n\in\mathbb N\). The family construction gives
\[
 W_e=\{n\geq 0:L_{(eP,nP)}\text{ intersects }[a^N]\},
 \qquad
 H_e=\{x(nP):n\geq 1,\ n\in W_e\},
\]
On the entire real fibre at first parameter \(eP\), the successful second parameters are precisely the \(nP\) with \(n\in W_e\), by the input guards. Thus \(H_e\) is the affine elliptic coordinate image of the full real parameter locus on that fibre. Here \((W_e)_e\) is the effective enumeration of the c.e. subsets of \(\mathbb N\) realized by the incidence. The set
\[
 \{e: \overline{H_e}^{\,\mathbb R}\text{ is uncountable}\}
\]
is \(\Sigma^1_1\)-complete under computable many-one reductions.

For the upper bound, an arithmetically checkable function witness assigns a nonempty closed rational interval \(J_\sigma\) to each finite binary string \(\sigma\). Require each child to lie in the interior of its parent, require siblings to be disjoint, bound each diameter by \(2^{-|\sigma|}\), and require the interior of every \(J_\sigma\) to meet \(H_e\). This last test is arithmetic: it asks for \(n\geq 1\) enumerated in \(W_e\) with its exactly computed rational elliptic coordinate inside the interval. A witness gives a different intersection point of the nested intervals for every infinite binary sequence. The diameter and intersection requirements put all these points in \(\overline{H_e}\). Conversely, an uncountable closed subset of \(\mathbb R\) has a nonempty perfect subset. Start with a rational interval of diameter at most \(1\) whose interior meets that subset. At every node pick two distinct perfect-set points in its interior and two disjoint smaller rational intervals around them. Each chosen interior meets \(H_e\) by the definition of closure. This proves the upper bound by the closed-set form of the Cantor--Bendixson theorem. \cite{Kechris}

For hardness, start with a computable tree \(T\subseteq\mathbb N^{<\mathbb N}\), closed under initial segments. Ill-foundedness of these trees is \(\Sigma^1_1\)-complete in the uniform form of Kleene normal form. Couple every node \(\sigma\in T\) with all binary words \(\tau\) of the same length. For each coordinate \(j<|\sigma|\), write a ternary block consisting of \(\sigma_j\) copies of \(0\), followed by \(2\), then \(2\tau_j\). Concatenate these blocks and continue with zeros forever. Embed the resulting sequences of ternary digits into the real interval \([9/4,11/4]\) by the usual ternary sum followed by the affine map \(u\mapsto 9/4+u/2\). Let \(E_T\) be the set of these finite-code points, which are rational. The ternary coding on \(\{0,2\}^{\mathbb N}\) is injective, since a first difference at position \(k\) contributes \(2\cdot3^{-k}\) and the remaining positions contribute at most \(3^{-k}\) in the opposite direction. It is continuous, so it is a homeomorphism onto its compact image after the affine rescaling. \cite{Kleene}

If \(T\) has an infinite branch, its digit blocks with any infinite sequence of binary labels yield a different element of \(\overline{E_T}\) for each label sequence. Each such point is the limit of the finite-code points from its prefixes. For the reverse implication, parse any ternary digit sequence in the closure of the finite-code sequences. Any parsed finite block prefix occurs in some finite code, since its digit cylinder is open in \(\{0,2\}^{\mathbb N}\). If infinitely many blocks can be parsed, their natural-number entries form a branch of \(T\). If parsing stops after finitely many blocks, all remaining digits are zero, since any further delimiter would have a following label digit. Such a sequence is itself a finite code continued with zeros. Thus when \(T\) is well-founded the closure of \(E_T\) is countable.

To realize this closure test with the elliptic readout, enumerate a c.e. set of positive integers as follows. At stage \(k\geq1\), handle all nodes \(\sigma\in T\) of length at most \(k\) with entries at most \(k\), and every binary label word of the corresponding length. For each resulting finite-code point \(z\), search for \(n\geq1\) with \(x(nP)\in(2,3)\) and \(|x(nP)-z|<2^{-k}\), and enumerate one such \(n\). The search is effective using rational elliptic addition and comparison. It terminates because \(E(\mathbb R)\) is a circle and positive multiples of the infinite-order point \(P\) are dense, so their \(x\)-coordinates are dense in \((2,3)\). Every finite-code point is approached at arbitrarily late stages. Conversely, any point in the closure of the output readout that avoids the countable set of output points is a limit of samples from stages tending to infinity, since each stage contributes only finitely many samples. Their distances to \(E_T\) tend to zero. Consequently the two closures coincide outside the countable set of output points, and uncountability of the output closure is equivalent to uncountability of \(\overline{E_T}\). The enumeration has an index \(g(T)\) computably obtained from the tree program, and the fixed family realizes \(W_{g(T)}\). This completes the reduction with a single integer parameter for the geometric family.

\section{Quantifier complexity over the complex and real fields}\label{sec:prefix}

\subsection{The real field and its standard integers}

We show first that the internally represented integers \(nP\) can be matched definably with ordinary nonnegative integers on the real line. The real locus of \(y^2=x^3-2\) is a compact connected one-dimensional Lie group, hence a circle. Positive multiples of the infinite-order \(P\) are dense in it. The rational numbers \(f(t)=x(tP)\), for positive integer \(t\), are consequently dense in the interval \((2,3)\). Their exact signed numerators and positive denominators are computable from \(t\), by rational elliptic arithmetic. The graph of that computation is first-order definable inside the interpreted standard integers. \cite{Hus}

For an ambient real \(r\) and an internally represented rational \(q_0\), both in \((2,3)\), the following formula expresses \(r<q_0\): there exists an internal positive \(t\) whose actual elliptic coordinate satisfies \(r<x(tP)\) in the real field and whose internally computed fraction satisfies \(f(t)<q_0\) in the interpreted arithmetic. Density gives both directions. Reversing the two inequalities expresses \(q_0<r\). Their joint failure identifies equality across the two sorts. Order is definable in the real field. For an ambient \(m>0\), compare \(2+1/(m+1)\) with the internally computed \(2+1/(n+1)\) for some internal \(n\ge1\). They agree exactly for the ordinary positive integers \(m=n\). Adding zero defines the actual subset \(\mathbb N\subset\mathbb R\).

The field with this subset can quantify over all subsets of \(\mathbb N\). For instance encode a subset by the real \(\sum_{k\ge0}d_k5^{-k-1}\), with digit 3 for membership and 1 otherwise. Integer arithmetic defines powers of 5, and comparisons with rational endpoints recover each digit without endpoint ambiguity on these codes. One can quantify over arbitrary reals in \([0,1]\) using the digit-3 test, identifying two codes extensionally. Every subset occurs. Conversely standard second-order arithmetic codes reals by fast Cauchy sequences of rationals and translates field operations and order. A chain can be described by integer lengths and degrees and a set coding its finite list of real coefficients. This translates the binary \(R_Y\) predicate as well as \(U_a\); hence the upper bound matches the lower bound.

In fact both predicates are definable in the real field with \(\mathbb N\) named. To implement the preceding chain description inside that field, one real codes a subset of \(\mathbb N\) as above. A fixed arithmetic pairing function can therefore code tables of digits for finitely many arbitrary real numbers, after a semialgebraic injection of the line into \((0,1)\). The equality of a decoded digit sequence to a specified real can be checked by comparison to every rational interval of the successive prefixes, using the named standard integers. This permits quantification over finite arrays of field coefficients of unbounded length, evaluation of a coded finite list of polynomial operations by a coded table of intermediate results, and verification of each curve and endpoint. It proves interdefinability. This coding principle is classical for the real field with the integers named. \cite{HT}

\subsection{The complex field}

For every \(s\geq 1\), the set of true prenex sentences of \((\mathbb C,U_a)\) with at most \(s\) alternating quantifier blocks starting existentially is \(\Sigma^0_{s+1}\)-complete under computable many-one reductions. Starting universally gives \(\Pi^0_{s+1}\)-completeness. The matrix may contain negated predicate atoms. The same assertions hold with \(R_Y\) in place of \(U_a\).

Fix a projective embedding \(Y\subseteq\mathbb P^M\) over \(\mathbb Q\). Represent each point by its unique homogeneous coordinate vector whose first nonzero entry is \(1\). Validity is quantifier-free in the field, by taking the disjunction over positions of the first nonzero entry and testing the homogeneous equations of \(Y\). The expanded field names a relation on these coordinate tuples, false on invalid tuples. Thus quantification over points uses a quantifier-free guard, and equality of valid point codes is coordinatewise equality. The field language may use rational constants. To eliminate them, let \(E(\bar c)\) be the conjunction of their defining linear equations over \(\mathbb Z\), which has a unique solution. In an existential first block quantify \(\bar c\) there and conjoin \(E\) to the matrix. In a universal first block quantify \(\bar c\) there and use \(E\) as antecedent. Either choice preserves the prefix. In the lower constructions regular maps on projective varieties are used through their polynomially described graphs and finitely many chart restrictions. Nonvanishing for each chart restriction is positive existential by using an inverse witness. All those witnesses are introduced before the final prenex conversion.

For the upper bound, choose a countable algebraically closed \(L\subseteq\mathbb C\) of countably infinite transcendence degree over \(\mathbb Q\). It has a computable field presentation, given by a computable algebraic closure of a rational function field in countably many independent variables. On \(L\)-points the predicate \(R_Y\) is computably enumerable. For each fixed length and choice of degrees of the rational curves, the existence of a chain is a field formula over its endpoints. The formula quantifies homogeneous coordinate polynomials, tests the identities defining \(Y\), tests absence of common projective zeros, and tests the rational parameter values joining consecutive endpoints. Algebraically closed field quantifier elimination decides this bounded test. It also shows that equivalence between \(L\)-points computed in \(\mathbb C\) descends to \(L\), so this enumeration computes the restriction of the expanded predicate. The unary class uses the same test with one endpoint fixed. \cite{Rabin}

The inclusion of the expanded \(L\) in the expanded \(\mathbb C\) is elementary. For any finite parameter tuple in \(L\) and any finite witness tuple in \(\mathbb C\), embed the field that they generate over \(\mathbb Q\) into \(L\), fixing the parameters. One first chooses the images of a finite transcendence basis over the parameter field in \(L\), and then extends across the finite algebraic extension. The embedding extends to an automorphism of \(\mathbb C\) by extending to algebraic closures and matching the remaining transcendence bases. The automorphism preserves rational-chain equivalence and fixes the rational anchor. The Tarski--Vaught test now applies. On the computable presentation of \(L\), evaluation of an arbitrary quantifier-free matrix is decidable relative to the halting set, since the field atoms are computable and the chain atoms are computably enumerable. An \(s\)-block existential-first number prefix over this oracle gives a \(\Sigma^0_{s+1}\) set. The universal-first case is dual.

For the lower bound, let \(C(\bar n)\) be any computably enumerable predicate of a fixed finite tuple of natural numbers. The identity language of the fixed universal word-equivalence group admits a computable map \(\bar n\mapsto w_{\bar n}\) satisfying \(C(\bar n)\) exactly when \(w_{\bar n}=1\) in the group. Indeed, a c.e. set can be made one equivalence class with a distinguished element, and all other elements singleton classes. Universality reduces this relation to word equality. Comparing the image of an input to the fixed image of the distinguished element gives the required identity word. In the marked orbit, the vertex \(j(A_{w_{\bar n}}b)\) belongs to \(U_a\) exactly when \(C(\bar n)\). The integer matrix entries of \(A_{w_{\bar n}}\) are a total computable function of \(\bar n\). Their graph has a positive existential definition from the interpreted arithmetic by the Davis--Putnam--Robinson--Matiyasevich theorem, with signed outputs represented by differences of natural numbers when necessary. Each coordinate of \(A_{w_{\bar n}}b\) is the corresponding signed integer multiple of \(P\), so the graph of \(\bar n\mapsto j(A_{w_{\bar n}}b)\) has a positive existential definition with exactly one resulting point. Adding the negative literal \(\neg U_a\) about that point defines \(\neg C\) by an ordinary existential formula on the interpreted natural numbers. Adding the positive literal gives the corresponding positive existential definition of \(C\). \cite{NS} \cite{Mat}

For input reductions, natural numerals are written effectively on the internal sort by elliptic addition. Equivalently their normalized rational point coordinates can be computed from the input before forming the sentence. Every \(\Sigma^0_{s+1}\) predicate has an \(s\)-block existential-first number prefix followed by a co-c.e. matrix if the last block is existential, or a c.e. matrix if the last block is universal. In the first case translate the matrix by the ordinary existential definition just obtained for co-c.e. predicates. In the second translate it by the negation of the existential definition of its complement. The matrix witnesses then join the existing last block. The natural-number guard on a coded field tuple is positive existential. An existentially quantified code introduces the guard witnesses into the same existential block. For a universally quantified code, the implication from an existential guard is equivalent to universally quantifying its witnesses and using the quantifier-free guard as an antecedent. Thus the domain restrictions also preserve the block count. This gives the required many-one reduction, and complementation gives the universal-first case. The use of the binary relation in this argument substitutes \(R_Y(a,-)\) for \(U_a\). Translation of formulas in the countable elementary presentation into arithmetic gives an upper bound of true first-order arithmetic for the entire complex theory. The interpreted standard integers give the reverse reduction. The finite-prefix upper and lower proofs also apply over every fixed computably presented characteristic-zero field, with c.e. chain testing there by enumeration of coefficients and the univariate gcd test for absence of basepoints, including the point at infinity.

\subsection{The real quantifier hierarchy}

Use the normalized finite chart presentation of \(U_a\) from the complex theorem, now over \(\mathbb R\). True ordinary existential sentences of \((\mathbb R,U_a)\) are \(\Sigma^0_2\)-complete. For each \(s\geq 2\), true prenex sentences with at most \(s\) alternating blocks starting existentially are \(\Sigma^1_{s-1}\)-complete in the effective analytical hierarchy. Universal-first sentences give the dual degrees. The lower bounds use computable many-one reductions. The analytical degrees use quantification over all reals, as in the usual standard model of second-order arithmetic.

\subsubsection{Eliminating a single block into arithmetic in the real parameters}

The class \(U_a\) in normalized point coordinates is a computably enumerable union of closed real algebraic sets defined over the real algebraic numbers. Indeed, every chain from \(a\) stays in the graph fibre. On vertices it follows the finite list of automorphisms and isogenies and their backward edges. All vertices reachable from the rational anchor are real algebraic. Forward evaluations are effective, and each isogeny has finite preimages computable over the real algebraic numbers. Enumerate all vertices so reached and each edge incident to one of them. An incident conic has a real endpoint and is a projective line over \(\mathbb R\). Its entire real point set is therefore reached. The same holds for the line image of a loop. The graph construction shows that these edges and vertices exhaust the class. In normalized coordinates the real point set of a projective algebraic component is a finite union of closed affine algebraic sets. In each chart impose the linear equations setting earlier coordinates to zero and the first nonzero coordinate to one, then use the homogeneous equations of the component. The component descriptions are effective by algebraic elimination from their graph-fibre data. Denote the resulting list by \((C_j)_j\).

Consider an existential formula with real parameters \(\bar x\), an existential tuple \(\bar y\), and a quantifier-free matrix. Split the matrix into finitely many conjunctions of literals. For each conjunction enumerate one \(C_j\) for each positive occurrence of \(U_a\) and impose membership in it. The remaining field conditions and these positive tests define a semialgebraic family \(S(\bar x,\bar y)\). Each negative occurrence asks that one polynomial tuple in \((\bar x,\bar y)\) avoid every \(C_j\).

Apply effective cylindrical algebraic decomposition to \(S\), taking the parameter coordinates first and using the decomposition with constant root multiplicities on the sections. This gives finitely many semialgebraic families of cells, with every nonempty fibre a connected real analytic manifold. For this analytic property one uses the usual recursive sections and sectors of cylindrical decomposition. A section is given by a real root of constant multiplicity \(m\) of a nonzero polynomial on the lower cell. Its \((m-1)\)-st derivative in the last variable has a simple root there, so the section is locally analytic by the implicit function theorem. Sector interiors are open in the product of the lower cell with the line. Restricting the construction fibrewise over the parameter coordinates gives the same analytic and connected cell description. All cell membership formulas can be produced over the real algebraic numbers with \(\bar x\) left as variables. \cite{BPR}

Fix a nonempty fibre cell \(N\). For each negative literal and each \(j\), the preimage of \(C_j\) is cut out on \(N\) by finitely many real analytic equations. This is closed relative to \(N\). If it is proper, at least one equation is nonzero somewhere. By the identity theorem on the connected analytic manifold, its zero set has empty interior, so the preimage is nowhere dense. Consequently the negative conditions have a simultaneous solution in \(N\) exactly when none of these preimages is all of \(N\), by the Baire category theorem. Whether an individual preimage contains its whole fibre cell is a semialgebraic predicate on \(\bar x\), computed by field quantifier elimination. This also applies to zero-dimensional cells.

Truth of the original existential formula at \(\bar x\) thus amounts to finding a disjunct, a finite list of the enumerated positive components, and a nonempty cell, such that no component enumerated at any stage contains the whole cell for any negative occurrence. For effective uniformity use the stage of enumeration to encode every component choice, and enumerate the components for the negative occurrences by stages as well. The semialgebraic predicates in this test are uniformly arithmetic in fast Cauchy names of \(\bar x\). Polynomial signs and equalities with real algebraic coefficients are arithmetic in such names, and the effective decomposition and quantifier elimination leave the parameters free throughout. It follows that truth of an existential block, and by complementation of a universal block, is arithmetic in its real parameters, uniformly in the formula. With no parameters, the same \(\exists\)-choice followed by the \(\forall\)-stage test is \(\Sigma^0_2\), since each algebraic containment test is decidable. The ordinary existential lower bound follows from the co-c.e. matrix construction in the complex theorem, which works over \(\mathbb R\) as well.

For \(s\geq 2\), eliminate the innermost block into arithmetic in the earlier real variables by the preceding equivalence. Represent each earlier real variable by a fast Cauchy name, with the validity of a name arithmetic. Each original quantifier block is then one block of second-order quantifiers. The resulting arithmetical matrix gives the \(\Sigma^1_{s-1}\) upper bound. Classical negation gives the dual upper bound.

\subsubsection{A real coding domain with a universal definition}

We give a uniform coding of Baire space inside the real interval \((2,3)\). Write
\[
 q(m)=x(mP)\qquad(m\geq 1).
\]
The \(q(m)\) are computable rationals and are dense in \((2,3)\), by the circle structure of \(E(\mathbb R)\) and the infinite order of \(P\). In the expanded field, comparison of \(r\in(2,3)\) with an internal rational \(v\in(2,3)\) is positive existential in either strict direction. For \(r<v\) choose an internal positive \(m\) with \(r<q(m)\) in the field and \(q(m)<v\) in the interpreted integers, representing the rational \(q(m)\) there by its exactly computed numerator and denominator. Density proves both directions of the equivalence. The other strict inequality works by reversal. The computations and order tests in interpreted arithmetic are positive existential by Diophantine representability. Field strict order is positive existential in the real field, using nonzero squares.

Construct a computable system of nondegenerate closed rational intervals \(J_\sigma=[l_\sigma,r_\sigma]\) indexed by \(\sigma\in\mathbb N^{<\mathbb N}\), with \(J_{\varnothing}\subset(2,3)\). For each node pick
\[
 c_\sigma=q(m_\sigma)\in(l_\sigma,r_\sigma)
\]
by rational search. Choose rational \(d_\sigma>0\) less than both \(r_\sigma-c_\sigma\) and \(2^{-|\sigma|-1}\). For each \(n\geq0\), put \(J_{\sigma^\frown n}\) strictly inside
\[
 (c_\sigma+d_\sigma 2^{-2n-2},\ c_\sigma+d_\sigma 2^{-2n-1})
\]
with rational endpoints. The closed child intervals are pairwise disjoint, and their only possible accumulation when \(n\) tends to infinity is the parent centre. The diameter of an interval at depth \(k\) is at most \(2^{-k}\). A branch therefore has a unique limit, lying in the interior of each nonfinal prefix interval. Distinct branches have distinct limits. No branch limit is a centre, since every child lies away from its parent centre, and different subtrees are disjoint.

Let \(K\) be the closure of the centres. It consists precisely of the centres and the branch limits. For this, within each parent interval a limit of centres either is its centre or belongs to one of the closed child intervals. A sequence in children of unbounded index converges to the parent centre, while for bounded indices some one child occurs along a subsequence. Iterating for a point that is never a centre gives an infinite branch. Conversely, a branch limit is approached by the centres of its prefixes.

Here \(K\) is effectively closed. At stage \(k\geq1\) use the finitely many nodes of depth at most \(k\) whose entries are all \(<k\). Keep the whole interval at depth \(k\). At each shallower retained node keep the closed interval of radius \(d_\sigma 2^{-2k}\) about its centre. This covers all centres. A longer node either has a retained prefix of depth \(k\), or its first omitted child has index at least \(k\) and lies within the stated radius of its retained parent. The resulting finite closed rational cover \(F_k\) contains \(K\), and every point of \(F_k\) is within \(2^{-k}\) of a retained centre. Thus \(K=\bigcap_{k\geq1} F_k\). Rational open intervals with endpoints in \((2,3)\) whose closures are disjoint from some \(F_k\) give an effective enumeration of the exterior of \(K\) inside \((2,3)\).

Membership in this exterior is positive existential in the expanded real field. Choose an internally coded enumerated interval and use the two strict rational comparisons above. Membership in the countable centre set is also positive existential. Choose a node, compute its index \(m_\sigma\) in interpreted arithmetic, and check actual equality \(r=q(m_\sigma)\) using the field coordinate of that elliptic point. Thus the validity of \(r\) as a Baire-space code, namely
\[
 r\in(2,3)\cap\bigl(K\setminus\{c_\sigma:\sigma\in\mathbb N^{<\mathbb N}\}\bigr),
\]
has a universal definition with quantifier-free matrix. In the pure ring language the complement of the fixed interval guard is existential, since a weak real inequality is a square test. On valid codes the prefix condition \(\sigma\prec f\) is just \(r\in\operatorname{int}J_\sigma\) for the branch \(f\) coded by \(r\). This too is positive existential, using the computed rational endpoints. The empty prefix can equivalently be tested by membership in the interior of the root interval.

\subsubsection{Analytical hardness with no additional block loss}

An effectively open subset of a finite product of Baire spaces is an effective union of product cylinders specified by finite prefixes. On valid real codes its pullback is positive existential. Choose an enumerated product cylinder and test the required prefix in each coordinate. An effectively closed set is therefore represented on valid codes by a universal formula, taking the complement of the effectively open complement. The computation from the open or closed index to the corresponding field formula is uniform, by Diophantine representation of the finite computations.

For the two-block lower bound, reduce from ill-foundedness of a computable tree \(T\subseteq\mathbb N^{<\mathbb N}\). Choose one real \(r\) and require its code to be valid and to avoid each prefix cylinder with prefix outside \(T\). This is one real existential quantifier followed by a universal block over field variables. By the interval construction it holds exactly when \(T\) has an infinite branch, and the reduction is effective. This gives \(\Sigma^1_1\)-completeness at two blocks. \cite{Kleene}

For the general lower bound put an arbitrary \(\Sigma^1_n\) predicate into alternating Baire-function quantifiers, beginning existentially. The terminal matrix may be taken effectively closed when the last function block is existential and effectively open when it is universal. To see the closed case, put the arithmetical matrix in number prenex form. Skolemize its existential number choices by one extra Baire function of the earlier universal numbers. The remaining universal number test is effectively closed in the tuple of functions. A failure uses only finitely many oracle values, so the failing product cylinders can be enumerated. The Skolem function joins the last existential Baire block using a recursive pairing of functions. For a last universal block, apply this construction to the negated terminal matrix and take its complement, producing an effectively open matrix. This is the effective product normal form needed here.

Replace each Baire variable with a real code. Its validity has the form \(\forall w\,V_0(r,w)\) with \(V_0\) quantifier-free. For an existential real quantifier conjoin validity. When the next block is universal, place \(w\) in that next block, which preserves the equivalence. For a universal real quantifier use implication from validity. Its negation is \(\exists w\,\neg V_0(r,w)\), so when the next block is existential place \(w\) in that block. A block with several code variables handles all of their validity witnesses together. These moves use that the quantified field is nonempty. At the final original block the closed matrix is universal if that block is existential, and the open matrix is existential if that block is universal. The final validity witnesses and the terminal matrix witnesses therefore combine into one appended block of the opposite type. All quantification in the translated sentence is over the full real field. The validity conditions enforce exactly the original Baire domains. This gives a computable translation to \(n+1\) alternating field blocks. With \(n=s-1\) it matches the upper bound at every \(s\geq2\).

\section{Local fields, all fields, and finite reductions}\label{sec:other}

\subsection{Finite extensions of a fixed local field}

Fix a prime \(p\). For every finite extension \(K/\mathbb Q_p\), the full first-order theory of \((K,U_a)\) is computably many-one equivalent to true full second-order arithmetic. The common first-order theory of all these expanded finite extensions has the same degree. Both conclusions also hold with \(R_Y\) in place of \(U_a\). In both expansions the actual subset \(\mathbb N\subseteq K\) is definable uniformly across the finite extensions of this fixed \(\mathbb Q_p\). The algebraic models are the fixed \(Y/\mathbb Q\) and its rational anchor. The characteristic-zero trace and its integer interpretation apply over these fields without change.

By the uniform valuation-ring definition of Cluckers, Derakhshan, Leenknegt and Macintyre, one parameter-free ring formula defines \(\mathcal O_K\) in every finite extension of \(\mathbb Q_p\). It follows that balls and comparisons of valuations are definable by the same formulas in all these fields. \cite{CDLM}

For positive integers \(n\), let \(f(n)=x(nP)\in\mathbb Q\), with \(x\) the affine coordinate on \(E\). The rational numerator and denominator of \(f(n)\) are computable from \(n\), so this computation is definable in the internally interpreted standard arithmetic. The same rational number is available as an actual field element by taking the affine coordinate of the code for \(n\). 

Let \(C\) be the closure in \(K\) of the actual \(f(n)\) with \(n>0\). It is first-order definable by the ball criterion for closure. It lies in the closed subfield \(\mathbb Q_p\) and contains an open \(\mathbb Q_p\)-ball. Indeed, \(E(\mathbb Q_p)\) is compact, and a positive multiple \(hP\) lies in an open subgroup on which the elliptic formal logarithm is an analytic isomorphism to an open subgroup of \(\mathbb Q_p\). The logarithm of \(hP\) is nonzero, so the closure of its nonnegative multiples contains an open subgroup. The sequence \(P+nhP\), \(n\ge0\), therefore has closure containing a neighborhood of \(P\). The coordinate \(x\) is locally analytically invertible at \(P=(3,5)\), since \(y(P)\ne0\). This proves the assertion about \(C\). It also shows that the formula for
\[
 \left\{\frac{x_1-x_2}{x_3-x_4}:x_i\in C,\ x_3\ne x_4\right\}
\]
defines \(\mathbb Q_p\) inside \(K\). All such ratios belong to \(\mathbb Q_p\), and any element of \(\mathbb Q_p\) is a ratio of two differences from a single ball in \(C\), by choosing the denominator sufficiently small and nonzero.

Choose \(c=3=x(P)\) and \(d=p^r\) with \(r\ge0\) such that the closed ball \(I=c+d\mathbb Z_p\) lies in \(C\). This is possible because the ball provided above is a neighborhood of \(x(P)\). The closure of the \(f(n)\) is the same subset of \(\mathbb Q_p\) in every finite extension, so \(c,d\) and the defining formula for \(I\) are independent of \(K\). For an actual \(q\in I\) and an internal rational \(q_0\in I\), test equality by requiring that they have the same membership in every ball
\[
 \{z:|z-f(i)|_p<|f(i)-f(j)|_p\},\qquad i,j>0,\quad f(i)\ne f(j).
\]
Membership of \(q\) is a field formula using the valuation ring. Membership of \(q_0\) is computed in the internal rational arithmetic, where comparisons of \(p\)-adic valuations of rational numbers are computable. These balls distinguish any two distinct points of \(I\). If their mutual distance is \(s>0\), choose a center \(f(i)\) within distance \(s/p\) of one of them, and choose \(f(j)\) at distance \(s/p\) from \(f(i)\). Both choices can be made in \(I\) because the \(f(n)\) are dense there and the sphere of that radius about \(f(i)\) is open. The resulting ball contains one point and omits the other. Membership in \(I\) and all these comparisons can equivalently use the absolute value induced from \(K\), since the ordering of values on \(\mathbb Q_p\) is the same. Comparing the actual value \(c+dm\) to the internal rational \(c+dn\) for some internal \(n\ge0\) now defines exactly the actual \(m\in\mathbb N\).

Every subset \(S\subseteq\mathbb N\) is coded by the \(p\)-adic integer \(\sum_{n\in S}p^n\). To define the digit at \(n\), compute \(p^{n+1}\) in the actual standard integers and use the unique integer \(0\le r<p^{n+1}\) congruent to the code modulo \(p^{n+1}\mathbb Z_p\). Reading digit \(1\) defines a subset for each code, and every subset occurs. This interprets full standard second-order arithmetic, with equality of sets interpreted extensionally. Conversely, by approximation and Krasner's lemma, \(K\) has a presentation \(\mathbb Q_p[T]/(g)\) for a fixed monic \(g\in\mathbb Q[T]\) irreducible over \(\mathbb Q_p\). Standard second-order arithmetic codes \(\mathbb Q_p\) by Cauchy sequences of rationals and hence codes this finite coefficient-vector model of \(K\) and its field operations. It expresses the existence of a finite rational chain by quantifying lengths, degrees, endpoint parameters and coefficient arrays. For fixed lengths and degrees the homogeneous polynomial equations, basepoint freeness, and endpoint conditions are field formulas. Translating each given sentence yields the reverse effective reduction. For this individual-theory reduction, \(p\) and \(g\) are fixed. For \(R_Y\), the lower reduction uses the rational anchor, and the upper reduction allows two arbitrary endpoints.

For the common theory, the lower reduction is the same formula in every finite extension at the fixed prime \(p\). The valuation comparison, the ball \(I\), the recovery of actual natural numbers and the digit coding all use the same formulas. Thus a sentence of full second-order arithmetic is true exactly when its translation holds in every expanded finite extension. For the upper reduction, quantify in second-order arithmetic over natural-number codes for all monic rational polynomials irreducible over \(\mathbb Q_p\), and apply the translation of field elements, chain predicates and the given sentence to each quotient \(\mathbb Q_p[T]/(g)\). Irreducibility is expressible by excluding factorizations of strictly smaller positive degrees with coefficients coded as \(p\)-adic numbers. The degree of \(g\) can vary because the finite coefficient vectors are coded as finite arrays. Krasner's lemma ensures that these presentations exhaust the finite extensions, and duplicate presentations do not affect universal truth.

Derakhshan and Macintyre asked for decidability of the common theory of all finite extensions of a fixed \(\mathbb Q_p\) in the language of rings. The conclusion here gives an exact degree for the version with the named rational-chain predicate. Kartas treats an asymptotic version with a valued-field cross-section. \cite{DM} \cite{Kartas}

\subsection{Validity over all characteristic-zero fields}

The set of first-order sentences true in \((K,U_a)\) for \textbf{every} extension \(K/\mathbb Q\) is \(\Pi^1_1\)-complete under computable many-one reductions. The same conclusion holds for \(R_Y\) in place of \(U_a\).

For the upper bound, apply downward L\"{o}wenheim--Skolem to the expanded field. A countable elementary substructure \(L\) is also an elementary subfield in the field language. Its restricted chain predicate is its intrinsic geometric predicate over \(L\). In fact, a chain over the larger field has finite length and specified finite degrees. The field formula asserting the existence of a chain with those bounds and with endpoints in \(L\) then holds in \(L\). The reverse implication is by field extension. This also works for the one fixed anchor, whose coordinates are rational. Thus it suffices to test all expansions on countable fields.

A set of natural numbers can code a countable field on domain \(\mathbb N\) by tables for its operations. The condition of being a characteristic-zero field is arithmetic in these tables. The intrinsic chain predicate is arithmetic by a search through finite witnesses. Basepoint freeness is checkable by the polynomial gcd on the affine chart and separately at infinity. Universally quantify both a field code and a set coding satisfaction for the first-order formulas of its expansion. The condition that the latter obeys all Tarski clauses on formula and assignment codes is arithmetic relative to the field code. For every valid field code there exists a satisfaction code in full standard second-order semantics. The assertion that for every such pair the input sentence is true is therefore \(\Pi^1_1\).

For the lower bound, use the real expansion's formula for the actual \(\mathbb N\) and its real digit coding of subsets of \(\mathbb N\). Write \(M(z,n)\) for the resulting fixed first-order membership formula, taking \(n\) on the standard internal integer sort. For example over \(\mathbb R\) encode a subset by a base-\(5\) real with digit \(3\) at members and digit \(1\) elsewhere. The actual standard integers handle the digit positions and powers of \(5\), and interval comparisons recover each digit. Over \(\mathbb R\), every subset is represented. Substitute this same literal formula \(M\) over each characteristic-zero field. For any scalar parameter \(z\) it defines some actual subset of the internal standard natural numbers, without requiring any interpretation as a radix expansion in that field.

Given a sentence with universal set quantifiers followed by an arithmetic formula, translate each set variable to a field parameter, each membership test to \(M\), and all number quantifiers and operations to their standard internal interpretations. If the original sentence is true, the translation holds in every expanded field, because every parameter tuple represents a tuple of genuine subsets of the standard natural numbers. If it is false, a counterexample tuple of sets can be encoded in \(\mathbb R\), so the translation is not in the common theory. The universal-set fragment of true second-order arithmetic is \(\Pi^1_1\)-complete. This proves the lower bound. Use \(R_Y(a,-)\) in this argument if the binary language is used.

\subsection{The cyclic rings in good reductions}

Use the same simply connected \(Y\) and an embedding from the restriction of
\[
 A=\mathcal O_{\mathbb P^m}(1)\boxtimes\mathcal O_D(b),\qquad b\ge3.
\]
This polarization is the restriction of an ambient very ample bundle and can be chosen on the already constructed variety. For this specialization statement use the predicate \(U_a^{\le2}\) for the class of \(a\) under chains whose constituent projective-line maps each have \(A\)-degree at most two. In characteristic zero it agrees with \(U_a\). Indeed every chain from \(a\) stays in \(Z\), and there its steps can be replaced by traversals of the embedded edge conics or of the line at any loop. This also reaches the interior rational points of an edge since its image is a line or a smooth conic with a rational point.

Spread out the smooth projective data, the rational anchor, the elliptic group, the morphisms and projective coordinate blocks giving \(Z\), and its scheme-theoretic identity with the fibre over the designated point of \(D\), after removing finitely many primes. The proper edge-bundle images still cover \(Z\) set-theoretically after this restriction. For instance the constructible complement of their images in \(Z\) has constructible image in the prime base missing its generic point, hence meeting only finitely many closed points. The very ample systems, endpoint formulas, and mixed-block decoding remain valid on the same good model. On a good fibre in any characteristic a nonconstant projection of a map from \(\mathbb P^1\) to \(D\) contributes at least \(b\) to its \(A\)-degree. The spatial contribution is nonnegative. Consequently every chain of the stated degree limit starting at the anchor stays in \(Z\), so the same graph trace is exact on each good finite field fibre. This argument makes no restriction on rational curves of larger degree in positive characteristic.

Let \(P_p\) be the reduction of \(P\) and let \(N_p\) be its order in \(E(\mathbb F_p)\). The trace on the arithmetic coordinates of the fixed marked slice is exactly \((nP_p,n^2P_p)\) for \(n\in\mathbb Z\), with \(n\) read modulo \(N_p\). Use doubled codes \(2nP_p\). To multiply codes \(2x,2y\), take square trace points \((x,u),(y,v),(x+y,w)\) and return \(w-u-v\). With \(x=nP_p\) and \(y=mP_p\), the result is \(2nmP_p\). It depends only on the two doubled codes even when \(N_p\) is even. In fact two integer labels have the same doubled code exactly when their difference is divisible by \(N_p/\gcd(N_p,2)\). Addition is elliptic addition, zero is \(O\), and one is \(2P_p\). The fixed positive existential interpretation therefore gives the cyclic ring
\[
 \mathbb Z/\bigl(N_p/\gcd(N_p,2)\bigr)\mathbb Z.
\]
The same doubled-code formulas give \(\mathbb Z\) in characteristic zero.

For every sufficiently large integer \(n\), some good prime \(p\) has \(N_p=2n\). Apply Silverman's primitive divisor theorem to the denominator of \(x(2nP)\) on an integral minimal Weierstrass model. A primitive prime divisor divides that denominator and no denominator of \(x(jP)\) for \(1\le j<2n\). Each prime excluded from the good model can be primitive at only one index, so all primitive primes supplied for sufficiently large indices are good. At such a good prime, divisibility of the denominator of \(x(jP)\) is equivalent to \(jP_p=O\). The primitive index is therefore exactly \(N_p\). This gives every sufficiently large cyclic ring, including even moduli, from the same bounded-degree class. \cite{Sil}

The eventual first-order theory of these interpreted rings over the good primes is decidable. A fixed finite order \(N_p\) occurs at only finitely many primes, because the sections \(N_pP\) and \(O\) are distinct on the generic fibre. The same follows for a fixed doubled-code modulus, since there are at most two possible orders. A ring sentence thus holds at all but finitely many good primes exactly when it holds in \(\mathbb Z/n\mathbb Z\) for all sufficiently large \(n\).

For this last decision, use the adelic interpretation of cyclic rings in the solution of Ax's Problem 5. It gives a definable ring \(B=\mathbb R\times\widehat{\mathbb Z}\) inside the decidable rational adele ring, and a definable family of parameters \(g\) for which \(B/(g)\) ranges exactly over the rings \(\mathbb Z/n\mathbb Z\) with \(n>1\). The parameters can be required to have nonzero local coordinates, value \(1\) at the real place, and value \(1\) at all but finitely many finite places. The modulus records the finite local valuations. The bad moduli for a sentence \(\varphi\) are finite precisely when they have a common multiple. In the adelic interpretation this says that there is an admissible \(G\) such that for every admissible \(g\) whose quotient fails \(\varphi\), there is \(b'\in B\) with \(G=gb'\). This is an effective first-order sentence of the adele ring. This conclusion concerns the interpreted ring fragment in good reduction. \cite{Ax}

\section{Chain metrics, finite reductions and filling functions}\label{sec:metrics}

\subsection{The word metric and its reductions}

There is a fixed smooth projective geometrically integral variety \(Y/\mathbb Q\) with ample canonical bundle and an effective system of rational marks \(P_w\), indexed by reduced words in a finite alphabet, with these properties.

\begin{enumerate}
\item Over \textbf{every} extension field \(K/\mathbb Q\), Manin \(R\)-equivalence on the marks is the same universal computably enumerable equivalence relation. In particular it is undecidable whether two specified rational points can be joined by a chain of complex rational curves on this fixed variety.
\item Every positive instance has a chain of embedded conics. On the marks, shortest chain length, allowing maps of arbitrarily high degree, is a subgroup word metric. The least total degree of a chain is exactly twice its length minimum. Each bounded-length test is decidable. No computable function of the input words bounds the necessary length on all positive instances.
\item In one smooth projective model outside a fixed finite set of primes, \textbf{every} marked pair is joined over every good residue field. For fixed marks their shortest lengths over these finite fields converge to their characteristic-zero distance in the extended nonnegative integers. In particular a negative instance is joined at every good prime, with shortest lengths tending to infinity.
\item On this same target, equality of the two point maps in the unstable motivic homotopy category and equality after localization of smooth varieties at birational morphisms are each universal for computably enumerable equivalence relations on these inputs.
\end{enumerate}

The words and the coordinates of both points are finite input data. A reduction between equivalence relations is a total computable function on the individual inputs preserving and reflecting equality of classes. A computably enumerable equivalence relation can itself be decidable. Universality means that every such relation reduces to this particular one. These assertions concern two specified points. A variety's rational connectedness is a different predicate about general points.

For the reduction modulo primes, use an abelian base for the smooth envelope. Let \(Z\subset\mathbb P^m\) be the conic graph of the automorphism edges constructed below, as in Section~\ref{sec:geometry}. Choose \(c\) degree-\(a\) generators of its ideal sheaf with \(a>m+1\), taking ample twists if necessary, and an elliptic curve \(C/\mathbb Q\) with rational origin. In \(\mathbb P^m\times C^N\), with \(N>c+m\), take \(c\) divisors of \(\mathcal O(a)\boxtimes H\) restricting to these equations on \(\mathbb P^m\times\{0\}\), where \(H\) is sufficiently ample. Along \(Z\) each transverse derivative row varies freely. Rank failure has codimension \(N-c+1>\dim Z\). Off the prescribed slice, sections vanishing twice on the slice generate first jets. The same incidence counts for each partial intersection give a smooth ample flag over a nonempty rational parameter open. Its final intersection \(Y\) is geometrically connected by the connectedness of ample sections, smooth, and canonically polarized by adjunction since \(ca>m+1\). Its scheme-theoretic fibre at the origin is \(Z\). Use a very ample bundle of the form \(\mathcal O(1)\boxtimes H'\) for degrees on this fibre.

After inverting finitely many primes the origin fibre still has these equations and \(C^N\) is an abelian scheme. In every remaining characteristic a morphism from a projective line to an abelian variety is constant. Thus every rational chain starting at a vertex stays in this one fibre, for arbitrary degrees, including in good reduction. The simply connected envelope of Theorem A serves the characteristic-zero interpretation; this abelian-base construction supplies the further good-reduction assertion.

Apply the conic construction to an abelian vertex variety with just the following automorphism edges. A nonconstant rational curve off the vertices has constant mixed-block label since that label takes values in an abelian variety. It traverses at most one edge. Each edge with distinct endpoints is an embedded conic, and a loop meets only its own vertex. Consequently a shortest graph path realizes the shortest chain, and every chain joining distinct vertices uses total degree at least twice the graph distance: each step with distinct endpoint vertices on an edge has degree at least two, and subdividing a traversal only increases that cost. Steps confined to loops can be deleted. This gives both the metric and its degree counterpart. For the unstable point-map comparison in (4) use the theorem of Cisinski and Kahn for smooth projective varieties in characteristic zero \cite{CK}. For birational localisation use Kahn and Sujatha, Theorem 6.6.3 \cite{KS}.
\subsubsection{From finite presentations to rational points}

Take a finitely presented group with a universal computably enumerable word-equivalence relation. Miller's theorem gives one, and Nies and Sorbi give a construction with uniformly effectively inseparable word classes. Embed it, by Bridson's Theorem B, in a finitely presented group \(G\) with no nontrivial finite quotients. Substitution of the fixed words for the images of generators is a computable reduction, so word equality in \(G\) is still universal. Word equality in a finite presentation is computably enumerable by enumerating products of conjugates of defining relators. \cite{NS} \cite{Src48}

Fix a finite presentation with free group \(F_r\), quotient map \(q\colon F_r\to G\), and kernel \(N_0\). In \(D=F_r\times F_r\) use the subgroup
\[
 H=\{(a,b)\mid q(a)=q(b)\}.
\]
It is generated by finitely many diagonal pairs of free generators and the pairs \((r_j,1)\) for the defining relators. Conjugating by diagonal words produces the entire \(N_0\times 1\), and factoring out a diagonal pair expresses every element displayed above. This is the fibre-product construction of Mihailova. \cite{Mih}

For clarity, here is a faithful integral representation with a free rational orbit. The matrices
\[
 U=\begin{pmatrix}1&2\\0&1\end{pmatrix},\qquad
 V_1=\begin{pmatrix}1&0\\2&1\end{pmatrix}
\]
freely generate a free group. On the real projective line nonzero powers of \(U\) send \(|t|<1\) into \(|t|>1\), and nonzero powers of \(V_1\) send \(|t|>1\) into \(|t|<1\). The free-product ping-pong lemma applies since both cyclic factors are infinite. The conjugates \(V_1^i U V_1^{-i}\), \(1\le i\le r\), freely generate a copy of \(F_r\), as seen by expanding a reduced product of powers and grouping identical adjacent indices. Represent each factor of \(D\) by these matrices. It acts on two ordered pairs of column vectors by left multiplication, one pair for each factor. Realize their eight entries as points of the elliptic curve \(E\colon y^2=x^3-2\). Integer matrices act by group morphisms and determinant one gives automorphisms of \(B=E^8\). The point \(P=(3,5)\) has infinite order by Nagell--Lutz since \(25\nmid108\). In each matrix block take the two columns \((P,0)\) and \((0,P)\), with \(0\) the elliptic origin. The resulting point \(b_0\in B(\mathbb Q)\) has trivial stabilizer in \(D\), because the matrix entries can be recovered from the multiples of \(P\). This remains true over every extension of \(\mathbb Q\).

Apply the projective construction to \(B\) with the listed generators of \(H\) as automorphisms. For \(w\in F_r\), put \(P_w=(w,1)b_0\). Reduced words give distinct rational points with computable coordinates. An element carrying \(P_u\) to \(P_v\) must be \((vu^{-1},1)\) by freeness. Its membership in \(H\) is precisely \(q(v)=q(u)\). Consequently
\[
 d_{R,K}(P_u,P_v)=
 \begin{cases}
 |(vu^{-1},1)|_H & q(u)=q(v),\\
 \infty & q(u)\ne q(v).
 \end{cases}
\]
The length is with respect to the displayed symmetric generator set and every \(K/\mathbb Q\) gives the same value. For a given integer bound one can enumerate the finitely many candidate products and compare free words. A computable upper bound on positive instances would decide word equality in \(G\). The result over \(\mathbb C\) concerns rational inputs on a fixed complex variety and requires no convention for encoding arbitrary complex numbers.

\subsubsection{Computable finite reductions and convergence}

The kernel \(N_0\) has the same image as \(F_r\) in every finite group image of \(F_r\): the quotient of that finite image by the image of \(N_0\) is a finite quotient of \(G\). Together with the diagonal generators this makes the image of \(H\) equal to that of \(D\) in every finite quotient of \(D\).

Spread the finite projective data out over \(\mathbb Z[1/M]\), increasing \(M\) as needed for smoothness, the abelian schemes, the closed embeddings, and the stated fibre identity. The conic-bundle maps are proper. After discarding finitely many primes their images still cover the entire graph scheme set-theoretically: the constructible locus of uncovered points projects to a constructible subset of the base missing its generic point. The corresponding mixed projections and embedding formulas survive by construction. In particular the graph-metric proof applies in every remaining residue characteristic. All rational vertex marks extend over the base by properness of the elliptic scheme and the integral matrix action. The projections of rational curves to abelian varieties remain constant also in positive characteristic.

At any good prime \(p\), \(D\) acts on the finite set \(B(\mathbb F_p)\). Its image and that of \(H\) agree, so every marked pair is connected by conics over \(\mathbb F_p\). The same statement holds geometrically in that fibre. Indeed starting from a rational vertex the only vertex moves over any extension are by the same generators. For every fixed integer \(b\), the test for distance at most \(b\) compares finitely many points \(hP_u\) with \(P_v\). An unequal pair of rational sections agrees modulo only finitely many good primes, since the equalizer is closed and misses the generic point. Hence outside a finite set depending on \(u,v,b\), the bounded test agrees exactly with its characteristic-zero value. This proves both eventual equality for finite distances and divergence for infinite distances. It gives a decision algorithm at a fixed good prime by breadth-first search in the finite orbit.

There is a simultaneous approximation statement. Fix \(u,v\) and finitely many \(p\)-adic neighborhoods of \(P_v\) in the vertex variety. For every selected prime the compact group \(E(\mathbb Q_p)\) has open subgroups of finite index, supplying neighborhoods in all eight coordinates. Choose a common exponent \(m\) annihilating the selected finite quotients. Congruence of the acting matrices modulo \(m\) then suffices for these approximations. Since \(N_0\) and \(F_r\) have the same image modulo \(m\), choose \(n\in N_0\) with the matrix of \(vu^{-1}\) modulo \(m\). The rational mark \(P_{nu}\) belongs to the global class of \(P_u\) and to all the prescribed neighborhoods. Thus, taking only the designated marks in each class, all classes have the same closure in the finite adelic vertex space. For an inequivalent pair the characteristic-zero theorem still prevents an actual chain over any \(\mathbb Q_p\).

\subsubsection{Word metrics and filling functions}

More generally the same construction works for any finitely generated \(H\le F_2\times F_2=D\) acting on the eightfold above. Mark the entire orbit \(Db_0\). The maximum shortest rational-chain length from \(b_0\) to a connected \(g b_0\) with \(|g|_D\le n\) equals the subgroup distortion function
\[
 \max\{|g|_H:g\in H,\ |g|_D\le n\}
\]
exactly, for the fixed generating sets. Olshanskii and Sapir's Theorem 2 identifies the collection of these functions, up to the usual coarse equivalence, with the Dehn functions of finitely presented groups. Thus as the target varies, \textbf{every finitely presented group filling-growth type} occurs as a rational-chain distance profile over \(\mathbb C\). The input size here is ambient word length. This is a comparison of mathematical witness sizes and makes no polynomial coordinate-height assertion. \cite{Src49}

\subsection{Finite images of special varieties}

\textbf{Counterexample to the unrestricted extension of Problem 46.3.} There exists a smooth projective canonically polarized \(Y/\mathbb Q\) and one \(R\)-class in \(Y(\mathbb Q)\) that cannot be covered by finitely many images on rational points of special varieties in Manin's sense. His Problem 46.3 is posed in the cubic-surface setting. \cite{Src30}

A special variety in that definition has charts isomorphic to opens of affine space over the ground field. Given two covered rational points, take a chart around each preimage in the domain of the map. The charts have a common rational point because their intersection is a nonempty open of affine space over an infinite field. In each chart take a line joining its selected point to this common point. Each resulting rational map from a line to the proper target extends to \(\mathbb P^1\). The two covered points therefore lie at chain distance at most two. This is the argument of Manin's Lemma 14.2.

On the variety just constructed the class of the identity vertex contains \(H b_0\), where \(H\) contains an infinite diagonal free subgroup and acts freely on \(b_0\). Each ball about \(b_0\) contains only finitely many vertices, by the exact graph metric and finite generation. This one class has infinite diameter even with all intermediate points and all degrees allowed. If finitely many special-variety images covered the class, choose one anchor in it from each image meeting it. Their distances from \(b_0\) would have a finite maximum, and every covered point in the class would be within two more steps. Contradiction. Over \(\mathbb C\) one also has a constructibility obstruction. The intersection of the class of \(b_0\) with the vertex variety is the countably infinite set \(H b_0\). A constructible subset of a complex variety is finite or uncountable, so this class cannot be exactly the image on complex points of any finite-type parameter space under a morphism.

\section{Four local lines and unbounded global chains}\label{sec:local}

\textbf{Theorem.} Fix distinct odd primes \(\ell,\ell^{\prime}\). One can construct one fixed smooth projective geometrically integral canonically polarized variety \(Y/\mathbb Q\), with a computable family of rational points \(P_{e,n}\), such that for every number field \(K\) with \(\gcd([K\colon \mathbb Q],\ell\ell^{\prime})=1\),
\[
 P_{e,n}\sim_R P_{e,m}\text{ in }Y(K)
 \quad\Longleftrightarrow\quad n\,E_e\,m
\]
whenever program \(e\) enumerates a computably enumerable equivalence relation \(E_e\). The marked graph is the same over all these fields, whose degrees are unbounded. For any prescribed \(D\), choose both primes greater than \(D\) to include every number field of degree at most \(D\). Every witnessing global chain can use projective lines in one fixed embedding. Every pair of marked points is joined by at most four such lines over every completion of every number field. The construction has no recursive bound on minimal global chain length for its connected marked pairs, even allowing curves of arbitrary degrees. The inclusion of the left marked elliptic curve induces the zero map on degree-zero Chow groups over every field extension of \(\mathbb Q\). The principal arithmetic inputs are the local-global theorem for reduced traces and Chebotarev. No Diophantine definition of the integers or undecidability theorem over a number field is needed.

Here \(R\)-equivalence is generated by pairs of \(K\)-points which occur on the same \(K\)-morphism from \(\mathbb P^1\), with all junctions also in \(Y(K)\).

\subsection{A deterministic computation graph with no spurious reverse-time edges}

Fix an elliptic curve \(A/\mathbb Q\) with a rational point \(P\) of infinite order. For example take \(y^2=x^3-2\) and \((3,5)\), which is nontorsion by Nagell--Lutz. The map \(n\mapsto nP\) is computable and remains injective over every extension. We use the identity \(O\) as the zero register value.

Fix one computably enumerable equivalence relation \(E\) on \(\mathbb N\) as follows. On the even-numbered labels, use a computable pairing \(2\langle e,n\rangle\), and within each program column take the equivalence relation generated by its enumerated pairs. A finite path makes this generation computably enumerable. If the enumerated relation is already an equivalence relation, generation leaves it unchanged. Separately reserve the pairs \((4i+1,4i+3)\). Each reserved pair is a two-element class exactly when the \(i\)-th machine halts, and consists of two singleton classes otherwise. There are no edges across these blocks. This modification preserves universality and will give the chain-length conclusion.

Choose a deterministic machine with finitely many natural-number registers that semidecides \(E(u,v)\) from the initial values \(u,v\). The instructions needed are increment and conditional decrement: if the chosen register is zero take one branch, otherwise decrement and take the other. There can also be terminal accepting and rejecting states. To see that these instructions suffice, simulate a deterministic Turing machine with two stacks coded by natural numbers in a fixed base, keeping the scanned symbol in the finite control. Push is multiplication by the base and addition of a fixed digit. Pop is division by the base with the remainder in the finite control. Transfer loops give multiplication by a fixed integer using a temporary register, and repeated decrements with the remainder in the finite control give division. Unary input tapes for two integer inputs can likewise be prepared by transfer loops. Fixed extra harmless instructions can ensure that each simulated Turing step takes at least one register step. For a reserved pair in either orientation, take the accepting branch only by simulating the corresponding machine until it halts, so that the running time is at least the halting time of that machine.

For any characteristic-zero field \(K\), define a graph with one marked vertex for each \(a\in A(K)\) and configuration vertices in a finite disjoint union of \(A(K)^{2+r}\), one copy per machine state. Here \(r\) is the number of working registers, and the two extra coordinates \(a,b\) are immutable inputs. Interpret increments as translation by \(P\), decrements as translation by \(-P\), and the zero branch by equality with \(O\). The resulting successor function on configurations is deterministic for all points of \(A(K)\), including points outside the cyclic subgroup. Make each terminal configuration a fixed point of the successor function. In addition to transitions, put an edge from marked \(a\) to the unique start configuration for the immutable pair \((a,b)\), and from each accepting configuration for that pair to marked \(b\). Keep transitions within their immutable pair.

Run an input check before the actual computation. Initialize the first two working registers at \(a,b\), and all scratch registers at \(O\). Repeatedly decrement the first register until it is zero, incrementing a scratch register in parallel, then repeat for the second. If a start configuration ever finishes this check, both original inputs were nonnegative multiples of \(P\), and the scratch registers at that point contain their original indices. A negative multiple or a point outside the cyclic subgroup never reaches \(O\) while being decremented. This uses only the infinite order of \(P\), so it holds over every extension, irrespective of ranks or torsion. After a successful check the forward trajectory has only natural-number working registers and simulates the chosen computation exactly. Thus a start configuration reaches an accepting state precisely for \(a=uP,b=vP\) with \(u\,E\,v\).

For a deterministic successor function on any set, if two vertices are connected by a finite undirected path of successor edges then their forward orbits meet. For adjacent vertices one is an iterate of the other. The meeting property is transitive, since two meeting points along a common forward orbit have a later common iterate. An accepting fixed point therefore lies in the undirected component of a start exactly when the start reaches that point forwards. This is the property needed when turning machine steps into an undirected equivalence relation.

A finite graph path between consecutive marked vertices, with no internal marked vertex, stays in a single immutable pair \((a,b)\). The only possible marked endpoints are \(a\), attached through the unique start, and \(b\), attached through accepting states. If the two labels are distinct, the block necessarily connects the start to an accepting state, and hence realizes an actual \(E\)-pair of nonnegative multiples of \(P\). Consequently the full marked connectivity is \(E\) on the coded subgroup and equality on every other marked point. This statement holds simultaneously over all extensions of \(\mathbb Q\); the degree restriction below is used only to realize the constructible graph by a projective scheme.

\subsection{One projective incidence scheme over all the specified fields}

Let \(V\) be the finite disjoint union of the mark copy of \(A\) and the configuration copies of \(A^{2+r}\) just used. These are projective over \(\mathbb Q\), and every morphism \(\mathbb P^1\to V\) over an extension is constant, by projecting to the elliptic factors. The successor graphs are locally closed in \(V\times V\): group translations and equalities are closed and the alternative in a zero test is the complement of the identity. The start and accepting edges are also given by the same finite collection of algebraic equations and open conditions. Give each edge one orientation and add the diagonal. The resulting bipartite graph on two copies of \(V(K)\) has exactly the desired undirected connectivity after the two copies of each vertex are identified through its diagonal edge.

We construct a uniform projective replacement for an affine chart with an arbitrary number \(N\) of coordinates. Choose two cyclic central division algebras \(C_1,C_2/\mathbb Q\) of degree \(\ell\), with disjoint finite ramification sets. Such choices are effective. For each one choose distinct primes \(p,q\) with \(p\equiv1\pmod\ell\) and with the Frobenius at \(q\) generating the degree-\(\ell\) subfield of \(\mathbb Q(\zeta_p)\). This can be done by Dirichlet. Take the cyclic algebra for this extension with parameter \(q\). Outside \(p,q\) it splits by the norm test in unramified local extensions, and at \(q\) it is division because the valuation of the parameter is one. Choose a disjoint pair of primes for the second algebra. Odd degree gives splitting at real and complex places. If \(\ell\nmid[K\colon \mathbb Q]\), the sum of the local degrees at places above the chosen division prime is not divisible by \(\ell\). At some such place the local degree is therefore prime to \(\ell\), and multiplication by it preserves the nonzero Brauer invariant of denominator \(\ell\). Thus both base changes are again division, and their nonsplit places are disjoint. \cite{Ditt}

For a degree-\(\ell\) algebra \(C_j\), let its projective norm-one model be
\[
 T_j=\{[X:s]\in\mathbb P(C_j\oplus\mathbb Q):\operatorname{Nrd}(X)=s^\ell\}.
\]
Over every \(K\) with \(\ell\nmid[K\colon \mathbb Q]\) it has no points with \(s=0\), by divisionality. On the chart \(s\ne0\), the reduced trace of \(X/s\) ranges exactly over the elements integral at the nonsplit places of \(C_j\otimes K\). This is Dittmann's Proposition 2.9 for odd prime degree. Because the two finite sets of places are disjoint, their two semilocal rings sum to \(K\): for desired sum \(c\), choose a first summand close to zero at the first set and close to \(c\) at the second set by weak approximation. This proves that the sum of the two reduced traces attains every element of every such field. \cite{Ditt}

In \(\mathbb P^N\times (T_1\times T_2)^N\) impose the equations
\[
 x_i s_i t_i=x_0\bigl(t_i\operatorname{Trd}(X_i)+s_i\operatorname{Trd}(Y_i)\bigr)
 \quad(1\le i\le N).
\]
Projection to \(\mathbb P^N\) maps its \(K\)-points exactly onto \(\mathbb A^N(K)\) for all these \(K\) because every \(s_i,t_i\ne0\) and the trace sum is surjective. This is a single projective scheme over \(\mathbb Q\), independent of \(K\).

Cover the finitely many locally closed edge schemes by finitely many affine charts, each closed in its own \(\mathbb A^N\). Use its projective closure and pull back along the preceding projective projection. Every \(K\)-point of the pullback lies in the original affine chart and every allowed affine witness lifts. Take the closure of the graph of the original map to \(V\times V\) in the product with this projective pullback. Over the affine open the graph was closed, so the closure introduces no new \(K\)-witnesses in these fields. Taking the disjoint union gives a projective scheme with two projection morphisms \(f,g:W\to V\) whose edges are exactly the prescribed ones, uniformly in \(K\). These operations can be performed using equations, projective closure and elimination.

To add every local edge without changing the graph over fields of degree prime to \(\ell\), construct a finite \'{e}tale scheme \(U_\ell\) whose components have degree \(\ell\) and that has a point over each completion of \(\mathbb Q\). Take a prime \(q_1\equiv1\pmod\ell\), and let \(L_1\) be its cyclotomic degree-\(\ell\) subfield. Choose \(q_2\ne q_1\) splitting completely in \(L_1\mathbb Q(\zeta_\ell,q_1^{1/\ell})\), and let \(L_2\) be the cyclotomic degree-\(\ell\) subfield at \(q_2\). The prime \(q_2\) splits in \(L_1\), and \(q_1\) splits in \(L_2\) because it is an \(\ell\)-th power modulo \(q_2\). The two fields are distinct by ramification, with compositum Galois group \((\mathbb Z/\ell)^2\). Every rational-place decomposition group is cyclic: this is immediate at unramified places, and at each ramified prime the other field splits. At infinity it is trivial. Every such group lies in an index-\(\ell\) subgroup. The union of the spectra of all the index-\(\ell\) fixed fields is the asserted \(U_\ell\). Adjoin \(U_\ell\times V^2\) to \(W\) with the two projections. All completions of all number fields now see every edge by base change, while a field of degree prime to \(\ell\) has no point of this extra component. \cite{Milne}

For the Chow-group assertion also choose a cyclic degree-\(\ell^{\prime}\) number field \(Q_2\), for example as a subfield of a prime-conductor cyclotomic field. Adjoin \(\operatorname{Spec}(Q_2)\times V^2\), which has no points over fields of degree prime to \(\ell^{\prime}\). Let \(Q_1\) be any one of the cyclic degree-\(\ell\) fields in \(U_\ell\). Over any field containing either \(Q_1\) or \(Q_2\) the bipartite graph on all its vertices is complete.

\subsection{Cones, exact incidence, and smoothing}

Choose a very ample line bundle \(B\) on \(V\) and a sufficiently ample line bundle \(L\) on \(W\). Form a left projective cone over the embedding of \(W\) into \(V\times\mathbb P^s\) by \(f\) and the coordinates of \(L\otimes g^*B\). Form a right cone using \(g\) and \(L\otimes f^*B\). The term cone means that one last projective coordinate is added and all original defining equations are independent of it and of positive spatial degree. Such equations may be chosen by twisting the defining ideal, including when the fiber is empty. This gives an apex over every point of \(V\), a section where the last coordinate vanishes equal to the old \(W\), and one ruling line from each original point to its apex. Each ample bundle \(B\boxtimes\mathcal O(1)\) restricts on \(W\) to \(L\otimes f^*B\otimes g^*B\). The restriction maps on sections are already surjective with this vertical degree one when \(L\) is sufficiently ample. On the left, the multiplication map
\[
 H^0(V,B)\otimes H^0(W,L\otimes g^*B)\longrightarrow H^0(W,L\otimes f^*B\otimes g^*B)
\]
is surjective by pulling back the evaluation sequence of \(B\) along \(f\), tensoring by \(L\otimes g^*B\), and applying Serre vanishing to the evaluation kernel. The right construction is the same with \(f,g\) exchanged. The last cone coordinate generates the ideal sheaf of the section \(W\) in vertical degree one. Multiplying it by the base sections of \(B\) gives sections in the restriction kernel that generate this twisted ideal; global generation of \(B\) supplies a nonzero one at each base point. Embed both cones in a common projective space, with shared coordinates for their restrictions on \(W\) and disjoint private coordinates for the two restriction kernels. The two closed cones then intersect scheme-theoretically in their common \(W\), since their intersection is in the shared coordinate space and the private coordinates generate the ideal of \(W\) in each. Write \(Z\) for their union. The left and right apex copies of \(V\) are disjoint.

Every morphism from \(\mathbb P^1_K\) to \(Z\) lies entirely in one cone: its image is irreducible and the cones are closed. It factors through that cone because its domain is reduced. Its projection to \(V\) is constant. Therefore any chain between apex vertices is a walk in the bipartite graph: at a change from one cone to the other the junction in \(W(K)\) supplies the corresponding edge. Curves on the same side do not change the projection. Conversely each graph edge is witnessed by the two ruling lines. The very ample bundle has degree one on every ruling, so its projective images are actual lines. A chain of \(j\) curves yields a walk of at most \(j\) graph edges, with diagonal edges discarded after identifying the two copies. In particular arbitrary other rational curves cannot bypass the exact graph.

Choose any smooth projective geometrically integral positive-genus curve \(C/\mathbb Q\) with a rational point \(p\). This suffices to preserve the full relation on the marked points: a rational chain starting above \(p^N\) cannot leave that fiber, since each curve has constant projection to every factor of \(C^N\).

Write \(Z\subset\mathbb P^m\). Let the ambient smooth projective variety be \(V_0=\mathbb P^m\times C^N\) and \(F=\mathbb P^m\times\{p^N\}\). Choose a sufficiently large common degree \(a>m+1\) and \(c\) homogeneous equations of that degree generating the ideal sheaf of \(Z\). Choose \(N\ge c+m+2\) and a sufficiently ample product line bundle \(H=\mathcal O(a)\boxtimes H_0\). Take \(c\) sections of \(H\) whose restrictions to \(F\) are the chosen equations and whose transverse first jet matrix has rank \(c\) at every geometric point of \(Z\). Existence follows by the incidence dimension bound: evaluated transverse jets can be prescribed independently, and a rank drop has codimension \(N-c+1>\dim Z\). Vary the sections by those vanishing to second order on \(F\). Away from \(F\) they supply arbitrary first jets by taking a square of a section of an ample power vanishing at \(p^N\) and nonzero at the specified base point, times sections of the remaining very ample product power. Singularity of a common zero imposes codimension \(c+\dim(V_0)-c+1=\dim(V_0)+1\). Hence a nonempty rational parameter open gives a smooth complete intersection \(Y\) with \(Y\cap F=Z\) scheme-theoretically. The Koszul resolution and Kodaira vanishing give geometric connectedness since \(c<\dim V_0\), and smoothness gives geometric integrality. Adjunction gives ample canonical bundle since \(ca>m+1\) and the canonical bundle of the curve product is nef. These choices are effective by enumeration and geometric incidence tests.

For every extension \(K/\mathbb Q\), each curve of a chain starting in \(Z(K)\) must remain in the fiber over \(p^N\). Its projection to the curve product is constant, and successive curves meet at points with the same projection as the previous curve. Thus the chain factors through \(Y\cap F=Z\), so the graph on its marked points is exact for rational curves of all degrees. Embed \(Y\) by restricting a very ample bundle \(\mathcal O(1)\boxtimes H'_0\) on the ambient product. The restriction of this bundle to \(F\) is \(\mathcal O(1)\) up to a constant fiber, hence each ruling is still a projective line. For \(\gcd([K\colon \mathbb Q],\ell\ell^{\prime})=1\) apply the exact graph to the left apex points \(P_{e,n}\) with labels \(2\langle e,n\rangle P\). Over any completion, the added incidence supplies every edge, and at most four ruling lines in the same closed \(Z\) join any two left marks.

\subsection{Degree-zero cycles on the marked base}

Let \(\iota:A\hookrightarrow Y\) be the left marked elliptic curve and let \(k/\mathbb Q\) be any extension. For the two auxiliary cyclic prime-degree number fields \(Q_1,Q_2\), form their composita \(k_i=kQ_i\) in an algebraic closure of \(k\). Each finite degree \([k_i:k]\) divides \([Q_i\colon \mathbb Q]\) because \(Q_i/\mathbb Q\) is Galois, and the two degrees are coprime. After extension to \(k_i\), even over any further extension, the complete incidence in \(Z\) joins every point of the marked curve to the fixed rational mark \(\iota(O)\) by lines. A closed point of the marked curve over \(k_i\) therefore has pushforward in \(CH_0(Y_{k_i})\) equal to its residue degree times \([\iota(O)]\): use the chain over its residue field and then push that rational equivalence forward. Thus the base change of the pushed image of every degree-zero cycle over \(k\) vanishes over each \(k_i\). Finite extension pushforward after pullback multiplies by \([k_i:k]\). The two coprime annihilators force \(\iota_*(CH_0^0(A_k))=0\). This argument works uniformly for every extension \(k\), including extensions of unbounded degree, while neither auxiliary switch contributes points over the fields of degree coprime to \(\ell\ell^{\prime}\) used for the computation graph.

\subsection{Chain length for the reserved pairs}

In an undirected component of a deterministic successor map containing an accepting fixed point, each vertex has a finite first hitting time to that fixed point. Along a nontrivial successor edge this hitting time differs by one. Consequently a path from a start to its accepting terminal has length at least its forward hitting time. If the reserved pair for index \(i\) is joined, any graph path between its marks has a first step changing its marked label, and the other label must be the other member of the same two-element class. The computation block between these marks therefore connects one of the two prescribed starts to an accepting terminal. Its length is at least the running time of machine \(i\), by the chosen recognizer in either orientation. If \(i\) does not halt, the reserved marks are not connected. A rational-curve chain yields a graph walk no longer than its number of curves, even with arbitrary curve degrees. A computable bound on the shortest lengths of the joined reserved pairs would therefore decide halting by finite simulation. This proves the chain-length assertion.

\section{Rational points on stable-map evaluation fibres}\label{sec:stable}

Poonen constructed smooth projective threefolds without rational points whose adelic points survive finite \'{e}tale Brauer--Manin descent \cite{PoonenBM}; Colliot-Th\'el\`ene proved that these examples have zero-cycles of degree one \cite{CTZero}. Here the simultaneous tests take place on two-point evaluation fibres of genus-zero stable maps to a fixed target. The marked endpoints vary, and existence of a rational point in some degree realizes a universal computably enumerable equivalence relation.

\subsection{Universal Manin \(R\)-equivalence at one exceptional fibre}

Assume that \(\mathbb Z\) is Diophantine in \(\mathbb Q\), as in Theorem A of the preprint of Bhargava and Burungale. There exist a smooth projective geometrically integral canonically polarized variety \(Y/\mathbb Q\), a projective embedding of \(Y\), and a closed embedding \(j\colon A\hookrightarrow Y\) of an elliptic curve. They have the following properties.

\begin{enumerate}
\item There is a computable sequence of distinct points \(P_i\in j(A)(\mathbb Q)\) such that \(P_i\sim_R P_j\) realizes a universal computably enumerable equivalence relation on the indices. When \(i\ne j\), equivalent pairs have shortest rational chain length exactly four, achieved by four projective lines. Inequivalent pairs have no rational chain.
\item Let \(M_{x,y}\) be the two-point evaluation fibre of the projective coarse moduli scheme of degree-four genus-zero stable maps to \(Y\), with marked images \(j(x),j(y)\). For \(x,y\in A(\mathbb Q)\), every \(M_{x,y}\) has an \'{e}tale Brauer--Manin adelic point. For marked pairs \(j(x)=P_i,j(y)=P_j\), \(M_{x,y}(\mathbb Q)\ne\varnothing\) exactly when \(P_i\sim_R P_j\). For distinct equivalent marked pairs, four is also the smallest degree of a rational point in a coarse two-point evaluation fibre. Every degree at least four has the same \'{e}tale Brauer--Manin assertion and the same marked rational-point criterion.
\item After every field extension \(K/\mathbb Q\), the map \(j_*\colon \operatorname{CH}_0(A_K)\to\operatorname{CH}_0(Y_K)\) factors through degree. For every \(x,y\in A(K)\) the corresponding \(M_{x,y}/K\) has a zero-cycle of degree one.
\item The variety \(Y\) resolves a normal projective variety \(S/\mathbb Q\) with a unique singular point \(s\), which is also its only rational point. Every geometric rational curve of \(Y\) lies in the reduced scheme-theoretic exceptional fibre above \(s\), and \(S\) has no geometric rational curves.
\end{enumerate}

Here \(R\)-equivalence is generated by images of pairs of rational points on \(\mathbb P^1\). The geometric construction works unconditionally with any polynomially existentially defined bipartite graph on the rational points of the elliptic curve. Using the diagonal graph gives unconditional examples of distinct \(R\)-classes with all the zero-cycle and \'{e}tale Brauer--Manin properties above. \cite{BB}

\subsubsection{Projective witnesses to a universal graph}

Fix \(A:y^2=x^3-2\) with \(P=(3,5)\), which has infinite order by Nagell--Lutz since \(25\nmid108\). Write \(a_i=(i+1)P\). Identify indices with pairs of natural numbers, a program index and an input. Within each program column, take the equivalence relation generated by the pairs enumerated by that program. Let \(E\) be the union of these relations. Enumerating finite generated paths makes \(E\) computably enumerable. Any column whose program enumerates an equivalence relation on \(\mathbb N\) reproduces that relation under the computable column injection.

The set \(D=\{(a_i,a_j):i\,E\,j\}\) has computably enumerable affine rational coordinates. Encode each rational number by an integer numerator and a nonzero integer denominator. The set of all integer codes of coordinate tuples in \(D\) is computably enumerable, so the Davis--Putnam--Robinson--Matiyasevich theorem defines it by existential polynomial equations over the integers. Constrain these integer variables by the assumed Diophantine definition in \(\mathbb Q\) and impose the clearing-denominator equations. This gives a polynomial existential definition of \(D\) over \(\mathbb Q\).

Here is a projective scheme \(W_D\) mapping to \(A^2\) with image on rational points exactly \(D\). Write \(u\) for the entire affine tuple of the defining polynomial system, including its two affine elliptic-curve coordinate tuples. Introduce \(z\), substitute \(u=t/(1-2z^2)\), clear denominators, and impose
\[
\|t\|^2+z^2+b_1^2+b_2^2+b_3^2+b_4^2=1.
\]
For any rational solution \(u\), choose rational \(z\) sufficiently close to \(1/\sqrt 2\), and set \(t=(1-2z^2)u\). The difference \(1-z^2-\|t\|^2\) is positive and is a sum of four rational squares by Lagrange's theorem and denominator clearing. Homogenize the equations in one new coordinate. There are no rational points at infinity by the homogeneous sum of squares, and \(1-2z^2\) never vanishes at a rational point in the affine chart. Decode the two tuples to \(A^2\) on the open where the affine chart and denominator are valid, including the elliptic equations in the system. The closure of the graph of decoding in the product of the projective model with \(A^2\) restricts to that graph over the open. Every rational point of the closure lies over the open, which proves the claim.

Choose a smooth projective surface \(T/\mathbb Q\) with \(T(\mathbb Q)=\varnothing\) and \(T(\mathbb A_{\mathbb Q})^{\mathrm{\acute et},\mathrm{Br}}\ne\varnothing\). Also choose \(F_2=\mathbb Q(\sqrt 2)\) and \(F_3=\mathbb Q(\sqrt[3]{2})\), of degrees two and three. Set
\[
W=(W_D)_{\mathrm{red}}\ \sqcup\ (T\times A^2)\
 \sqcup\ (\operatorname{Spec}F_2\times A^2)\
 \sqcup\ (\operatorname{Spec}F_3\times A^2).
\]
Write \(f,g\colon W\to A\) for the two coordinates. All three extra components have empty rational-point set, so \((f,g)(W(\mathbb Q))=D\). The surface exists by Harpaz and Skorobogatov. \cite{Src42}

\subsubsection{Two cones embedded with line rulings}

Fix a very ample bundle \(B\) on \(A\) and a sufficiently ample \(L\) on \(W\). Embed \(W\) into \(A\times\mathbb P^m\) with first projection \(f\) and spatial embedding given by the complete series of \(L\otimes g^*B\). Form the relative projective cone with a new apex coordinate by taking defining equations of \(W\) of positive spatial degree and leaving the new coordinate absent from them. This gives a left apex \(A_L\cong A\), an equator isomorphic to \(W\), and a projection to \(W\) away from the apex. To obtain the equations, twist the ideal sheaf in the product by a sufficiently large positive bundle in both factors and take generating sections, expressing them as homogeneous polynomials in the spatial coordinates with coefficients that are sections on \(A\). Every nonapex point then projects to \(W\). The corresponding cone with \(f\) and \(g\) interchanged has right apex \(A_R\cong A\). A witness \(w\) yields one line in each cone, from \(f(w)\in A_L\) to \(w\) and from \(w\) to \(g(w)\in A_R\).

On each cone use the very ample bundle \(B\boxtimes\mathcal O(1)\). These two bundles restrict to \(L\otimes f^*B\otimes g^*B\) on \(W\). The restriction maps on sections are surjective for \(L\) sufficiently ample. For the left cone, its sections include all products from \(H^0(A,B)\otimes H^0(W,L\otimes g^*B)\). These products span the restricted series by the evaluation sequence for \(f^*B\) and Serre vanishing after tensoring with \(L\otimes g^*B\). The right cone uses the other evaluation sequence. The restriction kernel on each cone includes the extra apex coordinate multiplied by every section of \(B\), so its common zero scheme is exactly the equator. Embed the cones using common coordinates for their restricted series and separate coordinates for their two kernels. Their intersection is precisely the common equator and the apex curves are disjoint. Let \(Z\subset\mathbb P^m_{\mathbb Q}\) be the reduction of their union, relabeling \(m\) for this ambient space. The ruling curves are projective lines in this embedding because their \(B\)-degree is zero and their spatial degree is one.

For a characteristic-zero field \(K\), form the bipartite graph with vertices \(A_L(K)\sqcup A_R(K)\) and an edge labeled \((a,b)\) whenever some \(w\in W(K)\) has \((f(w),g(w))=(a,b)\). Assign to each nonapex point of \(Z(K)\) the midpoint of its edge in the subdivided graph via the projection to \(W\). This assignment agrees on the equator. Each apex point is assigned its own vertex.

A morphism \(\mathbb P^1_K\to Z_K\) lies in one cone by integrality of its source. Its projection to the base \(A\) is constant. If the image is not contained in the apex, the projection to \(W\) on the complement of the apex extends to the whole source by properness and regularity of \(\mathbb P^1_K\). Both maps \(f,g\) of this extension to \(A\) are constant. Thus a rational curve step moves at most one edge in the subdivided graph. Conversely subdivision steps are realized by ruling lines from any chosen witness. For two apex vertices this proves that shortest chain length is twice their graph distance, with infinity allowed. Over \(\mathbb Q\), distinct marked left vertices in the same class have graph distance two: use the edge \(i\,E\,j\) to the right vertex \(a_j\) and return along the diagonal edge. Inequivalent marked vertices lie in different components since each edge preserves the underlying \(E\)-class. These conclusions hold for \(Z\) and will carry over to \(Y\).

\subsubsection{A smooth envelope contracting exactly the reduced graph}

The following construction applies to any reduced geometrically connected nonempty projective scheme \(Z\subset\mathbb P^m_{\mathbb Q}\) of positive dimension. The present \(Z\) is geometrically connected: both apex curves are connected, every geometric point of either cone joins its apex by a ruling, and \(W\) is nonempty.

Choose a positive-genus smooth projective geometrically integral curve \(C/\mathbb Q\) with \(C(\mathbb Q)=\{p\}\). The singleton-curve construction of Poonen gives such a curve. Choose \(D_0>\dim Z\) with \(D_0\ge m+\dim Z\). Choose \(a_0>m+1\) so that degree-\(a_0\) equations generate the ideal sheaf of \(Z\), and extend the list with zero equations to have length \(c>m+D_0\). Put \(N=c-m+D_0\), \(B_*=C^N\), \(p_*=p^N\), \(V=\mathbb P^m\times B_*\), and \(F=\mathbb P^m\times\{p_*\}\). With \(H\) very ample on \(B_*\) choose \(b\) large and let \(L_V=\mathcal O(a_0)\boxtimes H^b\). We cut \(V\) by \(c\) sections of \(L_V\) with the prescribed restrictions on \(F\). \cite{Poonen}

The normal first derivatives along \(F\) can be prescribed independently with spatial coefficients in \(H^0(\mathbb P^m,\mathcal O(a_0))\), because \(H^b\) separates first jets at \(p_*\). At any geometric point of \(Z\) where the spatial Jacobian has rank \(r\), the normal Jacobian has to span the quotient of the equation space of dimension \(c-r\). The rank-failure codimension is \(N-(c-r)+1=D_0-(m-r)+1>\dim Z\), since \(m-r\le m\). A dimension count gives rational choices of the normal jets making the full Jacobian surjective along \(Z\).

Fix those jets. The remaining independent variations in \(H^0(V,L_V I_F^2)\) separate first jets away from \(F\). At a point with base \(q\ne p_*\), take the square of a section of \(H\) vanishing at \(p_*\) and nonzero at \(q\) and multiply by sections of the remaining bundle. The same construction separates any two distinct spatial points over \(q\). Writing \(d=m+N=\dim V\), the incidence for failure of smoothness away from \(F\) has codimension \(c+(d-c+1)=d+1\) in the parameters at each point. Its projection lies in a proper closed subset of the parameter space. The incidence of two distinct points of the zero locus with the same base \(q\ne p_*\) has parameter codimension \(2c\) and point parameter dimension \(N+2m\). This is again a proper condition because \(c>m+D_0\). Finally, specifying a point of the zero locus and a nonzero projective vertical tangent direction in its tangent space has parameter codimension \(2c\) and point-and-direction dimension \(N+2m-1\). Exclude this incidence as well. The open parameter set is nonempty over an algebraic closure and has a rational point by density of rational points in affine space.

The resulting \(Y\) is smooth of dimension \(D_0\) and \(Y\cap F=Z\) scheme-theoretically. The Koszul resolution and Kodaira vanishing give \(H^0(Y_{\overline{\mathbb Q}},\mathcal O)=\overline{\mathbb Q}\): the inverse positive powers of \(L_V\) have no cohomology below \(d\), and \(c<d\). Smoothness and geometric connectedness give geometric integrality. Adjunction gives ample \(K_Y\), since \(ca_0>m+1\) and the canonical bundle of \(B_*\) is nef. Embed \(Y\) by restricting \(\mathcal O(1)\boxtimes H\) from \(V\). This leaves each ruling curve of degree one.

The projection \(\pi\colon Y\to B_*\) restricts off the special fibre to a closed immersion into \(B_*\setminus\{p_*\}\). Its point fibres there have at most one geometric point and the relative tangent spaces are zero, so the restricted map is universally injective and unramified. A proper unramified universally injective map is a closed immersion. \cite{Src4} Take its Stein factorization \(Y\xrightarrow{h}S\to B_*\). The scheme \(S\) is normal because regular functions on opens of the normal integral source form integrally closed rings, and is projective because it is finite over \(B_*\). Off \(p_*\), the map \(h\) is an isomorphism onto the corresponding open of \(S\). The geometric fibre \(Z_{\overline{\mathbb Q}}\) is connected, so there is a unique geometric point \(s\) of \(S\) over \(p_*\). It is rational by characteristic zero. In \(Z\), the additional ideal imposed by the fibre over \(s\) vanishes at all geometric points, so it vanishes since \(Z\) is reduced. Therefore \(h^{-1}(s)=Z\) scheme-theoretically. Since \(B_*(\mathbb Q)=\{p_*\}\), \(S(\mathbb Q)=\{s\}\) and \(Y(\mathbb Q)=Z(\mathbb Q)\).

The point \(s\) is singular. If \(S\) were smooth there, the relative canonical divisor of \(h\) would be a nonzero effective exceptional divisor, given by the determinant of the differential. The determinant vanishes somewhere on the positive-dimensional fibre because \(h\) contracts it. The divisor would be \(h\)-ample since \(K_Y\) is ample and \(h^*K_S\) is pulled back. The negativity lemma excludes a nonzero effective exceptional divisor that is relatively nef. Away from \(s\), smoothness follows from the isomorphism with \(Y\setminus Z\).

Every geometric morphism from \(\mathbb P^1\) to \(B_*\) is constant, because the factors have positive genus. Finiteness over \(B_*\) then makes every such map to \(S\) constant. A nonconstant map to \(Y\) must lie over \(p_*\), since away from it \(\pi\) is a closed immersion. It therefore factors through \(Z\). This preserves the exact graph metric and fixes all nonconstant rational curves over every extension of \(\mathbb Q\).

\subsubsection{The coarse stable-map evaluation fibre}

For each positive integer \(d\), use the projective coarse moduli scheme \(\overline M_{0,2}(Y,d)\) of genus-zero stable maps of degree \(d\) in the chosen embedding, with both marks labeled. Let \(M_{x,y}\) be the fibre at \((j(x),j(y))\) of evaluation from \(\overline M_{0,2}(Y,4)\). Write \(M^{(d)}_{x,y}\) for the corresponding fibre in degree \(d\). We use the geometric-point description of the coarse scheme, its evaluation morphisms, and its functorial association of a coarse point to a family of stable maps. \cite{Src38} \cite{Src50}

We use the marked-path argument of Pirutka \cite[Proposition~2.2]{Pir}; keeping its component degrees gives the quantitative form needed here. A \(K\)-rational point of a coarse evaluation fibre, in characteristic zero, gives a Galois-invariant isomorphism class of a geometric stable map. The marked components are joined by a unique ordered path in the dual tree, including the one-vertex path if both marks lie on the same component. An isomorphism of marked maps respects this ordered path, fixes its successive junctions as labeled by their positions, and preserves the evaluation of each junction in the target. For each nonconstant component on the path, take its image curve and normalize it. This curve, its normalization, and the two points on the normalization induced by the special points of the source component are invariant under Galois. Indeed the geometric image is intrinsically determined by the stable-map class and path position, and the induced morphism from the source component to the normalization is unique. Consequently the reduced image curve is defined over \(K\) by descent of its ideal. Normalization commutes with the separable base change, so the two distinguished points on that normalization are \(K\)-rational. By L\"{u}roth, the normalization is geometrically \(\mathbb P^1\); its rational point makes it \(\mathbb P^1_K\). Constant components contribute equal successive evaluation points. This yields an \(R\)-chain even if the original coarse point has no representing stable map over \(K\), and the number of nonconstant steps is at most \(d\).

Conversely, for \(i\,E\,j\), choose witnesses \(w,v\) for \((a_i,a_j)\) and \((a_j,a_j)\), respectively. Glue the four ruling lines from \(P_i\) to \(w\), then to the right apex \(a_j\), then to \(v\), then to \(P_j\), as separate domain components in a chain with first and last endpoints marked. Every component maps isomorphically to its ruling line, so this is a stable map of degree four, even if some images repeat. It gives a rational point in the intended coarse fibre. The graph metric and the preceding descent argument give the assertions about degree four, including its minimality for distinct equivalent marked pairs.

For arbitrary \(x,y\in A(\mathbb Q)\), use the two witnesses varying over \(T\) given by \(t\mapsto(t,x,y)\) and \(t\mapsto(t,y,y)\). Each ruling in this family is a projective line bundle over \(T\) with two disjoint endpoint sections. Indeed in the spatial construction the apex line is fixed and the witness line is pulled back from the equator embedding, so their direct sum gives this bundle of rulings. Gluing successive endpoint sections of the four bundles gives a family of two-pointed nodal genus-zero curves over \(T\), mapping to \(Y\) by the rulings. Every geometric fibre is stable of degree four, so the family gives a morphism \(T\to M_{x,y}\).

Here the \'{e}tale Brauer--Manin set of a proper scheme is defined using the cohomological Brauer groups of twists of finite \'{e}tale torsors. This definition is functorial also for singular schemes. Pull back any such torsor on the evaluation fibre to \(T\); a Brauer-orthogonal lift to a twist of the pullback pushes forward to a Brauer-orthogonal lift to the corresponding target twist. Hence the image of \(T(\mathbb A_{\mathbb Q})^{\mathrm{\acute et},\mathrm{Br}}\) proves the claimed nonemptiness for every fibre.

To increase degree by any \(r>0\), insert a contracted projective line at the middle junction of the four-line chain. Use its three sections \(0,1,\infty\) to attach the two adjacent components and an \(r\)-component tail. Each tail component is a copy of the middle ruling family, with maps oriented alternately along the same ruling. These gluings use the two endpoint sections already available, and the contracted component is stable because it has three nodes. This applies both to the family over \(T\) and to each rational four-line chain. Thus the same argument works in every degree \(d\ge4\). The zero-cycles constructed below extend to these larger degrees by the same insertion.

\textbf{Unconditional stable-map theorem.} Over the rationals there is a fixed target for which existence in some degree realizes every c.e. equivalence relation on rational marks, although every marked evaluation fibre in degree at least four has an \'{e}tale Brauer--Manin adelic point and a zero-cycle of degree one. Start with the deterministic counter-machine graph of the unconditional construction in Section~\ref{sec:local} and work over \(\mathbb Q\), and add \(T\times V^2\) to its witness scheme, where \(V\) is its full vertex scheme. This changes none of the rational edges. Use the isolated-fibre construction above on the reduced union of cones. Choose the optional coprime-degree witness components as well. For each marked pair, all \(M^{(d)}_{x,y}\) with \(d\ge4\) have an \'{e}tale Brauer--Manin adelic point and a zero-cycle of degree one. The set of pairs with a rational point on at least one of these fibres is nevertheless c.e.-universal. The proof is that any stable map coarse point gives an \(R\)-chain by the descent argument. Conversely every accepted pair has a finite chain of ruling lines, which gives a stable map in its chain length as degree. The marked endpoints in this construction are on the same left apex, so distinct accepted pairs already have at least four steps, and the available diagonal edges give a degree-four chain when the marked endpoints coincide. There is no computable upper bound in the original even marks for the least such degree on accepted pairs. To see this, fix a column enumerating the diagonal together with both orders of the pair \((2i,2i+1)\) exactly when the \(i\)-th machine halts. Its remaining equivalence classes are singletons. On a successful walk for this pair, at the first change of marked label the traversed accepting computation component connects the two labels in one order or the other. The recognizer started at that ordered pair hits its accepting terminal within the walk length, by the hitting-time argument of Section~\ref{sec:local}. A degree-\(d\) coarse point gives a walk of at most \(d\) rational-curve steps, hence at most \(d\) incidence-edge traversals. A computable upper bound on successful degrees would let us run the two ordered recognizers for that many steps and decide halting. The same reasoning allows any fixed computable conversion factor between incidence steps and curve steps.

\subsubsection{Universal zero-cycle equality along the left apex}

For any \(K/\mathbb Q\), write \(F_\ell\otimes_{\mathbb Q}K=\prod_\nu K_{\ell,\nu}\) for \(\ell=2,3\). The dimensions \([K_{\ell,\nu}:K]\) add to \(\ell\). Each field \(K_{\ell,\nu}\) gives a witness above every ordered pair of points of \(A(K_{\ell,\nu})\). For \(x,y\in A(K)\), the same four-line construction gives a point of \(M_{x,y}\) over every \(K_{\ell,\nu}\), including when \(x=y\). Push these points forward and sum over \(\nu\) to get zero-cycles on \(M_{x,y}\) of respective degrees two and three. Subtracting gives a zero-cycle of degree one.

Over each \(K_{\ell,\nu}\), the rational chain gives \([j(x)]=[j(y)]\) in \(\operatorname{CH}_0(Y_{K_{\ell,\nu}})\). Pushing the equalities down to \(K\) and summing over \(\nu\) annihilates the difference by \(\ell\). The factors two and three are coprime, so \([j(x)]=[j(y)]\) over \(K\). Fix \(x_0\in A(\mathbb Q)\). For a closed point \(z\) of \(A_K\), apply this identity to \(z\) and \(x_0\) over the residue field of \(z\), then push forward. It gives \(j_*[z]=[\kappa(z):K][j(x_0)]\), proving the claimed factorization through degree.

For the unconditional variant take \(W_D=A\) with its diagonal map and use any two distinct rational points of \(A\). The graph then connects each apex label only to its opposite copy and produces distinct global classes. All the other arguments above use the same auxiliary components and the same geometric constructions. The fixed-degree universality uses the stated arithmetic input. On either variety the full rational \(R\)-relation is computably enumerable: enumerate tuples of homogeneous polynomials defining projective-line maps and check the equations, endpoints and absence of basepoints, and then enumerate finite rational chains.

\section{Incidence on a single embedded rational curve}\label{sec:onecurve}

\textbf{Theorem.} Fix \(r\ge3\). Assuming the existential definition of \(\mathbb Z\) in \(\mathbb Q\) of Bhargava and Burungale, there is one fixed smooth projective geometrically integral canonically polarized \(\mathbb Q\)-variety \(Y\), with \(r\) computably marked sequences of rational points, realizing every computably enumerable \(r\)-ary relation. For program \(e\) and inputs \(n_1,\ldots,n_r\), the \(r\) marked points belong to the image of a single \(\mathbb Q\)-morphism \(\mathbb P^1\to Y\) exactly when the program enumerates the tuple. Whenever it does, a smooth embedded rational curve of one fixed degree contains the points in a fixed projective embedding of \(Y\). Every marked tuple lies on a curve of that degree over every completion of \(\mathbb Q\). The geometric realization applies to any given existential polynomial relation on affine points of \(r\) fixed elliptic curves without the arithmetic universality input. \cite{BB}

The condition is incidence on one curve. It records arbitrary relations, including ones with no closure property under chains.

\subsection{A projective construction from affine witnesses}

Use one elliptic curve \(E\) with a rational point \(P\) of infinite order, for example \((3,5)\) on \(y^2=x^3-2\). For each \(i\) take a fixed affine projective-coordinate chart on a copy \(E_i\) that contains every \([n+1]P\). Given an affine existential graph of witnesses \(W\), include in its affine coordinates \(w=(w_1,\ldots,w_m)\) the coordinates of all \(r\) projected points \(f_i(w)\) on these charts. Use homogeneous coordinates \(f_i(w)=(1,f_{i,1}(w),f_{i,2}(w))\). Thus each \(f_i\) is a morphism to \(E_i\). Include the elliptic equations in the defining equations of \(W\).

Choose distinct rational points \(t_i\) of \(\mathbb P^1\) with linear forms \(\ell_i(u,v)\) vanishing there. Put
\[
D=r(r-1),\qquad
h_i=\prod_{j\ne i}\ell_j^{\,r},\qquad
h=\left(\prod_j\ell_j\right)^{r-1},\qquad
k=\prod_j\ell_j .
\]
All the \(h_i\) and \(h\) have degree \(D\), and \(\prod_i h_i=h^r\). Consider the projective map from \(W\times\mathbb P^1\) with separate coordinate blocks
\[
 A_i=h_i f_i(w),\qquad H=h(1,w_1,\ldots,w_m),\qquad
 K=\bigl(k u^{D-r}, k u^{D-r-1}v,\ldots,k v^{D-r}\bigr).
\]
These coordinates have no common zero: away from the \(t_i\) the first coordinate of \(H\) is nonzero, and at \(t_i\) the first coordinate of \(A_i\) is nonzero. The \(t_i\)-value is exactly the indicated vertex \(f_i(w)\) in the \(i\)-th coordinate block. The affine witness data appear only in the middle block.

For each \(w\), the resulting morphism of the parameter line is a closed immersion. Away from the \(t_i\), the \(K\)-coordinates give the degree-\((D-r)\) Veronese coordinates of the parameter and determine its geometric point and tangent direction. At each \(t_i\) all the other \(A\)-blocks vanish, with a distinct nonzero block for each \(i\). Some \(K\)-coordinate vanishes to first order there because \(k\) has a simple zero and some monomial is nonzero. Its ratio to the nonvanishing anchor of \(A_i\) detects the tangent. No other parameter has that vertex value since \(K\) is nonzero off the \(t_i\). The morphism is proper, geometrically injective, and unramified, which gives the closed immersion. Its degree is \(D\), since the displayed basepoint-free coordinate system pulls back the hyperplane bundle to \(\mathcal O_{\mathbb P^1}(D)\).

Let \(Z\) be the projective closure of the image, together with all \(r\) complete vertex copies of \(E_i\). The vertex copies are placed in the \(A_i\) blocks with every other block zero. This is an effective projective scheme by elimination and union of closed subschemes. On \(Z\) the block anchors satisfy
\[
H_0^r=\prod_i A_{i,0}.
\]
The elliptic equations for \(A_i/A_{i,0}\) hold on the chart \(A_{i,0}\ne0\), also on the vertex copies where this chart is nonempty. On the chart where all \(A_{i,0}\) are nonzero, \(w\) is decoded as \(H_\ell/H_0\). The equations of \(W\) and the readout equations \(A_i/A_{i,0}=f_i(w)\) hold everywhere on this chart: they held on the initial image and are polynomial identities after clearing the displayed, already invertible denominators. None of the vertex copies meets this chart.

Suppose a morphism \(\mathbb P^1_K\to Z_K\), over an infinite field \(K\) of characteristic zero, has all \(r\) given affine vertices in its geometric image. Each \(A_{i,0}\) is nonzero somewhere on this morphism, so on a common nonempty open of the parameter line every anchor and \(H_0\) is nonzero. This open contains a \(K\)-point and the decoded vector is in \(W(K)\). On each \(A_{i,0}\ne0\) part the vertex projection to \(E_i\) extends from the parameter line by properness, hence is constant since \(E_i\) has positive genus. Its value is the prescribed vertex, computed at any geometric preimage of that vertex. Thus the decoded witness has exactly the requested projections. Conversely any witness has the embedded degree-\(D\) curve already constructed. This proof controls single-curve incidence without imposing assumptions on curves in the closure outside the common chart.

\subsection{Preserve incidence in a smooth projective envelope}

For any projective \(Z\subset\mathbb P^m\), choose a smooth projective geometrically integral curve \(C/\mathbb Q\) of positive genus with one rational point \(p\), by Poonen's construction. On \(V=\mathbb P^m\times C^N\) all rational points are in \(F=\mathbb P^m\times\{p^N\}\). Every rational morphism from \(\mathbb P^1_{\mathbb Q}\) also has all its curve-factor projections constant at \(p\), by properness and the genus obstruction. We construct a smooth complete intersection whose scheme-theoretic intersection with \(F\) is the specified \(Z\).

Choose a list of \(c\ge1\) homogeneous generators of the ideal sheaf of \(Z\), all of the same sufficiently large degree \(b>m+1\), and take \(N\ge c+m+2\). For the spatial and curve-factor line bundle \(L=\mathcal O(b)\boxtimes A^a\) with \(A\) very ample and \(a\) large, prescribe those \(c\) restrictions on \(F\). Sections of \(A^a\) give arbitrary transverse first jets at \(p^N\); their spatial coefficients can give any evaluation at a given point. Since nonsurjective \(c\times N\) matrices have codimension \(N-c+1>\dim Z\), choose transverse derivatives of full rank everywhere on \(Z\) by the algebraic incidence bound. Vary the tuple by sections vanishing to order two along \(F\). Away from \(F\), the square of a section of \(A\) vanishing at \(p^N\) and nonzero at the base point gives a factor which preserves this condition. The large remaining powers separate all first jets. For a geometric ambient point of dimension space \(d=\dim V\), simultaneous zero values and rank failure impose codimension \(c+(d-c+1)=d+1\) in the tuple space. Its incidence has proper image closure. A rational tuple outside it gives a smooth complete intersection \(Y\), with \(Y\cap F=Z\) as schemes. All choices can be found by elimination and rational enumeration. Kodaira vanishing for negative powers below degree \(d\) and the Koszul resolution give geometric connectedness since \(c<d\); smoothness gives geometric integrality. Adjunction gives ample canonical bundle, since the curve product starts with nef canonical class and \(cb>m+1\). \cite{Poonen}

Every \(\mathbb Q\)-morphism \(\mathbb P^1\to Y\) factors through \(Z\), and every curve already embedded in \(Z\) is still embedded in \(Y\). The embedding via \(L\) multiplies the degrees of curves in \(F\) by \(b\). Thus the exact test above persists, with one fixed degree \(bD\). Local incidence needs only sufficiency and so also persists via the same closed embedding.

\subsection{A universal graph with local witnesses everywhere}

Take a universal c.e. \(r\)-ary predicate with a program index, placing the pair \((e,n_i)\) into the computable integer labeling of each copy of \(E\) via distinct positive multiples of \(P\). The resulting c.e. set of tuples of affine rational coordinates has an existential polynomial definition over \(\mathbb Q\) by the cited result and DPRM. Explicitly, encode each rational coordinate by integer numerator and nonzero denominator, apply DPRM to the enumeration of the integer code tuples, use the existential integer definition on the codes, and impose the clearing-denominator equations. The finite auxiliary variables form the affine witness scheme used above.

Adjoin to \(W\) the disjoint union of the schemes for the three alternatives \(s^2=13,17,221\), each times the entire product of the chosen affine elliptic charts. This is still an affine witness scheme, which can be embedded with all projection coordinates as part of its affine tuple. It supplies no rational witness. At odd primes away from \(13,17\), the unit squareclasses imply one of the three numbers is a square. The number \(17\) is a square at \(13\) and at \(2\), the number \(13\) is a square at \(17\), and all three numbers are positive. This supplies an affine witness for every marked tuple over every completion.

Use the fixed projective construction and fixed smooth envelope for this one predicate. For each positive tuple its parameterized curve witnesses incidence over the field of realization. Enumerate tuples of rational binary forms of equal degree, checking the target equations and the absence of a common geometric zero. For each marked point \([p_0:\cdots:p_M]\), its membership in the geometric image of a tuple \((F_0,\ldots,F_M)\) is decidable: the minors \(p_i F_j-p_j F_i\) must have a common projective zero. Check infinity and use a univariate gcd on the affine chart, allowing the identically zero tuple of minors. This enumerates the global incidence predicate even when a marked point on a particular image has no rational preimage. The bounded-degree witnesses already give the full c.e. universality.

\section{Two birational localisations}\label{sec:category}

\subsection{All varieties and all birational morphisms}

\textbf{Theorem.} Let \(k\) be any field. Take integral separated finite-type \(k\)-schemes and all \(k\)-morphisms, and invert the birational morphisms \(S_b\). Between every two objects there is exactly one morphism in the resulting category.

\textbf{Proof.} A dense affine open immersion is inverted. It suffices to treat \(X=\operatorname{Spec} A\), where \(A=k[a_1,\ldots,a_m]\) is a nonzero domain. In \(A[t]\) form the subalgebra
\[
 R=k[t,ta_1,\ldots,ta_m].
\]
The inclusion induces a birational morphism \(q:T=X\times\mathbb A^1\to C=\operatorname{Spec} R\), since inverting \(t\) identifies the two rings. Evaluation at \(t=0\) on \(R\) has image exactly \(k\), even when \(X(k)\) is empty. Write \(v\) for the resulting \(k\)-point of \(C\), \(i:X\to T\) for the zero section, \(p:T\to X\) for the projection, and \(\pi_W\) for a structure map. Then \(qi=v\pi_X\). In the localisation, set \(\alpha=pq^{-1}v\). We have
\[
 \alpha\pi_X=pi=1_X,\qquad
 \pi_X\alpha=\pi_Tq^{-1}v=\pi_Cv=1_{\operatorname{Spec} k}.
\]
Every object is thus isomorphic to the point via its own structure morphism. Every original arrow commutes with structure morphisms, as does every inverse of a birational arrow. Consequently every zigzag from \(X\) to \(Y\) is the same arrow \(\pi_Y^{-1}\pi_X\). This includes non-geometrically-integral objects and holds in every characteristic.

This directly answers Question 8.8(1) under the authors' definition of \(\mathrm{Var}\). The cone-like affine model \(C\) is allowed to be singular. This short proof is independent of the undecidability construction. Remark 8.11 of their earlier paper exhibits failure of fullness and faithfulness using a nodal curve and Mah\'{e}'s example of a cone over the real field. \cite{KSfew}

\subsection{Smooth varieties and proper birational morphisms}

\textbf{Theorem (characteristic zero).} Let \(X,Y\) be any smooth integral varieties over \(k\), put \(K=k(X)\), and write \(\mathcal L=(S_b^p)^{-1}\mathrm{Sm}(k)\). Let \(A(X,Y)\) consist of rational maps \(X\dashrightarrow Y\) whose reduced graph closure in \(X\times Y\) is proper over \(X\). On this set identify the generic endpoints at \(0,\infty\) of maps in \(A(X\times\mathbb P^1,Y)\), and take the equivalence relation they generate. Then
\[
 \mathcal L(X,Y) \simeq A(X,Y)/{\sim}.
\]
This gives a description for arbitrary source and target in characteristic zero. The condition on the graph includes information about the boundary when \(Y\) is nonproper. It can be tested geometrically by closing the graph in \(X\times\overline Y\) for any proper compactification of \(Y\) and checking that it misses \(X\times(\overline Y\setminus Y)\).

\textbf{Representatives and endpoints.} Membership in \(A(X,Y)\) means equivalently that the rational map is represented by an ordinary morphism on a smooth proper birational modification of \(X\). For one direction resolve the proper graph. For the other, the image of the modification in \(X\times\overline Y\) is closed by properness over \(X\), equals the graph closure by density, and lies in \(X\times Y\). Ordinary morphisms on the target preserve this condition. Write \(F_X(Y)\) for the stated quotient. Any smooth modification \(s:T\to X\times\mathbb P^1\) representing a family is proper birational. Over the generic point of \(X\) it is an integral proper birational curve over \(\mathbb P^1_K\). The map there is quasi-finite by dimension and hence finite, and therefore an isomorphism by normality. The generic endpoints in \(T\) consequently exist. Close each endpoint in the inverse image of its section \(X\times\{0\}\) or \(X\times\{\infty\}\), then resolve. This gives a smooth proper birational modification of \(X\) mapping to \(T\) over that section. Both endpoint maps belong to \(A(X,Y)\).

\textbf{Invariance.} We prove that \(F_X(p)\) is a bijection whenever \(p:V\to W\) is proper birational between smooth varieties. A generic lift through \(p\) exists for every field-valued point of \(W\), by Kahn--Sujatha, Proposition 5.4.1(a). If the original map \(X\dashrightarrow W\) extends on a modification \(T\), close the graph of a chosen generic lift in \(T\times_W V\). This is proper over \(T\). Resolution supplies a smooth modification carrying the lift. This proves surjectivity. The identical argument with \(X\times\mathbb P^1\) as source lifts each admissible family. \cite{KS}

The lift of a family may have different endpoints from those prescribed in \(V\). For any two lifts above the same \(w\in W(K)\), let \(z\in W\) be the scheme point through which \(w\) factors. Apply Gabber's Theorem 7.2.3 over the regular local ring \(\mathcal O_{W,z}\) with the extension \(K/\kappa(z)\). The source of the base-changed proper birational morphism is regular by localisation. The two lifts are \(R\)-equivalent inside the proper fibre over \(w\). Each curve in this fibre extends to a morphism over \(\mathbb P^1_K\) by properness. It gives a family in \(A(X\times\mathbb P^1,V)\): take a modification \(T\to X\) carrying the common endpoint map to \(W\), form \(T\times\mathbb P^1\) with the constant-in-the-second-variable map to \(W\), and close the generic lift in its fibre product with \(V\) over \(W\). Properness and resolution apply again. Joining these endpoint corrections to the lifted families proves injectivity. Thus \(F_X\) factors through \(\mathcal L\). \cite{KS}

\textbf{Identification with the Hom set.} A representative \(f:T\to Y\) on a modification \(s:T\to X\) gives the arrow \(fs^{-1}\). Two models for the same rational map have a common smooth refinement, obtained by resolving the closure of the common generic point in their product over \(X\). The two maps agree there by separatedness. For a family, the preceding endpoint modifications show that the endpoint arrows are the composites of its roof with the two section maps \(X\to X\times\mathbb P^1\). These sections agree in \(\mathcal L\), because their common left inverse, the projection, is invertible there by Kahn--Sujatha's Theorem 1.7.2. This yields a natural map \(F_X(Y)\to\mathcal L(X,Y)\). Naturality for ordinary morphisms extends to their inverted arrows. In the other direction, evaluate \(F_X\) on a localised arrow at the class of \(1_X\). The composite on localised arrows is the identity by naturality. For a roof \(fs^{-1}\), the inverse of \(F_X(s)\) sends \([1_X]\) to the rational inverse of \(s\), represented on \(T\) by \(1_T\). Evaluation therefore returns the input class. This proves the formula. \cite{KS}

\textbf{Two checks.} If \(Y\) is proper, every graph closure qualifies and every \(\mathbb P^1_K\)-curve defines a qualifying rational family. The formula reduces to \(Y(K)/R\). At the other extreme, for \(Y=\mathbb A^1\) it gives precisely \(\Gamma(X,\mathcal O_X)\): a function on a proper modification of the normal variety \(X\) descends to \(X\), by the direct-image theorem for a proper birational morphism to a normal scheme. Every morphism \(\mathbb P^1_K\to\mathbb A^1_K\) is constant, so the relation identifies no distinct functions. In particular for \(X=Y=\mathbb A^1\) the Hom set is \(k[t]\). These two cases illustrate the effect of properness on a concrete Hom computation.

\textbf{A nonproper example where generic \(R\)-equivalence loses information.} Let \(X/k\) be a smooth projective curve of positive genus with \(x_0\in X(k)\). Delete \((x_0,1)\) from \(X\times\mathbb P^1\) to form \(Y\). The zero and infinity sections of \(Y\to X\) are joined by a complete projective line over \(K=k(X)\), but are distinct in \(\mathcal L(X,Y)\). To see this, project an admissible homotopy starting at the zero section to \(X\). Its generic projective line maps constantly to \(X_K\), since \(X\) has positive genus. The constant is the generic point section, and the same remains true throughout any chain. On a proper modification \(T\) carrying such a homotopy, the composite \(T\to Y\to X\) agrees by separatedness with the structure morphism \(T\to X\times\mathbb P^1\to X\). The latter is proper. Hence the composite \(T\to X\times\mathbb P^1\) through \(Y\) is proper and has closed image. If its map to the second projective line on the generic fibre were nonconstant, this image would contain the entire generic fibre and thus all of \(X\times\mathbb P^1\), including the deleted point. Each admissible homotopy in such a chain therefore has equal generic endpoints. The two sections are distinct as claimed.

\textbf{Decision consequence.} On the smooth projective \(Y/\mathbb Q\) constructed in Section~\ref{sec:geometry}, two ordinary maps specified by words \(u,v\) are equal in \(\mathcal L(\operatorname{Spec}\mathbb Q,Y)\) exactly when the words agree in a finitely presented group with universal computably enumerable word equality. A total equality algorithm for this one Hom set, on these representatives alone, would decide the halting problem. More generally, for any smooth integral source \(X/\mathbb Q\) the corresponding constant maps have the same equality criterion, since Theorem A preserves marked equivalence over every extension field, including \(\mathbb Q(X)\). The formula is a structural answer to Question 8.8(2) over characteristic-zero fields. Resolution of singularities enters the argument for this field hypothesis.

\section{Motivic point classes and the pushforward of zero-cycles}\label{sec:motivic}

\subsection{One morphism realises a spectrum of group actions}

Let \(\mathcal C=S_b^{-1}\mathrm{Sm}(\mathbb Q)\) be the category of smooth varieties with birational morphisms inverted. For a smooth source \(X\) and smooth proper target \(Y\), Kahn and Sujatha identify \(\mathcal C(X,Y)\) naturally with \(Y(\mathbb Q(X))/R\). Write \(j_w=j\circ A_w\) for the actual maps from \(B_0\). The generic-point argument above proves
\[
 j_u=j_v\ \text{in }\mathcal C \quad\Longleftrightarrow\quad q(u)=q(v).
\]
Indeed the two generic images are vertices. An \(R\)-chain gives a graph walk and hence the scalar-cleared matrix equality at the generic point. A word of \(H\) gives actual conic edges in the reverse implication. The \(A_w\) are distinct in \(\mathcal C(B_0,B_0)\) because \(B_0\) has only constant rational curves. Thus we have one genuinely free subgroup \(F_r\) of source automorphisms. \cite{KS}

For any finitely generated subgroup \(L\le F_r\) the orbit of \(j\) under precomposition by \(L\) is a copy of \(q(L)\) with its regular right action. Its faithful permutation group is \(L/(L\cap\ker q)\). Each finitely generated subgroup of \(G\) is obtained by choosing finitely many lifts of generators to \(F_r\). Higman's theorem now gives the asserted exact classification. This is an existence statement up to group isomorphism. The variety, the map, and the ambient free group are fixed. No algorithm for recognising isomorphism types of the resulting groups is required.

For a concrete automorphism group, write \(H_T(X)=\mathbb Z[\mathcal C(X,T)]\) for the free abelian group on the indicated maps, as a presheaf on \(\mathcal C\). These are the linearised representable functors. For smooth proper \(T\), their values on smooth integral schemes also have the description by zeroth transfer-free \(\mathbb A^1\)-homology. \cite{Shimizu}

On \(H_{B_0}\oplus H_Y\) take the block diagonal automorphisms induced by the generators \(A_w\) on the first summand, and the shear \((x,y)\mapsto(x,y+j_*x)\) induced by \(j\). Denote the group they generate by \(\Gamma\). The conjugates of the shear add the maps induced by the \(j_w\), with the index possibly inverted depending on conjugation convention. Two such lower triangular shears commute. Distinct elements \(g=q(w)\) index linearly independent maps: evaluate a combination at \([\mathrm{id}_{B_0}]\in H_{B_0}(B_0)\) and use the distinct basis symbols \([j_w]\) in \(H_Y(B_0)\). The diagonal free group is faithful and has trivial intersection with the shear subgroup. Consequently
\[
 \Gamma\simeq \mathbb Z[G]\rtimes F_r,
\]
with \(F_r\) permuting the additive basis of the group ring by the regular action through \(q\) (in a right-action convention, right multiplication by the inverse). Every group word can be expanded effectively into a free-group word and a finite signed list of \(G\)-words. Equality on these expressions is enumerable: freely reduce the first component, and enumerate matchings of positive and negative basis occurrences and proofs of the corresponding equalities in the finite presentation. Conversely two conjugates of the one shear agree exactly when their \(G\)-labels agree. The entire word-equivalence relation of this fixed finitely generated group is therefore universal among computably enumerable equivalence relations.

There is also a word-problem consequence on finite sums of suspension spectra, without taking an additive functor category. In the \(S^1\)-stable motivic homotopy category over \(\mathbb Q\), use
\[
 \mathbf 1\ \oplus\ \Sigma^\infty_{S^1}(B_{0,+})\ \oplus\ \Sigma^\infty_{S^1}(Y_+).
\]
Use diagonals for \(A_w\), the elementary shear in position \((2,1)\) for the point \(b\), and that in \((3,2)\) for \(j\). Conjugation by the diagonal replaces the point map by \(e_w=A_w b\). In the additive category the commutator of the latter two shears, taken in the order \((3,2),(2,1)\), is the shear in \((3,1)\) adding \(j e_w\). This follows by multiplying the three-by-three unitriangular matrices, whose off-diagonal squares vanish individually. Shimizu's Corollary 4.2 and Remark 4.10 identify the group of these point symbols with the free abelian group on \(Y(\mathbb Q)/R\), compatibly with the point maps. Thus two explicitly produced commutators agree exactly when their \(G\)-words agree. This proves universal hardness on a family of words in a single finitely generated automorphism group in this category. The enumeration argument for the full word problem uses the linearised representables. \cite{Shimizu}

\subsection{Universal integral Chow collapse on the source}

For \emph{every} extension \(K/\mathbb Q\) we now show
\[
 j_*\alpha=\deg(\alpha)[j(0)] \qquad (\alpha\in\mathrm{CH}_0(B_{0,K})).
\]
The two scalar edge types impose the following two identities. They ensure \(j(x)\) and \(j([s]x)\) are \(R\)-equivalent for \(s=2,M_0\) and every \(K\)-rational point \(x\) of \(B_0\). The points hence have the same class as zero-cycles: a principal divisor on the parameter line has these two values as its pushforward difference.

For \(x=(x_1,\ldots,x_8)\) put \(F_x(t)=[j(tx)]-[j(0)]\) for nonnegative integers \(t\). On an elliptic curve \([t x_i]=[O]+t([x_i]-[O])\) in the integral Chow group by the identification of its degree-zero divisor classes with the elliptic group law. Expanding the external product of these eight identities and pushing forward by \(j\) gives an identity of values \(F_x(t)=\sum_{i=1}^{8}c_it^i\) with coefficients in the abelian group \(\mathrm{CH}_0(Y_K)\). In particular this uses no division in a Chow group.

The polynomial with abelian-group coefficients \(p(t)=F_x(2t)-F_x(t)=\sum_i(2^i-1)c_i t^i\) vanishes at all nonnegative integers. In the basis of falling factorial polynomials \(t^{\underline{i}}\), the change of basis from monomials is integral unitriangular. If \(b_i\) are the coefficients in this basis, then \(\Delta^ip(0)=i!b_i=0\). Thus \(8!\) kills every \(b_i\) and every \((2^i-1)c_i\). Our choice of \(M_0\) kills every \(c_i\). We conclude \(F_x(1)=F_x(M_0)=0\). For an arbitrary closed point of \(B_{0,K}\), apply the pointwise identity over its finite residue extension and push it down to \(K\). Additivity on cycles yields the formula.

In particular the maps \(j_w\) have identical pushforwards on integral zero-cycles after \emph{every} field extension. Their equality as maps in birational localisation nevertheless realises the entire universal word relation. The point classes in transfer-free \(S^1\)-stable motivic homotopy separate exactly the same coded pairs. Passing to ordinary zero-cycles loses all those distinctions on the source. No claim about every zero-cycle on the target is needed.

Over \(\mathbb C\) this gives a further exact comparison. The designated point maps all agree after \(\mathbb P^1\)-stabilisation. Asok and Haesemeyer \cite[Theorems~4.3.1 and~4.3.2]{AH}, applied over \(\mathbb C\), identify the group of such stable point symbols with the twisted Chow--Witt group of zero-cycles, with comparison to \(\mathrm{CH}_0\) induced by forgetting the quadratic data. In top degree over \(\mathbb C\) this forgetful map is an isomorphism. Indeed all closed points have residue field \(\mathbb C\), for which the rank map from the Grothendieck--Witt group to \(\mathbb Z\) is an isomorphism, including one-dimensional twists. In the preceding term of the residue complex the map from twisted Milnor--Witt \(K_1\) onto Milnor \(K_1\) is surjective (trivialize the one-dimensional twist over the residue field). The differentials commute with forgetting. The two cokernels therefore agree. Naturality of the Hurewicz map identifies the image of a point with its ordinary point cycle. Thus the computably universal relation of the \(S^1\)-stable \emph{point} symbols becomes a single class on exactly the same inputs in \(\mathbb P^1\)-stable homotopy over \(\mathbb C\). \cite{AH}

\subsection{An existential tensor diagram}

In the \(S^1\)-stable \(\mathbb A^1\)-homotopy category over \(k\), write \(M(X)=\Sigma^\infty_{S^1}X_+\) and let \(\mathbf 1\) be the tensor unit. There is a fixed finite diagram of tensor and composition equations with morphism variables \(\mathbf1\to M(E)\), a fixed finite list of geometric arrows, and input arrows \(eP,nP:\mathbf1\to M(E)\). Over every \(k/\mathbb Q\), the solvability predicate on \(e,n\in\mathbb N\) is exactly \(n\in W_e\). In particular, fixing an index of a computably enumerable complete set gives completeness with one input arrow. The number of equations, object types, and variables is independent of the input.

For smooth proper \(X/k\), \cite{Shimizu} identify naturally
\[
   \operatorname{Hom}(\mathbf1,M(X))
      \simeq H_0^{\mathbb A^1}(X;\mathbb Z)(k)
      \simeq \mathbb Z[X(k)/R].
\]
The first identification uses the degree-zero \(S^1\)-stable Hurewicz map. In the second, a point map gives its class basis vector. For \(E\) and \(E^2\) the bases are their rational points, since abelian varieties contain no nonconstant rational curves. The suspension spectrum with a disjoint basepoint sends products to smash products. In particular tensoring two point maps gives the point map of their pair, and tensor is additive in each arrow variable.

Let \(\epsilon:M(E)\to\mathbf1\) and \(\Delta:M(E)\to M(E)\otimes M(E)\) be induced by the structure map and diagonal. On every variable \(x: \mathbf1\to M(E)\) impose
\[
             \epsilon x=\mathrm{id}_{\mathbf1},\qquad
             \Delta x=x\otimes x,
\]
with \(\mathbf1\otimes\mathbf1\simeq\mathbf1\). If \(x=\sum_p c_p[p]\), equality at pairs \((p,p)\) gives \(c_p^2=c_p\), while comparison at distinct pairs gives \(c_p c_q=0\) for \(p\ne q\). The first equation gives \(\sum_p c_p=1\). Thus every admissible variable assignment is the point map of exactly one \(p\in E(k)\), and every such point map satisfies both equations.

Use the marked embedding \(i:E^2\to Y\) and anchor \(a\) from the same Manin-incidence theorem. For typed arrow variables \(x,y\), the single equation
\[
                        M(i)(x\otimes y)=[a]
\]
holds exactly for the square pairs \((mP,m^2P)\). This follows by comparing the basis classes for \(Y\) and then applying the square-orbit property. Addition and inversion on such point maps are implemented by the arrows induced by elliptic addition and inversion. The group law is applied to the tensor of point maps, so each affine-linear expression used for a slot of \(L\) gives a finite arrow expression with the same value. Constants are fixed point maps and coefficients are implemented by the corresponding integer multiplication maps.

For each of the \(d\) integer variables of the incidence theorem use two typed arrow variables and impose the square equation. Form every multiplication slot \((z_i+z_j,w_i+w_j+2z_k)\) and every affine slot \((O,\lambda(\mathbf z))\) as in that theorem. Impose the equation with \([a]\) on every slot. The input equalities use the given point maps \(eP,nP\). The bases and the coalgebra equations prove that any solution of the diagram gives an actual point tuple satisfying the slot tests over \(k\). Conversely any such point tuple gives a solution of the diagram. The geometric incidence equivalence identifies the successful pairs with \(n\in W_e\). This proves both the computably enumerable upper bound and hardness on the stated finite diagram family.

\section{Two bilinear equations and a single group equation}\label{sec:alg}

\subsection{Decidability of two integral bilinear equations}

\textbf{Theorem.} There is a uniform algorithm which, given two bilinear forms \(A,C:\mathbb Z^m\times\mathbb Z^n\to\mathbb Z\) and two target integers \(a,c\), decides whether a single pair \((x,y)\) satisfies
\[
A(x,y)=a,\qquad C(x,y)=c.
\]
Equivalently, every \(\mathbb Z^2\)-valued integral bilinear map has recursive image, uniformly in the dimensions and coefficients.

The proof uses the degree-two restriction on the common factor of the maximal minors of the two-row pencil, then handles the linear-factor case by a return to two sublattices of \(\mathbb Z^2\). This resolves the recursiveness question for two outputs in \cite[Remark~3.31(1)]{Ganz}. The result gives decidability for products of any given number of prescribed powers of commutators in effective finitely generated class-two nilpotent groups with torsion-free commutator subgroup of rank at most two.  \cite{Ganz} \cite{Src53}

\subsubsection{Singular solutions and the case of coprime minors}

The zero target is automatic. For a nonzero target apply an effective unimodular change of the two output coordinates to move it to \((g,0)\), with \(g>0\). Write the left contraction matrix \(M(x)\) with rows the linear forms in \(y\) given by \(A(x,y)\) and \(C(x,y)\). If \(M(x)\) has rank at most one and the target is attained, its second row must be zero: the one-dimensional image over \(\mathbb Q\) contains \((g,0)\), hence is exactly its span. Conversely, to find such solutions restrict \(x\) to the integral kernel lattice of \(x\mapsto C(x,\cdot)\) and solve the scalar bilinear equation \(A(x,y)=g\). A one-output bilinear form has image the first Smith divisor times \(\mathbb Z\), including the zero image when all coefficients vanish. Indeed put its coefficient matrix in Smith form and use a single entry of the transformed left vector equal to 1. This handles all solutions when the generic rank of \(M\) is at most one.

Suppose the generic rank is two. If the nonzero \(2\)-minors have constant gcd over \(\mathbb Q[X]\), their common zero locus has codimension at least two. Here is why the full-rank problem reduces to finitely many local decisions. Choose a nonzero minor \(P\). Every prime \(\ell>\deg P\) not dividing its content admits a residue point with \(P\ne0\), by the finite-field polynomial root bound. At such a point \(M\) is onto over \(\mathbb Z_\ell\). At the remaining finitely many primes, Macintyre's quantifier-elimination theorem decides existence of \(x,y\) over \(\mathbb Z_\ell\) with \(M(x)y=b\) and a nonzero \(2\)-minor. A full-rank local witness persists on an open neighborhood of \(x\). Indeed choose a \(2\)-minor of valuation \(k\), perturb \(x\) modulo \(\ell^{k+1}\), and correct the resulting error in \(y\) on those two columns by the adjugate divided by the chosen minor. This keeps the correction integral.

At a fixed prime the \(x\)-locus of local solvability is compact before imposing full rank, since it is the projection of a closed subset of a compact product of copies of \(\mathbb Z_\ell\). After imposing full rank it is open and its boundary is contained in the rank-drop locus, a set of measure zero. Thus finitely many local conditions have integer-box density equal to the product of their Haar measures. At each other prime, failure requires reduction into the common zero locus of the minors there. The codimension-two geometric sieve bounds the upper density of integer tuples reducing into this locus at some prime \(\ell>T\) by a quantity tending to zero with \(T\). Also the finite-field proportions of this locus are \(O(\ell^{-2})\) for all sufficiently large \(\ell\). For example, choose two coprime combinations of the minors, then choose a rational direction nonvanishing on the top forms of both and clear denominators to make their leading coefficients constant in that direction. Separate by their nonzero resultant and count roots using polynomial root bounds to obtain this estimate. Hence if every local test succeeds, their product of local measures is positive, and the geometric sieve leaves a positive density of \(x\) satisfying all of them. The rank-deficient integer tuples have density zero. At every fixed full-rank integer \(x\), Smith form identifies solvability of \(M(x)y=b\) over \(\mathbb Z\) with solvability over all \(\mathbb Z_\ell\). This completes the algorithm when the gcd is constant. \cite{Src18} \cite{Src15}

\subsubsection{A linear common factor}

A primitive integral linear common factor can be made \(X_0\) by an effective unimodular change of the left coordinates. The matrices on \(X_0=0\) form a rational linear subspace of matrices of rank at most one. Such a subspace has either a fixed common image line or a fixed common row line. Indeed fix a nonzero matrix \(u v^\mathsf T\) in it. Each other nonzero matrix \(u'v'^\mathsf T\) must share one of its lines, since otherwise their sum has rank two. A matrix sharing only its image line and one sharing only its row line cannot both occur, since their sum would have rank two as well. If the subspace is zero, the image-line alternative applies.

If there is a common image line, choose it as the first coordinate line by a unimodular output change. The second component has the form \(X_0 L(y)\), where \(L\) is an integral linear form. For a nonzero second target coordinate there are finitely many signed factor pairs for \(X_0,L(y)\). For zero there are the two cases \(X_0=0\) or \(L(y)=0\). Within each case, solve the remaining linear constraints by Smith form, parametrize their integral affine lattice, and apply the integer decision algorithm for one quadratic equation to the first component. \cite{Src13}

If instead there is a common row line, choose a primitive integral functional for that line and make it \(Y_0\) by a right unimodular coordinate change. The complete map has the form
\[
X_0 D(y')+Y_0 E(x')+X_0Y_0 w
\]
for integer linear maps \(D,E\) into \(\mathbb Z^2\) and \(w\in\mathbb Z^2\). Set \(V=\operatorname{im}D\) and \(U=\operatorname{im}E\). These lattices are effective by integer normal form. Write the target as \(b\ne0\). Either scalar coordinate may be zero, yielding exactly the alternatives \(b\in V\) or \(b\in U\). Otherwise the positive gcd of \(X_0,Y_0\) divides the content of \(b\), so enumerate that gcd \(d_0\), divide the equation by it and replace \(w\) by \(d_0w\). It remains to decide
\[
 b-tsw\in tV+sU,\qquad t,s\in\mathbb Z\setminus\{0\},\quad \gcd(t,s)=1.
\]

The following finite tests decide this problem. A pair of residue classes \(t\equiv t_0,\ s\equiv s_0\pmod M\) contains coprime nonzero representatives exactly when no prime dividing \(M\) divides both residues. For sufficiency choose any nonzero representative \(t\), then apply CRT to choose \(s\) avoiding the primes of \(t\) not dividing \(M\). If \(s\) is instead fixed at a specified nonzero value, the test for existence of \(t\) is that no prime dividing both \(M\) and this \(s\) divides \(t_0\). These tests also cover exchanged roles, and two fixed integers can be checked directly.

* If \(U=0\), \(t\) divides the content of \(b\). Enumerate \(t\) and solve \(b/t=v+sw\) in \(V\) and \(s\) using integer linear algebra. The extra restriction \(\gcd(t,s)=1\) is finitely many residue alternatives modulo \(|t|\); also require \(s\ne0\). The case \(V=0\) is symmetric.
* If both have rank two, choose \(M\) with \(M\mathbb Z^2\subseteq U,V\). Coprimality gives \(M\mathbb Z^2\subseteq tV+sU\). Membership in the displayed condition modulo \(M\) is therefore exact, and all possibilities reduce to finite residue tests.
* If both have rank one and their rational lines differ, let \(v_0,u_0\) be generators and write the target and \(w\) in this rational basis. After clearing a fixed denominator \(N>0\), the two equations have the form \(t(Nj+s a)=b_1,\ s(Nk+t c)=b_2\), with \(j,k\) arbitrary integers. When \(b_1\ne0\) enumerate the divisors \(t\mid b_1\) and check \(N\mid b_1/t-sa\) by residues; if \(b_1=0\) check just \(N\mid sa\). Treat the second equation symmetrically. Residue-class coprimality handles the remaining choices.
* If both have rank one and their lines agree, project perpendicular to the common line. A nonzero transverse component of \(w\) fixes \(ts\) and gives finitely many choices. If \(w\) has no transverse component, then neither can \(b\). In that case the original map is scalar-valued in a primitive integral direction, and its full image is again computed by Smith form, with no need to impose the intermediate coprimality normalization.
* If \(U\) has rank two and \(V\) rank one, use an integral basis with the first vector primitive along \(V\). Write \(V=h\mathbb Ze_1\) and \(U=H\mathbb Ze_1+\mathbb Z(ae_1+q e_2)\) with \(h,H,q>0\). The second coordinate of the condition is \(s(qk+t w_2)=b_2\). If \(b_2\ne0\), enumerate \(s\mid b_2\); if \(b_2=0\), retain arbitrary \(s\ne0\). Put \(c=b_2/s\) in the former case and \(c=0\) in the latter. We need \(q\mid c-tw_2\), then \(k=(c-tw_2)/q\). The first coordinate is solvable if and only if
\[
 \gcd(th,sH)\ \mid\ b_1-sa k-tsw_1 .
\]
For coprime \(t,s\), that gcd divides \(hH\), as checked prime by prime. Consequently it equals \(\gcd(th,sH,hH)\). Its value and \(k\bmod hH\) are determined by the tested residues modulo \(qhH\) and by the fixed \(c\). Check all those residues and the applicable coprimality test. Interchanging \(U,V\) covers the other mixed case.

This treats every rank pattern of the two lattices.

\subsubsection{A common factor of degree two}

If there is no linear factor and the common gcd of the nonzero minors has degree two, the two rows \(P(x),Q(x)\) have exterior product \(G(x)\omega\) for one fixed nonzero rational two-vector \(\omega\). At an \(x\) where \(G(x)\ne0\), \(\omega\) is decomposable and spans a fixed two-plane of row vectors over \(\mathbb Q\). Thus both rows lie in this same plane for a Zariski-open set of \(x\). Since both are linear in \(x\), they lie in it identically. Take an integral lattice basis of the two-plane intersected with \(\mathbb Z^n\). The two evaluation functionals restrict \(y\) to a pair of integer coordinates, whose image is a computable rank-two lattice. Expressing that image lattice in its own basis reduces the problem to two integer unknowns on the right side, with the left side dimension unchanged.

For completeness, the same elementary argument decides any two-output pencil with a two-dimensional argument. Write this argument as \(dv\) with \(d>0\) and \(v\in\mathbb Z^2\) primitive. Since the target is nonzero, enumerate the positive divisors \(d\) of its content, replacing the target by its quotient by \(d\). Apply a unimodular output change to this quotient to obtain \((g,0)\). Rank-one solutions are already covered by the separate singular test above, which can be applied to the compressed map before this normalization.

On the rank-two part let \(G\) be the primitive gcd of the \(2\)-minors of the matrix linear in \(v\), and \(H\) the primitive gcd of the entries in its second row. The latter are not all zero and \(H\mid G\). The two lists of forms remaining after division by \(G\) and \(H\), respectively, have constant gcd. The gcd of the evaluations of each such list at primitive \(v\) divides an effective nonzero integer. To prove this, dehomogenize in each of the two charts and clear denominators in the univariate B\'{e}zout identity. Homogenizing gives two identities with right-hand sides \(a v_1^i,b v_2^j\) where \(ab\ne0\). At least one coordinate of primitive \(v\) is a unit at each prime, so the claimed gcd divides \(|ab|\). Thus these two positive evaluation gcds \(\alpha(v),\beta(v)\) are bounded and depend only on finitely many residue classes of \(v\).

Smith form, comparing the maximal minor gcds before and after adjoining \((g,0)\), gives the exact condition
\[
 |G(v)|\,\alpha(v)\ \mid\ g\,|H(v)|\,\beta(v).
\]
At rank two this becomes \(|F(v)|\,\alpha(v)\mid g\beta(v)\) with \(F=G/H,\ H(v)\ne0,\ F(v)\ne0\). On each residue class enumerate the finite list of admissible signed nonzero values \(F(v)=c\). If \(F\) is constant, and the tested value is that constant, the residue class contains a primitive vector avoiding \(H=0\) if and only if no prime dividing its modulus divides both coordinates of the class. This follows by fixing a nonzero first coordinate and using CRT to choose the second coprime to it, avoiding any point of intersection of the resulting line with \(H=0\). If \(H\) is constant there is no point to avoid. If the forbidden hyperplane is the vertical axis, the nonzero first coordinate already avoids it.

If \(F\) has positive degree, primitivity for \(F(v)=c\ne0\) is enforced by checking the two coordinates modulo the finitely many primes dividing \(c\). Refine the residue classes accordingly. Substitution into each resulting affine lattice leaves one quadratic equation. If \(H\) is nonconstant, its zero locus is a rational line through the origin. Along it the equation \(F(v)=c\ne0\) has finitely many integral solutions by homogeneity and positive degree. The algorithm for a single quadratic equation distinguishes finite and infinite solution sets and enumerates the finite sets. It therefore decides whether all solutions lie in the finitely many forbidden points. This completes the binary reduction and exhausts the possible common factors.

\subsection{Congruence-constrained bilinear pairs and single equations in class-two groups}

\textbf{Congruence theorem.} Let \(B:\mathbb Z^m\times\mathbb Z^n\to\mathbb Z^2\) be any integral bilinear map. There is a uniform decision algorithm for \(B(x,y)=b\) with prescribed congruences
\[
x\equiv a\pmod M,\qquad y\equiv c\pmod M,
\]
where \(M\ge1\). Different coordinate moduli are permitted by refining to finitely many classes modulo a common multiple.

\textbf{Group-equation theorem.} The single-equation problem is decidable for every effectively presented finitely generated nilpotent group of class at most two whose commutator subgroup has free rank at most two. Constants, arbitrary words in the unknowns, and group torsion are allowed. An effective consistent polycyclic presentation, or equivalent collection data, suffices. The question here is one equation; the system problem is a different language. This extends the rank-one single-equation theorem. \cite{Src53}

\subsubsection{The congruence theorem for a nonzero target}

Use the proof of the two-coordinate image theorem, which decomposes according to singular specializations and the gcd of maximal minors in the two-row pencil. Here is how each part changes with congruences. We refer to that argument only for its lattice and minor decompositions.

\textbf{Singular case.} Move \(b\) to \((g,0)\) by an integral invertible output change. At rank at most one the second row of the pencil is identically zero. Impose this linear condition on \(x\) and impose both residue classes. Parametrize the resulting two affine lattices by integer variables and use the decision algorithm for one quadratic equation on the first row. \cite{Src13}

\textbf{Full rank and coprime maximal minors.} The finite exceptional prime set is enlarged by the divisors of \(M\). At those primes add the congruences to the p-adic existential decision. The solvability set of \(x\) stays open at a full-rank witness: require \(x\) to vary modulo a sufficiently high prime power so that the chosen pivot-adjugate correction lies in \(M\mathbb Z_\ell^n\). The boundary remains inside the rank-drop locus by compactness. The proof by positive density and the geometric sieve is then unchanged. For a fixed integral \(x\), recovering an integral \(y\) in the given residue class is the usual local-to-global divisibility test for the \emph{linear} equation in \(y'\) obtained by writing \(y=c+My'\). In particular, the local witnesses need not agree in any additional way. \cite{Src18} \cite{Src15}

\textbf{Linear common factor with common image on the hyperplane.} A unimodular change of coordinates preserves the shape of residue classes. One equation factors as \(x_0L(y)=b_2\). Factor \(b_2\) if nonzero or split into its two zero cases otherwise. Combining those linear constraints with the congruences leaves one quadratic equation on a computable affine lattice.

\textbf{Linear common factor with common row on the hyperplane.} The original equation becomes \(t(v_0+v)+s(u_0+u)+tsw=b\), with \(v\in V\), \(u\in U\) and with \(t,s\) in fixed residue classes. Here \(v_0,u_0\) are the images of the specified residue representatives, while \(V,U\) are \(M\) times the old coefficient lattices. In particular each offset is in the rational span of its lattice. Zero scalar choices give a simpler problem, for example \(b=t(v_0+v)\) when \(s=0\). For \(b\ne0\) enumerate the divisors \(t\) of its content. When both scalars are nonzero, take the gcd \(d>0\) of \(t,s\), again an enumerated divisor of the target content, and divide by \(d\). The old congruences of \(t,s\) become computable congruences on their new coprime values.

Now perform the rank cases of the two-lattice calculation. If one lattice vanishes its offset vanishes. If both are full rank, include the offset terms in the same finite residue calculation. If both have distinct lines, use their rational directions as the coordinate axes. The equations after clearing denominators are \(t(Nj+a_0+s a)=b_1\) and \(s(Nk+c_0+t c)=b_2\), so the same divisor and residue tests apply. If their lines are parallel, projection across the common line removes both offsets. A nonzero transverse component of \(w\) again fixes \(ts\); if \(w\) is on that line, the problem is one quadratic on the affine lattices. In the mixed-rank case use \(V=h\mathbb Z e_1\), \(U=H\mathbb Z e_1+\mathbb Z(a e_1+q e_2)\). The \(V\)-offset has second coordinate zero. The second equation is \(s(qk+u_{0,2}+tw_2)=b_2\), so the same divisors and congruences determine \(k\) modulo \(hH\). The first equation adds \(t v_{0,1}+s u_{0,1}\) to the same divisibility check by \(\gcd(th,sH)\), which is bounded by \(hH\) in the divisibility order. All tests are still finite residue conditions together with optional fixed values of \(t,s\).

\textbf{Pencil with a two-dimensional argument.} The quadratic common-factor case compresses one argument to a two-dimensional integral quotient; the image of its residue class is the corresponding quotient residue class. For that binary argument write \(y=dv\) with primitive \(v\), enumerating the positive divisors \(d\) of the target content. Impose the transformed congruence \(dv\equiv c\pmod M\). Normalize the divided target to \((g,0)\), and write \(L(v)\) for the two-row matrix on the other argument. Its maximal minors have primitive common factor \(G\); its second-row entries have primitive common factor \(H\mid G\). On the rank-two part \(H(v)\ne0\), and set \(F=G/H\). The gcd of the residual \(2\)-minors, \(\alpha(v)\), is bounded and periodic on primitive \(v\) by the binary resultant argument. Ignoring temporarily the congruence of the other argument, the original Smith comparison still implies that \(F(v)\) lies in the same finite set of possible nonzero signed values, using also the bounded and periodic gcd of the residual second-row entries.

Now restore \(x=a+Mx'\). For a chosen value \(f=F(v)\ne0\), solvability of \(ML(v)x'=(g,0)-L(v)a\) is the exact Smith condition
\[
 M|f|\alpha(v)\ \mid\
 \frac{\det\big(L_j(v),\ (g,0)-L(v)a\big)}{H(v)}
 \quad\text{for every column }L_j.
\]
Indeed the coefficient minors start with a factor \(M^2\), augmented minors with \(M\), and all share the cancelable factor \(H(v)\). The quotients on the right are integer polynomials, because both second-row terms are divisible by \(H\). With \(\alpha(v)\) fixed on a residue class, these are additional polynomial congruences modulo a fixed integer. Solve \(F(v)=f\) on the refined residue classes exactly as before, retaining the condition \(H(v)\ne0\) and primitivity. This completes the proof for a nonzero target.

\subsubsection{The congruence theorem at target zero}

If \(M=1\) the zero witness suffices. Suppose \(M>1\). Rank-zero solutions of the left contraction pencil are a linear problem for \(x\) with its congruence. For rank-two solutions, it suffices to test existence over the finitely many \(\mathbb Z_\ell\) for primes \(\ell\mid M\), with the congruences and rank two. The good sets of \(x\) are relatively open, as in the pivot argument. CRT chooses an integral \(x\) in those open conditions and of rank two. At primes outside \(M\), \(y=0\) meets the p-adic residue condition, which is vacuous there. Smith form for the resulting fixed linear system in \(y'\) gives a single integral \(y=c+My'\) globally. The local existential tests and the CRT argument therefore decide this case, even when the rank-drop locus has a divisorial component.

For rank one use a projective annihilator \(\lambda=(\lambda_1,\lambda_2)\). Let \(C_\lambda\) be the \(n\)-by-\(m\) matrix of the linear map taking \(x\) to the transposed row \(\lambda_1 M_1(x)+\lambda_2 M_2(x)\). A rank-one solution has a rational annihilator line, and can be taken with primitive integral coordinates. Conversely, \(C_\lambda x=0\) and \(M(x)\ne0\) with \(\lambda\ne0\) say exactly that the left contraction matrix has rank one.

Fix a primitive integral \(\lambda\). At each prime \(\ell\mid M\) test the existence of \(x,y\) with
\[
 C_\lambda x=0,\quad M(x)\ne0,\quad M(x)y=0,\quad x\equiv a,\ y\equiv c\pmod M.
\]
Necessity is immediate. For sufficiency use CRT in the saturated integral kernel lattice of \(C_\lambda\), whose p-adic extension is the corresponding p-adic kernel by Smith form. For \(x\) in that kernel, the nonzero-row pivot in the one remaining equation makes the condition on \(y\) a relatively open condition on \(x\). Pick an integral \(x\) approximating the finitely many local choices in that kernel, and again solve the fixed linear equation in \(y'\), with zero allowed at every prime outside \(M\). This decides the problem at a specified \(\lambda\).

The generic rank \(r\) of \(C_\lambda\) is effective. The rational projective directions with lower rank belong to the zeros of any chosen nonzero generic \(r\)-minor, hence are finite and computable by factoring a binary form. Test them separately by the fixed-\(\lambda\) procedure. If \(r=0\), both bilinear components vanish and the zero-target problem is immediate. For the generic rank, at each \(\ell\mid M\) ask whether the displayed conditions hold with variable \(\lambda\) of rank \(r\) and with at least one unit coordinate. A successful test persists on an open neighborhood of the chosen \(\lambda\). To see this, fix an invertible \(r\)-minor of \(C_\lambda\), hold the nonpivot \(x\) coordinates fixed and solve the pivot coordinates continuously in \(\lambda\). Rank \(r\) makes the remaining rows consistent. This keeps \(x\) in its residue class after shrinking the neighborhood, and a chosen entry of the nonzero row of \(M(x)\) remains nonzero. Holding the other \(y\) coordinates fixed, solve that row for its pivot coordinate continuously. The second row is dependent and \(y\) remains in its residue class. Nonzero generic minors and the unit-coordinate requirement also persist. The existence of such neighborhoods thus gives a primitive integral \(\lambda\) meeting all of them by the elementary coprime CRT construction: choose a nonzero first coordinate satisfying the finite residues, then choose the second agreeing with the prescribed residues and avoiding primes of the first outside those residues. For this \(\lambda\) the fixed-direction proof applies. All local tests are first-order existential tests in p-adic fields, and all exceptional directions are tested over finitely many primes. This proves the congruence theorem.

\subsubsection{Proof of the group-equation theorem}

Put \(C=[G,G]\), a finitely generated abelian central subgroup, and \(A=G/C\), a finitely generated abelian group. Collection data compute presentations and coordinates in both and lifts of generators. All commutators factor through the bilinear map \(A\times A\to C\). Run effective Nielsen transformations on the variables to make the vector of their exponent sums \((d,0,\ldots,0)\), with \(d\ge0\); this changes variables by a bijection on group tuples and leaves the coefficients in the word fixed.

If \(d>0\), the abelianization equation fixes the first variable to a finite computable set of values in \(A\), or makes the instance impossible. For each value choose a lift in \(G\). Changing this lift by a member of \(C\) changes the word value by its \(d\)-th power, while the central parts of the balanced variables make no change. After picking the lift, the resulting word with all remaining variables balanced first requires its constant abelianization to vanish. Collect its value in \(C\) as a product of commutators and a fixed constant, as in the next paragraph, and test in the finite quotient \(C/dC\). The bilinear map into this finite quotient depends only on residue classes of the free coordinates of \(A\) and the finite coordinates of \(A\). Enumeration decides this finite test. If it succeeds, a central correction of the first variable restores the exact equality.

It remains that every exponent sum is zero. Central coordinates of all variables are now irrelevant. Choose finite coordinates in the torsion subgroup of \(A\) by enumeration and replace their lifts by constants. Collection in a class-two group gives a constant multiplied by a product of powers of commutators between pairs of the free variable coordinates, and commutators between individual variables and constants. This follows by moving all group constants to a fixed end of the word, collecting the variables in a fixed order, using centrality of each introduced commutator and the vanishing of the exponent sums. Convert to additive coordinates in \(C\). If the constant projects nontrivially to \(A\) there is no solution. To handle the finite part of \(C\), enumerate residues of the free variable coordinates modulo the exponent of its torsion subgroup and retain exactly those giving the required finite component.

For the free component of \(C\) the commutator map induces an alternating integral bilinear map \(\beta\) on the free part of \(A\). Its values involving a torsion argument are zero in that component. In the free variables the equation is now a sum of pair terms \(a_{ij}\beta(x_i,x_j)\), individual terms \(\beta(x_i,c_i)\), and an integer vector constant. The skew matrix with coefficients \(a_{ij}\) admits an integral simultaneous row-and-column change of variable basis to a direct sum of blocks \(d_i\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)\) and a radical. This alternating Smith form follows by Euclidean elimination with basis additions and swaps, splitting off a nonzero alternating pivot plane whose entry divides the remaining entries in its two rows and columns, then repeating. The changes are unimodular, so coordinate residue classes transform to coordinate residue classes. The terms from each nonzero block therefore have the form
\[
 d_i\beta(x_i,y_i)+\beta(x_i,a_i)+\beta(y_i,b_i).
\]
They equal \(\big(\beta(d_i x_i-b_i,d_i y_i+a_i)+\beta(b_i,a_i)\big)/d_i\). The affine substitution is exact, with both new variables in explicit residue classes, allowing also the preexisting finite-part congruences. Radical variables have only linear terms and range over residue classes, so their total contributions form a computable lattice coset.

Clear the integer denominators \(d_i\), move all constants to the target, and quotient the free target lattice by the lattice contributed by radical variables. Solve the finite quotient coordinates by enumerating residues of the new variables modulo the exponent of that quotient's torsion part. The remaining free rank is at most two. Its equation is membership in the image of a two-output integral bilinear map on the direct sums of all left and right block variables, with prescribed coordinate congruences. When the rank is one, use the same theorem with a redundant zero coordinate. When it is zero, the finite tests suffice. Apply the congruence theorem to each remaining candidate. All operations used in the reduction preserve the existence of the original group solution.

\section{The smooth source dimension for even spheres}\label{sec:compact}

\textbf{Theorem B.} Let \(d\ge2\) be even. For the actual sphere \(S^d\), extension from codimension-zero markings in closed smooth manifold sources is decidable through dimension \(2d\). In dimension \(2d+1\) it is c.e.-complete on one fixed closed smooth \((d-1)\)-connected source with one fixed marking. Only the degree on one marked \(S^d\times D^{d+1}\) varies. The other marked components have fixed maps.

In particular the exact smooth cutoff for \(S^4\) is nine and for \(S^6\) is thirteen. The torsion in the intermediate sphere homotopy groups is retained in the decision procedure. For hardness we realize a uniform multiple of each square-zero primary class in the actual sphere, then use homogeneous quadratic divisibility rows to ensure that scaling the marking cannot create fractional arithmetic witnesses. \cite{CM} \cite{MW}

\subsection{Finite stages and relative primary periods}

Write \(D=2d\), \(K=K(\mathbb Z,d)\), \(P=P_{D-2}(S^d)\), and \(B=\pi_{D-1}(S^d)=\mathbb Z\oplus T\) for a chosen splitting. The stages above \(d\) and through \(D-2\) have finite homotopy groups. The next \(k\)-invariant is a class \(k\in H^D(P;B)\). Its free part is a nonzero rational multiple \(\lambda x^2\) of the square of the primary class. Indeed \(P_{\mathbb Q}\simeq K(\mathbb Q,d)\) in this range. If the rational \(k\)-invariant were zero, the degree-\((D-1)\) rational stage would have nonzero \(H^D\) from \(x^2\). The map \(S^d\to P_{D-1}(S^d)\) is \(D\)-connected, forcing \(H^D(P_{D-1}(S^d);\mathbb Q)\) to inject into the zero \(H^D(S^d;\mathbb Q)\). This proves the nonzero assertion. \cite{Serre}

Here is a relative periodicity lemma for any fixed finite Postnikov tower above \(K\) whose later groups are finite. For any finite pair \((X,A)\), the relative primary classes of maps to its last stage with a prescribed boundary map form a finite union of cosets modulo \(L H^d(X,A;\mathbb Z)\), with \(L\) computable from the tower. Provided a primary extension exists, choose one; the primary extensions form a torsor under this relative group. Feasible cosets and maps at a representative of each can be computed by finite obstruction tests.

For the proof, if \(Q\) has finite type, a sufficiently divisible multiplication on the second factor kills all finite-coefficient cohomology of \((Q\times K,Q\times *)\) in any fixed degree range. Over \(\mathbb F_\ell\), relative K\"{u}nneth gives every summand positive degree on the \(K\) factor. On \(K\), pull the cohomology class back along the \(N\)-fold sum and expand by K\"{u}nneth supports. On the diagonal the summands of fixed support size \(s\) are equal by permutations and the strict unit. Their multiplicity \(\binom Ns\) vanishes for \(N=\ell^r\) exceeding the degree bound and \(1\le s\) up to that bound. Exact coefficient sequences then give the same claim for any finite abelian coefficient group by iterating for prime powers.

Start with addition as an action on the primary stage \(K\). At every subsequent stage \(Q'\to Q\), compose the preceding action \(Q\times K\to Q\) with the projection in its first argument. Its lift is specified to be the identity on \(Q'\times *\). The obstruction to the relative lift is in the indicated based-pair cohomology with finite coefficients, and dies after a second-coordinate multiplication. Lift the action and proceed upward, multiplying the primary increment by the chosen factor each time. The final action preserves the specified boundary and adds \(L\) times an arbitrary relative primary increment, including negative increments. At each representative primary map, every further lift stage has a computable obstruction and finitely many choices parameterized by a finite cohomology group. Enumerate those choices. This gives exactly the claimed feasible cosets. Effectivity of obstruction computations can use fixed Postnikov cochain models for the finite stages. \cite{Vok}

\subsection{Decision in the critical dimension}

Cut along the boundary of the marking, then solve on each connected exterior \(X\) with its prescribed boundary values on \(A=\partial X\). An unmarked component admits a constant map. In dimensions below \(D\) the finite stages through \(P\) suffice, so the lemma applies directly.

In dimension \(D\), for an orientable exterior first use the finite tower ending at \(P_T=\operatorname{hofib}(P\xrightarrow{k_T}K(T,D))\) to solve for the torsion projection of the obstruction. The boundary lift is supplied by the prescribed actual sphere map. This is a finite tower above the free primary degree, so it has the computed cosets from the lemma. On a feasible coset choose a lift with primary \(u_0\), and let \(o_0\in H^D(X,A;\mathbb Z)\) be its free obstruction. For \(v\in L H^d(X,A;\mathbb Z)\), the free obstruction in rational relative cohomology is
\[
o_0+\lambda(2u_0v+v^2).
\]
To justify the equality, choose a homotopy on \(P\) from the rationalized free classifying map to the cup-square formula composed with the primary projection. Transport the fixed boundary nullhomotopy by its restriction to the prescribed boundary map. The transported boundary nullhomotopy is the same for every lower extension. Thus the relative free obstruction depends on the relative primary class alone. In an abelian-group model of \(K\), the square difference defines a based-pair class on \((K\times K,K\times *)\). Its absolute image is \(2x_1x_2+x_2^2\), and this image determines the relative class because the restriction map is split by projection. Pull back by the baseline and increment maps. This verifies the formula including the boundary term.

The orientable obstruction group is infinite cyclic by Poincar\'{e}--Lefschetz duality, so the rational image detects its vanishing and arbitrary torsion in the primary increment contributes zero. Clear denominators to obtain one integer quadratic equation on the free coordinate increments of the coset. Its solvability is decidable. The torsion and free lifts combine to a lift to \(P_{D-1}(S^d)\): that stage is the homotopy fibre of the pair of classifying maps for the two components of \(k\), and both prescribed boundary lifts match. The comparison fibre to the actual sphere is \((D-1)\)-connected, so this stage suffices in dimension \(D\).

For a connected nonorientable exterior use the finite tower ending at \(P_{B/2B}=\operatorname{hofib}(P\to K(B/2B,D))\) with the projected invariant. By duality \(H^D(X,A;B)\cong B/2B\), and the coefficient map to \(B/2B\) induces an isomorphism in this top relative degree. Thus the projected obstruction detects the full obstruction. The finite-coset algorithm decides existence of the projected lift, and any solution lifts to the full stage with the original boundary values. This proves the decision statement for both orientation cases. \cite{GS}

\subsection{Uniform realization of a square-zero class}

\textbf{Lemma.} For each fixed even \(d\) there is a computable positive integer \(C\) with the following property. Suppose \(X\) is a finite complex of dimension at most \(D+1=2d+1\), \(H^D(X;\mathbb Z)\) is torsion-free, and \(H^{D+1}(X;G)=0\) for every constant abelian coefficient group \(G\). Then every \(u\in H^d(X;\mathbb Z)\) with \(u^2=0\) has a multiple \(Cu\) realized by an actual map \(X\to S^d\).

Apply the finite action lemma through \(P\) with the constant baseline and no boundary. It supplies a map \(X\to P\) with primary class \(L_0u\). Its free next obstruction vanishes rationally by the square formula and integrally by the torsion-free hypothesis. Thus its \(B=\mathbb Z\oplus T\) obstruction lies in the summand with coefficients \(T\). Choose \(m\ge1\) annihilating \(T\). A degree-\(m\) self-map of \(S^d\) annihilates \(T\subset\pi_{2d-1}(S^d)\). Indeed, the metastable EHP sequence identifies the kernel of
\[
\pi_{2d-1}(S^d)\longrightarrow\pi_{2d}(S^{d+1})
\]
as the subgroup generated by \([\iota_d,\iota_d]\). For even \(d\) its Hopf invariant is \(\pm2\), so the subgroup has zero intersection with \(T\). The suspension is therefore injective on \(T\). On the stable group on the right the suspended self-map acts as multiplication by \(m\), which kills the image of \(T\). For \(d=2\) there is no torsion in \(\pi_3(S^2)\), so the same conclusion holds directly. \cite{Hatch}

Postcompose the \(P\)-valued map by the induced stage map of the degree-\(m\) self-map. Naturality sends its obstruction by the induced endomorphism of \(B\), now zero. It therefore lifts to \(P_{D-1}(S^d)\) with primary class \(mL_0u\). At most one further obstruction arises when lifting to \(S^d\) on a \((D+1)\)-complex. It is in degree \(D+1\) with constant coefficients and is zero by hypothesis. This proves the lemma with \(C=mL_0\).

\subsection{A closed smooth cup-square realization}

For any finite list of homogeneous integer quadratics \(Q_i(x)\) there is a connected closed oriented smooth \(M_0^{2d+1}\) such that \(H^d(M_0;\mathbb Z)\) is the free coordinate lattice of the variables, with each chosen coordinate represented by evaluation on a protected product core. There is a free row basis \(a_i\) of \(H^1(M_0;\mathbb Z)\) and for the class \(u\) with coordinates \(x\),
\[
\langle a_i u^2,[M_0]\rangle=2 Q_i(x).
\]
Also \(H^{2d}(M_0;\mathbb Z)\) is free, and \(u^2=0\) is equivalent to all row equations.

Start with the connected sum of \(S^1\times S^d\times S^d\) blocks, one per signed occurrence of an unordered monomial, repeated according to its coefficient. Reverse orientation for a negative term. The circle receives the row label and the two sphere cores receive the variable labels, including two copies of one label for a square term. Include an \(S^1\times S^{2d}\) reference block for each row and an \(S^d\times S^{d+1}\) reference block for each variable. These reference blocks contribute zero to the prescribed products. Reserve framed parallel copies of the reference cores, the cores to be marked, and a small free ball. In each product block the sphere copies for distinct purposes may be placed at distinct circle coordinates. At the input connected sum separate blocks have zero mixed products and the signed monomial evaluation on a single product block is \(2a_i x_jx_k\).

First identify each circle with the reference circle for its label by disjoint framed 1-surgeries on the difference loops. Use loops which as free words are \(g_jg_0^{-1}\) for the chosen basis loops \(g_j,g_0\) of that label. Their 2-handle trace kills exactly these relations and has reverse handles of index \(2d\). Thus \(H_1\) and \(\pi_1\) become the free abelian and free row groups respectively. The \(H_d\) group is unchanged. For \(d>2\) the handle dimensions give this from the two exact sequences. For \(d=2\) the incoming relative 2-handle boundary to \(H_1\) is injective, and the reverse handles of index four give the same assertion. The product sphere cores and their tubes remain untouched.

Next identify each \(d\)-sphere class with its variable reference using \(d\)-surgeries on framed embedded band sums of primitive differences. The bands follow disjoint arcs in the complement of the reserved cores and tubes. Product core copies are disjoint and their normal framings connect along the bands. Equivalently normal orientation on the endpoints can be chosen consistently and the trivial product tubes joined along a thin arc. The forward and reverse handle indices are both \(d+1\) in the trace \(W\). The forward relative sequence identifies \(H_d(W)\) with the free quotient by the primitive differences. At the reverse end the only possible new kernel of \(H_d(M_0)\to H_d(W)\) comes from \(H_{d+1}(W,M_0)\). Duality for the trace identifies it with the dual of the group of forward relative \((d+1)\)-cores. The composite
\[
H_{d+1}(M_{\rm in})\longrightarrow H_{d+1}(W)\longrightarrow H_{d+1}(W,M_0)
\]
is, up to the orientation convention, the boundary connecting map applied to the degree-\(d\) Poincar\'{e} duals on \(M_{\rm in}\). Evaluating on a forward handle core evaluates the incoming dual class on its attaching sphere. Evaluation onto the dual of the primitive difference group is surjective, since a homomorphism on that direct summand extends to all of \(H_d(M_{\rm in})\) and then lifts by universal coefficients. Thus \(H_d(M_0)\to H_d(W)\) is an isomorphism. The degree-\((d-1)\) homology groups are free on both sides and in the trace. For \(d>2\) they are zero and for \(d=2\) they are the row \(H_1\). This gives the claimed cohomology lattice and identifies its classes as restrictions of extending classes. The new surgeries leave the row groups unchanged. \cite{Wall}

The degree-one and degree-\(d\) classes extend across these traces. Evaluating their products against the two end fundamental classes agrees by cobordism. The monomial calculation on each initial block gives the displayed evaluation, and Poincar\'{e} duality identifies \(H^{2d}(M_0;\mathbb Z)\) with the free row lattice \(H_1(M_0;\mathbb Z)\). Hence the evaluations detect the whole square.

\subsection{Hardness with exact integral normalization}

Fix a Diophantine representation of a c.e.-complete set and a fixed quadratic gate system for it, with input variable \(T\). Homogenize the gates with anchor variable \(b\). The two marked values will be \(b=C\), \(T=Ct\), using the uniform integer \(C\) of the lemma. Positively chosen \(C\) is fixed, and all equation rows are homogeneous. To force every original gate coordinate \(X\) to be divisible by \(C\), choose an integer \(r\ge2\) strictly larger than every prime exponent of \(C\) and adjoin rows
\[
Z_1=X,\qquad XZ_j=bZ_{j+1}\quad(1\le j<r),
\]
where \(Z_1\) means the original variable \(X\) itself and is no extra equation. These give \(X^r=C^{r-1}Z_r\). For \(X\ne0\) and \(p^a\) exactly dividing \(C\), this forces \(r\,v_p(X)\ge(r-1)a\), hence \(v_p(X)\ge a\) because \(r>a\). A zero \(X\) is divisible as well. Since \(b=C\ne0\), all auxiliary coordinates in a witness are then \(Z_j=C(X/C)^j\), also divisible by \(C\). Dividing the homogeneous gates by \(C^2\) gives an integral witness at \(t\). Conversely any integral witness at \(t\) gives a solution to all rows with each coordinate divisible by \(C\), by multiplying each ordinary wire by \(C\) and choosing its prescribed \(Z_j\). \cite{Mat}

Use the cup-square construction once for this fixed system. Puncture the free ball, giving \(V\) with free boundary \(S^{2d}\). The restriction \(H^d(M_0)\to H^d(V)\) is an isomorphism. So is restriction in degree \(2d\), since the orientation comparison \(H^{2d+1}(M_0,V)\to H^{2d+1}(M_0)\) is an isomorphism. By duality for \(V\) with nonempty boundary, \(H^{2d+1}(V;G)=0\) for all constant abelian \(G\). Mark two protected product tubes for the anchor and input, with sphere degree \(C,Ct\), respectively.

An extension into \(S^d\) gives a primary class whose square is zero, hence solves the rows with precisely the required marked degrees. It decodes an integral witness by the divisibility chains. Conversely, take a solution with all coordinates divisible by \(C\). Write its primary class as \(Cu\). The row equations are homogeneous, so the class \(u\) is also square-zero by the cup tensor. The uniform realization lemma gives an actual map with primary class \(Cu\). Its degrees on the two marked cores agree with the prescribed ones. Since the tubes retract to their sphere cores, homotopy extension gives exact agreement of maps on the tubes.

To obtain a \((d-1)\)-connected closed source, choose disjoint tubular neighborhoods of a free basis of the row group in \(V\), away from the existing marks and the free boundary. Prescribe a fixed constant map on these tubes. Any map extending the old marks can be homotoped to agree there because \(S^d\) is simply connected. Do circle surgery inside each tube and retain the replacement \(D^2\times S^{2d-1}\) as a constant mark. The extension problem is identical since the unmarked exterior and its prescribed boundary maps have stayed the same.

The outgoing punctured half is \((d-1)\)-connected. To check this in all even degrees, the initial product connected sum, punctured at its free ball, has no cells in dimensions \(2,\ldots,d-1\): each product block has one top cell, and the punctured connected sum retracts onto the wedge of their lower skeleta. The trace of all surgeries from that punctured input has 2-handles on label-difference loops and then on a row basis, together with handles of index \(d+1\). The 2-handle attaching maps can all be taken in the graph of the initial basis since the successive fundamental group quotients are explicit. The graph with their relator disks contracts by eliminating each ordinary labelled loop against its reference and then eliminating each row loop; when \(d=2\) this directly gives simple connectivity. For \(d>2\) there are no further cells below \(d\). Hence the trace has zero homotopy groups through degree \(d-1\). The reverse handles have indices \(d+1\) and \(2d\), so the outgoing half has the same vanishing groups. Double along the remaining \(S^{2d}\), keeping the marking on one half. The fold and restriction preserve extension. Van Kampen and Mayer--Vietoris give simple connectivity and vanishing homology through \(d-1\); Hurewicz then gives the claimed connectivity of the double.

All the underlying spaces, decorations and fixed-degree maps are fixed independently of \(t\). The maps on the varying tube are computed by integer degree maps. Relative simplicial approximation gives semidecidability on the resulting triangulated fixed pair. This proves c.e.-completeness and the exact smooth cutoff.

\section{Central winding into a Nil three-manifold}\label{sec:nil}

\subsection{One solid torus gives undecidable extension to a Nil circle bundle}

Fix a closed principal circle bundle \(Y_e\to T^2\) of nonzero Euler number \(e\) and let \(z\) be a fixed generator of its fibre subgroup. For a solid torus \(P\) marked inside a closed oriented three-manifold \(M\), let \(D_e(M,P)\) be the positive integers \(t\) for which the map \(P\to Y_e\) factoring through its core with class \(z^{et}\) extends to \(M\).

\textbf{Theorem.} The spectra \(D_e(M,P)\) containing every nonsquarefree positive integer are exactly
\[
\{t\ge1:t\text{ is nonsquarefree}\}\ \cup\ E ,
\]
with \(E\) a computably enumerable subset of the positive squarefree integers closed under taking squarefree multiples. Every such spectrum occurs on a closed orientable hyperbolic three-manifold \(M\), with one solid torus marking \(P\) whose complement interior is one-cusped hyperbolic. The pair can be chosen effectively from an enumeration index for \(E\). In particular, one fixed such pair has c.e.-complete extension even among the prime parameters. The same problem for arbitrary codimension-zero markings on closed surfaces is decidable. Thus the smooth source dimension cutoff for \(Y_e\) is three.

The boundary map on the single torus \(\partial P\) is constant on the meridian and has class \(z^{et}\) on the longitude. Extension of this boundary map across the cusp exterior is equivalent to extension across \(M\) of the solid torus map. All hardness conclusions concern this actual target and these specified maps.

\subsubsection{Upper restriction on possible spectra}

In integral coordinates the group of \(Y_e\) has multiplication
\[
(u,v,w)(u',v',w')=(u+u',v+v',w+w'+euv'),\qquad z=(0,0,1).
\]
The universal cover is contractible. For \(m\ge1\), the assignment \((u,v,w)\mapsto(mu,v,mw)\) is a group endomorphism and sends \(z\) to \(z^m\). It is realized by a self-map of \(Y_e\), by asphericity. Postcomposition and homotopy extension on the marked torus therefore show closure of the positive spectrum under multiples. Effective relative simplicial approximation gives computable enumerability. This proves the upper restriction whenever all nonsquarefree positive integers belong to the spectrum. \cite{Src35}

\subsubsection{Encoding arithmetic in determinants with one prescribed value}

Fix \(E\) as in the theorem. Let \(A\) be its union with the nonsquarefree positive integers. This is an upward closed computably enumerable set of positive integers. Choose a Diophantine representation of the signed predicate \(|n|\in A\) over unrestricted integers and compile it into a finite system of addition, multiplication and constant gates with input \(T\). An enumeration index can be used as a fixed extra input to a universal Diophantine representation. Four-square substitutions handle nonnegative quantified variables. \cite{Mat}

There are two anchor columns \(a,b\in\mathbb Z^2\), and a pair of columns \(L_i,R_i\in\mathbb Z^2\) for each gate coordinate. Use \([C,C']=\det(C,C')\) in this section. Require the homogeneous determinant rows
\[
[a,L_i]=0,\qquad [b,R_i]=0,\qquad [L_i,b]=[a,R_i].
\]
Encode the gate rows using \([L_i,R_j]\) for a product, \([L_i,b]\) for a variable and \([a,b]\) for the unit. For example multiplication \(x_ix_j=x_k\) gives \([L_i,R_j]-[L_k,b]=0\); a constant gate \(x_i=c\) gives \([L_i,b]-c[a,b]=0\). Encode addition and the final zero in the same way by sums or a single evaluation. Add a fresh paired coordinate \(Z\) and impose the extra row
\[
[L_T,R_T]=[a,R_Z].
\]
There is just one prescribed, possibly nonzero determinant:
\[
[L_T,b]=t .
\]

If \(t>0\) is squarefree, the clone identity gives \([a,R_T]=t\), so \(a\ne0\). Since \(L_T\) is proportional to \(a\) and \([L_T,b]\ne0\), the anchors are independent. Write \(a=\alpha a_0\), \(b=\beta b_0\) for primitive vectors and positive contents, and \(\Delta=[a_0,b_0]\ne0\). All left columns are \(l_i a_0\) and all right columns are \(r_i b_0\), with integral \(l_i,r_i\). At the input,
\[
t=\Delta\,l_T\beta=\Delta\,\alpha r_T,\qquad
\Delta\,l_T r_T=\Delta\,\alpha r_Z.
\]
If a prime divided both \(\alpha,\beta\), the two factorizations of the squarefree \(t\) would force that prime to divide none of \(\Delta,l_T,r_T\). The third equation contradicts this. Thus \(\gcd(\alpha,\beta)=1\).

Every clone identity now gives \(\alpha\mid l_i\), \(\beta\mid r_i\) and \(l_i/\alpha=r_i/\beta=x_i\in\mathbb Z\). For these normalized coordinates, all the readings for quadratic, linear and constant terms are multiplied by the common nonzero factor \([a,b]=\Delta\alpha\beta\). The rows give a genuine integral witness at \(x_T=t/[a,b]\). Since \(|x_T|\) is a positive squarefree divisor of \(t\) and \(|x_T|\in A\), upward closure gives \(t\in A\), hence \(t\in E\).

Conversely, for any positive \(t\in A\), choose the standard unit basis vectors for the anchors and set \(L_i=x_i a\), \(R_i=x_i b\) from a witness at \(t\). Set \(x_Z=t^2\). All the rows and the prescribed determinant hold. If \(t\) is nonsquarefree it lies in \(A\) by construction, so no converse restriction at those parameters is needed. The determinant system therefore gives exactly \(A\) among positive \(t\).

\subsubsection{Realizing the determinant rows in one hyperbolic marked pair}

Let \(W\) be the free abelian lattice of cohomology coordinates on the column labels. Every row above is an integral alternating form \(\beta_i\) on \(W\): on a pair of coordinate vectors \(u,v\) its basic summands are \(u_jv_k-u_kv_j\). Adjoin row directions \(s_i\) to form \(V=W\oplus\bigoplus_i\mathbb Zs_i\), and define the alternating trilinear form
\[
\Phi=\sum_i\beta_i\wedge s_i^*
\]
on \(V\), extending \(\beta_i\) by zero on the row directions. Sullivan realizes \((V,\Phi)\) by the first integral cohomology and oriented triple cup form of a closed oriented three-manifold \(N\), with \(H_1(N;\mathbb Z)\) free. His construction gives a Heegaard gluing from fixed three-coordinate blocks and is effective in the coefficients. \cite{Src33}

We give the needed hyperbolic replacement argument. In \(N\), choose an excellent knot in the homotopy class of the unknot using Myers's theorem. Its compact exterior \(L\) has finite-volume hyperbolic interior. Let \(\mu\) be the meridian and \(\lambda\) the preferred nullhomologous longitude in \(L\). The longitude exists since the knot is nullhomologous in \(N\), and it is represented by the boundary of a Seifert surface in \(L\). Fill \(L\) along \(\mu+n\lambda\), using \(n\) such that the resulting closed manifold \(M\) is hyperbolic, guaranteed by hyperbolic Dehn filling. The two fillings give the same quotient of \(H_1(L)\), since \(\lambda\) is nullhomologous. There is a degree-one map \(f:M\to N\) restricting to the identity on \(L\). On the collar of the new filling torus, identify the peripheral tori and radially contract the disk factor of the old solid torus down to its core. Continue along a nullhomotopy of that core in \(N\), and take the map constant on the rest of the new filling. A point of the old solid torus off its core and off the two-dimensional nullhomotopy image has one preimage of positive local degree. The induced map on \(H_1\) is the shared quotient map just described, hence an isomorphism. The triple cup form is preserved by naturality and degree one. So \(H^1(M;\mathbb Z)\) is identified with \(V\) with triple cup form \(\Phi\), and \(H_1(M;\mathbb Z)\) is free. \cite{Src2} \cite{Src43}

In \(M\) choose based loops \(g_j\) whose homology classes are the basis dual to the column and row coordinates. The free homotopy class of the one commutator \([g_{L_T},g_b]\) has an excellent embedded knot representative by Myers's theorem on the closed source. Let \(P\) be its product tubular neighborhood. Its complement interior is one-cusped hyperbolic and \(P\) is fixed independently of \(t\). Prescribe on \(P\) the map factoring through its core with the class \(z^{et}\).

If there is an extension on \(M\), project to the base torus to get integral characters \(u,v\in H^1(M;\mathbb Z)\). The pullback of the bundle Euler class is \(e\,uv\) and vanishes because the pulled-back bundle has a section. By orientability and Poincar\'{e} duality \(H^2(M;\mathbb Z)\cong H_1(M;\mathbb Z)\) is free, so \(uv=0\). For each row direction, \(\langle uv s_i,[M]\rangle=\beta_i(u|_W,v|_W)\); hence every determinant row vanishes. The target commutator law is
\[
[(u_1,v_1,w_1),(u_2,v_2,w_2)]=z^{e(u_1v_2-u_2v_1)} .
\]
The prescribed class of the marked knot therefore gives \(\det(c_{L_T},c_b)=t\). Conjugation from choosing a basepoint path does not affect the central class.

Conversely, choose columns satisfying the rows and the single marked value. Extend the two coordinate vectors to \(V\) by zero in the row directions. Then \(\Phi(u,v,-)\) vanishes on \(W\) by definition and on the row directions by the equations. By duality and the freeness of \(H^2(M;\mathbb Z)\), this gives \(uv=0\). The map to \(T^2\) representing \(u,v\) lifts to \(Y_e\) because its pulled-back principal circle bundle has zero Euler class. Its restriction to the core is in the specified central homotopy class by the commutator law. As \(P\) retracts to its core, the restriction is homotopic to the prescribed map on \(P\). The inclusion \(P\subset M\) is a cofibration, so homotopy extension gives exact agreement. This proves the spectrum statement and, by gluing, its single-boundary-torus version.

For effectivity, in the hyperbolic replacement enumerate polygonal knots in the fixed triangulation of \(N\), van Kampen proofs of nullhomotopy, and test hyperbolicity of their torus exteriors. The guaranteed knot makes the search terminate. Compute \(\lambda\) in integral homology and enumerate fillings until hyperbolicity holds. For the marked knot use the same search with proofs that its free class equals the designated commutator. The polygonal knot exterior and filling tests are the usual decidable three-manifold recognition problems. The maps of the solid torus and its boundary are computed from a fixed piecewise-linear fibre loop by concatenation and subdivision. Choosing \(E\) to be the squarefree numbers with a prime factor whose index lies in a fixed c.e.-complete set proves hardness even at prime parameters. \cite{Src19}

\subsubsection{Decision on marked surfaces}

After cutting a closed marked surface along the boundary of its codimension-zero marking, process each exterior component separately using the loops specified on its boundary. Components with no boundary admit the constant map. For a connected exterior with boundary, the surface has a relative presentation with paths from one boundary point to the other boundary circles, handle or crosscap generators, and one relation. That relation is the product of the handle commutators or crosscap squares, followed by the conjugates of the boundary loops in their polygon orientations. The boundary loop at the basepoint uses the trivial connecting path. Choose fixed reference target paths to the basepoints of the other boundary circles. The unknown connector images then contribute arbitrary conjugating group elements, while the remaining boundary words become specified constants. With these transports, extension to the one relative two-cell is precisely a single equation in \(G_e\). A solution gives a map on the relative one-skeleton and fills the polygon. Conversely an extension provides those elements. The construction keeps the boundary maps exactly fixed. Levine's one-equation algorithm applies to \(G_e\), a finitely generated class-two nilpotent group with cyclic commutator subgroup. Below dimension two, paths in the connected target suffice. \cite{Src25}

\section{Extension to a sphere on an infinite cyclic cover}\label{sec:cover}

\textbf{Theorem.} There is one fixed closed smooth connected five-manifold \(D\), an epimorphism \(\pi_1(D)\to\mathbb Z\), and a compact submanifold \(P\) of the associated infinite cyclic cover \(X\). There is a computable sequence \(f_t:P\to S^2\) for which deciding extension to \(X\) is \(\Sigma^1_1\)-complete. Only one sphere degree in the marking varies. Every \(f_t\) extends over every compact subset containing \(P\), including on negative instances. For the family coding a recursive tree \(T_t\), the branch space \([T_t]\) is a retract of the space of relative homotopy classes, with its quotient of the compact-open topology.

The result concerns the actual two-sphere. The smooth base and the infinite cyclic cover stay fixed. The relative homotopy space may have additional classes over a branch.

\subsection{A periodic quadratic program}

By the effective analytic normal form, take a uniformly decidable family \(T_t\subseteq\mathbb N^{<\mathbb N}\) of rooted trees whose ill-foundedness set is \(\Sigma^1_1\)-complete. To obtain uniform totality, use the recursive predicate in the normal form for a fixed \(\Sigma^1_1\)-complete set and close each finite-sequence test under all shorter prefixes. Equivalently one can use a universal enumeration of primitive recursive tree predicates. \cite{Kleene}

A fixed register machine keeps a code for its current prefix and a register for \(t\). In one transition it guesses an arbitrary nonnegative integer \(b\), appends \(b\) to the prefix by deterministic computation, and checks the enlarged prefix with the uniform decider. It halts with no outgoing transition if the test fails, and otherwise repeats. Use an unrestricted one-step natural-number guess, so a choice cannot produce an infinite internal waiting computation. The deterministic checking and updating computations halt on every valid choice. A universal counter machine implements the required recursive operations with finitely many registers, increment, conditional decrement and finite control. An infinite forward trajectory is therefore equivalent to a branch. \cite{Minsky}

Add a finite countdown before the first tree guess. The countdown value is guessed once, decreases by one at each step until zero, and then hands control irreversibly to the tree machine. There is a separate past feeder mode in which all non-parameter registers are zero, with either a self-loop or a transition to the designated initial mode. Neither the initial mode nor any later mode can return to the feeder. In a doubly infinite history through the designated start this supplies a past, and the start has all registers fixed except \(t\). A valid finite window of arbitrary length exists by choosing a sufficiently large finite countdown. For histories through the start, the sequence of tree guesses gives a continuous map to \([T_t]\). Reading any finite initial segment of guesses uses finitely many transitions. Conversely a branch gives a history continuously by selecting countdown zero, the feeder past and the deterministic machine computations.

The transition relation is a finite disjunction of fixed systems of affine integer equations using input, output and auxiliary registers. Unit increments and control jumps are affine, the nonzero decrement branch is \(r=r'+1\) with \(r'\ge0\), and an arbitrary guess leaves its new register unconstrained except for nonnegativity. Encode naturalness by writing each designated register as a sum of four integer squares. To encode the finite disjunction, multiply the sums of squares of the residuals of its individual alternatives, with private auxiliary variables for each alternative. Over the integers this product vanishes exactly when one alternative is satisfied. The nonactive auxiliary variables can be chosen as zeros, except for common nonnegativity witnesses that are chosen separately. Compile evaluation of the product into quadratic addition, multiplication and constant gates. Homogenize the gates with the input anchor \(z=1\), and require equality of input and output anchors by \((z-z')^2=0\). The resulting fixed homogeneous quadratic system \(q_i(x)=0\) uses distinct labels for each input and each output register, and arbitrary fixed auxiliary labels. A marked anchor at time zero then propagates through the full line. On the chart \(z=z'=1\) the quadratic system is precisely the transition, after projecting out auxiliary registers. For each transition choose auxiliary values by a fixed search over integer tuples. This choice is continuous on the discrete set of transitions.

\subsection{A smooth block with spherical ports}

Write \(x\) for the list of all distinct register labels and auxiliary labels. Construct a closed spin five-manifold \(M\) whose \(H_1\) is freely generated by the equation labels and whose \(H_2\) has a basis indexed by the variable labels. The pairing of \(a_i\in H^1(M;\mathbb Z)\) with \(u^2\), where \(a_i\) is dual to loop label \(i\) and \(u\) has coordinates \(x\), is
\[
 \langle a_i\smile u^2,[M]\rangle=2q_i(x).
\]
Consequently \(u^2=0\) precisely at solutions, by Poincar\'{e} duality and the freeness of \(H_1\).

Here is the cup-tensor construction. Use one signed oriented block \(S^1\times S^2\times S^2\) per signed occurrence of a monomial \(x_jx_k\) in \(q_i\). Its loop has label \(i\) and its two spheres have labels \(j,k\), which may coincide. Add a reference block \(S^2\times S^3\) for every variable label, and use disjoint parallel sphere copies there for the ports and the interior marking cores. Use a reference \(S^1\times S^4\) for any equation label without a monomial. These blocks contribute zero to the cup formula. Take the oriented connected sum of all the blocks. Before identifying labels each block contributes twice the product of its two degree-two coordinates, with the sign of its orientation. Identify equal loop labels by 1-surgeries on disjoint representatives of the differences, using the product of one loop with the inverse of a reference loop of that label. Their classes are independent and primitive in \(H_1\). The forward trace has only 2-handles, with injective relative boundary map into \(H_1\), and the reverse trace has only 4-handles. Thus \(H_2\) is preserved and \(H_1\) becomes exactly the free label group. Choose the circle framings to extend the spin structure over the trace.

Now identify equal sphere labels by 2-surgeries on independent primitive differences of product sphere classes. They are represented by disjoint embedded spheres by general position. Their oriented normal rank-three bundles are trivial because the ambient manifold is spin. In the trace \(W_2\) the quotient of \(H_2\) by the primitive sublattice of attaching spheres gives \(H_2(W_2)\). The outgoing boundary has the same \(H_2\). Indeed its reverse trace also has only 3-handles, and \(H_3(W_2)\) maps onto the reverse relative handle group. To see this, incoming three-cycles paired with the forward attaching spheres can take arbitrary integer values. This uses primitivity of the sublattice, universal coefficients in cohomological degree two, and Poincar\'{e} duality. In the relative handle pairing, the map from incoming three-cycles to the reverse handle group is this intersection pairing, because the dual of an incoming cycle in the trace is the connecting class of the dual cocycle on the boundary. It evaluates on a forward relative core as the old cocycle on its attaching sphere. The reverse exact sequence now gives the asserted \(H_2\). The 3-handles leave \(H_1\) unchanged. The labelled \(H^1,H^2\) classes all come from classes on the successive traces and restrict to the equal labelled coordinates on the preceding boundaries. The evaluation on the two fundamental classes therefore agrees. This proves the cup formula. \cite{Wall}

Reserve disjoint product neighbourhoods \(S^2\times D^3\) of protected spherical representatives for each input and output register and anchor. These are the ports. They can be kept away from the surgery regions by general position and selection of small tubular neighbourhoods. Repeated copies of any specified core can also be kept in the interior for the state's marking. In particular there is a second copy of each input register core for the initial marking in block zero. The homology classes of the \textbf{port} cores form a subset of the basis of \(H_2(M)\) because the input and output registers, including the two anchors, had separate labels. Additional marked interior copies of input cores are not ports and do not enter this independence requirement.

Remove a disjoint open ball to obtain \(M^\circ\) with a free \(S^4\) boundary. Remove also the interiors of the port neighbourhoods to get the block \(C\). For each removed port its boundary is \(S^2\times S^2\), with the first factor coming from the core. Restriction induces an isomorphism \(H^2(M;\mathbb Z)\to H^2(C;\mathbb Z)\) and an injection \(H^4(M;\mathbb Z)\to H^4(C;\mathbb Z)\). First, puncturing preserves both degrees, by excision and the orientation isomorphism in degree five. The Thom isomorphism for the disjoint codimension-three cores then gives \(H^2(M^\circ,C)=H^4(M^\circ,C)=0\) and \(H^3(M^\circ,C)=\mathbb Z^{\#\mathrm{ports}}\). The latter maps injectively into \(H^3(M^\circ)\) by the independence of the port classes. Indeed in the closed \(M\) the same map sends the Thom generator to the Poincar\'{e} dual of its core, and \(H^3(M)\to H^3(M^\circ)\) is an isomorphism. The relative cohomology sequence proves the restriction assertions.

Any map \(C\to S^2\) has a primary cohomology class restricted from a unique \(u\in H^2(M)\). On every port the first factor has degree the corresponding coordinate of \(u\). The meridional factor has degree zero because the class extends over the removed tube. Since a square pulled back from \(S^2\) vanishes, and the absolute fourth-cohomology restriction is injective, \(u^2=0\) in \(M\). Thus every map of the block gives a solution of the quadratic transition.

Conversely suppose \(x\) satisfies the transition equations. On each full port tube in \(M^\circ\) prescribe the standard degree-\(x_j\) map of its core, composed with projection. If an initial mark is also prescribed and its degrees agree, prescribe those maps on the disjoint protected interior tubes. Call the disjoint union of prescribed tubes \(A\). Its third and higher cohomology vanish, so \(H^4(M^\circ,A)\cong H^4(M^\circ)\), and \(H^5(M^\circ,A)=0\). The coordinate class \(u\) restricts to the prescribed primary degrees. It gives a map to \(K(\mathbb Z,2)\) extending the marked primary map by the homotopy extension property. The third-stage relative obstruction for \(S^2\) is \(u^2\), via the fourth-cohomology isomorphism. It vanishes by the cup formula. The only remaining obstruction in this five-dimensional pair lies in \(H^5(M^\circ,A;\pi_4(S^2))=0\). This constructs an actual sphere map with all port maps fixed, not merely their homotopy classes. Restrict to \(C\), where on each port boundary the map is exactly projection to the first sphere followed by its prescribed degree map. The same construction works for any fixed choice of those degree representatives.

\subsection{Gluing the cyclic cover}

Glue the output port of each register to its input port by a diffeomorphism preserving the first sphere coordinate and reversing the second, with the choices of signs giving an oriented gluing. This makes a compact connected smooth manifold \(D_0\) with sole boundary the free \(S^4\). Map \(D_0\) to a circle by counting every interface crossing from output to input as \(+1\). An explicit representative is constant away from disjoint interface collars and goes once around the circle as the collar coordinate runs from one end to the other. The resulting map \(\pi_1(D_0)\to\mathbb Z\) is onto, since one can cross a selected interface and return to the start through the connected block without crossing another interface. The cover for its kernel is a line of copies \(C_j\), \(j\in\mathbb Z\), with each output port of \(C_j\) glued to its counterpart on \(C_{j+1}\). Each copy still has its free \(S^4\) boundary.

Double \(D_0\) along its free boundary to get the closed \(D\). Pull the cover back by the fold map. The resulting \(X\) is the double of the block cover along its free boundary spheres, and is connected since the induced homomorphism on fundamental groups is onto. A map defined on the first half of \(X\) extends across the double by folding. Necessity of constraints uses only restriction to that first half. Put the whole marking \(P\) in that half's block zero, using the protected interior copies of the input-state spheres. Prescribe anchor degree one, the start tag, all zero initial register degrees except the parameter \(t\), and \(t\) on its designated core. Extend these core maps across their product tubes by projection.

If an extension exists, the degrees on port first factors, together with the interior auxiliary degrees read from each \(u\), solve the stationary quadratic system on every block. The gluing preserves the first sphere coordinates, so these degrees form one bi-infinite history. The time-zero marking identifies its initial state. The countdown is a single finite natural number and the subsequent tests terminate on the chosen prefixes, so the infinite history contains infinitely many successfully checked guesses. Their values yield an infinite branch of \(T_t\).

In the other direction take a branch and its history with countdown zero and the feeder past. For each block choose auxiliary values and one map extending the exact projected degree maps on its ports, and also the fixed marking in block zero. All shared port maps then agree under the gluing. The resulting map is continuous on the union by local finiteness and extends across the double by folding. Thus global extension is equivalent to ill-foundedness. In the necessity direction the degree description expresses existence as an existential quantifier over an integer sequence followed by arithmetical conditions on finite adjacent tuples. This also gives membership in \(\Sigma^1_1\) without a separate enumeration of arbitrary maps.

For the finite-window claim, any compact subset of \(X\) lies in finitely many blocks of its locally finite decomposition. Use the feeder on the negative side and select a countdown long enough for all those blocks on the nonnegative side. This history satisfies every selected transition without testing a prefix of the tree. Choose the block maps for that window and use folding as before. Restriction gives an extension over the compact subset. Choose fixed compatible smooth triangulations on the base; the marking is contained in one block and the sole varying degree map is computable by degree representatives and simplicial approximation.

\subsection{A branch-space retract}

Give the relative mapping space the compact-open topology and the space of relative homotopy classes its quotient topology. Degree readout on each core sphere is continuous to the discrete integers. Indeed maps sufficiently close on that compact sphere are joined there by shortest geodesics. The sequence of degrees is invariant under a relative homotopy, and so descends continuously to the quotient. The \(k\)-th tree guess can be read from a finite initial segment of any actual infinite trajectory that reaches that guess. Hence the map from extension classes to \([T_t]\) is continuous.

For a continuous right inverse, use the canonical history of a branch with countdown zero and the fixed feeder. Choose its auxiliary values by the discrete choices above. For each admissible local tuple choose one actual map of the block with the fixed exact port maps, and in block zero with the fixed marking as well. The chosen extension of any branch is then continuous as a function of the branch in the compact-open topology. A compact set is contained in finitely many blocks, and the local tuples on those blocks depend on finitely many entries of the branch by determinism of the finite computations. Compose with the homotopy quotient. The composite with branch readout is the identity, proving the retract assertion.

\section{Exact recurrence on a conservative square}\label{sec:planar}

\textbf{Theorem C.} There is one rational piecewise-affine area-preserving homeomorphism \(F\) of the square, equal to the identity near its boundary, with one fixed rational open slab \(O\) and a family of marked product sections
\[
 M_e=K_x\times(\alpha_e+\lambda_e K_z).
\]
Here \(K_x,K_z\) are fixed binary Cantor sets in the respective axes, \(\alpha_e,\lambda_e>0\) are rational affine marking data, and the program index changes a finite prefix in the second axis only. The recurrent sets in \(M_e\) realize exactly all effectively \(G_\delta\) relations on the two binary inputs. An effectively closed relation \(C\subseteq2^{\mathbb N}\times\mathbb N^{\mathbb N}\) in particular has its exact recurrent fibers on these sections by unary witness coding. The set of marked recurrent witnesses is then computably homeomorphic to \(C\) over the literal first axis.

There is also a fixed smooth area-preserving square diffeomorphism with the same marked symbolic action. Dimension two is minimal even if an interval realization were allowed to encode both inputs by an arbitrary continuous section. The rational piecewise-affine proof supplies a relative area correction that leaves all prescribed determinant-one box maps exactly intact.

\subsection{A reversible local interpreter with two tape halves}

An ordinary deterministic interpreter with one physical tape reads a finite program followed by an infinite binary input on the right and another infinite binary input on the left. Its cells have an immutable input track and a writable work track. It visits a distinguished checkpoint state once per verified open test. At test \(j\) it enumerates a prescribed effective open set \(U_j\) of pairs and searches for an enumerated cylinder whose two prefixes match its actual inputs. Enumeration and comparisons dovetail using the work track and the single head. Upon success, signal once and advance to \(j+1\); otherwise keep searching. Thus the infinite checkpoint condition is exactly \((x,z)\in\bigcap_j U_j\). The fixed number of tracks changes the cell alphabet only. The work routine may use ordinary finite tape algorithms, with the input accessed by moving over its immutable track. For a closed \(C\) with Baire witness, use the effective \(G_\delta\) condition that \(z\) has infinitely many delimiters and its completed unary blocks never match an enumerated forbidden prefix together with \(x\).

The following one-head compiler preserves the two arbitrary infinite inputs. Add an immutable sign track identifying left, origin and right cells, a writable marker for the simulated head, and a writable history track with its own unique cursor. Initially the actual and simulated heads are at the origin, the history cursor is one cell to the right, and all history cells are blank. At each simulated step perform the original finite rewrite of the simulated cell and relocate its marker by the simulated head movement. A bounded neighborhood suffices. The physical head follows this movement, carrying in finite control the full branch identifier, including the previous control, all changed symbols and the movement. The finite information retained makes this step injective on all local configurations where its rule is defined.

The physical head travels from the new simulated head to the origin, and then to the history cursor. Test that the current history cell is blank and marked by the cursor and that its right neighbor is unmarked. Push the branch identifier into the blank history cell and shift the history cursor one cell right; the physical head remains on the newly written cell. Discard the identifier from control since it is readable in the output cell. Return left to the origin and then to the simulated head. The new simulated control stays in finite control throughout. The sign of the simulated head, carried to choose the return direction, can be discarded at the end because the immutable sign at that cell gives it back. If the simulated head is at the origin the two relevant scans are zero length. No traversal writes any input symbol. This logs one record per simulated step in the same physical tape, including over the occupied right input, by using the independent history track.

Each scan between delimiters is implemented by a distinct phase state. A moving entry tests that the source delimiter holds and the destination delimiter fails at the old cell, then moves in the specified direction; continuation moves in the same direction only from cells that are neither delimiter; an exit rule changes phase at the ending delimiter. In the reverse direction a move recovers the preceding cell and distinguishes entry from continuation by the starting predicate. For the scan back from the logged cell the starting predicate is that the history cursor is its right neighbor. The other endpoints are distinguished by the origin, simulated-head and history-cursor tracks. Phase labels distinguish all distinct scans. Zero-length scans have a separate finite phase and carry the sign until tested at the end, so their entries and eventual merges are reversible as well. The checkpoint control is used only after the whole simulated step, so the logging microsteps add no checkpoint. These rules are partial one-to-one finite-neighborhood rewrites with physical shifts in \(\{-1,0,1\}\). On the indicated starts the scheduled scans and rewrites are always defined, also for nonaccepting infinite runs.

Represent the tape by its two stacks, the left cells listed outward from the head and the right cells listed from the current cell outward. Put one digit for the finite control at the front of the left stack. On every finite branch the two finite prefixes are rewritten, and a head shift transfers one symbol from one stack to the other. Therefore the total prefix length of a branch is unchanged. The source rectangles are disjoint by the deterministic rules, and the range rectangles are disjoint by the reverse reconstruction. To see this even on arbitrary tapes with invalid global marker patterns, the reverse reconstruction tests the prior phase and prior-cell predicates in the same bounded window. Uniqueness of the markers is used for successful execution on intended starts, while inverse uniqueness is local.

Complete the finite partial table if desired on the full Cantor square. Refine the complement on each side to rectangles all of the same total prefix length \(L\), large enough for both finite clopen partitions. Each original branch preserved product counting measure as its total prefix length stayed fixed. Thus the two complements have the same number of the refined rectangles of measure \(B_0^{-L}\), where \(B_0\) is the size of the digit alphabet, and can be matched arbitrarily by balanced prefix substitutions. Forward iterates on marked starts never need complementary rules.

\subsection{Equal-area branch rectangles}

Embed the symbol alphabet in a common integer base \(B\) with a gap between used digits, and affinely scale both Cantor axes into the square interior. A finite prefix of length \(l\) gives a rational interval of length proportional to \(B^{-l}\). Thus the balanced symbolic branch between two box rectangles gives a positive diagonal affine map of determinant one. The boxes on either the source side or the range side are disjoint with positive clearance. The state digit in the left stack isolates the checkpoint in a single rational open vertical slab.

Initial left stacks have a fixed prefix and then the two alternatives for each successive \(x\)-symbol, with work and history tracks blank. This gives \(K_x\) independent of \(e\). Initial right stacks have a finite program and delimiter prefix followed by the two alternatives for each successive witness bit, again with blank work and history. The single initial cursor and origin marks are in that fixed-prefix part. This gives the stated rational affine copy of \(K_z\). The two coordinates contain independent inputs. In the relation on marked points we identify each Cantor axis with its binary coding space. Binary decoding on each axis uses the separated intervals, and unary witness decoding reads through finitely many delimiters for any finite requested prefix. Hence the coded section and the recurrent orbit identification have computable inverses.

Construct a preliminary rational piecewise-affine ambient map \(F_0\) taking each source box affinely to its designated target. First shrink every source box to a common small square, move them one at a time to rational parking centers, then move them to the designated centers and expand. For the translations choose finitely many rational polygonal paths avoiding the other stationary centers. Choose all paths before choosing the small common side length and support margins. Positive clearance then keeps each supported motion disjoint from the boxes that should be stationary at that time. Shrink and expand use disjoint local supports around the corresponding boxes. All these maps can be made the identity outside an interior rational square \(S\).

For a single-coordinate operation, choose a rational increasing piecewise-linear bijection \(\gamma(s)\) that is the desired affine map on the interval to move and equals \(s\) outside a larger interval. Let \(\rho(t)\) be a nonnegative rational piecewise-linear cutoff in the other coordinate. The formula
\[
 (s,t)\longmapsto
 \bigl(\operatorname{median}(s-\rho(t),\gamma(s),s+\rho(t)),t\bigr)
\]
is piecewise affine with rational coefficients. For each \(t\) it is increasing and onto in \(s\), and the inverse has rational affine pieces as well. On the moving box take \(\rho\) at least the largest displacement, and outside its allowed support take \(\rho=0\). This produces the stated preliminary map by composition. Supports can be chosen so it has the specified affine formula on neighborhoods of the boxes.

\subsection{Relative rational area correction}

Let \(D\) be a connected rational polygonal domain with holes, with a rational triangulation and positive rational densities constant on its triangles. Suppose two such densities have equal total mass. There is a rational piecewise-affine homeomorphism of \(D\) fixing its entire boundary pointwise that pushes the first measure to the second. Here is a direct construction.

For a pair of adjacent triangles, suppose the two densities agree elsewhere and give the same total mass to the pair. Normalize the pair by sending the shared edge endpoints to \((-1,0),(1,0)\), and send the two outer vertices to \((0,m_+),(0,-m_-)\), where \(m_+,m_-\) are the masses of the two triangles. Use the affine vertex map on each triangle. Its image has area equal to the original triangle's mass, so this normalization sends its weighted measure to area. Apply the same normalization using the desired masses. The two normalized diamonds have the same total height \(m_++m_-\). Split each along the vertical line between its apices. Corresponding left and right triangles have equal area, and their affine vertex maps agree on the dividing line. The composite of source normalization, these two affine maps and inverse target normalization transports the first weights to the second. It fixes each exterior edge pointwise because the restriction there is affine and fixes both endpoints. The configuration of the original two triangles need not be convex. All coordinates and affine formulas are rational. This is a weighted relative use of the bipyramid construction. \cite{HP}

To handle all triangles, take a spanning tree of the adjacency graph through interior edges. This graph is connected since an interior path can be perturbed to cross the triangulation away from vertices. The required mass change is a rational zero-sum vector on vertices. Put on every oriented edge from a parent to a child the sum of the required mass changes in the child's subtree. This routes the total changes. Execute the transfers in many equal sweeps, each doing a fixed ordering of all tree transfers divided by the number of sweeps. At the end of each complete sweep the triangle masses interpolate linearly between initial and final masses. The excursion during a sweep in each triangle is at most the sum of absolute tree transfers divided by the number of sweeps. Choose enough sweeps to keep this excursion below half the smallest endpoint triangle mass. Every intermediate density is then strictly positive. Applying the adjacent construction at each operation and composing gives a finite rational map fixing the boundary and transporting the exact measures.

Apply this correction on \(D=S\setminus\bigcup_i\operatorname{int} B_i\), where \(B_i\) are the source boxes. Refine a rational triangulation to the linear pieces of \(F_0\). Its determinant \(f\) is positive rational on each triangle. Since \(F_0\) maps \(S\) onto itself and sends each \(B_i\) with determinant one to its designated box, the mass of \(f\) on \(D\) equals the area of \(D\). Let \(\Psi\) push \(f\) times area to ordinary area, fixing the entire boundary of \(D\). Extend \(\Psi\) by the identity on the boxes and outside \(S\). Then \(F_0\circ\Psi^{-1}\) is globally area preserving and rational piecewise affine, agrees with all prescribed affine maps on the boxes, and equals the identity near the square boundary. The finite branch proof therefore gives the exact recurrent relations.

The smooth construction uses the same box motion with supported smooth affine velocities, giving \(F_0\) smooth and affine near the boxes. The determinant density is then positive and smooth, equal to one near the boundaries of the connected complement, and has the correct total mass. Round the corners of the complement within collars where the density is one, choosing a connected smooth domain containing the support of its difference from one. Removing these collars preserves the integral condition. Write \(f=\det DF_0\). By the supported divergence construction of Teixeira (Theorem~3 and Remark~3), there is a smooth vector field \(V\), zero on a boundary collar, with \(\operatorname{div}V=f-1\). With \(f_t=(1-t)f+t\), the flow of \(V/f_t\) satisfies the continuity equation \(\partial_t f_t+\operatorname{div}(f_t V/f_t)=0\). Its time-one map \(\Psi\) thus satisfies \(\Psi^*dx=f\,dx\). The composition \(F_0\circ\Psi^{-1}\) preserves area and agrees with the prescribed affine maps near the boxes. No added dimension is needed, because the balanced branches already have determinant one. \cite{Teix}

\subsection{Dimension and external comparison}

Every area-compilation ingredient is fixed as the program mark varies. On marked points, the return test is effectively clopen at each time, computed from the finite prefix table. Thus the upper effective \(G_\delta\) class holds as well. Complete two-sided orbits are determined by their marked starts under the ambient homeomorphism; no claim about other recurrent starts is needed.

An interval homeomorphism that preserves Lebesgue measure is either the identity or reflection. An increasing one preserves lengths of \([0,x]\) and fixes every \(x\); compose a decreasing one with reflection to reduce to that case. Its infinite-return set to an open target is consequently open, namely the union of its preimages at times zero and one. The return locus along any continuous marking is open. It cannot realize an arbitrary effective \(G_\delta\) relation, for instance a singleton in a Cantor product. This gives the dimension lower bound even with general continuous markings.

Smooth planar conservative simulation of reversible generalized shifts is established by Cardona, Miranda, Peralta-Salas and Presas. Reversible one-head machines already give balanced two-stack dynamics. The additions here are a literal two-axis exact recurrence verifier, a dimension-minimal square realization, and a rational piecewise-affine conservative extension with the prescribed branch maps kept intact. \cite{Cardona} \cite{Morita}

\section{Measures and category of recurrent fibres}\label{sec:mass}

Let \(X=2^{\mathbb N}\). Equip a second copy of Cantor space with fair-coin measure \(\mu\). Use the smooth area-preserving square diffeomorphism and slab of the preceding section. Marked starts \(m_e(x,z)\) have separate literal Cantor coordinates \(x,z\), the program prefix incorporated in the affine marking of the second axis. Define
\[
 R_e(x)=\{z:F^n(m_e(x,z))\in O\text{ for infinitely many }n\},\qquad
 p_e(x)=\mu(R_e(x)).
\]
The functions \(p_e\) are exactly the functions \(f:X\to[0,1]\) with uniformly effective \(G_\delta\) weak upper cuts \(\{f\ge a\}\) for rational \(a\). Equivalently they are the decreasing pointwise limits of uniformly effectively lower semicontinuous functions \(f_j:X\to[0,1]\). Each can be realized with the precise compact fiber
\[
 R_e(x)=\{z:B(z)\le f(x)\},\qquad B(z)=\sum_{i\ge0}z(i)2^{-i-1}.
\]
For effective \(\Sigma^0_3\) sets \(P\) and effective \(\Pi^0_2\) sets \(Q\), one program gives \(\{p_e>0\}=P\) and \(\{p_e=1\}=Q\) exactly when \(Q\subseteq P\).

The same system classifies probability and category jointly. Given such a function \(f\), an effective \(\Sigma^0_3\) set \(N\), and an effective \(\Pi^0_2\) set \(C\), one program realizes \(p_e=f\) and has \(N\) as the nonmeager-fiber locus and \(C\) as the comeager-fiber locus exactly when
\[
 \{f=1\}\subseteq C\subseteq N.
\]
This joint realization may use noncompact fibers. The rational piecewise-affine square homeomorphism gives the same realization because its marked symbolic dynamics agrees.

\subsection{Exact probability functions and compact fibers}

For each index \(e\), the preimage of the checkpoint at time \(n\) on the marked carrier is effectively clopen, computed by composing the finite prefix table. Let \(W_j\) be the union of these preimages over \(n\ge j\). For an effective open \(W\) in the product, \(x\mapsto\mu(W_x)\) is effectively lower semicontinuous. The finite cylinder approximants to \(W\) give computable locally constant dyadic section measures increasing to it. Continuity of finite measure from above now gives \(p_e(x)=\inf_j\mu((W_j)_x)\).

If \(f=\inf_j f_j\) for a sequence as in the theorem, then \(\{f\ge a\}=\bigcap_{j,k}\{f_j>a-2^{-k-1}\}\). Conversely let \(\{f\ge a\}=\bigcap_j U_{a,j}\) for rationals \(a\in[0,1]\). The function equal to \(1\) on \(U_{a,j}\) and \(a\) elsewhere is effectively lower semicontinuous and lies above \(f\). Whenever \(f(x)<a\), one such function takes value \(a\) at \(x\). Taking finite minima over these functions gives a decreasing sequence converging to \(f\).

Program the verifier with
\[
 U_j=\{(x,z):B(z)<f_j(x)+2^{-j-1}\}.
\]
These are uniformly effective open sets. A valid strict test is witnessed by a rational \(q\) with \(B(z)<q+2^{-j-1}\) and \(q<f_j(x)\). If \(B(z)\le f(x)\), every test holds with strict slack. If \(B(z)>f(x)\), eventually \(f_j(x)+2^{-j-1}<B(z)\). The intersection is exactly the claimed closed sublevel on every witness tape. The pushforward of \(\mu\) by \(B\) is uniform measure on \([0,1]\), by checking dyadic intervals. The countably many double binary representations have measure zero and are included according to their value. Thus the fiber mass is exactly \(f(x)\), including at \(0,1\).

The bounds for \(\{f>0\}\) and \(\{f=1\}\) follow by weak rational cuts. Conversely, write \(P=\bigcup_{k\ge0}P_k\) with uniformly effective \(G_\delta\) sets \(P_k\), and take
\[
 f=\tfrac12\,1_Q+\sum_{k\ge0} 2^{-k-2} 1_{Q\cup P_k}.
\]
Each indicator has a decreasing approximation by indicators of effective open sets. Using their \(j\)-th approximants gives a decreasing sequence of effectively lower semicontinuous weighted sums. Increasing finite partial sums verify effective lower semicontinuity, and the geometric tails justify convergence. This \(f\) has \(P,Q\) as its positive and full sets.

\subsection{Joint probability and category}

For any effective \(G_\delta\) relation \(R=\bigcap_j W_j\), its section \(R_x\) is comeager exactly when each \((W_j)_x\) is dense. A section is nonmeager exactly when it is comeager in some basic clopen cylinder, by the Baire property. Relative density in a fixed cylinder asks that every basic subcylinder intersect the open section, a countable intersection of effective open tests on \(x\). Thus the comeager and nonmeager loci have the asserted levels. A full-probability section meets every basic cylinder and is consequently a dense \(G_\delta\), hence comeager. These give the displayed compatibility condition.

For sufficiency, construct an effectively lower semicontinuous function \(h\) on the witness space with uniform distribution and closed nowhere dense sublevels at every \(t<1\). Partition witness positions into successive blocks of lengths \(j+1\), \(j\ge1\). Let \(K_n\) require every block with index \(j\ge n\) to contain a one. The \(K_n\) are increasing, effectively closed and nowhere dense, with
\[
 m_n:=\mu(K_n)=\prod_{j\ge n}(1-2^{-j-1})\longrightarrow 1.
\]
Put \(K_0=\varnothing\) and \(m_0=0\). The masses of \(K_n\) intersected with cylinders are uniformly computable from the finitely many constrained blocks and the geometric tail estimate. For \(D_n=K_n\setminus K_{n-1}\), let
\[
 H_n(t)=\mu\{z\in D_n:B(z)\le t\}.
\]
This is computable continuous. The values at dyadic rationals use the computed cylinder masses. The variation between \(t\) and \(t'\) is bounded by \(|t-t'|\), since \(B\) is uniformly distributed.

Set \(h(z)=m_{n-1}+H_n(B(z))\) on \(D_n\), and \(h=1\) elsewhere. The cumulative distribution function of the atomless measure \(B_*(\mu|_{D_n})\) pushes that measure to ordinary interval measure on \([0,m_n-m_{n-1}]\). Indeed, an interior level \(u\) has a last preimage \(t\) under the continuous nondecreasing cumulative function, and its sublevel has mass \(H_n(t)=u\). The endpoints follow by continuity and atomlessness. The translated intervals \([m_{n-1},m_n]\) concatenate to give the uniform distribution. For \(t<1\), choose \(M\) with \(m_M>t\). The sublevel equals
\[
 \bigcup_{n=1}^{M} K_n\cap\{z:m_{n-1}+H_n(B(z))\le t\}.
\]
This follows directly on each layer: a point in an earlier layer has \(h\le m_{n-1}\), and a point in a layer after \(M\) has \(h\ge m_M\). The formula is a closed subset of \(K_M\). For rational \(t<1\), \(M\) is found by computable search and the complement of the formula is effectively open. This establishes the sublevel and lower-semicontinuity claims.

The relation \(R_{\mathrm{mass}}=\{(x,z):h(z)\le f(x)\}\) is effective \(G_\delta\). For every rational \(a\in[0,1]\), require \(h(z)\le a\) or \(f(x)\ge a\). The former is effectively closed and the latter uniformly effective \(G_\delta\). This gives mass \(f(x)\) and contributes a compact nowhere dense section when \(f(x)<1\), or the whole section when \(f(x)=1\).

Let \(Z=2^{\mathbb N}\setminus\bigcup_n K_n\), a comeager null effective \(G_\delta\). Write \(N=\bigcup_{j\ge0}N_j\) with uniformly effective \(G_\delta\) pieces. Take disjoint nonempty clopen cylinders \(V_j=[0^{j+1}1]\), reserving \([1]\). The relation \(\bigcup_j(N_j\times V_j)\) is effective \(G_\delta\): require \(z\in\bigcup_j V_j\) and require \(z\notin V_j\) or \(x\in N_j\) for every \(j\). Define
\[
 R_{\mathrm{cat}}=(X\times Z)\cap
 \left((C\times 2^{\mathbb N})\cup\bigcup_j(N_j\times V_j)\right).
\]
Its sections are null. They are comeager on \(C\), comeager in some \(V_j\) and empty in \([1]\) on \(N\setminus C\), and empty off \(N\). The union with \(R_{\mathrm{mass}}\) is effective \(G_\delta\) and has the desired mass and category everywhere. On \(N\setminus C\), \(f(x)<1\) makes the mass contribution meager even inside the reserved cylinder. Off \(N\) the whole section is nowhere dense. The binary verifier realizes this union.

\section{Branches in one integer register}\label{sec:strip}

\subsection{Exact analytic fibers with one integer register and one load}

There is a fixed stationary relation on \((v,b,v')\in\mathbb Z\times\{0,1\}\times\mathbb Z\), a finite union of affine lattice cosets. Exactly one alternative has infinite forward branching. It loads from a single fixed state into one arithmetic progression. Every other alternative has finite fibers in both projections.

With a fixed scalar initial mark, every effectively closed \(C\subseteq 2^{\mathbb N}\times\mathbb N^{\mathbb N}\) has a uniformly computable causal embedding \(J_C:2^{\mathbb N}\to2^{\mathbb N}\) such that \(C\) is computably homeomorphic, over \(x\), to the full space of marked lifts of \(J_C(x)\). A fixed bit phase of these frames reads the original bits of \(x\). Other phases include a tree code determined by \(x\). The frame width is fixed. A fixed periodic observed past gives exact two-sided lifts as well.

Consequently one stationary binary observation with one hidden integer and one unbounded alternative is effective analytic complete. When all alternatives have finite fibers in both projections, observations are uniformly effective \(F_\sigma\). Zero hidden registers give finite-state safety. This proves both minima for non-Borel observation in the specified class.

\subsubsection{Branches as framed parses}

At each binary node \(s\) of length \(l\), decode its completed unary witness blocks \(0^k1\). Label the node \(1\) when it ends in a delimiter and none of the first \(l\) computation steps of the forbidden-cylinder enumeration gives a witnessed violation of \(C\) for the first \(l\) bits of \(x\) and the completed witness prefix. A forbidden pair is tested only once both relevant prefixes are available. Thus a branch has infinitely many label \(1\) visits exactly when it encodes a full \(y\) with \((x,y)\in C\). On a bad witness a fixed finite failure is eventually detected permanently, and on an incomplete witness there are finitely many delimiters.

Serialize the tree levels separated by \(A\), alternating their lexicographic and reverse lexicographic orders. After a selected label \(a\), let \(u\) be the remaining labels of that level. The two children occur at zero-based positions \(2|u|\) and \(2|u|+1\) of the next level. Thus a token \(a u A v\) with \(|v|\in\{2|u|,2|u|+1\}\) ends immediately before a selected child label. A factor is a sequence of tokens with selected labels in \(0^*1\). Infinitely many factors starting at the root are exactly branches with infinitely many \(1\)-labels. Any internal parse of a factor on this tree code is uniquely determined by its first node and the node following the factor, since a tree node has a unique ancestral path. This is the exact fiber version of Finkel's alternating-level substitution. \cite{Src14}

After each datum, including \(A\), place two markers \(D,R\). Decorate datum number \(n\) with an ignored field \(x_n\), prefix the whole word by one \(R\), and use a constant-width binary code for this finite alphabet, with its first bit equal to \(x_n\) on each datum. Reserve another code for the left-tail marker. This gives \(J_C(x)\). The original \(x\) is recovered from one fixed bit per datum frame. The node at datum position \(n\) has length at most \(n\). Its code is therefore causal in frame index. The image is effectively closed and compact, since a violation is witnessed by a finite prefix and the recovered \(x\).

\subsubsection{Exact one-counter parser}

The parser starts at a reset anchor. The leading \(R\) loads and enters the state that reads a selected label \(a\). It remembers \(a\), increments a counter for each remaining label \(u\), and on \(A\) starts reading the next level. Each pair of next-level labels decrements the counter once. A finite phase records whether the first label of the pair has been read, and the first can only be read when the counter is positive.

At the \(D\) marker directly after \(A\) or after a completed pair, if the counter is zero, either finish this token or consume one additional datum in \(\{0,1\}\). The extra-datum case necessarily finishes at the next \(D\). Finishing with \(a=0\) makes the next datum the selected child. Finishing with \(a=1\) enters the anchor at that \(D\), so the immediately following \(R\) loads and starts the next factor. Finishing always has counter zero. Outside the specified decisions at \(D\) and resets at \(R\), markers are deterministic idle transitions. This finite control implements exactly the two allowed lengths of \(v\), including the possibility of zero. A branch determines which extra-data choices were used.

\subsubsection{The scalar lift}

Choose a modulus \(M\) large enough for distinct control residues \(q\) and write \(v=M N+q\). Encode the parser counter as the exponent of \(3\) in \(N\), the clock in powers of \(Q=25\), and require \(N\) odd. Each ordinary parser-symbol transition requires \(Q\mid N\) and updates
\[
 N'=3^\delta N/Q,\qquad \delta\in\{-1,0,1\},
\]
where \(\delta\) is the counter change. Test counter zero or positivity by \(3\nmid N\) or \(3\mid N\). All guards are finite unions of congruence classes, and restricted to each such class the integral update is an affine graph with nonzero slope. Thus these transitions are finite unions of rank-one affine lattice cosets with finite fibers in both projections. Binary framing is a finite control extension that reads the prefix without changing \(N\), then executes the macrotransition at the final bit. Every bit advances the frame phase. Bit-prefix copying also uses ordinary affine graphs.

On the last bit of \(R\) at the anchor with \(N=1\), allow a single vertical affine coset loading \(N'\equiv1\pmod 6\) at new-factor control. The source includes the uniquely determined prefix of the \(R\) frame. This is the only infinite-branching alternative. Start at the framed anchor with \(N=1\) before the first \(R\). The distinct left-tail frame has an identity transition only at the exact anchor and does not appear on the coded future.

Every run on the coded carrier loads infinitely often: since \(N\) is odd and nonzero, its finite \(5\)-valuation drops by two at each ordinary macrotransition. Each frame has finite fixed length, so finitely many loads cannot support an infinite path. Each noninitial load takes place after a recognized factor and requires \(N=1\). If there are \(k\) ordinary macrotransitions since the preceding load, the net counter change is zero, since the factor starts and ends at counter zero. The endpoint forces the preceding loaded value to be exactly \(Q^k\), excluding extra prime factors and negative sign. Conversely \(Q^k\equiv1\bmod6\) makes this load legal and enables every ordinary step of a factor of exactly that duration. All clock values are thus uniquely recovered from the factorization.

To compute a trajectory coordinate from \((x,y)\in C\), read the branch through the first factor end beyond that coordinate. This gives its finite parse, clock loads and states. Such an end exists because the branch has infinitely many label \(1\) visits. Conversely the lifted controls show the selected positions at each level and therefore the branch directions. To decode a requested witness prefix, scan until its finitely many delimiters have appeared. Together with the fixed visible bit field, these are computable inverses continuous in the product topologies. For a bi-infinite lift, prescribe repetitions of the left-tail frame before time zero. The mark fixes the alignment and only the anchor identity can read this frame, yielding exactly one such past.

The full observation language is effective analytic by quantification over the integer trajectory in a computable relation. The exact realization of arbitrary effective closed relations on the coded carrier gives effective analytic completeness by the ill-founded-tree representation.

For the upper bound, fix a central hidden state in any finite-union strip whose alternatives have finite fibers in both projections. In each direction every node has finitely many possible hidden-and-observed successors. The trajectory space at the central state is compact. Its observations form a closed set whose complement is effectively open: a failed observation has a finite infeasible window, and such windows are checked by finite branching, solving the affine membership and projection equations. Finite lattice marks can also be checked in this way. The countable union over central states is effective \(F_\sigma\). With zero hidden integer states a local finite-alphabet constraint is a finite-state safety language. The lower construction therefore uses the minimum number of scalar registers and unbounded alternatives for this non-Borel conclusion.

\section{A common tree problem}\label{sec:compare}

For finite inputs the incidence theorem and Theorem B can already use the same c.e.-complete set: take its Diophantine representation for the incidence gates and for the homogeneous cup-square rows. A single integer then specifies both a fibre hit and the degree on the varying marked sphere. Infinite witnesses give the following stronger comparison.

\textbf{Theorem D (common tree).} Fix the uniformly recursive family \(T_t\subseteq\mathbb N^{<\mathbb N}\) used in the construction of the cover, complete for ill-foundedness. From the index \(t\) one can compute each of the following four inputs.
\begin{enumerate}
\item An existential-universal sentence over the real field expanded by \(U_a\).
\item A marking for sphere-map extension on the fixed cyclic cover of Section~\ref{sec:cover}.
\item A marked section of the fixed area-preserving square map of Section~\ref{sec:planar}, with the first Cantor coordinate fixed and the second free.
\item A computable binary observation for the fixed single-register affine relation of Section~\ref{sec:strip}, with its prescribed initial mark.
\end{enumerate}
The sentence is true, the sphere map extends, the square has a recurrent witness, and the binary observation has a lift under exactly the same condition: \(T_t\) has an infinite branch. Every compact restriction of the sphere problem extends. Its space of relative homotopy classes has the branch space as a retract. The \emph{entire} recurrent witness fibre and the \emph{entire} marked lift space are each computably homeomorphic to \([T_t]\) in their indicated codings.

\textbf{Proof.} Use the interval code of Section~\ref{sec:prefix} for the sentence and the quadratic transition system of Section~\ref{sec:cover} for the extension marking. The degree readout and section there give the retract. For the square, use a program ignoring its first tape. On its second tape encode \(b\in\mathbb N^\mathbb N\) as \(0^{b(0)}1\,0^{b(1)}1\cdots\). Require infinitely many delimiters and membership of each completed prefix in \(T_t\). This is an effective \(G_\delta\) condition, uniformly in \(t\). The square realizes exactly that condition. Any finite output prefix needs only finitely many entries of \(b\). Conversely, reading a specified number of delimiters takes finite time on every admissible tape. The two algorithms give the claimed homeomorphism.

For the scalar relation use \(C_t=2^{\mathbb N}\times[T_t]\), which is effectively closed uniformly in \(t\), and give the observation \(J_{C_t}(0^\infty)\) to the fixed parser. Section~\ref{sec:strip} identifies all its marked lifts computably with \([T_t]\). Composing these two identifications gives a computable homeomorphism between all marked lifts and all recurrent witnesses. All four input transformations use only the finite tree index. In the smooth square realization the algorithms read or write coordinates on the indicated Cantor carrier, where the rules are finite prefix substitutions. They require no evaluation of the smooth extension away from that carrier. \(\square\)

For example, the tree of finite strictly decreasing sequences of natural numbers has nodes at every depth and no infinite branch. Its sphere marking extends on every compact window, yet has no extension on the cover. Its square marking has no recurrent second-axis witness. The tree of initial segments of the all-zero sequence instead gives exactly one recurrent witness and one marked scalar lift. In the sphere problem the degree readout records that branch.

\clearpage
\appendix

\section{Marked sphere degrees and mixed cup products}\label{sec:fibres}

\subsection{Exact degree spectra for a single marked sphere in dimension five}

Let \(P=S^2\times D^3\) be a smooth codimension-zero marking in a closed smooth five-manifold \(M\). Let \(D(M,P)\) be the positive integers \(t\) for which the degree-\(t\) map on the core sphere, pulled back along the projection from \(P\), extends to \(M\to S^2\).

\textbf{Theorem.} The spectra \(D(M,P)\) that contain all nonsquarefree positive integers are exactly
\[
\{t\ge1:t\text{ is nonsquarefree}\}\ \cup\ E,
\]
where \(E\) is a computably enumerable subset of the positive squarefree integers, closed under taking squarefree multiples. Every such spectrum is realized by a closed connected smooth orientable five-manifold and one marking \(P=S^2\times D^3\), effectively from an enumeration index for \(E\). It is also realized on a closed smooth simply connected five-manifold if the marking is allowed finitely many additional pieces \(D^2\times S^3\) with fixed constant maps. Dimension five is optimal for undecidability into \(S^2\) with codimension-zero manifold markings.

The simply connected construction uses one varying sphere degree and additional designated constant pieces. The construction with a single product marking allows a nontrivial fundamental group. The upper bound in the first sentence follows from effective relative simplicial approximation and composition with maps of \(S^2\) of arbitrary positive degree. Homotopy extension changes the composite on the tube to the prescribed representative of the resulting degree.

\subsubsection{An exact homogeneous integer system with one designated degree}

Fix an enumeration index for \(E\). Use Diophantine representation over the integers for the signed predicate \(|n|\in E\), and compile the representing polynomial into a quadratic gate system with input coordinate \(a\). Homogenize every addition, multiplication and constant gate using coordinate \(U\), so dividing all coordinates by a nonzero \(U\) recovers the original gates. For uniformity one can start with one Diophantine representation of the relation in the index and \(n\), and pin a new index coordinate \(I\) by \(U(I-eU)=0\). Four-square substitutions allow unrestricted integer witnesses. \cite{Mat}

In the first gadget adjoin
\[
UT=a^2,\qquad T^2=UZ,\qquad X_i^2=UZ_i
\]
where \(X_i\) ranges over the remaining original gate coordinates. Consider a positive squarefree \(a\). If \(e_p=v_p(|U|)\), the first two equations give \(3e_p\le4v_p(a)\) for every prime \(p\). Hence \(|U|\) is a squarefree divisor of \(a\). The divisibility equations give \(U\mid X_i\) because \(|U|\) is squarefree. Thus dividing the original gates by \(U^2\) gives an integral witness at \(a/U\). The prescribed signed predicate and upward closure on squarefree integers imply \(a\in E\). Conversely if \(a\in E\), take the witnesses of that predicate, \(U=1\), \(T=a^2\), \(Z=a^4\), and \(Z_i=X_i^2\). The gadget allows the all-zero assignment, with output \(a=0\).

In the second gadget use disjoint variables and equations
\[
bZ'=X^2,\qquad XR=b^2,\qquad b^2=2X^2+w_1^2+w_2^2+w_3^2+w_4^2 .
\]
For nonzero squarefree \(b\), the first equation forces \(b\mid X\), whereas the remaining two give \(0<|X|<|b|\). This is impossible. For any \(p^2\mid b\) with \(p\) prime, take \(X=b/p\), \(Z'=b/p^2\), and \(R=bp\). The remaining nonnegative integer \(b^2-2X^2\) is a sum of four squares. Again the all-zero assignment provides output zero.

With \(t\) the only designated coordinate, join these gadgets by
\[
t(a+b-t)=0,\qquad ab=0 .
\]
For \(t>0\) exactly one output is \(t\) and the other is zero. A squarefree \(t\) is therefore accepted exactly when \(t\in E\), while every nonsquarefree \(t\) is accepted by the second gadget. All equations are homogeneous quadratics in the degree variables. At \(t=0\) the all-zero assignment suffices. Simultaneous sign reversal gives the same answer at \(t\) and \(-t\).

\subsubsection{Realizing the system by cup squares}

We construct a closed connected smooth oriented \(M_0^5\) and a protected core sphere \(S^2\) with a product tube. For a prescribed finite list of integer homogeneous quadratics \(Q_i(x)\), the classes \(u\in H^2(M_0;\mathbb Z)\) are indexed by the free degree coordinates \(x\), evaluation on the protected core is \(t\), and \(u^2=0\) is equivalent to \(Q_i(x)=0\) for every row \(i\).

Start with the connected sum of oriented \(S^1\times S^2\times S^2\) blocks. Use one block per signed occurrence of an unordered monomial, repeating for the absolute coefficient and reversing orientation for a negative sign. Assign the circle the row label, and the two core spheres the two variable labels, allowing the same label for both. Include an \(S^1\times S^4\) block for each row and an \(S^2\times S^3\) block for each variable, in particular the protected copy for \(t\). The two extra block types contribute zero to the tested products. The products of classes in different connected-sum blocks vanish in the degrees used here. On a product block, if the circle coefficient is \(a_i\) and the sphere coefficients are \(x_j,x_k\), the evaluation of the circle class times the square is \(2a_ix_jx_k\), with the chosen orientation sign.

For each label identify the core classes with that label by surgeries on differences between each ordinary core and its label's designated core. Use separate framed parallel copies for all occurrences. For the circle stage, band-sum product circles with reversed orientations as appropriate. Choose all bands in the complement of the core copies, of the protected tube, and of a small free ball. For degree-two cores take framed band sums of product spheres and disjoint parallel copies. Bands and spheres can be made pairwise disjoint: the relevant sphere dimensions sum to at most four in dimension five, and the specified product core copies are disjoint. The normal rank-three bundles of the band sums are trivial by the framed connected sum construction. The circle framings can be chosen compatibly with an ambient orientation. Surgery on the circles first leaves the chosen degree-two spheres and their normal bundles untouched.

The circle surgery trace has relative 2-handles from the incoming side and relative 4-handles from the outgoing side. Its attaching classes are independent primitive differences in \(H_1\). Thus \(H_1\) becomes the free group on row labels in homology and \(H_2\) is unchanged. In this assertion about \(H_2\), the incoming exact sequence uses injectivity of the relative handle boundary to \(H_1\), and the outgoing exact sequence uses absence of relative groups in dimensions two and three. The degree-two surgeries have 3-handles from either side. From the incoming side \(H_2\) becomes the free quotient by the primitive variable differences. This is exactly the outgoing \(H_2\) as well. To see it, the possible added summand is the image of the reverse relative group \(H_3(W,M_{\rm out})\). Poincar\'{e}--Lefschetz duality for the trace identifies the map
\[
H_3(M_{\rm in})\longrightarrow H_3(W)\longrightarrow H_3(W,M_{\rm out})
\]
with the evaluations of \(H^2(M_{\rm in})\) on the incoming attaching spheres. This follows by expressing the boundary of the Poincar\'{e} dual via the cohomology connecting map; evaluation on a forward relative core gives its boundary attaching sphere. Evaluations onto the dual of the primitive difference subgroup are surjective. The reverse exact sequence now gives the claim. These surgeries leave \(H_1\) unchanged. The protected degree-two sphere survives.

The new circle classes and degree-two classes extend over each trace. On the initial manifold they have constant coefficients on equal-labelled cores by the exact sequences just used. Evaluation on the two boundary fundamental classes agrees for any product of extending classes. On the resulting \(M_0\) we consequently have
\[
\langle a_i u^2,[M_0]\rangle=2Q_i(x).
\]
Poincar\'{e} duality and the freeness of \(H_1(M_0;\mathbb Z)\) show that these row evaluations detect all of \(H^4(M_0;\mathbb Z)\).

The construction is effective on triangulated pairs. Use product triangulations of the blocks and the reserved tubes, choose disjoint bands along finite subdivided PL arcs in their indicated complements, and triangulate each standard framed handle product before gluing. The arcs and product framings admit smooth representatives with the same surgery and marking up to homeomorphism. The difference circles may be chosen to represent \(g_jg_0^{-1}\) for chosen generators of the free group of the connected sum. The trace kills exactly these relations on fundamental groups; reverse handles of index at least three preserve the fundamental group. The degree-two surgeries preserve it as well. It follows that \(\pi_1(M_0)\) is the free group on the row circles. \cite{Wall}

\subsubsection{Extension to the actual sphere}

Remove the interior of the free ball, obtaining \(V\) with unmarked boundary \(S^4\). The restriction is an isomorphism on \(H^2\) and \(H^4\): in degree four the oriented comparison map \(H^5(M_0,V;\mathbb Z)\to H^5(M_0;\mathbb Z)\) is an isomorphism. On \(V\) mark only the protected tube \(P=S^2\times D^3\). The third Postnikov section of \(S^2\) is the homotopy fibre of the cup-square map \(K(\mathbb Z,2)\to K(\mathbb Z,4)\). With primary class \(u\) of the given degree on the marking, its relative obstruction is detected by \(u^2\) since \(H^4(V,P;\mathbb Z)\to H^4(V;\mathbb Z)\) is an isomorphism. The next and only remaining obstruction to a map to \(S^2\) lies in \(H^5(V,P;\pi_4(S^2))=0\), by duality on the oriented punctured manifold and because \(P\) has the homotopy type of \(S^2\). These arguments use the prescribed actual boundary lift throughout. Homotopy extension gives the exact prescribed product map.

Double \(V\) along the free \(S^4\) and keep the marking on one half. A map extends on the double if and only if it extends on the half, by restriction and folding. This proves the single-mark assertion for a closed smooth source.

For the simply connected assertion, before doubling reserve disjoint product tubes \(S^1\times D^4\) in \(V\) on a free basis of \(\pi_1\), away from \(P\) and the free boundary. Mark them by the constant at the sphere basepoint. An extension on \(V\) can be homotoped, keeping the protected tube fixed, to agree with these additions because each tube retracts to a circle and \(S^2\) is simply connected. Do framed circle surgery entirely within each added tube, marking each replacement \(D^2\times S^3\) constantly. The unchanged unmarked exterior with the identically fixed maps on its boundary has exactly the same extension problem. The surgeries kill the fundamental group by the handle description. Doubling along the still unmarked \(S^4\) produces the closed simply connected marked pair.

To see dimension optimality, cut any marked four-manifold along the boundary of its codimension-zero marking. On each exterior connected component \(C\), first solve the linear primary problem with fixed boundary map into \(K(\mathbb Z,2)\), then vary a chosen solution \(u_0\) by \(v\in H^2(C,\partial C;\mathbb Z)\). The relative obstruction differs from its value at \(u_0\) by \(2u_0v+v^2\). One can derive this identity by lifting the ordinary cup-square polarization to the pair \((K(\mathbb Z,2)^2,K(\mathbb Z,2)\times *)\), for which restriction from the product is split by projection, so the absolute polarization has a unique relative class. The fixed boundary lift cancels in the difference. The obstructing group is \(\mathbb Z\) for an orientable connected exterior and \(\mathbb Z/2\) for a nonorientable one, by duality. A single integral quadratic equation is decidable, and a quadratic equation in a finite residue module is decidable by enumeration. The obstruction is the last one in dimension four. Below dimension four the primary linear problem suffices. An obstruction on the chosen primary extension is computable by extending over successive cells and expressing its last boundary maps in the fixed homotopy group \(\pi_3(S^2)=\mathbb Z\) by Hopf invariants. \cite{GS}

\subsubsection{Uniform spectrum consequences}

For an enumeration index \(e\), let \(E_e\) consist of the squarefree integers divisible by a prime with index in \(W_e\). Realize the resulting spectra uniformly by the theorem. The positive spectrum has a missing prime \(p_i\) precisely when \(i\notin W_e\). Hence inclusion and equality of spectra on this promised family are \(\Pi^0_2\)-complete, and cofiniteness is \(\Sigma^0_3\)-complete. For cofiniteness the missing positives are exactly the products of distinct missing primes, including the empty product. The upper bounds also follow directly from uniform computable enumerability. In particular, a single fixed pair has a c.e.-complete degree spectrum, even when the varying degree is promised prime.

\subsection{A sharp manifold cutoff for wedges of odd spheres}

\textbf{Theorem.} Fix odd integers \(3\le p\le q\), and put \(D=p+q\). Extension to the actual wedge \(Y=S^p\vee S^q\) from codimension-zero markings in closed smooth manifold sources is decidable through dimension \(D\). In dimension \(D+1\) it is c.e.-complete on one fixed closed smooth simply connected source with a fixed marking. Only the degree of one marked product sphere varies.

In particular \(S^3\vee S^7\) has the sharp smooth cutoff at dimension eleven, and this family realizes first undecidable smooth dimensions \(7,9,11,\ldots\). The manifold decision bound uses the single mixed cup-product obstruction on each exterior. The hard construction keeps realizability of all needed sphere degrees through smooth surgeries on both sets of labels. \cite{CM} \cite{Src24}

\subsubsection{The obstruction for the actual wedge}

Write \(B=S^p\times S^q\) and let \(j:Y\hookrightarrow B\) be the coordinate wedge. Let \(k:B\to K(\mathbb Z,D)\) classify \(x y\), for the two integral degree-\(p\) and degree-\(q\) fundamental classes. Choose \(k\) to factor through the smash quotient \(B/Y=S^D\), so it is exactly constant on \(Y\). Then \(j\) factors through the homotopy fibre \(Z\) of \(k\) via the constant nullhomotopy on \(Y\).

The pair \((B,Y)\) has a single relative cell of dimension \(D\), hence is \((D-1)\)-connected. Relative Hurewicz identifies its first relative homotopy group with \(\mathbb Z\), generated by the cell. The class defining \(k\) evaluates to one on that generator. By comparing the two homotopy fibres over \(B\), the map \(Y\to Z\) has \((D-1)\)-connected homotopy fibre: the map \(\operatorname{hofib}(j)\to K(\mathbb Z,D-1)\) is an isomorphism on the degree-\((D-1)\) group by the relative calculation, the lower groups are zero, and the Eilenberg--MacLane target has zero degree-\(D\) group. Thus on a pair of dimension at most \(D\), a product extension \(g:C\to B\) of the marked wedge map lifts to the actual wedge up to relative homotopy precisely when \(o(g)=[kg]\in H^D(C,\partial C;\mathbb Z)\) vanishes. The class uses the strict zero boundary value. In dimension \(D+1\) the only further obstruction after lifting to \(Z\) is in \(H^{D+1}(C,A;\pi_D\operatorname{hofib}(Y\to Z))\). All coefficients here are untwisted since the targets and stages are simply connected.

\subsubsection{Effective control of sphere primary classes}

For \(k=p,q\), there is a computable positive integer \(L_k\) such that, on any finite input pair \((C,A)\) of dimension at most \(D\) with a prescribed map to \(S^k\), a given relative primary extension class is realizable if and only if every class in its \(L_k H^k(C,A;\mathbb Z)\)-coset is realizable. The finite set of feasible cosets and a representative sphere map for each can be computed.

Let \(K=K(\mathbb Z,k)\). For a finite-type CW complex \(X\) and fixed finite abelian coefficient group \(F\), the map \((1,[N]):(X\times K,X\times *)\to(X\times K,X\times *)\) annihilates \(H^i(X\times K,X\times *;F)\) in any fixed finite degree range for a sufficiently divisible \(N\). For \(F=\mathbb F_\ell\), the relative K\"{u}nneth formula has positive second-factor degree in every summand. To see why \([N]^*\) on \(K\) kills these summands, choose \(N=\ell^r\) exceeding the degree range. The pullback along the \(N\)-fold sum \(K^N\to K\) of a positive-degree class splits into K\"{u}nneth summands with nonempty supports. After pullback to the diagonal, the summands of a given support size \(s\) give equal contributions by permutation symmetry and the unit. The coefficient is \(\binom Ns=0\bmod\ell\) for \(1\le s\) at most the degree. Exact coefficient sequences give the relative claim for \(\mathbb Z/\ell^a\) by iteration, and then for every finite abelian \(F\).

Starting at \(P_k(S^k)=K\), construct an action map \(A_j:P_j(S^k)\times K\to P_j(S^k)\) equal to first projection on \(P_j(S^k)\times *\). Its primary effect will be \(u+N_j v\). Begin with addition on \(K\). To go from stage \(j-1\) to \(j\), compose \(A_{j-1}\) with the Postnikov projection in the first factor. The required lift over \(P_j(S^k)\times *\) is the identity there. Its obstruction is a class of the preceding relative pair in degree \(j+1\) with coefficients \(\pi_j(S^k)\), a finite group by Serre's theorem for odd spheres. Postnikov stages here have finite type. Apply a multiplication on the increment factor killing this obstruction, then lift relative to the specified subspace. This yields \(A_j\) and multiplies \(N_{j-1}\) by the chosen integer. Continue through stage \(D-1\) and set \(L_k=N_{D-1}\). The required exponents are obtained from the fixed finite homotopy groups in this range. Given an actual sphere map on \(C\) and a based increment map \(C/A\to K\), apply the action to its projected Postnikov map. It agrees on \(A\) with the old map and adds \(L_k\) times the requested relative primary class. The comparison fibre for \(S^k\to P_{D-1}(S^k)\) is \((D-1)\)-connected, so the resulting stage map lifts to the actual \(S^k\) relative to \(A\). A negative increment gives the reverse operation on primary classes. This proves periodicity on the relative primary torsor.

For the algorithm, cochain linear algebra first constructs a primary \(K\)-extension or detects its absence. The possible relative primary classes then form a torsor under \(H^k(C,A;\mathbb Z)\). Inspect the finitely many coset representatives modulo \(L_k\). For a prescribed representative, lift over the higher Postnikov stages through degree \(D-1\), keeping \(A\) fixed. At each stage the obstruction is a computable cellular cohomology class with fixed finite coefficients, and whenever it vanishes the relative lift choices are represented by the corresponding finite cohomology group. Recursing over those finite choices is exhaustive. After feasibility has been proved, enumeration of simplicial maps and relative homotopies also finds a representative actual sphere map with the required class. \cite{Vok}

\subsubsection{Decision on manifolds through dimension \(D\)}

Cut along the marked boundary and process the connected exteriors independently, using the given map on each exterior boundary. If an exterior is unmarked, a constant map suffices. On a marked exterior \(C\), find the feasible relative primary cosets of product maps, using the two projections of the given wedge map. For a pair of feasible cosets choose an actual product extension \(g_0\) whose primary coordinates are \(u_0,v_0\). The possible increments are
\[
u\in L_p H^p(C,\partial C;\mathbb Z),\qquad v\in L_q H^q(C,\partial C;\mathbb Z),
\]
and each choice is attainable. The first wedge obstruction is
\[
o(g_0)+u_0v+uv_0+uv\quad\text{in }H^D(C,\partial C;\mathbb Z).
\]
Here is a relative derivation. Set \(E=K(\mathbb Z,p)\times K(\mathbb Z,q)\) in abelian group models, and let \(W_E\) be their wedge. The external cup product of the two based primary classes defines a class on \((E,W_E)\), represented by a map \(\kappa:E\to K(\mathbb Z,D)\) exactly constant on \(W_E\). Its pullback to \((B,Y)\) represents the relative smash class, since \(H^D(B,Y;\mathbb Z)\to H^D(B;\mathbb Z)\) is an isomorphism and both absolute classes are \(xy\). Thus the relative obstruction can be computed from any primary representative preserving the marked boundary, because relative primary homotopies preserve that boundary in \(W_E\). The universal difference \(\kappa(a+b)-\kappa(a)\) vanishes strictly on \((a,*)\). Its class on \((E\times E,E\times *)\) is determined by its absolute image, as projection splits restriction and makes the relative-to-absolute map injective. Expanding the absolute cup gives the three displayed terms in the indicated order. Pull back this relative identity by the baseline and increment maps. The baseline obstruction can be computed directly by composing with the smash quotient and reading its relative degree class.

In dimension \(D\) the obstruction group is \(\mathbb Z\) on a connected orientable exterior and \(\mathbb Z/2\) on a connected nonorientable exterior. The orientable equation is one integral quadratic in the free lattice coordinates, since all terms involving torsion vanish. Grunewald--Segal decides its solvability. In the nonorientable case the formula depends only on increments modulo twice their lattice and finite enumeration decides it. In smaller dimension the obstruction group vanishes. The comparison with the wedge has no further obstruction in these dimensions. \cite{GS}
\subsubsection{A smooth realization of the mixed cup tensor}

For the moment suppose \(p<q\). Fix finitely many integer bilinear equations \(Q_i(x,y)=0\), with left variables \(x_j\) and right variables \(y_k\). We construct a closed connected smooth oriented \((D+1)\)-manifold \(M_0\) with free bases of degree-\(p\) and degree-\(q\) primary classes corresponding to the two sets of variables and degree-one classes \(a_i\) dual to row circles. Every choice of the degree-\(p\) and degree-\(q\) classes is represented by an actual map to its respective sphere. For the chosen classes \(u,v\),
\[
\langle a_iuv,[M_0]\rangle=Q_i(x,y),\qquad
uv=0\ \Longleftrightarrow\ Q_i(x,y)=0\text{ for all }i.
\]

Take the connected sum of an oriented \(S^1\times S^p\times S^q\) block for each signed monomial occurrence, repeated by multiplicity. Reverse orientation for a negative contribution. Tag its factor cores by the row, left and right labels for the monomial. Include one reference block \(S^1\times S^D\), \(S^p\times S^{q+1}\), or \(S^q\times S^{p+1}\) for each label of the corresponding kind. These reference blocks do not contribute to the tested triple product. Their core tubes, or parallel copies, can be reserved for marking.

Identify each label's circle classes with the reference circle using 1-surgery on differences, chosen as embedded loops representing \(g_jg_0^{-1}\) for a chosen reference generator \(g_0\). The trace has 2-handles in one direction and \(D\)-handles in the other. Incoming primitive differences give the free quotient on row labels, both for \(\pi_1\) as a free group and for \(H_1\) as its abelianization. The relevant higher homology is unchanged. In degree two this uses injectivity of the relative handle boundary to \(H_1\). These loops and their tubes are disjoint from the chosen sphere cores, their parallel copies, and the free ball.

For each left or right label, use disjoint framed band sums of the difference between a factor sphere and a parallel copy of the reference sphere of that label. Inside each product block all factor sphere copies can be reserved at distinct circle coordinates. This supplies initial disjointness even for spheres above the middle dimension. The bands follow disjoint arcs in the complement of the core spheres and the protected tubes, possible since every core has codimension at least four. Connect the product normal framings along each band to obtain a framed embedded sphere, reversing the sphere orientation for a negative term. Keep the marked core copies and the free ball throughout. Perform these disjoint framed surgeries with a single trace \(W\). Its forward handle indices are \(p+1,q+1\) and its reverse indices are \(q+1,p+1\). The forward relative groups give exactly the primitive labelled quotients in \(H_p(W),H_q(W)\).

The outgoing boundary \(M_0\) has the same \(H_p,H_q\) as \(W\). For \(l=p,q\), the possible kernel of \(H_l(M_0)\to H_l(W)\) comes from \(H_{l+1}(W,M_0)\). Duality for this \((D+2)\)-dimensional trace identifies this reverse group with \(H^{D+1-l}(W,M_{\rm in})\). The composite from \(H_{l+1}(M_{\rm in})\) identifies, after Poincar\'{e} duality on \(M_{\rm in}\), with the cohomology connecting map out of \(H^{D-l}(M_{\rm in})\). This is the boundary compatibility of cap product. Evaluation on the complementary forward handle cores is evaluation on their attaching spheres, because the attaching spheres are the boundaries of the relative cores. At \(l=p\) these are the right \(q\)-spheres, and at \(l=q\) they are the left \(p\)-spheres. The attaching difference subgroups are primitive direct summands. Every integral homomorphism on a difference subgroup extends to the full incoming homology and lifts to the indicated cohomology by universal coefficients. The map to the reverse group is therefore onto, proving the desired injectivity. Surjectivity follows because there are no reverse handles in degrees \(p,q\).

The predecessor groups \(H_{p-1},H_{q-1}\) in the trace and outgoing boundary are free. The incoming groups are free by the product blocks and the circle surgeries. The sphere handles miss each predecessor unless \(q=p+2\) and the predecessor is \(q-1=p+1\). In that case the forward handle boundary on the left differences is injective, so \(H_{p+1}(M_{\rm in})\cong H_{p+1}(W)\). No reverse handles have index \(p+2\), hence \(H_{p+1}(M_0)\) injects into that free group. Universal coefficients now give the stated degree-\(p\) and degree-\(q\) cohomology bases and show that they both extend over \(W\). The sphere surgeries preserve the free row group \(\pi_1\).

The labelled \(H^1,H^p,H^q\) classes restrict from the traces to both ends, with the stipulated label values on the initial factor cores. Pairing their extending products against the two end fundamental classes gives the same result by cobordism. Each signed product block contributes just its monomial. Duality identifies \(H^D(M_0;\mathbb Z)\) with the free row lattice \(H_1(M_0;\mathbb Z)\), so these evaluations detect the whole of \(uv\). \cite{Wall}

There are also actual maps representing every required labelled class. On the initial source, collapse the connected sum to its wedge of product blocks and compose the appropriate factor projection in each block with a degree map. The collapse can be chosen constant near the joining disks. The map to \(S^p\) takes the stipulated degree \(x_j\) on each product \(p\)-sphere of label \(j\) and is null on each product \(q\)-sphere. The map to \(S^q\) has the symmetric property. Each map extends over the circle trace by simple connectivity. On each sphere attaching band sum it represents the difference of the homotopy classes of the two factor cores. This follows by shrinking the band to a path between the two summands; simple connectivity of the target makes basepoint transport independent of that path. The difference is zero either by equality of labelled degrees or because both core images were null. Hence each map extends over the sphere surgery trace by filling its attaching classes. It retains its core degrees on the protected spheres. Homotopy extension on their disjoint product tubes realizes any chosen representatives of those degrees, pulled back along the product projections.

\subsubsection{Hardness on one fixed closed smooth source}

Choose one Diophantine predicate for a c.e.-complete set, and compile it to a fixed system of quadratic computation gates. Replace every variable by a left and a right copy. Give the two sides anchors \(x_0,y_0\), and replace each gate by a bilinear gate, using the two anchors for linear terms and the constant term. Identify each pair of copies by
\[
x_jy_0-x_0y_j=0 .
\]
At \(x_0=y_0=1\) these are exactly the original integer gates. Prescribe the input \(t\) on one left copy. This is a fixed list \(Q_i\), and only \(t\) varies. \cite{Mat}

Apply the tensor construction. Remove the interior of the free ball, obtaining \(V\) with free \(S^D\) boundary. Restriction is an isomorphism in degrees \(p,q,D\), the last by the oriented puncture exact sequence. Mark the disjoint product tubes of the three protected cores for the anchors and input, and denote their union by \(A\). Specify degree one or \(t\) in the appropriate summand of \(Y\).

Any extension on \((V,A)\) has primary classes of the required marked degrees and \(uv=0\), since the product vanishes on the wedge. It therefore supplies a solution of the gates. Conversely a solution gives classes \(u,v\) with \(uv=0\) and actual maps to the two spheres, with their product map agreeing with the marked wedge map. The first relative obstruction vanishes since \(H^D(V,A;\mathbb Z)\to H^D(V;\mathbb Z)\) is an isomorphism, as \(A\) has homotopy dimension at most \(q<D-1\). Each remaining possible obstruction in dimension \(D+1\) lies in \(H^{D+1}(V,A;G)=0\) with constant coefficients. This follows from the same bound on \(A\) and duality for the connected oriented \(V\) with nonempty boundary. Therefore there is an extension into the actual wedge. The comparison lifting and homotopy extension preserve the prescribed maps.

Choose disjoint product tubes of a free basis of \(\pi_1(V)\) in the complement of the marking and the free boundary. Make these additional constant marks and perform 1-surgery entirely inside each, marking each replacement by the same constant. Adding the original tubes preserves extendability since their circle cores are nullhomotopic in the simply connected wedge, and homotopy extension enforces the constant maps. The surgeries preserve the entire extension problem because the unmarked exterior and its boundary maps are unchanged. They kill the fundamental group. Double along the free unmarked \(S^D\), retaining the marking in one half. The fold and restriction preserve the extension problem, and van Kampen gives a closed simply connected \((D+1)\)-manifold. All these choices are fixed before the input degree varies. Relative simplicial approximation semidecides extension on this finite pair, proving c.e.-completeness.

\subsubsection{Equal odd degrees}

For \(p=q\) the decision argument still applies with \(D=2p\). The product has one mixed cell in degree \(2p\), and the proof uses the two primary factors individually. The cup-tensor realization for hardness now records determinants of pairs of columns, replacing the products of coordinates in distinct degrees. For each label \(j\) use a column \(c_j=(u_j,v_j)\) from the degrees of the two component maps on its core. A signed \(S^1\times S^p\times S^p\) block with sphere labels \(j,k\) contributes
\[
u_jv_k-u_kv_j=\det(c_j,c_k)
\]
to the designated row because \(p\) is odd. Reference cores use \(S^p\times S^{p+1}\). Perform the circle surgeries as above and one family of \(p\)-sphere differences in the dimension-\((2p+2)\) trace. Both forward and reverse indices are \(p+1\). The cap-product argument identifies \(H_{p+1}(W,M_0)\) with the dual of the forward relative group, and incoming classes evaluate onto it because the difference subgroup in \(H_p\) is primitive. Consequently outgoing \(H_p\) is precisely the labelled quotient and \(H_{p-1}\) stays free. The determinant row evaluations detect \(uv\) by \(H_1\)-duality, just as above.

At two marked reference cores prescribe \(c_a=(2,0)\), \(c_b=(0,2)\). For each arithmetic variable use labels \(L_i,R_i\) and require
\[
\det(c_a,c_{L_i})=0,\qquad \det(c_b,c_{R_i})=0,\qquad
\det(c_{L_i},c_b)=\det(c_a,c_{R_i}).
\]
These force \(c_{L_i}=(X_i,0)\), \(c_{R_i}=(0,X_i)\). Products \(X_iX_j\) are read by \(\det(c_{L_i},c_{R_j})\), linear readings \(2X_i\) by \(\det(c_{L_i},c_b)\), and \(4\) by \(\det(c_a,c_b)\). Multiplying any integer quadratic polynomial in the \(X_i\) by four therefore expresses it as a linear combination of determinant readings. Such a linear combination is one row of the cup tensor.

Take any fixed quadratic gate system for a c.e.-complete predicate. Interpret its arithmetic coordinates as \(X_i/2\), clearing denominators in each equation. Add a new paired variable \(Z_i\) and row \(X_i^2-2Z_i=0\) for each original arithmetic coordinate. These rows force \(X_i\) even, and then \(Z_i=2(X_i/2)^2\) is even as well. They introduce no additional restriction on \(X_i/2\). The third marked core is \(L_{\rm input}\) with column \((2t,0)\). Thus vanishing of all determinant rows yields an integral solution at input \(t\). Conversely an integral solution gives columns with all entries even, including the auxiliary and anchor columns, that cancel every row.

For such even columns each actual factor map exists on every initial product block. Prescribe the two core degrees \(r,s\) for that factor. The top cell of \(S^p\times S^p\) attaches by a Whitehead product, whose image is \(rs[\iota_p,\iota_p]\). The odd-dimensional Whitehead square is annihilated by two by graded anti-commutativity, and \(r,s\) are even. Extend over the product and pull back along the projection from the full block. The subsequent band sums again have zero image in each sphere, since their factor-core classes have equal degrees. Both component maps therefore extend over the surgery traces. The puncture, marked fundamental group surgeries and doubling now give a fixed closed smooth simply connected \((2p+1)\)-source with exactly the claimed varying-degree decision problem. This includes dimension seven at \(p=3\).

\subsection{Exact mapping-space classification for two--four cell quotients}

Let \((X,A)\) be a finite CW pair with \(X\) and \(A\) simply connected and \(A\) nonempty. Suppose the quotient \(Z=X/A\) is obtained from a wedge of \(d\) two-spheres by attaching \(c\) four-cells. Fix an actual boundary map \(a:A\to S^2\). Let \(\mathcal E_\xi\) be the space of extensions with fixed pullback \(\xi\in H^2(X;\mathbb Z)\) of the fundamental class of \(S^2\). The theorem concerns each \(\xi\) for which such an extension exists.

Let \(r\) be the rank of the Steenrod square
\[
 \mathrm{Sq}^2:\widetilde H^2(Z;\mathbb F_2)\to\widetilde H^4(Z;\mathbb F_2).
\]
Set \(U=\Omega^2 S^3\), \(H=\operatorname{Map}_*(\mathbb{CP}^2,S^3)\), and \(W=\Omega^4 S^3\).

\textbf{Theorem.} For every nonempty \(\mathcal E_\xi\) there is a homotopy equivalence
\[
 \mathcal E_\xi\simeq U^{\,d-r}\times H^{\,r}\times W^{\,c-r}.
\]
In particular each feasible \(\xi\) has exactly \(2^{c-r}\) relative extension classes. At any extension the first two homotopy groups are
\[
 \pi_1(\mathcal E_\xi)\cong\mathbb Z^d\times(\mathbb Z/2)^{c-r},
 \qquad
 \pi_2(\mathcal E_\xi)\cong
 (\mathbb Z/2)^{d-r}\times(\mathbb Z/6)^r\times(\mathbb Z/12)^{c-r}.
\]
The homotopy type of a single component determines \(d,c,r\). Indeed the free rank of \(\pi_1\) is \(d\), the three-primary rank of \(\pi_2\) is \(c\), and the torsion rank of \(\pi_1\) is \(c-r\). Thus, within this class, the triple \((d,c,r)\) classifies the component type and the type of each feasible primary fibre. The number of feasible primary classes is independent information.

\subsubsection{Proof}

\textbf{Fixed-primary extensions and rotations.} Choose one extension \(g\) in \(\mathcal E_\xi\) and identify \(S^2\) with \(\mathbb{CP}^1\). The map \(h\mapsto h\cdot g\) from \(\operatorname{Map}_A(X,\mathrm{SU}(2))\), where \(h=1\) on \(A\), is onto \(\mathcal E_\xi\). Equality of the pulled-back line classes gives a unitary line isomorphism from the line of \(g(x)\) to that of the new map at each \(x\). A unitary isomorphism of lines in \(\mathbb C^2\) extends canonically to a determinant-one unitary transformation by applying the conjugate phase to the Hermitian perpendicular. This yields a lift. On \(A\) the lift acts by a circle-valued scalar on the reference line, which has a continuous real argument since \(A\) is simply connected. Extend that argument by Tietze and cancel the scalar on \(A\) by right multiplication by the inverse reference-line rotation.

This orbit map has local sections in the compact-open topology. Using unit imaginary quaternions for \(S^2\), the normalized quaternion \(1-vu\) takes \(u\) to \(v\) when they are not antipodal, since \((1-vu)u=v(1-vu)\). At \(u=v\) it is the identity. Thus any chosen lift \(h\) of a map can be changed continuously to lifts of all uniformly close maps, remaining the identity on \(A\). A fibre consists of all right multiplications by scalar rotations of the reference line, equal to one on \(A\). The scalar functions have unique continuous real logarithms vanishing on \(A\), by simple connectivity of \(X\) and connectedness of \(A\). This identifies the group of such functions with a real topological vector space. The identification is topological since a sufficiently small uniform change in the circle-valued function has a continuous principal argument. The base of the orbit bundle is metrizable in the uniform topology. Using a locally finite partition of unity, average local sections in the affine fibres via the logarithms. The affine transition functions are translations and so preserve weighted averages with weights summing to one. This provides a global section and proves the orbit map is a homotopy equivalence.

Accordingly
\[
 \mathcal E_\xi\simeq \operatorname{Map}_*(Z,S^3)
 \simeq \operatorname{Map}_*(\Sigma Z,B\mathrm{SU}(2)),
\]
where the second equivalence uses \(S^3=\mathrm{SU}(2)\simeq\Omega B\mathrm{SU}(2)\) and based suspension--loop adjunction. The first argument is a relative form of the rotation method used for maps of three-manifolds. \cite{Src45}

\textbf{Suspension reduces the attaching maps to a binary matrix.} Let \(C:\bigvee_c S^3\to\bigvee_d S^2\) be the attaching map. Its suspension has type \(\bigvee_c S^4\to\bigvee_d S^3\). Projection to each \(S^3\) identifies \(\pi_4(\bigvee_d S^3)\) with \((\mathbb Z/2)^d\). Indeed the inclusion of the wedge into the product has no relative cells through dimension five, so induces an isomorphism on \(\pi_4\). Taking components of \(\Sigma C\) gives a binary matrix \(M\) whose entries are the Hopf coefficients modulo two. Restrictions to one attached cell and projection onto one sphere identify the matrix with that of \(\mathrm{Sq}^2\) in the cellular bases (up to transposition). More explicitly, for a fixed column first restrict to the subcomplex with that one four-cell and all two-spheres. Collapsing all but a specified sphere gives \(S^2\cup_{k\eta}e^4\) where \(k\) is the integral Hopf coefficient of the projected attachment. On this two-cell complex the square of the mod-two generator evaluates on the top cell as \(k\bmod2\). To see this without choosing a Hopf-invariant convention, use the map of two-cell complexes induced by the identity on the bottom sphere and the degree-\(k\) map on the attaching sphere, extending over the top disk into the cofiber of \(\eta\). In \(\mathbb{CP}^2\) the square is the top generator. Naturality gives the value in the projected complex and then in \(Z\).

Reduce \(M\) over \(\mathbb F_2\) to the diagonal matrix with \(r\) ones and all other entries zero. The elementary row and column changes lift to integral unimodular matrices and are realized by based self-homotopy equivalences of the corresponding wedges of \(S^3\) and \(S^4\). For example, every elementary addition is realized by a pinch followed by the relevant wedge inclusions, with inverse realized by subtraction, and permutations are actual homeomorphisms. The induced effects on \(\pi_4(\bigvee_d S^3)\) are the binary elementary operations because projection computes this group entrywise. Taking cofibres therefore gives
\[
 \Sigma Z\simeq\bigvee_{d-r}S^3\ \vee\
                \bigvee_r\Sigma\mathbb{CP}^2\ \vee\
                \bigvee_{c-r}S^5.
\]
Each matched one is the suspended Hopf cell attachment, each unmatched sphere gives an \(S^3\), and each unmatched cell gives an \(S^5\). Mapping this wedge into \(B\mathrm{SU}(2)\) and using suspension--loop adjunction proves the product formula.

The spaces \(U,H\) are path-connected. For \(H\), use the fibre sequence of Hopf precomposition and the surjection from \(\pi_3(S^3)\) to \(\pi_4(S^3)\) given by precomposition with \(\Sigma\eta\). The space \(W\) has two components by \(\pi_4(S^3)=\mathbb Z/2\), and ordinary multiplication of based maps into \(\mathrm{SU}(2)\) identifies their types. The groups for \(U,W\) follow by adjunction from the usual low homotopy groups of \(S^3\). For \(H\), \([\Sigma\mathbb{CP}^2,S^3]\cong\mathbb Z\) and \([\Sigma^2\mathbb{CP}^2,S^3]\cong\mathbb Z/6\), using the suspended cofiber sequence. The first also follows since \(\pi_4(S^3)\to\pi_5(S^3)\) by \(\Sigma^2\eta\)-precomposition is an isomorphism and \(\pi_3(S^3)\to\pi_4(S^3)\) has kernel \(2\mathbb Z\). \cite{Src37}

\subsubsection{Manin and Lens consequence}

In the cell compiler with a private Hopf pair per arithmetic row, the guards and retained rows span independent columns of the mod-two Hopf matrix, so \(r=c\). This identifies the algebraic reason why existing constructions retain exactly one relative class per arithmetic solution. For a compiler without guards the defect \(c-r\) gives the complete multiplicity per feasible primary class, even when the unsuspended Whitehead part contains mixed arithmetic relations. Its positive homotopy type is determined by the same two-cell data. The two-stage computation does not decide which primary classes are feasible.

More concretely, for fixed \(X,A\), every component of every nonempty extension space into \(S^2\) has the same type, including when the exact boundary map \(a\) changes. Thus loose comparisons between different markings on the same pair that use only the positive homotopy groups of one extension component cannot see the arithmetic. The number of primary classes, or the maps between components induced by changes of source, can still encode it. For the simultaneous deletion maps of the guarded construction the actual factor map is the bottom-sphere restriction \(H\to U\), established by the parameterized Whitehead-product filling and the coordinate shear.

The one-top-cell suspension split is the classical simply connected four-dimensional Poincar\'{e}-complex case, with the suspended Hopf cell appearing exactly when its binary column is nonzero. The relative extension formula above combines the rotation bundle with simultaneous reduction of an arbitrary matrix of top cells. \cite{Src21}

\section{Affine strips, finite-state observations and exact fibres}\label{sec:orbits}

\subsection{A uniform normal form for periodic affine integer strips}

\textbf{Uniform decision and recovery.} Given one affine lattice relation at each phase of a finite period and any finite affine marking, there is an algorithm deciding whether a bi-infinite integral trajectory exists. The feasible marking values of any fixed affine readout at finitely many specified times are effectively presented as an affine lattice, or are empty. Every feasible finite assignment has a computable lift whose two tails satisfy monic integer linear recurrences with unit constant terms. The proof also describes all lifts, with exact coordinate recovery.

\textbf{Sharp observation complexity.} The image of such a strip under any periodic finite-window affine observation is uniformly effective \(F_\sigma\). The result applies to one-sided or two-sided observed streams and has the same bound after restricting the observation alphabet to any fixed finite subset. Eventual constancy already gives a \(\Sigma^0_2\)-complete binary admissibility example for one affine relation.

\subsubsection{Reduction to polynomial equations}

Use the forward shift \(t\), with \((tx)_n=x_{n+1}\). Group a full period into one block without discarding intermediate states. Affine lattice cosets can be encoded by affine equations with additional integer witnesses unique per block. If an allowed tuple belongs to \(a+B\mathbb Z^r\), use an independent basis for the columns of \(B\) and record the unique column coefficient vector. Lattice-equation or congruence presentations convert by integer Smith normal form. Thus it suffices to treat a stationary system
\[
A(t)x=c,\qquad x:\mathbb Z\longrightarrow\mathbb Z^d,
\]
with integer polynomial coefficients, a constant right-hand side \(c\), and a finite set of affine constraints on coordinates of \(x\) at specified times. Initial grouping and the change of lattice presentation preserve all trajectories in both directions.

Take an effective Smith diagonalization \(U A V=S\) over the univariate PID \(\mathbb Q[t]\) using polynomial unimodular matrices \(U,V\). Write \(x=Vz\). Every polynomial change also acts on bi-infinite sequences, and the polynomial matrix inverses make the change reversible. Normalize each nonzero diagonal entry of \(S\) by removing its lowest power of \(t\). On \(\mathbb Z\) this is a shift of that equation, so it preserves a constant right-hand side. The nonzero diagonal equations now have scalar polynomials \(p_i\) with both endpoints nonzero. Any zero row of \(S\) requires its transformed forcing term zero. Coordinates without a diagonal equation are free.

Choose positive integers \(D,E\) with \(D V^{-1}\) and \(E V\) integral polynomial matrices. Set \(W=EV\), \(M=DE\), and \(w=Dz\). Then an integral \(x\) gives an integral stream \(w\), and the exact converse criterion is
\[
x=\frac{Ww}{M},\qquad (Ww)_n\equiv0\pmod M\quad\hbox{at every }n .
\]
The \(i\)-th forced coordinate satisfies \(p_i(t)w_i=D(Uc)_i\), and reconstruction from any such integral stream meeting the displayed congruences gives the original equation. A degree-zero equation forces one rational constant, which is checked for integrality. At positive order, the finite initial window of the recurrence determines its whole rational trajectory in both directions.

\subsubsection{The integral lattice of a rational recurrence}

For a rational matrix \(B\), let \(\mathcal I_+(B)\) be the integer states \(v\) for which \(B^n v\) is integral for every \(n\ge0\). If \(B\) is invertible, write \(\mathcal I_{\pm}(B)\) for integrality at every \(n\in\mathbb Z\).

Factor the characteristic polynomial of \(B\) over \(\mathbb Q\). For \(\mathcal I_+\), retain the monic irreducible factors belonging to \(\mathbb Z[t]\), with all multiplicities. For \(\mathcal I_{\pm}\), retain only those monic integral factors whose constant terms are units. Let \(W_0\) be the rational primary sum for the retained factors, and let \(G_0=W_0\cap\mathbb Z^m\). If \(r=\dim W_0>0\), the desired lattice, in the corresponding case, is
\[
L=\{v\in G_0:B^jv\in G_0\text{ for }0\le j<r\}.
\]
With \(r=0\) the lattice is zero.

Indeed, if \(v\) has the required trajectory, the integer span of its forward or full orbit is a subgroup of \(\mathbb Z^m\), hence finitely generated and free. The restriction of \(B\) to it is an integer endomorphism or an integer automorphism respectively. Its rational characteristic polynomial divides that of \(B\) and is monic integral. In the automorphism case its constant term is a unit. Monic rational factors of a monic integer polynomial have integer coefficients by Gauss's lemma, and constant terms of the factors must separately be units when their product is a unit. The primary decomposition therefore places \(v\) in \(W_0\). Conversely the characteristic polynomial of \(B|_{W_0}\) is monic integral. Cayley--Hamilton propagates the displayed finite list of integral states forward. If the retained constant term is a unit, the same identity propagates it backward. The finite list can be computed as rational kernel and congruence conditions and reduced to an integer basis with Smith operations.

For an affine scalar recurrence with constant forcing, use the rational companion matrix on its initial window and adjoin a final constant coordinate one. The companion is invertible when both endpoint coefficients are nonzero. The preceding calculation gives an explicit invariant lattice for the augmented initial window. Its affine slice at last coordinate one gives all integral affine initial windows. Taking the product over the forced coordinates gives a lattice \(L_{\mathrm{reg}}\), an integral automorphism \(B_{\mathrm{reg}}\) of it, and specified affine equations for which last coordinates are one. Every regular sequence value at time \(n\) is an integer linear reading of \(B_{\mathrm{reg}}^n v\), where \(v\) belongs to that affine slice. Degree-zero forced coordinates, if present, are fixed integer terms in the readout. No integral recovery step assumes that a rational companion matrix preserves the ambient integer lattice.

\subsubsection{A finite search determines feasibility}

Work modulo \(M\) from the polynomial diagonalization. For each possible residue class of the regular initial vector in \(L_{\mathrm{reg}}/ML_{\mathrm{reg}}\), its entire regular residue trajectory is fixed and periodic by the residue automorphism. The free coordinates of \(w\) can take any residue symbols in a finite product of \(\mathbb Z/M\). The congruences \(Ww=0\bmod M\) impose a finite sliding-window constraint on these symbols with the known periodic regular background. Absorb the phase into a finite alphabet or include the residue state as a graph vertex. The resulting finite graph records overlapping windows and their successive phase or residue state. There is no difficulty at width zero, where each symbol is simply checked at its own time.

There are finitely many free positions that occur in the expanded finite affine marking, since \(W\) has finite support. Enumerate their prescribed residue values, together with the regular residue class. Admissibility of a two-sided graph walk with these finite partial pins is decidable. Enumerate the finite paths crossing the pins and require the left endpoint to be reachable from a directed cycle and the right endpoint to reach one. If shift time zero is not already a pin, include it in the finite interval for the initial regular residue class. For a one-sided graph only the right-tail condition is required. The ordinary forward residue map need not be invertible in that case.

For each surviving finite residue datum, impose the exact marking equations and the regular affine equations on \(v\) and on the free integer values used in that marking, in their computed residue classes. These are finite affine integer systems after clearing the common denominator. Smith normal form decides them. Congruence symbols outside this finite set need no further integral condition: independently take any integer representative, since they do not participate in the exact marking. Reconstruction \(x=Ww/M\) gives a genuine trajectory. Every trajectory appears in the search by its finite residue datum, and the procedure can return negative if all its finitely many cases fail.

The same enumeration computes the full marking image. For a surviving datum solve the regular affine equations and residue constraints first, then take the image under the finite linear marking map. Each case gives a computable coset of a finitely generated lattice. Their finite union is the image, which is itself a coset if nonempty, since the full trajectory space is a translate of a group. Subtract a representative from one case and generate the image lattice from the individual lattice bases and all representative differences. This yields in particular the full viable state lattice at time zero.

The algorithm recovers \textbf{all} lifts: choose a surviving datum, an exact finite lattice solution, a compatible residue graph path, and integer lifts of its free symbols outside the pinned positions. The polynomial change retrieves this data uniquely from each original trajectory if the graph stores its actual symbol windows. All maps use finitely many original coordinates per requested coordinate, except for the choice of a graph path itself, which is part of the freely given data. To output one computable lift, take a walk cycling in each tail, and fixed residue representatives outside the finite positions needed for the marking. Integer recurrence on the regular lattice, together with periodic free sequences on each tail and finite polynomial reconstruction, gives the claimed eventual recurrences. The product of the regular characteristic polynomial and the finitely many tail factors \(t^q-1\) is monic integral with unit constant term on the corresponding tail.

\subsubsection{Effective Borel rank of visible streams}

For a prescribed visible stream \(y\), adjoin its observation equations to the hidden equations, writing them as
\[
A(t)x=c+B(t)y
\]
with fixed integer polynomial matrices and finite affine marks. Take the same rational Smith transformations of \(A\) and the same denominator bounds. A zero row imposes a finite-window linear check on \(y\) at every time. For a nonzero row the resulting \(p_i(t)w_i\) has a forcing stream computable locally in \(y\), including when a Laurent shift is needed to place its lowest power at zero. Fix a particular tuple of integer initial windows for all forced tracks. The rational recurrences now determine all forced values in both time directions from \(y\) and this fixed finite tuple. Each output coordinate is computed from finitely many values of \(y\). Their integrality at every time is an effectively closed condition on \(y\).

Fix in addition the finitely many actual integer values of free coordinates that can occur in the exact finite marks. A candidate free residue path ranges over a compact finite-alphabet product. All remaining constraints on it are finite-window congruences, with coefficients or right-hand sides computable locally from the fixed regular streams, together with finitely many residue pins. For a fixed observation \(y\), the tail has a path exactly when every finite block of these constraints is satisfiable. Thus failing this requirement is semidecidable from the stream: enumerate finite intervals of constraints and exhaust the finitely many symbols used by each. A finite failure is witnessed by finitely many observed coordinates. The finite marking equations themselves and the transformed zero-row checks likewise have computably open failure sets. Consequently for each fixed tuple of regular initial windows and pinned free values the set of feasible observations is effectively closed, uniformly in those finite integers. Take the computable union over all tuples. This gives the effective \(F_\sigma\) representation and its complement as an effective \(G_\delta\) intersection of open-failure conditions.

The argument on forward paths uses the polynomial Smith form on \(\mathbb N\) without cancelling powers of the shift. Each positive-order forced recurrence runs forward from a finite window because the highest coefficient is nonzero; its constant coefficient may vanish. For constant forcing the same decision and viable-state construction uses the forward lattice \(\mathcal I_+\) instead of the full orbit lattice. If the actual trajectories are two-sided and observation starts at a fixed time with only a forward infinite record, start the forward calculation at or before the earliest referenced coordinate or finite pin. The set of block states at that start which admit an unobserved full past is computable by the constant-forcing decision algorithm for the reversed one-sided strip, allowing its initial-state marking to vary. Add membership in that affine lattice to the finite forward conditions. Glueing independently chosen past and future at the selected state then gives the exact possible positive-time observations. Finally restriction to a finite alphabet is a closed computable intersection and preserves the claimed rank bound.

For sharpness, use a hidden integer \(v_n\) and observed integer \(b_n\) with
\[
v_n=2v_{n+1}+b_n .
\]
Restrict the observed half-stream to binary bits. Then \(v_{n+1}=\lfloor v_n/2\rfloor\). Every nonnegative \(v_0\) eventually reaches zero, and every negative \(v_0\) eventually reaches \(-1\). The respective bit tails are all zero or all one. Conversely a binary stream with either constant tail has a lift, by taking zero or \(-1\) on that tail and propagating the recurrence backwards. The unobserved negative half-line can always be filled with \(b_n=0\) and backwards multiplication. The readout thus gives exactly the eventually constant binary streams. This is \(\Sigma^0_2\)-complete under computable continuous reductions. For an effective \(F_\sigma\) set write it as an increasing union of effectively closed sets \(C_m\). At stage \(n\) use the least \(m\le n\) not yet excluded for the given observation by the first \(n\) forbidden-cylinder tests with known prefixes, or \(n+1\) if all such \(m\) are excluded. The least candidate is nondecreasing and changes finitely often exactly when the input lies in some \(C_m\). Emit a one on a change and a zero otherwise. Interspersing fixed zeroes at every other position rules out an eventually-one output. This is a computable continuous reduction to eventually constant streams.

\subsubsection{Consequences}

\subsection{Bounded Lens lifts are exactly effective unions of finite-state safety languages}

For a periodic integer constraint strip, call a trajectory bounded if one integer bounds the absolute values of every register over the whole trajectory, including all witnesses. The bound may depend on the trajectory. Read one binary coordinate per period. A finite-state safety language means the set of binary streams on which a finite partial deterministic automaton, with a fixed initial state, can run forever.

\textbf{Theorem.} The languages of streams with bounded lifts in computably given finite-width periodic integer strips are exactly the effective countable unions of finite-state safety languages. The converse, with equivalent bounded Gram and sphere realizations below, is realized by one fixed finite-width quadratic strip with one variable integer program mark and one literal observation coordinate. In this converse the visible image of all lifts coincides with the visible image of bounded lifts.

\textbf{Upper bound.} With a bound \(K\) imposed, a state ranges over a finite alphabet. All local tests are decidable on this alphabet. Grouping a full period yields a finite directed graph with observable labels. A finite marking may first be compiled into a finite initial condition and ordered prefix tests. For a two-sided strip whose observation starts at the origin, an initial state has a bounded left history exactly when it is reachable from a cycle in the finite graph with the left marking imposed. Restrict possible initial states to these. For a prescribed observed stream, finite runs matching all its prefixes give a single infinite run by K\"{o}nig's lemma. The language of possible prefixes is recognized by a finite subset automaton, and an infinite word is accepted exactly when its successive subset states are never empty. This is a finite partial deterministic safety automaton. Its finite table is computable from \(K\), the strip and the marking. Union over \(K\).

In particular, if a bounded-lift language is nonempty it contains an ultimately periodic stream. A run of one of its safety automata repeats a state, and one may follow its prefix and repeat the intervening cycle indefinitely. Thus a singleton computable aperiodic stream is an effective closed set which has no realization as a bounded-lift language. The class is a proper subclass of the effective \(F_\sigma\) sets. It nevertheless contains the \(\Sigma^0_2\)-complete language of eventually-zero streams, by taking the union of safety conditions requiring zero from each fixed time onwards.

\subsubsection{Fixed quadratic compiler}

A partial finite safety automaton can be encoded by a natural number, with initial state zero and no outgoing arrows on inputs for which the step is undefined. Programs for effective unions are those which on input \(e\) output the \(e\)-th finite table. Uniformly in the program code \(p\), the predicate
\[
R(p,e,s,b,t)\quad\Longleftrightarrow\quad
\text{program }p\text{ on }e\text{ outputs a valid table whose }b\text{-step from }s\text{ is }t
\]
is computably enumerable on integer tuples. It is false on invalid codes, non-binary letters and non-state inputs. This uses ordinary effective finite table verification after the program halts. By DPRM over the integers there is one fixed polynomial \(P\) and one fixed witness arity such that \(R(p,e,s,b,t)\) holds exactly when \(P(p,e,s,b,t,w)=0\) has an integer witness.  Reduce \(P=0\) to a fixed system of quadratic equations using gate variables, all uniquely evaluated once the arguments and witness are fixed. No finite-fold Diophantine representation theorem is used.

In every block, carry the program \(p\) and the chosen selector \(e\) unchanged, enforce the quadratic version of \(R(p,e,s_n,b_n,s_{n+1})\), and read \(b_n\). Mark the program coordinate with \(p\), and fix the initial automaton state zero while leaving the selector unmarked. For a two-sided version, give the origin a fixed start-mode tag and use a constant feeder as its only past. For the feeder-to-start transition freely load \(e\), then start in state zero and preserve \(p,e\) on all live steps. The finite tagged union is compiled by the product of sums of squares and quadratic gate evaluation. All feeder registers can be fixed or copied, so a bounded live trajectory has a bounded forced feeder past.

Every trajectory represents a run of one selected finite safety automaton. Conversely each word accepted by that automaton has a run with finitely many distinct edge triples \((s,b,t)\). For each edge used, choose one witness to \(P=0\) and reuse that same witness every time the edge occurs. The whole trajectory and its gate registers are then bounded. For a fixed selector \(e\), a canonical bounded lift is obtained by taking the first witnessing tuple in a fixed computable enumeration whenever an edge is used. This search halts because the edge is known valid. Replacing all local witnesses by canonical ones is a continuous retraction over the visible stream and selector, and the automaton is deterministic, so the canonical lifts are in computable bijection over \(x\) with the selected automata that accept \(x\). This is an exact statement about the canonical lifts; the full arithmetic witness fibers can be larger.

\subsubsection{Geometric realizations with bounded coordinates}

For Gram completion prescribe a fixed integral reference triple \(e_1,e_2,e_3\) with Gram matrix the identity, including its diagonal. Any rank-at-most-three integral positive semidefinite Gram completion then has integral coordinates in that basis: the \(i\)-th coordinate is the matrix entry against \(e_i\). It suffices to specify dot-product constraints on integral triples. Fixed coordinates and fixed triples are imposed by their pairings against the reference basis.

Represent a scalar \(s\) by a vertex of type \(T_1(s)=(1,0,-s)\). Use a vertex of type \(T_2(s)=(0,1,-s)\) when the second coordinate is read instead of the first. Two copies of either type can be equated by making their dot products with one common vertex \((u,0,1)\) or \((0,u,1)\) zero. To equate the two types, use a vertex \((u,v,1)\) orthogonal to both copies and to the fixed vector \(e_1-e_2\). It forces \(u=v=s\). Each vertex of type \((u,v,1)\) thus reads its two scalars by two such zero dot products.

For an addition gate \(x+y=z\), impose orthogonality of \((x,y,1)\) and \((1,1,-z')\). To identify \(z'\) with the output, insert \((u,0,1)\) orthogonal to \((1,1,-z')\) and to \(T_1(z)\). For a product gate \(xy=z\), impose orthogonality of \((x,z,1)\) and \((y',-1,0)\). Insert \((1,v,1)\) orthogonal to \((y',-1,0)\) and to \(T_2(y)\), forcing \(y'=v=y\). Constants, including equality of adjacent output and input wires, follow from fixed coordinates and the copy constraints. Distinct gadget vertices are allowed even if their coordinates agree. The observed bit is read as the third coordinate of \(T_1(b)\) with sign reversed, or as the literal first coordinate of an added copy \((b,0,1)\) paired against \(e_1\). Thus the fixed periodic circuit and its finite marks give a Gram specification. All introduced coordinates are fixed integers or copies of wire values, up to sign. Bounded wire values therefore give bounded dot products over all vertex pairs. Conversely, bounded entries of a completion bound all wire coordinates via the fixed basis.

For the sphere realization, apply the cup-tensor block and port construction in the construction of Section~\ref{sec:cover} to the homogeneous quadratic version of the transition here. Use distinct input and output labels and anchor them by degree one, just as in that construction. An extension has registered degrees obeying each transition by injectivity of \(H^4\) after port excision. For a prescribed bounded trajectory the local sufficiency argument gives a map in every block with exact port sphere maps, so the maps glue. Thus boundedness of the registered degrees gives the same visible languages for marked relative homotopy classes, with no condition on other representatives of the homotopy class.

\subsubsection{A uniform complexity consequence}

Universality of the bounded-lift image of the fixed compiler is \(\Pi^1_1\)-complete in the program mark, even when the image is dense. For the upper bound, quantify universally over binary streams and then existentially over an integer bound. Acceptance by the resulting finite safety graph is arithmetic. For hardness take a primitive recursive tree \(T\) on finite sequences of natural numbers, using the usual complete well-foundedness index set. Encode a branch \(a\) in binary by \(0^{a(0)}1\,0^{a(1)}1\cdots\). The complement of the branch-code set is the union of the following effectively enumerated finite-state safety languages:

\begin{itemize}
\item the clopen cylinder of each word which has already completed a unary prefix outside \(T\);
\item for each \(N\), the safety language of words all zero after position \(N\).
\end{itemize}

Every stream with infinitely many ones decodes a unique branch candidate, and every stream with finitely many ones is covered by the second class. Hence this union is all Cantor space exactly when \(T\) is well founded. For density, apply the same test on the closed nowhere dense subspace whose even positions are all zero, putting the decoded bits on the odd positions. This transforms regular safety languages effectively into regular safety languages. The complement of the subspace is a computable union of clopen cylinders, which ensures density without changing the universality test. Apply the fixed program-mark compiler above to the resulting effective union.

\subsection{Binary observations of a scalar affine strip}

Consider the stationary strip
\[
 qv_{n+1}=pv_n+s+r b_n,\qquad v_n\in\mathbb Z,\quad b_n\in\{0,1\},\quad n\in\mathbb Z.
\]
Its entire literal binary observation language is effectively classified. It is empty, full, a finite set of periodic streams, or, up to time reversal, the product of a full future with \(\{0,1\}^*P\) on the past read backwards. Here \(P\) is a computable nonempty finite set of periodic one-sided words. The last language is dense, proper and effectively \(\Sigma^0_2\)-complete. The algorithm returns the finite cycles and exact state recovery in the nonunit cases.

For a primitive rational slope with nonunit numerator and denominator and nonconstant forcing, two distinct forcing digits always give periodic lifts. Three digits suffice for a computable Cantor family of uniquely lifted words with distinct and aperiodic positive tails. The same behavior with one literal bit and one scalar state per phase has minimum period two, when the reduced slope over the full period has nonunit numerator and denominator.

\subsubsection{Primitive reduction and residue stripping}

When both \(p,q\) are nonzero, let \(g=\gcd(p,q)>0\). Discard every digit \(b\) for which \(g\) does not divide \(s+r b\), then divide the equation by \(g\). If both survive, this divides \(s,r\) individually. If just one survives the input is constant. If neither survives the language is empty.

For a fixed digit or for \(r=0\), a nonunit coefficient in the primitive equation forces a constant state. Adjacent differences satisfy \(q\,\Delta v_{n+1}=p\,\Delta v_n\). Forward iteration gives \(|q|^k\mid\Delta v_n\) for every \(k\), and backward iteration gives \(|p|^k\mid\Delta v_n\). If either coefficient is a nonunit the difference vanishes. Test \((q-p)v=s+r b\). When both coefficients are units, choose any \(v_0\) and solve each way for all allowed input bits, constant or otherwise. When exactly one coefficient is zero, every state participates in only one equation and the allowed digits are those for which the nonzero coefficient divides \(s+r b\). When both coefficients are zero, the allowed digits solve \(s+r b=0\). These cases give the empty, singleton or full languages.

Suppose both bits survive, \(pqr\ne0\), and \(|q|>1\). If \(q\mid r\), all states of a full solution share the residue \(t\) determined by \(pt+s\equiv0\bmod |q|\). Substitute \(v_n=t+q w_n\) at every time. The equation becomes
\[
 q w_{n+1}=p w_n+\frac{(p-q)t+s}{q}+\frac rq b_n .
\]
This is an exact change of integral states and preserves the visible word. Repeat while \(q\) divides the new nonzero digit coefficient, whose absolute value decreases each time. At termination the two digits give distinct residues modulo \(q\). Each state then has at most one integral successor together with its digit. Reversing time exchanges \(p,q\) and negates \(s,r\), so the same normalization can force determinism in the reverse direction when \(|p|>1\).

\subsubsection{Two nonunit coefficients}

Orient time so \(|p|>|q|>1\) and normalize to make the forward direction deterministic. In the new coordinates set \(D=\max(|s|,|s+r|)\). A predecessor satisfies
\[
 |v_n|\le\alpha |v_{n+1}|+\beta,\quad
 \alpha=|q/p|<1,\quad\beta=D/|p|.
\]
Every full past eventually enters the integer interval \([-K,K]\) for \(K=\lceil D/(|p|-|q|)\rceil+1\), and stays there in the negative direction. This follows by iterating the bound \(\alpha^j|v_0|+\beta/(1-\alpha)\). Repeated states occur arbitrarily far in the negative tail. Determinism forward from each repeated state forces a cycle on its whole forward tail, with all digits determined. Any two such cycles agree once their tails overlap. Thus the whole solution is periodic.

Enumerate the cycles of the deterministic graph on the \(2K+1\) states. Every possible cycle lies in that box by the predecessor estimate applied repeatedly around the cycle, and every enumerated cycle gives a full solution. Include every phase and undo the affine normalization. The lift of a specified word is unique: the homogeneous difference of two lifts has \(q^j\) dividing each entry for every \(j\).

\subsubsection{One unit coefficient}

Orient time so \(q=\pm1\), and write \(v_{n+1}=A v_n+c(b_n)\) with \(A=p/q\) and \(|A|>1\). Every forward digit is allowed at every integer state. For \(r\ne0\) apply the residue normalization in reverse. In the normalized coordinates the forward denominator remains a unit, the reverse step is deterministic, and the contraction factor backwards is \(1/|A|\). Every infinite past therefore enters an explicit finite box and eventually follows a cycle of the reverse graph there. The finite reverse cycle list gives \(P\), including phases and their integer states. Any finite prefix in backwards read order can precede any member of \(P\), by starting from the appropriate cycle state and applying the bits in forward order. Every future is free. These two operations give all lifts. A past determines \(v_0\) uniquely because the difference of two candidate states is divisible by \(A^k\) for every \(k\). The constant-forcing case was covered in the primitive reduction.

If \(P\ne\varnothing\), the past language \(\{0,1\}^*P\) is countable, dense and proper. It is effectively \(F_\sigma\) by enumeration of its elements. To prove completeness, fix \(z\in P\) and a common multiple \(L\) of all periods. Flip its bit at \(j(L+1)\) iff the input \(x(j)\) is one. On an eventually-zero input the result is eventually \(z\). If there are infinitely many flips it cannot be eventually \(z\). It cannot eventually follow any other aligned periodic word in \(P\) either, since it agrees with \(z\) on arbitrarily late blocks of length \(L\) with no flips. This reduces the effective \(\Sigma^0_2\)-complete eventual-zero set. For this latter completeness fact, represent an effective \(F_\sigma\) set as an increasing union of effectively closed sets \(C_i\). At step \(j\) select the least index \(i\le j\) not excluded by the first \(j\) finite cylinder tests, with fallback \(j+1\). Emit one when the selected index changes. The selected index is nondecreasing and stabilizes exactly on membership in the union.

\subsubsection{Finite affine lattice marks}

With two nonunits, filter the finite cycle list. The zero or two-unit cases reduce to finite bit blocks and ordinary integer equations. In the one-unit case, enumerate bit blocks on a finite interval covering all marked coordinates, with left endpoint \(a\). In the normalized coordinates, each relevant hidden state is an affine integral function of the single state \(v_a\) on a fixed block. Convert marks back through the known affine normalization when passing to those functions. Integer Smith normal form then gives the allowed \(v_a\) as empty, a singleton, a residue class or all of \(\mathbb Z\).

For a singleton and nonzero digit coefficient, follow the deterministic reverse transitions until a failure or a repeated state. This terminates by the contraction box and returns an exact eventually periodic past when one exists. For a residue class modulo \(m\), read the finite past prefix backwards and compute both \(A^j\) and \(\sum_{i=0}^{j-1} A^i c(b_{a-1-i})\) modulo \(m\). A finite automaton can choose a tail entrance and a cycle state, check the resulting residue at time \(a\), and follow that periodic tail forever. For all states the check is unnecessary. This gives an explicit B\"{u}chi description, with the remaining future unrestricted once the finite bit block is fixed. When the forcing is constant, use the constant-state test and filter the marked coordinates directly.

\subsubsection{Sharpness with three digits or two phases}

Take \(2v_{n+1}=3v_n+d_n\) with \(d_n\in\{0,1,2\}\). Use the zero past up to \(v_0=0\), then use \(d_0=2\) to enter \(v_1=1\). At each positive even state choose either \(0\) or \(2\). At each positive odd state use \(1\). Positive states strictly increase. An all-odd tail would make the nonzero value \(v_n+1\) multiply by \(3/2\) at every step, which requires the initial \(v_n+1\) to be divisible by every power of \(2\). Thus there are infinitely many free choices. The resulting Cantor map and its inverse read finitely many symbols per requested position, since the even-visit digits are precisely \(0,2\) after the fixed start. If the positive digits were eventually periodic with period \(\ell\), the state differences \(v_{n+\ell}-v_n\) on that tail would obey the homogeneous recurrence. Divisibility by every power of \(2\) would contradict strict increase. The same homogeneous difference argument gives unique full lifting of these words.

For one bit per phase alternate
\[
 v_{2n+1}=v_{2n}+b_{2n},\qquad
 2v_{2n+2}=3v_{2n+1}+b_{2n+1}.
\]
The grouped slope is \(3/2\), and the four possible forcing values are \(3b_{2n}+b_{2n+1}\in\{0,1,3,4\}\). Use the zero past, exit via \(4\), choose \(0\) or \(4\) at positive even grouped states and \(1\) at positive odd grouped states. The same proofs show infinitely many choices, aperiodicity and unique full lifting. The grouped forcing value determines its pair of literal bits. Eventual periodicity of the literal bit stream would imply eventual periodicity of the grouped forcing stream. The stationary binary classification proves minimality of period two.

\subsubsection{Consequences}

The earlier affine-strip theorem gives a general effective \(F_\sigma\) bound. The present result resolves the full stationary scalar binary class, with exact cycle recovery and a sharp aperiodicity threshold. Rational-base numeration and fractional-multiplication traces study related division recurrences, including richer alphabets and different time domains. The arithmetic argument here uses residue stripping and the two-sided trajectory requirement. \cite{Src46} \cite{Src23}

\subsection{Synchronous observation of exact Lens fibers}

One fixed periodic integer-affine strip has the following property. For every effectively closed relation
\[
C\subseteq 2^{\mathbb N}\times\mathbb N^{\mathbb N}
\]
one integer mark selects a trajectory space \(X_C\) with a fixed-coordinate, fixed-phase readout \(\pi:X_C\to2^{\mathbb N}\). There is a computable homeomorphism \(H_C:C\to X_C\) commuting with projection to \(2^{\mathbb N}\). This is uniform in an index enumerating forbidden cylinders. Thus each fiber of \(\pi\) has exactly the computable topology of \(C_x\), relative to the observed stream \(x\).

At most two affine relations occur at each phase. All are single-valued partial affine maps except for one alternative at one phase, whose nonempty successor fibers are integer affine lines. At the marked phase every coordinate is fixed except the index of \(C\). A forced past can be added without changing any fiber. Every finite observed prefix has integral paths of arbitrarily large finite length, including prefixes without a full extension.

\subsubsection{A fixed-rate input and a variable-rate verifier}

Let \(e\) enumerate forbidden prefix pairs for \(C\). At hidden prefix length \(k\), simulate \(k\) steps of the enumeration, and reject if a forbidden pair seen in those steps consists of prefixes of the two current words of length \(k\). These bounded tests halt for every index. A genuine forbidden pair is detected once \(k\) exceeds its lengths and enumeration time. Passing every test is equivalent to membership in \(C\).

Store the finite program index as the base encoded contents of a delimited tape in the marked register. Its code is computable from \(e\). A fixed program executes one affine microinstruction per period. Independently every period chooses a bit \(b\in\{0,1\}\) and updates
\[
P'=2P+b,\qquad N'=N+1,\qquad (P,N)_{\mathrm{initial}}=(1,0).
\]
The integer \(P\) encodes the entire available binary prefix with a leading sentinel and \(N\) is its length. Read the bit register immediately after its assignment in every period.

To guess the next hidden digit, load an unrestricted integer clock \(c\), use ticks \(c=4c'+1\), and permit exit at \(c=0\). Each tick emits one unary symbol, and exit writes a delimiter. The unique code for exactly \(j\) ticks is \(C_j=(4^j-1)/3\). There is no infinite sequence of ticks, since \(3c+1\) would be divisible by every power of four and is nonzero for integral \(c\). Keep the emitted digits on a protected tape. Each emitted digit, even zero, uses at least one microinstruction, so at checkpoint \(k\), after the \(k\)-th delimiter, at least \(k\) visible bits are available.

At the checkpoint copy \(P,N\) to frozen work registers. The deterministic verifier decodes the first \(k\) entries of that finite snapshot and runs the bounded cylinder test on those entries and the \(k\) hidden digits. Subsequent input continues to arrive but is not used by that verification. Every microinstruction of the verifier, including cleanup, takes one tick of a new clock. Only acceptance at clock zero permits return to digit guessing. A rejecting calculation has no such continuation. Given the saved data, an accepting runtime \(j\) forces the same unique clock code \(C_j\), so no runtime choice survives.

Both uses of the clock go through one shared load instruction. Set a finite continuation tag before calling it and dispatch on the tag afterwards. All other elementary instructions are single-valued partial affine updates. For a tape, pushing symbol \(a\) is \(s'=Bs+a\) and popping a prescribed symbol is \(s=Bs'+a\), with disjoint residue domains. For a snapshot, copy \(P\) to a base-two work stack, pop its finite binary word using \(N\), and reverse it on scratch tape. Writing, copying and resetting registers are affine equations in fixed control states.

Allow the marked start to enter a separate terminal-free ticking loop through the shared load instruction. Every finite length has a clock that long and each visible bit remains independently available on this branch. The loop has no infinite continuation. For a forced past use a single feeder mode with a self-transition and one outgoing transition to the marked start. In feeder periods require the selected bit zero and reset \(P,N\) to their initial values. Carry the index code unchanged and fix the rest of the feeder state. No mode can return to the feeder or start, and observed bits begin in the first live period. If only one register is marked in the two-sided presentation, make it the positive index code in the start mode and zero in all other modes. The incoming feeder relation then fixes the rest of the initial state.

\subsubsection{Two alternatives and exactness}

Save the work state \(s\), the newly chosen bit and the input update in temporary registers. Set the selection flag and candidate work output to zero. Test each instruction template in its own phase. Skip copies registers unchanged. Execute requires flag zero, applies the template to \(s\), writes its output to the candidate and sets flag one. Retain \(s\) unchanged throughout. The last phase requires flag one, moves the candidate into the next work state and resets scratch data. The input assignment itself has two affine alternatives, \(b=0\) and \(b=1\). The work templates are disjoint as relations on pairs: use disjoint source tags, disjoint tape residues or distinct destination tags when there is a control choice. Each work transition determines its one successful test phase. The shared load is the sole non-single-valued test, and it frees just one integer register.

A full trajectory yields a visible stream and a hidden digit stream, because every guessing and verification phase terminates and a rejected test has no continuation. Its tests establish \((x,y)\in C\). Conversely simulate on \((x,y)\), loading the forced code for each digit and determining the accepting verifier runtime by a simulation on the frozen data before loading its clock. This specifies a unique trajectory. Computing a time coordinate requires finitely many queries to the two streams, and extracting a digit requires only a finite search for its delimiter on a full trajectory. This proves the asserted computable homeomorphism over the literal projection.

\subsubsection{The sharp comparison with finite branching}

From a fixed full start, all-single-valued alternatives give an effectively finite-branching trajectory tree. Integer linear algebra decides whether each partial affine map is defined and computes its output. The finite trajectories that match a given observation prefix over a prescribed number of periods can therefore be computed. K\"{o}nig's lemma says that a stream with surviving lifts at every finite depth has a full lift. The visible image is effectively closed. Conversely every effectively closed subset of \(2^{\mathbb N}\) occurs: run the same fixed-rate input buffer, omit hidden digits and clocks, and check progressively longer frozen prefixes against their bounded forbidden-cylinder enumerations. All checks terminate and the work program uses only single-valued affine updates. In general the visible image of a computable integer-affine strip is effective analytic, by projecting the effectively closed predicate that all successive states satisfy their constraints and that the prescribed bits match their observation coordinates. Thus one rank-one load gives the exact change from effectively closed images to arbitrary effective analytic images.

\subsubsection{One affine relation per phase gives Borel images}

This holds with an arbitrary finite-dimensional integer lattice at each phase and an affine marking. A nonempty solution space is a translate of a closed subgroup \(G\) of the product of discrete state lattices, since subtracting one solution converts every condition into its homogeneous difference. For a coordinatewise affine readout into a product of integer lattices, subtract the same solution's readout to obtain a continuous homomorphism \(G\to\mathbb Z^{\mathbb N}\), or to a finite product thereof. Its kernel is closed. The quotient by the kernel is Polish and maps continuously and injectively into the target. Lusin--Souslin gives a Borel image. Additional restriction of the visible stream to the closed binary alphabet preserves Borelness. If the readout of the entire affine path space is already binary-valued, every nonempty image has size one: a subgroup coset containing two values in some integer coordinate would contain arbitrary integer multiples of their difference in that coordinate. The rank-one-load construction with two alternatives gives a non-Borel binary image, so two alternatives are sharp for this phenomenon even if arbitrary successor ranks are permitted. \cite{Src52}

\subsubsection{A non-Borel unique-lift locus with a computable section}

Encode subsets of the finite natural sequences by binary streams and let \(C\) consist of the pairs \((x,y)\) for which every finite prefix of \(y\) is marked present by \(x\). This relation is effectively closed, and its projection is complete analytic under computable continuous reductions. Indeed represent any effectively closed relation over a Cantor parameter by a computable tree of pairs. For each argument \(x\), output the code of the tree whose nodes are the compatible hidden finite prefixes. The decision for each output bit uses a finite prefix of \(x\). Thus a Borel decision for the image on tree codes would imply that ill-foundedness is Borel.

Replace \(C_x\) by the clopen disjoint union of a point with \(C_x\times 2^{\mathbb N}\). The point is represented by the all-zero hidden stream. A tag of one followed by coordinatewise pairs of a hidden witness and an auxiliary binary stream represents the second part. This is again effectively closed. Each fiber has one or continuum many members, and the unique-lift and countable-lift loci both equal the complement of the original analytic image. One fixed strip and one fixed mark therefore have a \(\Pi^1_1\)-complete unique-lift locus under computable continuous reductions and a computable canonical lift for every observed stream.

For any computable strip of this kind, the locus of countable fibers is coanalytic. In a computable tree presentation of the fiber at \(x\), uncountability is witnessed by a family of finite nodes indexed by finite binary strings. Each pair of children must be incompatible proper extensions of their parent, and every chosen node must be in the tree. The witness conditions are arithmetic in \(x\). Taking the union along each binary branch gives a Cantor family of different full paths. Conversely an uncountable closed fiber contains a nonempty perfect set, from which such a family is obtained by nested binary splitting. The \(\Pi^1_1\) example therefore attains the general upper bound. Finkel discusses the same coanalytic upper bound for countable sections of Borel accepting-run relations and proves global ambiguity consequences in his Theorems 4.2 and 4.4. The construction here locates a complete countable-lift locus on a single surjective fixed affine observation with a computable section. \cite{Src16}

\subsubsection{Full visibility is \(\Pi^1_2\)-complete even under density}

Full visibility is \(\forall x\in2^{\mathbb N}\,\exists y\in\mathbb N^{\mathbb N}\,(x,y)\in C_e\), hence lightface \(\Pi^1_2\) as an integer-index question. For hardness let \(B\subseteq\mathbb N\) be any lightface \(\Pi^1_2\) set. Its effective normal form uses a uniformly effectively closed relation \(F_e\subseteq\mathbb N^{\mathbb N}\times\mathbb N^{\mathbb N}\) with
\[
e\in B\iff\forall a\ \exists w\ (a,w)\in F_e .
\]
For this form, put the arithmetic matrix after the two real quantifiers in number-prenex form. Skolemize its existential number quantifiers by functions included in the existential real. Include finite computation witnesses for the resulting decidable checks. The remaining universal number tests then give an effectively closed relation.

Encode \(a\) as \(0^{a(0)}1\,0^{a(1)}1\cdots\). Its graph with \(a\) carried in the witness is effectively closed: every block agrees with a finite coordinate test. Every binary stream with infinitely many ones decodes to exactly one \(a\). Accept all streams with finitely many ones by a separate witness branch specifying a cutoff beyond which every bit is zero. This condition with cutoff carried in a discrete coordinate is effectively closed. The resulting binary image is full exactly when \(e\in B\).

For the density promise, run this test only in the closed nowhere dense space of streams with all even bits zero, using their odd bits as the tested stream. Add every stream outside it by allowing a witness carrying an even index at which the bit equals one. A finite-tag union of these witness relations remains effectively closed. Every finite observable prefix now extends to a full trajectory for every \(e\), because the image contains the open dense complement. Full visibility still holds exactly when \(e\in B\). This proves \(\Pi^1_2\)-completeness under computable many-one reductions with a fixed strip and a single variable integer mark. Universality for real-time B\"{u}chi one-counter automata was previously shown in Finkel's Theorem 3.9 to be \(\Pi^1_2\)-complete. Here the observable is a repeated coordinate of an affine local constraint system, with entire fibers preserved. \cite{Src7} \cite{Src16}

\subsection{Recurrent cube sections with a separate program coordinate}

There exist a finite dimension \(d\), one rational piecewise-affine bi-Lipschitz homeomorphism \(F\) of the cube, and a fixed rational open slab \(O\) with the following property. There are marked initial sections
\[
M_e=\{a_e\}\times K\times K\times\{a_*\}
\]
after reordering coordinates. Here \(K\) is an affinely scaled ternary Cantor set in the interior, \(a_*\) is fixed, and the rational coordinate \(a_e\) is computable from the integer index \(e\). For every effectively closed \(C\subseteq2^{\mathbb N}\times\mathbb N^{\mathbb N}\), one \(e\) gives a computable homeomorphism from \(C\) onto
\[
\{u\in M_e:F^n(u)\in O\text{ for infinitely many }n\ge0\}.
\]
The homeomorphism commutes with projection to the first free \(K\) coordinate, identified with the observed binary stream. It also gives exact full-orbit spaces, since an initial point determines its entire orbit and is recovered at time zero.

There is a second version with one fixed \(C^\infty\) Lebesgue-preserving diffeomorphism, identity near the boundary, with one more ambient coordinate fixed on the marked sections. The symbolic action is the same. In either version the visible projections are exactly the effective analytic Cantor sets. Deciding full visible recurrence in a parameter \(e\) is lightface \(\Pi^1_2\)-complete, even for the subfamily whose visible images contain an open dense set.

\subsubsection{A finite reversible prefix table}

Start with a fixed deterministic interpreter. Its input consists of a finite index \(e\) and two read-only binary streams \(x,c\). Interpret the second stream in the delimiter code
\[
c=0^{y(0)}1\,0^{y(1)}1\,0^{y(2)}1\cdots .
\]
At iteration \(k\), read enough to get the first \(k\) visible bits and first \(k\) complete unary blocks, and test the first \(k\) steps of the forbidden-cylinder enumeration with index \(e\). A test rejects when it finds an enumerated forbidden pair of prefixes of the read words. Perform the test with a standard deterministic tape routine on finite data. If a test rejects, enter a reject mode which loops without signalling. A missing delimiter keeps the interpreter scanning without signalling. Each successful test emits a single checkpoint control state and then begins the next iteration. Consequently infinitely many checkpoint visits occur exactly when \(c\) encodes an entire \(y\) and \((x,y)\) belongs to the closed relation indexed by \(e\).

Use two one-sided Cantor stacks for each tape, splitting it at the current head. A symbol read or written at the head, a head move, and a change of finite control are all cylinder prefix substitutions on finitely many binary stacks. A finite tape alphabet may be enlarged to power-of-two size and coded by fixed-length bit blocks. A fresh one-sided history stack is initially blank. At every microstep push the identifier of the full instruction branch, including the finite symbols read, onto that history stack. This makes each branch a product prefix homeomorphism from its source cylinder rectangle to a target cylinder rectangle. Each applied coordinate operation deletes and prepends finite prefixes without moving the tail between axes. Two different branches have disjoint ranges because their fresh history identifiers differ. Their source rectangles are disjoint by deterministic control and by the tested symbols. A state that has declared rejection can keep logging the reject-loop branch indefinitely. Its future remains in the reject control state.

Reserve one unused control cylinder, neither a source nor a range of these branches. The complement of the finite source partition and that of the finite range partition are nonempty clopen sets. Partition each into finitely many cylinder rectangles and increase the smaller count by binary subdivisions of a rectangle until the counts agree. Pair them arbitrarily by product prefix substitutions. This finishes a single bijective prefix table on the compact Cantor product, hence a homeomorphism and an element of the finite-dimensional Brin--Thompson prefix-replacement model.

The initial sections fix the control, blank work data, blank history, and all past-side stacks. Only the two input stacks holding \(x,c\) vary. The program index uses one separate stack, initially holding a delimited finite code and a zero tail. This fixes a single rational Cantor coordinate \(a_e\). Forward iterates of these sections remain in the stipulated interpreter branches, so the arbitrary complement completion cannot contribute extra recurrent points. On the recurrent locus the unary decoder is a computable inverse of the witness encoding, using only finitely many bits to find any finite sequence of delimiters. This proves the over-base homeomorphism in the symbolic model.

\subsubsection{Extension to the whole cube}

Use the ternary coding in each axis, with rational affine scales and translations into the interior. A cylinder rectangle then has a rational bounding box. Distinct rectangles in a prefix partition have disjoint boxes separated by positive gaps. Each symbolic branch is the restriction of the unique positive diagonal affine map between its source and target boxes.

To realize finitely many such affine box maps at once, first consider one axis. An increasing rational piecewise-affine homeomorphism \(g\) of the line can send a chosen interval \(I\) affinely onto \(I'\) while being the identity outside a larger interval \(I_0\). In the remaining coordinates choose a nonnegative rational piecewise-affine function \(\rho\), supported in a slightly larger box than the projections to be moved, with value at least \(\sup|g-\mathrm{id}|\) on those projections. The map in the changing coordinate can be written
\[
s\longmapsto \operatorname{median}\bigl(s-\rho(z),\,g(s),\,s+\rho(z)\bigr),
\]
where \(z\) denotes the remaining coordinates, left fixed. This agrees with \(g\) on the box and is the identity outside the prescribed support. For fixed \(z\) it is strictly increasing and onto: each of the three functions is strictly increasing and equal to a bounded perturbation of \(s\), and the median is monotone in each argument. It is a rational piecewise-affine homeomorphism, with a finite rational affine inverse obtained on its pieces.

Shrink the source boxes about their centers to a common small cube, move them one at a time along rational axis-parallel polygonal paths to distinct parking centers, then move them to the target centers and expand them. The finite center paths can be chosen to avoid the other stationary centers in dimension at least two. Plan all paths before choosing the common small side length; positive clearance along these finitely many compact paths ensures that the motion supports miss every box then stationary. Shrinking and expansion use supports near the disjoint source and target boxes respectively. Each step uses the preceding coordinate construction, and its restriction on the moving box is affine with positive diagonal part. This gives the specified affine map on every original box. Everything is the identity near the boundary. A finite piecewise-affine homeomorphism of the cube with affine inverse pieces is bi-Lipschitz.

The checkpoint is one control prefix. Its Cantor interval is separated by gaps from every other control prefix; a fixed rational open slab around that interval meets the invariant Cantor product precisely at the checkpoint cylinder. This proves that the symbolic checkpoint condition is literally infinite visits to the same open subset of the Euclidean cube.

\subsubsection{A smooth conservative version}

Enlarge the dimension by one and put the Cantor carrier in the hyperplane with new coordinate \(1/2\). On each source box of the prefix table, prescribe additionally the affine map in the new coordinate that fixes \(1/2\) and scales by the reciprocal of the positive determinant of that branch. Then the affine map on the enlarged box has determinant one. Choose each auxiliary source interval short enough that its corresponding target interval remains inside the cube. The source and target boxes are separately disjoint, since disjointness already holds in the symbolic coordinates.

The same finite shrink, move and expand operation has a smooth version which is affine on neighborhoods of these boxes. For a one-coordinate change, interpolate the interval endpoints linearly between source and target. The unique affine scalar velocity of those moving endpoints gives a time-dependent affine vector field in that coordinate. Multiply it by a smooth bump which is one on the full swept box in space-time and vanishes outside its allowed support. For every initial point of the moving box the prescribed affine motion solves this ODE, hence equals the supported flow by uniqueness. The supports again avoid all stationary boxes. Composing these diffeomorphisms gives a smooth \(F_0\) equal to the specified determinant-one affine map on a neighborhood of each original source box, and identity near the cube boundary.

Let \(\Omega\) be the cube interior with the disjoint closed source boxes removed. It is bounded, open and connected. Let \(f=\det DF_0\). The function is smooth and strictly positive, equal to one on a neighborhood of the source boxes and outside a compact subset of the cube interior. Since \(F_0\) maps the cube onto itself, total volume is preserved in the integral, and subtracting the source boxes where \(f=1\) gives \(\int_\Omega f=\operatorname{vol}(\Omega)\). Choose a connected relatively compact smooth subdomain of the complement containing the support of the density difference. Its integral of the difference is zero. The supported Jacobian theorem gives a correction on this subdomain, extended by the identity to the cube. Then \(F_0\circ\Psi^{-1}\) is volume-preserving by the chain rule and leaves the constructed affine restrictions unchanged. The extra coordinate remains fixed on the invariant Cantor carrier. \cite{Teix}

\subsection{Effective recurrence on literal real cubes}

Fix positive integers \(a,b\). There exist a dimension \(d\), a smooth Lebesgue-preserving diffeomorphism \(F:[0,1]^d\to[0,1]^d\) equal to the identity near the boundary, and one rational open slab \(O\) with this property. The initial mark \(m_e(x,y)\), for \(x\in[0,1]^a\) and \(y\in[0,1]^b\), has \(x,y\) as separate blocks of literal real coordinates up to fixed affine scalings. One rational coordinate varies with the finite program index \(e\), and all other coordinates are fixed. The recurrent relations
\[
 \{(x,y):F^k(m_e(x,y))\in O\text{ for infinitely many }k\}
\]
are exactly the effective \(G_\delta\) subsets of \([0,1]^a\times[0,1]^b\), uniformly by program. All real input coordinates are invariant along the marked trajectories. The precise recurrent start section is affinely identified with the prescribed relation, and the complete orbit is recovered from the start. In particular an entire connected compact real witness fiber can occur with its own Euclidean topology and its Lebesgue measure.

\subsubsection{A finite-hit enumeration of each open test}

Write the prescribed relation as \(\bigcap_i U_i\) using uniformly effective opens. Replace these by the nested opens \(V_n=\bigcap_{i\le n}U_i\), enumerating rational open boxes in the ambient real coordinate space whose intersections with the marked cube form \(V_n\). The marked cube is allowed some rational ambient padding. We use an exhaustion in the padded region, so points on the boundary of the marked cube can still be in ordinary ambient open boxes.

For each \(n,m\), take the boxes enumerated in the first \(m\) computational steps for \(V_n\), shrink their endpoints inwards by \(2^{-m}\), discard degenerate boxes, and let \(K_{n,m}\) be the finite union of the resulting closed boxes. Let \(A_{n,m}\) be the union of the interiors of those individual boxes. These definitions give \(K_{n,m}\subseteq A_{n,m+1}\) and \(\bigcup_m A_{n,m}=V_n\) when restricted to the marked cube. With negative indices interpreted as empty, set
\[
 E_{n,m}=A_{n,m}\setminus K_{n,m-2}.
\]
Each \(E_{n,m}\) is given by a computable finite family of rational open boxes. In fact the complement of a closed axis-aligned box is the union of its coordinate exterior half spaces, and distributing the finite intersections produces the required boxes. All boxes may be intersected with the fixed open padded region.

For any point in \(V_n\), the first \(m\) with membership in \(A_{n,m}\) gives membership in \(E_{n,m}\), since \(K_{n,m-2}\subseteq A_{n,m-1}\). The point only lies in finitely many \(E_{n,m}\), since it eventually stays in \(K_{n,m-2}\). For any point outside \(V_n\), there are no such memberships. Dovetail all pairs \((n,m)\), each once, and announce the finitely many boxes for that pair one at a time. If a point belongs to every \(V_n\), it belongs to infinitely many of the announced tests. If it fails some \(V_N\), there are no hits for \(n\ge N\) and only finitely many hits for each remaining \(n\), so the point has finitely many hits in total. This finite-hit property is needed because an ordinary open enumeration could keep testing an already passed open condition indefinitely.

\subsubsection{Fixed scheduler and literal geometric tests}

A fixed deterministic tape machine with program index \(e\) runs the schedule. Whenever it announces a box it first writes a self-delimiting finite binary code for its rational endpoints as a prefix of a designated one-sided stack, then visits a checkpoint control state for exactly one microstep. The schedule runs on the discrete tapes alone. It never reads, changes, or encodes \(x,y\). The program stack starts with one finite index and a fixed zero continuation, so its initial ternary Cantor coordinate is rational. All other symbolic initial coordinates are fixed.

Split every tape at its head into two Cantor stacks and log every transition identifier on an extra history stack. As in the recurrent cube construction, this makes a finite table of reversible product-prefix changes with disjoint source and range rectangles. Extend it to a bijection by subdividing and pairing the two complementary clopen regions. Use ternary Cantor coordinates for its branches. Each finite descriptor prefix is then an isolated clopen subset of the descriptor Cantor coordinate, realized by an explicit rational open interval around its ternary bounding interval. There is also a rational open interval isolating the checkpoint on the control coordinate. Consequently a single open ambient set \(G\) can deliver every test. Its defining union is over the finite codes for all rational boxes. The term for box \(B\) requires the checkpoint interval, the interval for the code of \(B\), and that the literal real coordinate block belong to \(B\). Self-delimiting codes are prefix free, so on a checkpoint the test is exactly membership in the announced box. The set \(G\) is fixed independently of \(e\), and can be confined to a fixed padded interior region containing the relevant carrier.

For the ambient scheduler, enlarge the symbolic source and target boxes by the same spectator box in the real coordinates and two new gate coordinates \(q,r\). Require the branch maps to be the identity on that spectator box. As before, one extra symbolic-correction coordinate at \(1/2\), scaled by the reciprocal branch determinant, makes each prescribed full box map determinant one. The smooth shrink, translate and expand construction extends these finitely many box maps to a preliminary diffeomorphism equal to the identity near the boundary. Its determinant equals one near all source boxes. The compact-support prescribed-Jacobian correction on their connected complement makes it globally volume preserving. Thus the resulting fixed map \(T\) acts as the symbolic schedule on the Cantor carrier and fixes the full spectator block there, including \(q,r\) on a fixed neighborhood of \((1/2,1/2)\). Use the higher-dimensional box extension and supported Jacobian correction just proved.

\subsubsection{Convert every test to the same rational slab}

Write \(u\) for all coordinates except \(q,r\). Choose a fixed nonnegative smooth \(g(u)\) supported in the cube interior, positive exactly on \(G\), with arbitrarily small supremum. For example, enumerate rational boxes with closures in \(G\), choose smooth bumps positive on them, and sum the bumps with coefficients small enough that their derivatives of order at most \(j\) are bounded by \(2^{-j}\) at the \(j\)-th summand. This gives convergence in all derivative orders. The set \(G\) is confined to a padded interior region, so \(g\) is compactly supported there. The starting control differs from the checkpoint, so \(g\) vanishes at the starting section.

Let \(\rho(q,r)\) be a smooth interior bump equal to one near \((1/2,1/2)\). In the two gate coordinates use the compactly supported smooth vector field
\[
 \dot q=\partial_r L,\qquad \dot r=-\partial_q L,\qquad
 L(u,q,r)=g(u)(r-1/2)\rho(q,r),\qquad \dot u=0 .
\]
The divergence is zero because the mixed gate derivatives commute, and the field vanishes near the cube boundary. Its time-one map \(H\) is therefore a volume-preserving diffeomorphism equal to the identity near the boundary. Choose the supremum of \(g\) small enough that the path from \(q=1/2\) to \(q=1/2+g(u)\), at \(r=1/2\), lies in \(\rho=1\). On that path the vector field is exactly \((\dot q,\dot r)=(g(u),0)\). Consequently
\[
 H(u,1/2,1/2)=(u,1/2+g(u),1/2).
\]
Set \(F=HTH^{-1}\) and choose the one fixed rational open slab \(O=\{q>1/2\}\). The starting section is fixed by \(H\). Every iterate of the \(F\)-orbit is the \(H\)-image of the corresponding scheduler iterate at gates \((1/2,1/2)\). It belongs to \(O\) exactly when \(g(u)>0\), hence exactly when the current announced box contains the point. The finite-hit argument proves precisely the desired recurrent relation. Both \(T\) and \(H\) fix the real coordinate block on the relevant orbits. Conversely, for any \(e\), the time-\(k\) return condition is either empty or a fixed rational open box in the real parameters, found from the first \(k\) discrete scheduler steps. Infinite return is uniformly effective \(G_\delta\).

\subsubsection{Scope and applications}

The relative interior and effective enumeration of rational boxes handle dyadic endpoints and all other boundary points of the marked cube. Every effective closed relation on the real cubes is one special case. For a single real witness, a weak-upper-cut function \(f\) as in the preceding conditional theorem can be realized by the literal interval fiber \([0,f(x)]\); its conditional return probability under ordinary normalized real Lebesgue measure is exactly \(f(x)\). The proof here does not transform that interval into a symbolic code or add another witness coordinate. Higher-dimensional domains admit arbitrary prescribed effective \(G_\delta\) witness topology.

\section{Low-rank pencils, exterior quotients and localization}\label{sec:pencils}

\subsection{Integral bilinear pencils of generic rank at most two}

\textbf{Theorem.} Let \(B:\mathbb Z^m\times\mathbb Z^n\to\mathbb Z^p\) be an integral bilinear map. Suppose that the matrix of \(B(x,-)\) has rank at most two over \(\mathbb Q(x)\), or that the matrix of \(B(-,y)\) has rank at most two over \(\mathbb Q(y)\). There is a uniform algorithm deciding whether \(B(x,y)=b\) has an integral solution when each input lies in a specified coset of a full-index integral lattice. Here \(m,n,p\) are unrestricted. In particular the restriction is on the pencil rank, so the input spaces and the subgroup spanned by its output vectors can all have unbounded dimension.

The rank condition and the hypothesis on the cosets are effective. The proof uses the two-output congruence theorem of Section~\ref{sec:alg} for its two-output branch. The two-dimensional input branch without congruences appears in \cite[Theorem~3.14(2) and Proposition~3.18(2)]{Ganz}; the congruence refinement below incorporates the input cosets. The new result applies the bounded-rank pencil classification, with a direct proof below, and handles congruences and zero targets in all branches. \cite{Ganz} \cite{Src17}

\subsubsection{Rational classification of the pencil}

It suffices to work with the contraction in the first variable. A linear space of matrices of upper rank one has either a common image line or a common kernel hyperplane. To see this, compare each rank-one matrix with one fixed nonzero matrix. Their sum could have rank two if they shared neither line. A matrix sharing only the image line and one sharing only the row line would likewise have a rank-two sum.

For upper rank exactly two, choose a rank-two matrix in the space and put it in the form \(E=\operatorname{diag}(I_2,0)\) by independent rational row and column operations. Write a general matrix as \(\left(\begin{smallmatrix} A&C\\ B&D\end{smallmatrix}\right)\). Since \(M+tE\) has rank two over the rational function field in the parameters and \(t\), its lower Schur complement is zero. The leading terms at \(t=\infty\) give \(D=0\), \(BC=0\) and \(BAC=0\). These are polynomial identities in the parameters. If \(B=0\) or \(C=0\), there are only two essential output coordinates or only two essential right-input coordinates, respectively.

Otherwise \(B\) and \(C\) both have generic rank one since \(BC=0\) and the intermediate dimension is two. Their specializations also have rank at most one. If the generic kernel of \(B\), or the generic image of \(C\), is a fixed line, then both are that same fixed line since one is contained in the other. Choose that line as the first intermediary coordinate line. Then \(B=(0,B_2)\), \(C=(C_1,0)^{\mathsf T}\), and \(BAC=0\) forces \(A_{21}=0\). Every entry off the first row and second column vanishes. This is the mixed compression form.

In the remaining case \(B\) has a fixed image line and \(C\) a fixed row line by the rank-one observation. The nontrivial matrix reduces to a \(3\)-by-\(3\) block, with \(B=(u,v)\) for independent linear forms \(u,v\). The identity \(BC=0\) forces the entries of \(C\) to be a nonzero constant multiple of \((v,-u)^{\mathsf T}\), by coprimality of the linear polynomials \(u,v\). Rescale that column. The identity \(BAC=0\) is then
\[
uv(A_{11}-A_{22})+v^2 A_{21}-u^2 A_{12}=0.
\]
First set \(u=0\), then \(v=0\). This gives \(A_{21}=\alpha u\) and \(A_{12}=\beta v\) for rational constants \(\alpha,\beta\), and \(A_{11}-A_{22}=\beta u-\alpha v\). Subtracting \(\beta\) times the third row from the first and \(\alpha\) times the third row from the second makes \(A\) a scalar matrix. Left multiplication of its top two rows by \(\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)\) makes the entire nontrivial block skew-symmetric. Thus the final case, after rational changes of coordinates, is a three-coordinate cross product of two rational linear images of the inputs.

All the choices just made are effective rational linear algebra with the coefficient matrices. Equivalently the rank check is an identity test on minors followed by rational enumeration for the verified block form.

\subsubsection{Compression and cross-product cases}

A linear quotient removes a common kernel, and a restriction to the span of the outputs removes a common image. Use saturated integral lattices in these rational spaces, and express the projected input coset relative to its computable image lattice. An image of a full-index coset has full index in the image lattice. Replacing a coset by its finitely many coordinatewise residues modulo a common integer preserves the decision problem. The two-output compression therefore invokes the two-output congruence theorem. The two-dimensional right-input compression invokes the binary algorithm proved below. Rank zero or one also lands in those pure compression cases.

In mixed compression there is a rational input linear functional \(s\) and a rational output line \(U\) such that projection to the quotient output gives \(s(y)A(x)=\bar b\). After clearing denominators take \(s,A,\bar b\) integral. If \(\bar b\ne0\), the nonzero \(s(y)\) is a signed divisor of its coordinate gcd. Fix each value and solve the resulting linear constraints on \(x\) and \(y\) in the given affine lattices. If \(\bar b=0\), split into the cases \(s(y)=0\) or \(A(x)=0\). In each branch the remaining equation along \(U\) is one scalar quadratic equation on an effective affine integral lattice. This has a decision algorithm. \cite{Src13}

In the cross-product case write the equation, after clearing denominators, as \(u(x)\times v(y)=c\) in \(\mathbb Z^3\). If \(c\ne0\), constrain both \(u(x)\) and \(v(y)\) to the kernel of the dot product against \(c\). Their cross product is then on the line of \(c\), and any nonzero coordinate of \(c\) gives one scalar equation sufficient for the equality. Again use one quadratic on an affine lattice. If \(c=0\), first try either vector zero by linear algebra. Otherwise both must lie in the intersection of the rational spans of the two image lattices. Intersect the affine image lattices with this rational subspace. Empty intersections or dimension zero cannot contribute nonzero vectors. In a basis of its saturated integer lattice a proportional pair takes the form \(r z,s z\) with \(z\) primitive and \(r,s\) nonzero integers. The two input membership conditions depend only on the residues of \(z,r,s\) modulo a fixed integer. Nonzero representatives of scalar residues always exist. In dimension one test the primitive representatives \(\pm 1\). In dimension at least two a residue class of vectors contains a primitive vector exactly when it is nonzero after reduction at every prime dividing the modulus. Choose a nonzero first coordinate and use CRT to choose the second avoiding its prime factors outside the modulus. Thus finite residue enumeration decides this last case.

\subsubsection{Binary input with congruences and arbitrary output}

We give the extension because fixed cosets must survive the preceding classification. Let \(y\) be the binary argument, \(L(y)x=B(x,y)\), and impose \(x\equiv a,\ y\equiv c\pmod M\). Write \(y=dv\) for \(d>0\) and primitive \(v\in\mathbb Z^2\), with \(y=0\) tested separately. Set \(\rho\) equal to the generic rank of \(L(v)\). The possible rank-exceptional primitive directions are finite because the rational projective zeros of one nonzero homogeneous \(\rho\)-minor are finite. They can be found by rational factorization and checked by Smith form. Generic rank zero is immediate.

\subsubsection{Nonzero target}

Enumerate the positive divisors \(d\) of the target content, divide the target by \(d\), calling the result \(b\), and add \(dv\equiv c\pmod M\). Choose a generic \(\rho\)-minor. We may test all its primitive zero directions separately, whether exceptional in rank or not. If an augmented \((\rho+1)\)-minor of \([L(v),b]\) is a nonzero polynomial, its finite rational projective zero directions contain every solution of generic rank. The result in that case is a finite test. Otherwise the augmented pencil has generic rank \(\rho\), with consistency over \(\mathbb Q\) throughout the generic-rank part.

Let \(G\) be the primitive polynomial gcd of the maximal coefficient minors, and \(H\) the primitive polynomial gcd of the maximal augmented minors involving the target column. The second family is nonzero because \(b\ne0\) and the generic column space contains \(b\). Write \(D=\gcd(G,H)\), \(F=G/D\) and \(J=H/D\), with primitive integral polynomial factors. Zero directions of \(G,H\) can be tested separately. On the remaining directions, the two determinantal gcds have the form \(|G(v)|\alpha(v)\) and \(|H(v)|\beta(v)\).

Here \(\alpha(v)\) and \(\beta(v)\) each divide an effective positive constant and are periodic on primitive vectors. Indeed for any list of homogeneous binary forms of common degree and constant polynomial gcd, dehomogenize on each of the two charts and apply polynomial B\'{e}zout on each chart. Homogenize after clearing denominators to obtain powers of the two coordinates multiplied by nonzero integer constants in the ideal generated by the forms. At a primitive vector, at least one coordinate is a unit at any prime. The integer gcd of the evaluations divides the product of the two constants and is determined by residues modulo that product. The same reasoning for the coprime forms \(F,J\) bounds \(\gcd(F(v),J(v))\). B\'{e}zout and homogenization apply even when those two forms have different degrees by homogenizing each identity to a large enough common degree.

Unrestricted integer membership first requires \(|G(v)|\alpha(v)\mid |H(v)|\beta(v)\) by Smith form in rank \(\rho\). In particular \(|F(v)|\) divides the product of the bound on \(\beta\) and the bound on \(\gcd(F(v),J(v))\). Enumerate the resulting signed nonzero values \(f=F(v)\). Restoring the coset on \(x\) means testing membership of \(b-L(v)a\) in the integral image of \(ML(v)\). The augmented rank condition still holds. For each maximal mixed minor of \([L(v),b-L(v)a]\), its polynomial \(R_i(v)\) is divisible by \(D(v)\): expansion of the target column expresses it as one original augmented minor minus an integral combination of maximal coefficient minors. The exact Smith tests, after canceling \(D(v)\) and the common power \(M^{\rho-1}\) from the augmented minors, are
\[
M |f|\alpha(v)\mid (R_i/D)(v)\quad\text{for every }i.
\]
These are finite congruence conditions once the residue class of \(v\) fixes \(\alpha(v)\). The exceptional directions in the argument can all be computed in advance and excluded here.

We are left with \(F(v)=f\ne0\) in prescribed residues and outside finitely many rational directions, with \(v\) primitive. If \(F\) is constant, CRT gives a primitive vector in a given class by the coprime construction above, and varying the second coordinate in that construction avoids the finitely many forbidden lines after fixing the first nonzero. If \(F\) has positive degree, enforce primitivity by the primes dividing \(f\). Factor \(F\) and enumerate the signed values of its irreducible factors, which divide \(f\) after removing constant content. With a factor of degree at least three, use the effective Thue algorithm on its nonzero value and test its finite list of solutions. With only one distinct factor of degree at most two, use the single quadratic algorithm after imposing the residue class. Its finite-versus-infinite decision and enumeration for finite sets suffice, since a nonzero homogeneous level has only finitely many points on each forbidden line. With two distinct factors of degree at most two, their fixed nonzero level curves have finite intersection and one can compute it by elimination. Indeed a common nonconstant divisor of their level polynomials would have top homogeneous part dividing both distinct irreducible homogeneous factors. This completes the nonzero case. \cite{Src1} \cite{Src13}

\subsubsection{Zero target}

With \(M=1\) the zero pair works. For other \(M\), test \(y=0\) when permitted, and enumerate \(d\) modulo \(M\) for the branch \(y=dv\). Any residue has a positive representative, and the equation \(L(v)x=0\) is independent of that representative. At each finite exceptional primitive direction test the equation on the input coset by Smith form. On the generic-rank branch, for each prime \(\ell\mid M\) decide the p-adic condition
\[
\operatorname{rank} L(v)=\rho,\quad L(v)x=0,\quad x\equiv a,\ dv\equiv c\pmod M,
\quad v\text{ has a unit coordinate}.
\]
The domain of both vectors is \(\mathbb Z_\ell\). These are p-adic first-order decisions. At a witness, keep the nonpivot coordinates of \(x\) fixed and solve for its pivot coordinates using a nonzero \(\rho\)-minor. The solution varies continuously with \(v\) and has the desired residue on some open neighborhood of the original \(v\). Rank \(\rho\) is the generic maximum, so extra rows are consistent. The pivot and primitive condition persist on a smaller neighborhood. Choose one integral primitive \(v\) in all the neighborhoods by the coprime CRT. With this \(v\) fixed, all primes dividing \(M\) admit the specified \(x\). Every other prime admits zero, since the residue condition is then vacuous. Smith form on the linear system in \(x'= (x-a)/M\) gives a single integral solution. Conversely an integral solution supplies every local witness. This completes the binary algorithm and the theorem. \cite{Src15}

\subsection{Decidability for every four-dimensional exterior-product quotient}

\textbf{Theorem.} Let \(\pi:\bigwedge^2\mathbb Z^4\to\mathbb Z^p\) be an arbitrary integral linear map, and let \(L_1,L_2\) be specified cosets of full-rank sublattices in \(\mathbb Z^4\). There is a uniform algorithm that decides whether
\[
\pi(u\wedge v)=b,\qquad u\in L_1,\quad v\in L_2.
\]
All targets, inclusive of zero, are allowed. This applies to rational changes of coordinates and rational linear preprocessing that sends each input lattice onto a lattice of rank four, by clearing denominators first. It covers pencils of generic rank three with more than two essential output or input coordinates, such as the full exterior map and its five-coordinate projection. In the bounded-rank terminology it handles the four-dimensional alternating contraction orientation, with arbitrary linear output quotients. \cite{Src17}

Write \(E=\mathbb Z^4\). Choose a common positive integer \(M\) for the two input cosets by Smith form. Enumerate their permitted ambient residue pairs modulo \(M\), and work in one fixed residue pair at a time. In particular the subsequent local tests retain one pair of global residue classes throughout. A bivector has six integer coordinates \(w_{ij}\). It is decomposable over \(\mathbb Q\) exactly when
\[
P(w)=w_{12}w_{34}-w_{13}w_{24}+w_{14}w_{23}=0.
\]
For a nonzero bivector select a nonzero coordinate \(w_{ij}\). In that chart the vanishing relation expresses the remaining complementary coordinate as the minor of a \(2\)-by-\(4\) matrix whose first two selected columns are a basis. Thus vanishing is sufficient as well as necessary. The same observation applies over \(\mathbb Q_\ell\) at any prime \(\ell\).

\subsubsection{Primitive integral bivectors and their finite residue data}

If \(w\ne0\) is an integral primitive decomposable bivector, its rational plane \(U\) determines a saturated rank-two lattice \(U\cap E\) that is a direct summand in \(E\). Choose an integral basis \(g_1,g_2\) and extend to a basis of \(E\). In that basis \(w=k g_1\wedge g_2\) for an integer \(k\) with \(|k|=1\); choose the orientation with \(k=1\). For \(d>0\), all factorizations \(u\wedge v=d w\) therefore use integer coordinates in this basis and require precisely that their \(2\)-by-\(2\) coordinate matrix have determinant \(d\).

The reduction of \(w\) modulo \(M\) determines the reduced plane and the orientation of its bases. Over \(\mathbb Z/M\), there is at least one unit bivector coordinate locally at every prime dividing \(M\). Any pair \(\bar g_1,\bar g_2\) with wedge equal to that reduction is a basis of the same rank-two summand. This can be checked over each \(\mathbb Z/\ell^{v_\ell(M)}\) using a unit two-coordinate minor. The image of the pair is exactly the kernel of wedging a vector with \(w\), and the wedge determines the determinant of a basis change. Two such bases are consequently related by a matrix of determinant one. Every matrix of determinant one over \(\mathbb Z/M\) lifts to an integral matrix of determinant one. To see this, lift its first column to a primitive pair using CRT, complete to an integral determinant-one matrix, and alter its second column by a multiple of the first until its reduction is the prescribed second column. The possible reductions of determinant-\(d\) factorizations thus depend only on \(w\bmod M\) and \(d\).

Explicitly, take any basis of the reduced plane with the specified orientation. Enumerate the residue matrices whose resulting ambient vector residues are allowed by \(L_1,L_2\). For each one test whether it is the reduction of an integral \(2\)-by-\(2\) matrix of determinant \(d\). This is a single integral quadratic equation on a specified residue class. The result gives a finite residue test for \(d w\) to have a factorization in the two input cosets. With \(M=1\) the test always passes, since an oriented integral basis gives a factorization with coefficients 1 and \(d\). \cite{Src13}

\subsubsection{Nonzero target}

For any solution, \(u\wedge v=d w\) with \(d>0\) and \(w\) primitive. Enumerate the positive divisors \(d\) of the content of \(b\), and require \(\pi(w)=b/d\). Any prime dividing the content of \(w\) then divides the content of \(b/d\); so primitivity is a finite condition modulo those primes. Refine residues modulo \(M\) by those conditions and retain the classes passing the finite factorization test. For each class, solve the linear constraints \(\pi(w)=b/d\) and the residues by Smith form to give an explicit affine lattice in the six coordinates. Substituting its parametrization into \(P(w)=0\) gives one integral quadratic equation, with a decision algorithm. Every resulting \(w\) is a primitive integral decomposable bivector by the tests, and admits the required factorization. Conversely a solution passes the branch for the content of its wedge. This proves the theorem for nonzero targets.

\subsubsection{Zero target}

First decide whether there is an allowed dependent pair. Try either input zero by linear algebra. Otherwise the pair has the form \(r z,s z\) with primitive \(z\in E\) and \(r,s\ne0\). Enumerate residues of \(r,s,z\) modulo \(M\) that make the inputs allowed. A class for \(z\) has a primitive representative if it has a nonzero coordinate modulo every prime dividing \(M\). Choose a nonzero first coordinate and use CRT to choose another coordinate avoiding all prime divisors of the first outside \(M\). Any scalar residue has a nonzero representative. This decides the dependent branch.

An independent solution yields a rational point \([w]\) of the projective quadric \(Q\) defined by \(P(w)=0\) in \(\mathbb P(\ker(\pi_{\mathbb Q}))\). Such a point gives a saturated oriented rational plane, with a primitive integral generator of its wedge line. At each prime \(\ell\mid M\) take the unique local plane of \(w\), reduce its saturated lattice modulo \(\ell^{v_\ell(M)}\), and require that this plane contain an allowed residue from each input coset. The plane is computed by choosing a primitive integral local representative of \([w]\) and taking the kernel of wedging with that representative in the residue ring. The condition depends on the neighborhood of the projective direction and is open: normalize any unit coordinate of the representative to 1 and keep every other coordinate in its class modulo \(\ell^{v_\ell(M)}\). The local existence tests, including optionally smoothness on \(Q\), are first-order and decidable over each \(\mathbb Q_\ell\). \cite{Src15}

An integral solution supplies these projective local conditions. Conversely, suppose a rational \([w]\) satisfies all the conditions, and take an integral basis of its saturated plane. The reduction of that plane modulo each \(\ell^{v_\ell(M)}\) agrees with the plane computed there from the primitive bivector. Each input vector can therefore be chosen in that plane with allowed residues everywhere by CRT on its two basis coefficients. These two chosen coordinate classes contain independent integer vectors: the determinant is a nonzero polynomial in the four free variables parametrizing the residue classes. Their wedge lies in the rational line represented by \(w\), hence maps to zero. Thus it remains exactly to decide whether a rational point of \(Q\) lies in the indicated finite collection of open projective conditions.

This last decision is effective for a rational projective quadric, including degenerate ones. Diagonalize its quadratic form over \(\mathbb Q\) and split off its radical. If the rank is zero, the whole projective linear space is available. In rank one the rational zero locus is the projective radical. In rank two, either the nondegenerate binary part splits over \(\mathbb Q\), giving two projective linear subspaces, or only the radical contributes. In all these cases test each nonempty rational projective linear space at the finitely many primes. Any collection of successful local open conditions on one such space can be met by a single rational point by weak approximation of \(\mathbb Q\) in affine coordinates in a suitable chart.

In rank at least three, check the projective radical as a separate branch. For the smooth branch, decide rational isotropy of the nondegenerate part by the Hasse--Minkowski theorem. This is effective even by dovetailing rational isotropic-vector enumeration with the real test and the local nonisotropy tests at successive primes. If rational isotropy holds, the smooth locus has a rational point. Projection from a rational smooth point supplies a rational parametrization on a dense open chart. In fact, with two isotropic vectors having nonzero mutual polarization, choose rational linear coordinates giving equation \(xy+q(z)=0\), where \(z\) includes radical coordinates if any. The chart \(x\ne0\) is affine space. At a local smooth point with \(x=0\), if a derivative of \(q\) is nonzero, vary \(x\) and solve for that coordinate by the p-adic implicit function theorem. If all those derivatives vanish, \(z\) belongs to the radical of \(q\), and smoothness forces \(y\ne0\). Vary \(z\) by a small nonzero multiple of a vector on which \(q\) is nonzero, and solve for \(x\) using \(y\). This proves that the chart \(x\ne0\) is dense in the local smooth locus. Thus any successful local smooth condition can be met in this chart. Weak approximation of the affine parameters then gives one rational smooth point satisfying all local conditions. This proves sufficiency and necessity of the finite tests in the smooth branch, after the rational isotropy decision, and completes the zero-target algorithm.

The algorithm is uniform in the output rank and lattice data. The dimension four enters at the single Pfaffian relation, and gives a finite quadratic decision in the nonzero branch and a projective quadric in the zero branch.

\subsection{Primitive rank-three integral bilinear pencils}

\textbf{Theorem.} Integral image membership with arbitrary full-index input lattice cosets is decidable for any integral bilinear map whose rational contraction matrix space is primitive of upper rank three. The condition may hold for either contraction. Here primitive has the matrix-space meaning: the space is reduced and neither a restriction of its domain to a hyperplane nor a quotient of its image by a line lowers its upper rank.

In characteristic zero Atkinson's classification, in the form of de Seguins Pazzis \cite[Theorem~5.8]{Src17}, gives two possible orientations of the alternating four-dimensional matrix space. The first has image map \((u,v)\mapsto\pi(u\wedge v)\), with \(\pi\) a rational linear quotient, and is decided by the exterior-product theorem in the exterior quotient argument above. In the other orientation the bilinear map is the contraction \((x,\omega)\mapsto\omega(x,-)\), where \(x\in\mathbb Q^4\) and \(\omega\) ranges over a rational subspace \(S\subseteq\bigwedge^2(\mathbb Q^4)^*\). The contraction formula is the transpose of the evaluation of \(\pi(u\wedge v)\) against a functional on the quotient. Inputs redundant over \(\mathbb Q\) are projected onto their image lattices. Reduction to these forms is effective under the promise, by enumerating rational coordinate changes and verifying the tensor identities. We prove the decision theorem for the entire contraction orientation, for all subspaces \(S\), and hence complete the primitive rank-three case. \cite{Src17}

\subsubsection{Contraction at nonzero target}

After clearing denominators choose integral coordinates for \(x\) and \(\omega\), with \(\omega\) in an affine coset of a full-rank lattice of \(S\). Move the nonzero target to \(g e_4^*\) for a nonzero integer \(g\), by a unimodular change of basis. The identity \(\omega(x,x)=0\) gives \(x\in U=\mathbb Q^3\times0\). Write \(\omega\) as its restriction to \(U\) and its final pairing coordinate \(\eta\in U^*\). A volume form on \(U\) identifies its alternating two-forms with vectors \(\tau\in U\). Under these identifications the equation is
\[
\tau\text{ is proportional to }x,\qquad \eta(x)=g.
\]
The first condition includes \(\tau=0\). Test that branch first: the allowed forms with \(\tau=0\) are an effective affine lattice, and \(\eta(x)=g\) is one scalar quadratic equation. \cite{Src13}

If \(\tau\ne0\), write \(x=d z\) where \(d>0\) divides \(g\) and \(z\in\mathbb Z^3\) is primitive. Since \(\tau\) is integral, \(\tau=s z\) for a nonzero integer \(s\). Let \(T\) be the rational projection of \(S\) to the \(\tau\)-coordinate. Every such \(z\) lies in \(T\), so choose a basis of \(T\cap\mathbb Z^3\) for its coordinates. The kernel of that projection is a rational linear subspace of \(U^*\). Choose a rational linear splitting and express the possible \(\eta\) as
\[
\eta=A\tau+\sum_j w_j k_j.
\]
Choose a rational basis \(k_j\) of the kernel, rescaling it by an integer denominator so all forms in the original coset have integral \(w_j\). The allowed \((\tau,w)\) now form a computable full-index lattice coset in the product of the coordinate lattices. With \(\tau=s z\) the membership of \((\tau,w)\) and of \(d z\) in their cosets is a finite condition on their respective residues. After choosing coordinates and clearing denominators, the remaining equation is
\[
s Q(z)+\sum_jw_j L_j(z)=c\ne0,
\]
where \(Q\) is homogeneous quadratic and the \(L_j\) are homogeneous linear. A finite union of coordinate residue classes describes all the conditions on \(z,s,w\). In this decision we may allow any integral \(z\) and any \(s\), retaining the original substitutions \(x=d z\) and \(\tau=s z\). These still produce actual original solutions whenever they succeed. Every original solution with \(\tau\ne0\) is covered by its primitive factorization; the \(\tau=0\) branch already decides all other solutions.

If every coefficient is identically zero, the nonzero target is impossible. If all the \(L_j\) vanish, decide the problem by enumerating the signed divisors \(s\) of \(c\) and testing one quadratic in \(z\) for each value. This completes that branch. Suppose henceforth that some \(L_j\) is nonzero. If the nonzero coefficient polynomials have a nonconstant common factor, the linear forms span a line, and that factor is a primitive linear form \(L\) dividing every coefficient. Since \(L(z)\mid c\), enumerate its signed values. At a fixed value solve the linear constraint on \(z\), cancel that value in the equation, and decide one scalar quadratic with the remaining congruences. This handles all cases with a nonconstant gcd.

Otherwise the coefficient polynomials have constant gcd over \(\mathbb Q\), so the common zero locus has codimension at least two. Here is the required exact local-global decision. Choose a nonzero coefficient polynomial. At primes outside the modulus, its content and the primes at most its degree, some residue of \(z\) has that coefficient a unit, by the polynomial root bound. At the remaining finitely many primes decide the local equation and cosets over \(\mathbb Z_\ell\). At any local witness a coefficient is nonzero since \(c\ne0\). Vary \(z\) in a sufficiently small neighborhood and correct the matching coordinate of \((s,w)\) by division by that coefficient. The correction is small enough to preserve its required residue. Thus the good local locus for \(z\) is open and has positive Haar measure whenever nonempty. It is also compact, as the projection of a closed locus in a compact product. At any prime outside the fixed exceptional set, the bad locus can only reduce into the common zero locus of the coefficient polynomials. The finite-field proportions of this locus are \(O(\ell^{-2})\) at sufficiently large primes, by choosing two coprime combinations and eliminating one variable. The codimension-two geometric sieve bounds the upper density of tuples failing reduction at some prime \(\ell>N\) by a quantity tending to zero as \(N\to\infty\). At finitely many primes the density equals the product of the local measures by CRT, and these products are bounded away from zero by the proportion estimate. The sieve therefore gives an integral \(z\) satisfying all local conditions. For that \(z\) the equation for \((s,w)\) on its specified coset is an integer linear equation, and solvability at all primes is exactly solvability over the integers by Smith form. Thus the finitely many local decisions are sufficient as well as necessary. \cite{Src18} \cite{Src15}

\subsubsection{Contraction at zero target}

Test whether \(x=0\) or \(\omega=0\) is allowed, by the corresponding coset membership test. Otherwise \(\omega\) must have rank two, since it has a nonzero kernel in dimension four and is nonzero and alternating. Equivalently its projective direction \([\omega]\in\mathbb P(S)\) lies on the Pfaffian quadric. An allowed actual form is some nonzero integral multiple of a primitive representative in the saturated lattice \(S\cap\bigwedge^2(\mathbb Z^4)^*\). An allowed \(x\) lies in the saturated kernel plane of that representative. Take a common modulus \(M\) relative to the two ambient saturated lattices. Enumerate the allowed ambient residue pairs and fix one pair for all the local tests. The saturated form lattice is a direct summand of the ambient integer exterior lattice, so its primitive local vectors are primitive in the ambient coordinates as well.

At each prime dividing \(M\), choose a primitive local representative of the form direction. Check that some multiple modulo the corresponding prime power is allowed for \(\omega\) and that its kernel plane contains an allowed residue for \(x\). The kernel reduction is computed from the alternating matrix of the primitive form, which has a unit entry, hence an invertible \(2\)-by-\(2\) alternating minor. Solving with that minor expresses the kernel as a direct summand and shows its reduction is the kernel of the reduced matrix. Both conditions are open in the projective direction: fix one unit coordinate to normalize the scalar and retain all entries modulo the prescribed prime power. They are p-adic first-order tests. For a rational direction satisfying them, the local primitive representatives differ from one global primitive representative by local units. CRT chooses a nonzero integral scalar that meets the form's coset. CRT in the global saturated kernel lattice chooses a nonzero vector meeting the other coset. Conversely any solution supplies the local conditions. Thus the remaining decision is the rational realization of finitely many open projective conditions on a Pfaffian quadric. The projective quadric decision proved in the exterior-product theorem applies directly, treating the radical and the smooth branch separately. This completes the transpose orientation and the primitive rank-three theorem.

The two orientations give genuinely higher-rank cases. For instance the full exterior map has six output coordinates and generic rank three, while its transpose gives the full alternating contraction onto four output coordinates. Primitivity is the hypothesis used to reduce a general rank-three pencil to these two orientations.

\subsection{Semi-primitive rank-three bilinear pencils with at least four outputs}

\textbf{Theorem.} Let \(B\) be an integral bilinear map, with both inputs confined to prescribed cosets of finite-index sublattices. If a rational contraction matrix space is semi-primitive of upper rank three and has at least four essential output coordinates, integral image membership is uniformly decidable. Semi-primitive means reduced, with no hyperplane restriction of the contracted argument lowering the upper rank. This includes the primitive case, handled above by the two alternating orientations. The new case is a four-output compression with three coordinates forming a cross product and a fourth arbitrary bilinear coordinate.

In Proposition 3.2 of de Seguins Pazzis, let \(p\) be the number of top rows removed to obtain the primitive lower block of upper rank \(3-p\). If \(p=0\), reducedness rules out the remaining zero columns, so the initial space is primitive. If \(p=1\), the lower block is of upper rank two and primitive, hence equivalent to the three-dimensional space of alternating \(3\)-by-\(3\) matrices by Theorem 5.5. If \(p=2\), the lower block would be primitive of upper rank one, which is impossible by the rank-one common-line classification. If \(p=3\), the reduced primitive lower block of rank zero is empty, so the space has only three output coordinates. Thus the asserted compression covers exactly the additional case needed. Rational transformations and clearing denominators preserve the input-coset problem as in the exterior quotient argument above. \cite{Src17}

\subsubsection{Reduction to one polynomial linear in a private group of variables}

Write the non-primitive block, with integral coordinates after rational changes and denominator clearing, as
\[
((u,z),(h,w))\longmapsto \left(u\times h,\; (A u+Cz)\mathbin{\cdot} h+(D u+Ez)\mathbin{\cdot} w\right),
\]
where \(u,h\) have three coordinates, and all four input groups have specified joint cosets, which are decided one residue class at a time modulo a common integer. The permitted linear changes use the surjective rational projection onto the lower alternating matrix space and lift a coordinate basis of that image. If the cross-product target is nonzero, impose that both \(u\) and \(h\) are perpendicular to it. Then their product lies in its line and the problem has just two effective scalar bilinear outputs on computable affine input lattices. The two-output congruence theorem gives the decision. If the cross-product target is zero, first try \(u=0\) and \(h=0\) separately by a single scalar quadratic equation. Otherwise write \(u=d v\) and \(h=s v\) with integral \(d,s\) and primitive \(v\). Retaining the substitution but allowing all integral \(d,s,v\) gives only actual solutions and includes every proportional pair. The residue constraints become a finite selection of residue classes for the separate groups \(d,s,v,z,w\). The remaining equation is
\[
sQ(d,v,z)+\sum_j w_j L_j(d,v,z)=c,
\qquad Q=d q(v)+\sum_i z_i\ell_i(v),
\qquad L_j=d m_j(v)+N_j(z),
\]
with homogeneous quadratic \(q\) and homogeneous linear \(\ell_i,m_j,N_j\). It suffices to decide this scalar equation in any fixed residue classes of all its variables.

\subsubsection{Nonzero scalar target}

When the coefficient polynomials \(Q,L_1,\dots\) have constant polynomial gcd, use the scalar codimension-two sieve from the proof of the transpose primitive theorem. Its argument works for arbitrary polynomial coefficients: a nonzero coefficient gives p-adic openness of the good parameter set, sufficiently large primes are locally automatic by the polynomial root bound, and the locus where all coefficients vanish has codimension at least two. At fixed integral parameters, membership in the specified coset reduces to an integer linear equation, so Smith form closes the local-global step.

If all \(L_j\) vanish, \(s\) divides \(c\). Fix each signed value and reduce to \(d q(v)+\sum_i z_i\ell_i(v)=c/s\). An equation with one homogeneous quadratic and any list of homogeneous linear coefficients is exactly the scalar decision proved in the transpose primitive case, with \(d,z\) as its private linear variables.

Otherwise first consider a nonzero \(N_j\), and suppose the coefficient gcd is nonconstant. The chosen \(L_j=d m_j(v)+N_j(z)\) is irreducible over \(\mathbb Q\), since it is linear with constant nonzero coefficient in one coordinate of \(z\). Thus its primitive integral associate \(L\) divides every coefficient. Degree in the group of variables \((d,z)\) implies that every quotient is a polynomial in \(v\). The nonzero constant coefficient of a \(z\)-coordinate in \(L\) then shows each \(L_j/L\) is a constant and \(Q/L\) is homogeneous linear in \(v\), possibly zero. Enumerate signed divisors \(a=L(d,v,z)\) of \(c\). Solve this equation for the identified \(z\)-coordinate. Its integrality and required residue are congruences modulo a fixed multiple of the coefficient of that coordinate. Choosing residues for the other variables enforces them exactly. The equation after canceling \(a\) is one scalar quadratic in \(s,w,v\) and has a decision algorithm on each resulting residue class.

If all \(N_j\) vanish, the nonzero \(L_j\)'s are \(d m_j(v)\). One possible common factor is \(d\). When it divides \(Q\), enumerate its signed values as divisors of \(c\). The reduced equation again has a homogeneous quadratic and homogeneous linear coefficients in \(v\), decided by the preceding scalar result. Otherwise the only possible nonconstant common factor is a primitive linear form \(L(v)\), with all nonzero \(m_j\) proportional to \(L\) and \(Q\) divisible by it. Fix a signed value \(a=L(v)\) dividing \(c\). After division the coefficient of \(s\) is \(d q'(v)+\sum_i z_i c_i\), with linear \(q'\) and integral constants \(c_i\), and the nonzero coefficients of the other linear unknowns are constant multiples of \(d\). Some \(c_i\ne0\), since the case where \(d\) divides \(Q\) has already been treated. Thus the coefficient gcd is constant even after parametrizing the affine lattice \(L(v)=a\) with its congruences. Apply the scalar sieve there. These cases are exhaustive for a nonzero target.

\subsubsection{Zero scalar target}

The following elementary gluing observation will be used twice. Suppose polynomial coefficients \(f_i(t)\) multiply private linear unknowns \(r_i\), all variables in prescribed coordinatewise residues modulo \(M\). To decide \(\sum f_i(t)r_i=0\) on the locus where at least one \(f_i(t)\ne0\), it is enough to test the equation, the nonzero condition and the residues over \(\mathbb Z_\ell\) for \(\ell\mid M\). At a local witness, hold all \(r\)-coordinates except one corresponding to a nonzero coefficient fixed. Solve continuously for that coordinate and choose a neighborhood of \(t\) where integrality and congruences persist. Use CRT to choose one integral \(t\) in all neighborhoods. For this \(t\), outside those primes zero is always an allowed value of \(r\), so Smith form solves the linear equation globally on the specified residue class. At \(M=1\), just test that the coefficient vector is not the zero polynomial vector and take \(r=0\). This argument also works with extra linear restrictions on \(t\), by parametrizing its affine lattice first. \cite{Src15}

Apply the observation with \(t=(d,v,z)\), \(r=(s,w)\) to handle the locus where the coefficient vector is nonzero. In the remaining locus \(Q=L_1=\cdots=0\), the variables \(s,w\) may be ignored. The equations \(L_j=0\) say \(Nz=-d m(v)\). Put the integral matrix \(N\) in Smith form. Each nonzero pivot then determines one coordinate of \(z\) as a rational multiple of \(d\) times a linear form in \(v\). Require it to be an allowed integer by a congruence in \(d,v\) modulo the pivot times the residue modulus. The remaining rows say \(d m'_i(v)=0\). Split into \(d=0\) and the branch where all the resulting linear forms \(m'_i(v)=0\); these two branches cover the solutions. Substitute the determined coordinates of \(z\) in \(Q=0\), clearing numerical denominators, to obtain
\[
d q'(v)+\sum_i z'_i\ell'_i(v)=0,
\]
where \(z'\) are the free Smith coordinates, \(q'\) is homogeneous quadratic and \(\ell'_i\) are linear. Enumerate finitely many refined residue classes for the congruences from the determined coordinates. In the branch \(d=0\) the \(q'\)-coefficient is omitted. In the other branch apply the same gluing observation with the private linear variables \(d,z'\). The coefficient-zero locus in this last equation is specified by linear equations on \(v\) and at most the single quadratic \(q'(v)=0\). This has a decision algorithm on the affine lattice. Every reduction respects the original residue classes, which completes the zero case and the theorem. \cite{Src13}

\subsection{Effective integral lifting for small-kernel exterior quotients}

\textbf{Theorem.} Let \(\pi:\bigwedge^2\mathbb Z^n\to\mathbb Z^p\) be integral, and let \(A_1,A_2\) be specified cosets of finite-index sublattices of \(\mathbb Z^n\). Write \(k=\dim_{\mathbb Q}\ker\pi\). There is a uniform algorithm deciding
\[
 \pi(u\wedge v)=b,\qquad u\in A_1,\quad v\in A_2
\]
for every target \(b\) whenever \(k\le3\), in arbitrary dimension \(n\). There is also an algorithm for \(n=5,k=4,b\ne0\) whenever the affine locus of decomposable bivectors mapping to \(b\) has dimension at most one. The dimension hypothesis is decidable by elimination, and includes the generic rank-four alternating pencils with six essential outputs and smooth elliptic quintic sections.

The proof first carries the two separate input cosets through decomposable bivectors using primitive plane data, then computes integral points on the resulting affine linear sections of the Grassmannian. Geometric genus at most one is the property that makes the one-dimensional branches effective. For the additional \(k=4\) case, positive-dimensional projective loci at infinity are allowed. \cite{Src9}

\subsubsection{From exterior factors to a bivector with finite residue data}

The cases \(n\le1\) are constant maps. Otherwise choose a common modulus \(M\) for the input cosets and fix one permitted pair \(u\equiv u_0,\ v\equiv v_0\pmod M\) at a time. The Pl\"{u}cker quadrics cut out the affine cone of decomposable bivectors over \(\mathbb Q\), including zero. For a nonzero bivector this follows directly on a chart where one entry \(w_{ij}\ne0\): choose two vectors with a corresponding two-coordinate minor equal to \(w_{ij}\), obtain their other coordinates using the entries involving \(i\) or \(j\), and use the quadrics involving \(i,j\) to recover all remaining coordinates. The same calculation works over a ring in a chart where \(w_{ij}\) is a unit.

For \(b\ne0\), a wedge attaining \(b\) is \(d w\), with \(d>0\) dividing the content of \(b\) and \(w\) primitive integral. For each divisor \(d\), impose \(\pi(w)=b/d\). Primitivity of \(w\) follows if its residue is nonzero at every prime dividing the content of \(b/d\), because every common prime factor of its coordinates divides every coordinate of \(b/d\). This gives a finite residue test.

For primitive decomposable \(w\), its rational plane has saturated rank-two lattice \(L\) in \(\mathbb Z^n\). Extend a basis \(g_1,g_2\) of \(L\) to a basis of \(\mathbb Z^n\). Primitivity of \(w\) gives \(w=\pm g_1\wedge g_2\); orient the plane by the plus sign. An integral factorization of \(d w\) is then precisely two vectors in \(L\) whose coordinate matrix in this oriented basis has determinant \(d\). The condition of obtaining the prescribed input residues depends only on \(w\bmod M\) and \(d\). Indeed for each prime dividing \(M\) there is a unit two-coordinate minor of \(w\), so the unit chart identifies its plane modulo the corresponding prime power as the kernel of wedging with \(w\). Bases whose exterior product is \(w\) are related by a determinant-one matrix. CRT gives the same assertion modulo \(M\). Every determinant-one \(2\)-by-\(2\) matrix over \(\mathbb Z/M\) lifts to an integral one: lift its first column to a primitive pair by CRT, take a determinant-one completion, and then change its second column by a multiple of the first to match the prescribed residue. The coprime first-column lift exists because at each prime dividing \(M\) at least one coordinate is a unit. Choose a nonzero first coordinate and use CRT to make the second avoid the prime factors of the first outside \(M\).

Enumerate an oriented basis of the reduced plane and all coordinate matrices taking its two vectors to the permitted ambient residues. In each matrix residue class, one quadratic decision tests whether an integer matrix of determinant \(d\) exists. The determinant-one lifting result makes the outcome independent of the chosen oriented reduced basis. When \(M=1\) take any integral oriented basis and multiply one vector by \(d\). Thus the input cosets become finite residue conditions on \(w\), with no unbounded factorization search. After refining residues and imposing the linear equations by Smith form, the remaining question is whether there is an integral point of the Pl\"{u}cker quadrics on an explicit affine lattice. \cite{Src13}

\subsubsection{Geometry of the nonzero-target section}

If the affine slice \(\pi(w)=b/d\) is nonempty over \(\mathbb Q\), it is a chart of the projective linear space
\[
 \{[w]:\pi(w)\in\mathbb Q b\},
\]
which has dimension \(k\). Its complement in that projective space is the hyperplane \(\pi(w)=0\). Let \(X\) be the intersection of this linear space with \(\operatorname{Gr}(2,n)\). Every affine irreducible curve component in the chart has projective closure which is an irreducible component of \(X\), since it meets the chart. This also holds after passing to the algebraic closure.

A curve component spanning a line is rational. A curve spanning a plane has degree at most two: if its degree is larger, every defining quadric vanishes identically on the plane, which would be a higher-dimensional component or be contained in one. For a curve component spanning a \(\mathbb P^3\), restrict all the quadrics to that span. If their nonzero members are coprime as a family, choose two coprime combinations by avoiding the finitely many irreducible factors of one nonzero member. The complete intersection of those two quadrics has degree four and contains the curve, giving degree at most four. If the quadrics share a nonconstant factor, the curve component cannot be contained in its surface, and the residual equations are linear or constant. They could only give a linear component away from that surface, which is incompatible with a curve spanning \(\mathbb P^3\). A curve spanning \(\mathbb P^3\) therefore has geometric genus at most one by Castelnuovo's degree-four bound. This covers every curve when \(k\le3\). Any higher-dimensional affine component in an affine slice of dimension at most three is either the full slice or a hypersurface. In the latter case its irreducible defining polynomial divides any nonzero defining quadric, so its degree is at most two. Rational primary decomposition and then the single-quadratic algorithm suffice for these components, whether or not they are geometrically irreducible. \cite{Src31}

In the additional case \(n=5,k=4\), the only new possibility is an affine curve component whose projective closure spans \(\mathbb P^4\). The degree of \(\operatorname{Gr}(2,5)\) is five: the Pieri rule for six successive hyperplanes counts the five increasing two-row tableaux of shape \((3,3)\). The sum of degrees of the distinct reduced irreducible components of a linear section is at most the degree of the original variety, including sections of excess dimension. To see this, cut by successive hyperplanes. At each step a component contained in the hyperplane survives with the same degree, and for each other component the sum of degrees after cutting is at most its previous degree by hyperplane B\'{e}zout, with repetitions discarded. Thus every curve in question has degree at most five, and Castelnuovo's bound in \(\mathbb P^4\) gives genus at most one. This reasoning also covers any higher-dimensional components of the projective section that lie entirely in the omitted hyperplane. In the permitted affine chart the dimension is at most one by hypothesis. Over the algebraic closure, smooth proper linear sections of expected dimension one give elliptic normal quintics, so this genus bound is attained.

\subsubsection{Explicit rank-four genus-one instance}

An explicit family at the extra boundary uses the six linear readouts
\[
(w_{12},\ w_{13},\ w_{14}+w_{23},\ w_{15}+w_{24},\ w_{34}+w_{25},\ w_{45}+A w_{23}-B w_{12})
\]
with target \((1,0,0,0,0,0)\), for any integers \(A,B\). They are independent, so \(k=4\). Contraction by \(e_1\) has rank four since the first four coordinates detect its four wedge coordinates. On the chart \(w_{12}=1\), the constraints put the two wedge factors in the coordinates of \((1,0,x,y,d)\) and \((0,1,0,x,y)\). Their fifth readout is \(x^2-d\), and the last is \(y^2-dx-Ax-B\). Thus the affine wedge locus is exactly the Weierstrass curve \(y^2=x^3+Ax+B\), with the other coordinates determined by \(x,y\). When its discriminant is nonzero, its projective closure in the linear section is the degree-five embedding with coordinates \((1,x,y,x^2,xy)\) given by \(5\) times the point at infinity. This illustrates the genuinely genus-one branch of the algorithm with explicit integral inputs.

\subsubsection{Effective integer points in the affine chart}

Use algebraic elimination to find irreducible components, dimensions and coordinate projections. All zero-dimensional components can be solved by finite algebraic elimination. A curve component over \(\overline{\mathbb Q}\) that is not defined over \(\mathbb Q\) can contain a rational point only in the finite intersection with a distinct conjugate; compute that intersection over a defining number field and test its rational points. It remains to treat a geometrically irreducible curve over \(\mathbb Q\) of genus zero or one. Residue conditions can either be imposed when testing points or absorbed into its affine coordinates by the invertible rational substitution \(w=r+M' z\). Use the corresponding affine linear equations and solve in the integer coordinate lattice.

For geometric genus one, choose a nonconstant integral linear coordinate \(x\). The function field is finite separable over \(\mathbb Q(x)\), and an integer linear combination \(y\) of the original coordinate functions can be chosen as a primitive element. For each of the finitely many distinct pairs of embeddings over \(\mathbb Q(x)\), failure of separation is a proper linear constraint on the coefficients. Enumerate combinations and check the projection degree by elimination until it is one. The resulting plane curve is absolutely irreducible of geometric genus one. Apply Schmidt's effective height bound to its affine plane equation with rational coefficients cleared. This theorem takes the equation as input and uses a computable number-field extension obtained from a place above infinity; it requires no given rational point. It gives a finite computable search for all integer coordinate pairs. For each listed pair, solve the original fibers by algebraic elimination. The fibers are finite because \(x\) is nonconstant on the irreducible curve. Singular points can also be obtained separately as a finite zero-dimensional locus. This proves an unconditional decision for the given space curve even if there are no rational points. \cite{Src32}

For geometric genus zero compute the smooth projective normalization, a conic over \(\mathbb Q\), and decide whether it has a rational point by Hasse--Minkowski. If there is none, only the finitely many singular points of the original curve can be rational. Otherwise the normalization is \(\mathbb P^1\) over \(\mathbb Q\). Its projective map to the original closure is given by one tuple of integral binary homogeneous forms \(P_0,\dots,P_h\), all of the same positive degree and with no common zero. Here the affine chart uses \(P_0\ne0\). Every integral affine point in the image has coordinates \(P_i(v)/P_0(v)\) for a primitive integer pair \(v\). The gcd of the evaluations of all the \(P_i\) divides a computable constant: dehomogenize on each of the two coordinate charts, apply the polynomial B\'{e}zout identity, and homogenize after clearing denominators to obtain powers of each coordinate in the ideal, multiplied by nonzero integers. At a primitive pair at least one coordinate is a unit at each prime. The condition \(P_0(v)\mid P_i(v)\) for every \(i\) therefore restricts \(P_0(v)\) to finitely many signed nonzero values \(f\). At a fixed value \(f\), all divisibility and affine point residue conditions are congruences on \(v\). Its primitivity is a finite condition at primes dividing \(f\), because \(P_0\) has positive degree.

The equation \(P_0(v)=f\) in finite residue classes is decidable. Factor the binary form and enumerate the nonzero signed divisors for each factor value. An irreducible factor of degree at least three gives an effective Thue search. One distinct factor of smaller degree gives a single quadratic on an affine lattice. With at least two distinct factors of degree at most two, fixing their nonzero values yields a finite algebraic intersection: a nonconstant common factor of those level polynomials would have a highest-degree homogeneous part dividing both distinct original homogeneous factors. Apply elimination in that case. This supplies the needed integral decision for every rational normalization. \cite{Src1} \cite{Src13}

\subsubsection{Zero target for \(k\le3\)}

First decide the dependent pairs. Try either input zero by the corresponding residue test. Otherwise write the pair as \(r z,s z\) with \(z\) primitive and \(r,s\ne0\). The conditions on these three variables are finite residue conditions. In dimension at least two, a residue class contains a primitive vector precisely when at each prime dividing the modulus some coordinate of its residue is nonzero. This is proved by the same coprime CRT construction used for the first column above. In dimension one test \(z=\pm1\). Nonzero scalar representatives always exist for a permitted scalar residue.

For an independent pair, the possible plane directions are rational points of \(X_0=\operatorname{Gr}(2,n)\cap\mathbb P(\ker\pi)\). Its ambient dimension is at most two. Since it is cut out by quadrics, the reduced components are projective linear spaces, conics or points. Non-rationally-defined components contribute rational points only through finite conjugate intersections, unless they coincide. At each prime dividing \(M\), normalize one unit coordinate of a local primitive Pl\"{u}cker vector and check that its reduced plane contains both fixed prescribed residues. This is an open condition on the projective direction and is a finite p-adic decision on a rational component. On a smooth conic decide first whether it has any rational point by Hasse--Minkowski. A smooth rational conic is rationally isomorphic to \(\mathbb P^1\), so a successful set of local tests on it is sufficient by weak approximation. The same holds for projective linear spaces, and points can be tested directly. A singular conic contributes linear components or finite conjugate intersections already covered. \cite{Src15}

For a rational plane satisfying these conditions, take an integral basis of its saturated lattice. Using CRT on the two coefficient pairs gives integral vectors in it having the required global residues. Choose independent representatives inside those classes: in the affine classes of basis coefficients the determinant is a nonzero polynomial, since each coordinate may be shifted by any multiple of \(M\). Their wedge therefore lies on the desired projective line in the kernel of \(\pi\). Conversely every independent solution supplies the local residue-plane conditions. The argument proves the case \(b=0, k\le3\). The additional five-dimensional case of the theorem concerns nonzero targets, so the genus-one procedure throughout is for affine integral points.

\subsection{Exact localization spectra for four-output primitive bilinear pencils}

\textbf{Theorem.} For every integer \(M\ge2\) and integer \(a\), there is an explicit integral bilinear map from \(\mathbb Z^4\times\mathbb Z^4\) to \(\mathbb Z^4\) with a primitive rational contraction space of upper rank three and a target with the following exact spectrum. In the localization \(R_S=\mathbb Z[S^{-1}]\), with \(S\) any set of primes, the target is attainable precisely when the class of \(a\) lies in the subgroup generated by \(-1\) and the classes of primes in \(S\) modulo
\[
 M_S=\prod_{\substack{\ell\mid M\\\ell\notin S}}\ell^{v_\ell(M)}.
\]
If \(M_S=1\), the condition holds automatically. For \(\gcd(a,M)=1\), the same bilinear target is attainable over every \(\mathbb Z_\ell\), as well as over \(\mathbb Q\) and \(\mathbb R\).

The spectrum can realize any finite monotone CNF on tests of whether \(S\) meets specified pairwise disjoint infinite prime progressions. This statement for a given formula uses localizations with \(S\) contained in the union of the specified progressions. On all prime sets, the exact spectrum continues to be given by the displayed subgroup rule. In particular finite sets of individual primes do not suffice to determine the spectrum, even on singleton localizations. A fixed pencil and target also give a c.e.-complete uniform problem when the prime-membership decider for the localization is supplied, even under the promise that the prime set has at most one element.

\subsubsection{The bilinear construction}

For \(w=u\wedge v\) with coordinates \(w_{ij}=u_i v_j-u_j v_i\), take the four outputs and target
\[
 (w_{12},\ w_{14},\ w_{34},\ w_{13}-M w_{23})=(1,0,1,a).
\]
The Pfaffian relation is \(w_{12}w_{34}-w_{13}w_{24}+w_{14}w_{23}=0\). The displayed constraints therefore force \((a+M w_{23})w_{24}=1\). Conversely, in any commutative unital ring, let \(x=a+M z\) and \(xy=1\). Take
\[
 u=(1,0,-z,-y),\qquad v=(0,1,x,0).
\]
Their wedge is \((1,x,0,z,y,1)\) in the standard order. The ring-level equivalence thus holds without a local or field hypothesis.

The output map is surjective over \(\mathbb Q\). Its kernel is spanned by \(M e_{13}+e_{23}\) and \(e_{24}\), and the restricted Pfaffian is the nonzero split form \(-M ZY\). Here \(e_{ij}=e_i\wedge e_j\). The contraction by \(u\ne0\) has domain wedge space \(u\wedge\mathbb Q^4\), of dimension three. The original quotient and every quotient by one further output line have kernel of dimension two or three containing a bivector with nonzero Pfaffian. In either kernel, the projectivized decomposable locus has dimension at most one. Its associated two-planes sweep a subset of \(\mathbb P^3\) of dimension at most two, by the incidence variety with fibers projective lines. Consequently some rational \(u\) has \(u\wedge\mathbb Q^4\) disjoint from that kernel, giving rank three. Restricting the contracted argument to any hyperplane also preserves rank three, since for \(u\) outside that hyperplane the wedge space is unchanged by the restriction. Rank three is open in \(u\), and rational points exist in the intersection of the two nonempty opens. Reducedness holds because the outputs span the target and a fixed common kernel vector would yield a three-dimensional wedge space inside the two-dimensional kernel. These facts give primitivity directly.

\subsubsection{Exact global and local tests}

In \(R_S\), the ideal generated by \(M\) equals the ideal generated by \(M_S\). Reduction modulo this ideal gives \(\mathbb Z/M_S\mathbb Z\) because all denominators from \(S\) are invertible modulo \(M_S\). Its class \(a\) has a unit lift exactly when \(a+M z\) is a unit for some \(z\in R_S\). Every unit of \(R_S\) is a sign times a finite product of powers of primes in \(S\), with arbitrary integer exponents, and every such product is a unit. This proves the subgroup criterion on arbitrary prime sets. At a prime \(\ell\nmid M\) we may choose \(x=1\) because \(M\) is a unit in \(\mathbb Z_\ell\). At a prime \(\ell\mid M\) we may choose \(x=a\), which is a unit when \(\gcd(a,M)=1\). The same witness choice with \(x=1\) works over \(\mathbb Q\) and \(\mathbb R\).

For example, take \(M=7\) and \(a=2\). There is no solution over \(\mathbb Z\) since 2 is neither sign modulo 7. The localization at a prime \(p\equiv2\pmod7\) is solvable and the localization at a prime \(p\equiv1\pmod7\) is unsolvable. Infinitely many primes occur in each class. Thus even on singletons, membership of the inverted prime in a finite exceptional set of individual primes cannot determine solvability. All the local integral tests succeed for the underlying target. \cite{Src6}

For the uniform computability statement keep this very same map and target. Effectively enumerate the primes \(p_t\equiv2\pmod7\) in increasing order. For machine index \(e\), form the computable prime set \(S_e=\{p_t\}\) if its computation halts at step \(t\), and \(S_e=\varnothing\) if it never halts. A uniform membership program for \(S_e\) is total: test primality and its residue, find the index \(t\) of the input prime by finite enumeration, then simulate exactly \(t\) steps. Solvability over \(R_{S_e}\) is equivalent to halting. Conversely enumerate finite products of permitted prime powers and their signs, or enumerate prospective rational witnesses and check their denominator primes. This semidecides success for every total prime-membership program. The result remains c.e.-complete with an infinite promised prime set of the same relative density for every input, by adding all primes congruent to 1 modulo 7 to every \(S_e\). Those primes do not change the generated residue subgroup, and adding at most one prime does not change their density.

\subsubsection{Independent prime conditions and arbitrary monotone formulas}

For a formula with \(k\) nonempty clauses, choose distinct odd primes \(r_1,\ldots,r_k\). By CRT and Dirichlet choose distinct primes \(q_i\) such that
\[
 q_i\equiv1+r_i\pmod{r_i^2},\qquad q_i\equiv2\pmod{r_j}\quad(j\ne i).
\]
Each progression used here is reduced. Set \(M=\prod_i q_i\). Choose \(a\bmod q_i\) of order exactly \(r_i\) and lift the residue tuple by CRT. The \(r_i\)-primary part of \((\mathbb Z/M)^{\times}\) is cyclic of order \(r_i\) and belongs solely to the \(q_i\)-factor. The sign contributes trivially to these odd-order components. In any finite abelian group, taking powers isolates the primary part of each subgroup element. Since \(a\) has only the listed primary components, its membership in the subgroup is equivalent to nontrivial generation of every such component still present modulo \(M_S\). Thus the precise condition is that for each \(i\), either \(q_i\in S\), or \(S\) contains a prime \(p\ne q_i\) whose residue has order divisible by \(r_i\) modulo \(q_i\).

For each Boolean variable \(j\), use CRT to choose a unit residue class modulo \(M\) whose \(r_i\)-primary component is nontrivial exactly for the clauses containing \(j\). Refine these classes modulo an auxiliary large prime, coprime to \(M\), to make them pairwise disjoint even when two variables occur in exactly the same clauses. Every chosen class contains infinitely many primes by Dirichlet. Take \(S\) contained in their union. No \(q_i\) is then inverted. Writing variable \(j\) as true when its progression meets \(S\), the subgroup criterion is exactly the prescribed monotone CNF. The constantly true and constantly false cases on such a restricted family can be obtained by taking \(a=1\), or by taking \(M=7,a=2\) and restricting to progressions congruent to 1 modulo 7, respectively. This realizes every finite monotone Boolean function on the chosen progression-hit variables while the bilinear format stays four inputs on each side and four outputs.

For arbitrary singleton sets in the \(k\)-clause construction, the success primes have relative density \(\prod_i(1-1/r_i)\) by CRT and equidistribution in reduced classes. These numbers can be arbitrarily small and positive, by taking larger finite lists of odd primes, while the bilinear format remains fixed. The spectrum differs both from a finite set of necessary inversions and from solvability over every strict overring.

\subsection{A determinantal local-global theorem and a single-pencil undecidability family}

\subsubsection{A local-global theorem after canceling the common minor factor}

Consider a finite system over \(\mathbb Z\) in disjoint linear blocks
\[
 A_j(X)Y_j=b_j(X),
\]
where \(X\in\mathbb Z^m\), the matrix entries and right-hand sides are integer polynomials, and each private \(Y_j\) appears only in its own block. Set \(r_j=\operatorname{rank}_{\mathbb Q(X)} A_j\) and \(B_j=[A_j\mid b_j]\). Say a witness has generic rank if each evaluated \(A_j\) has rank \(r_j\). Suppose for every block:

\begin{enumerate}
\item \(\operatorname{rank}_{\mathbb Q(X)} B_j=r_j\).
\item The two lists of \(r_j\)-minors of \(A_j,B_j\) have the same gcd up to a nonzero rational factor in \(\mathbb Q[X]\).
\end{enumerate}

These are effective polynomial-ring tests. In particular the gcd can have arbitrary nonconstant factors, so the rank-drop locus is permitted to have divisorial components. If \(r_j=0\), the first hypothesis forces \(A_j=b_j=0\) and the block can be removed.

There is an effective finite set \(E\) of rational primes outside which generic-rank \(\mathbb Z_\ell\)-solvability is automatic. Let \(D\subseteq E\) be the primes where this local solvability fails. The set \(D\) is computable. For \textbf{every} set \(S\) of rational primes, including noncomputable sets, the system has a generic-rank solution over \(R_S=\mathbb Z[S^{-1}]\) exactly when
\[
D\subseteq S.
\]
In that case \(X\) can be taken integral, and the density in centered integer boxes of such integral \(X\) allowing generic-rank witnesses over \(R_S\) is positive and equal to
\[
\prod_{\ell\notin S}\mu_\ell,\qquad
\mu_\ell=\mathbb P_{X\in\mathbb Z_\ell^m}
\left(\text{the specialization admits generic-rank local witnesses}\right).
\]
If membership in \(S\) is decidable, the density is computable to arbitrary absolute error, and on positive decision one can compute a witness. With an oracle for \(S\), both procedures are uniform in that oracle. Conversely every finite \(D\) occurs, already for the scalar block \((\prod_{\ell\in D}\ell)Y=1\). Thus the solvability loci in the space of prime sets are exactly the positive cylinders specified by one finite set, for this covered class and generic-rank interpretation.

\subsubsection{Comparing the two column lattices}

Choose the common gcd \(h_j\) primitive in \(\mathbb Z[X]\). By Gauss's lemma it divides every maximal nonzero minor of both matrices over \(\mathbb Z[X]\). Let \(I_j'\) and \(J_j'\) be the respective lists of \(r_j\)-minors divided by \(h_j\). The first list has gcd \(1\) up to constants; the second includes the first. At a generic-rank evaluation over \(\mathbb Q_\ell\), \(h_j(X)\ne0\), and \(B_j\) still has rank \(r_j\), since all \((r_j+1)\)-minors vanish identically.

Over any DVR \(O\) with fraction field \(F\), the column lattices \(L=\operatorname{im}_O A_j(X)\) and \(L'=\operatorname{im}_O B_j(X)\) lie in the same \(r_j\)-dimensional \(F\)-span. Their common saturation is that span intersected with \(O^{\text{rows}}\). By Smith form, the index lengths in the saturation are the valuations of the \(r_j\)-minor ideals. The lattices are equal exactly when those valuations agree, because \(L\subseteq L'\). Equality holds whenever any member of \(I_j'\) is a unit: the valuations of both unscaled ideals are then \(v_\ell(h_j(X))\). This remains true even at a reduction modulo \(\ell\) where every unscaled minor vanishes.

For a fixed integral \(X\) of generic rank, Smith form over \(\mathbb Z\) also shows that a witness over \(R_S\) exists exactly when the local tests at all \(\ell\notin S\) succeed. Indeed all rational row-consistency conditions hold, and for each nonzero Smith diagonal entry only the prime-power divisibilities at uninverted primes matter.

\subsubsection{The finite tests and the sieve}

Pick one nonzero unscaled \(r_j\)-minor in every block and take their product \(P\). If \(\ell>\deg P\) and does not divide its content, some evaluation makes \(P\) a unit. This solves every block: the rows belonging to the chosen pivot minor can be solved, and the preserved augmented rank forces the other rows to hold. This gives an explicit finite \(E\). At any prime in \(E\), Macintyre quantifier elimination decides the existential valued-field sentence specifying a solution with pivot minors nonzero. Positive instances also have finite certificates. Reduce a solution modulo \(\ell^e\) after \(e\) exceeds every chosen minor valuation. In the reverse direction, lift \(X,Y_j\), and on the chosen columns correct the residual error in the chosen rows by applying the adjugate divided by the chosen minor. The correction is integral since the error is divisible by \(\ell^e\) and the minor has smaller valuation. The residual difference is in the rational column span, and the projection to the chosen rows is injective on that span. Hence the corrected equations hold in every row.

For each \(I_j'\), choose two integer linear combinations of its members that are coprime over \(\mathbb Q[X]\). This is effective by taking one nonzero member and choosing a combination that avoids all its irreducible factors. A nonzero constant member is even simpler. At generic-rank \(X\), any large-prime local failure forces these two polynomials to vanish modulo that prime. The codimension-two geometric sieve therefore bounds the upper density of \(X\) with some failure at \(\ell>T\) by \(C/T\) for explicit \(C\), and the same two-polynomial estimate gives \(1-\mu_\ell=O(\ell^{-2})\). One may obtain the effective bounds directly by choosing a unimodular direction where both polynomials have constant nonzero leading coefficients, taking their nonzero resultant in that direction, and counting its zeros by the polynomial root bound. For primes larger than the box side length, each nonzero specialized resultant has only a bounded number of such prime divisors, and their root counts in the remaining coordinate are bounded. The integer zero locus of any chosen nonzero unscaled minor product has density zero. See the geometric sieve for the general method. \cite{Src18}.

For finitely many primes, the local generic-rank sets have measure-zero boundary. Before imposing nonzero pivot minors, the set of \(X\) with local witnesses is compact by projection from the compact product of all \(\mathbb Z_\ell\) coordinates. The generic-rank slice is open by the lifting certificate, and any remaining boundary lies in the polynomial rank-drop locus. Approximation by residue classes and CRT give the finite-prime density. The omitted tail is bounded by the same sieve, uniformly in the set \(S\). Thus the displayed product is the desired density. It is positive exactly when every factor is positive, and a local set has positive measure exactly when nonempty, by openness. For effective approximation, enumerate the finite lifting certificates as lower approximants and unrestricted modular witnesses as upper approximants. Their measures converge from opposite directions to each local factor. Use the explicit tail bound and then enumerate integral \(X\) until Smith form over \(R_S\) produces a witness. Testing a particular candidate \(X\) only asks membership in \(S\) for finitely many prime divisors of the Smith entries.

The row-surjective special case with coprime maximal minors is recovered by taking \(h_j=1\) up to a constant. For example \([x^2,xy](u,v)^T=x\) has a divisorial rank drop, yet the common factor \(x\) cancels and its generic-rank problem is equivalent to \(xu+yv=1\) with \(x\ne0\). The positive-cylinder conclusion describes actual solvability on the generic-rank locus. The hypotheses do not classify witnesses on lower-rank strata. \cite{Src51} \cite{Src15}

\subsubsection{One square pencil with all proper localizations solvable}

There are fixed dimensions and an effective one-parameter family of square integral affine-linear pencils \(M_t(X)\) with the following properties.

\begin{itemize}
\item Their determinant is positive at every real specialization, and the same principal minor of size one less than the full size is identically 1.
\item With one fixed right-hand side \(e\), deciding whether \(M_t(X)Y=e\) has an integral solution is c.e.-complete.
\item Every \(t\) admits a solution over every proper unital subring of \(\mathbb Q\) strictly containing \(\mathbb Z\), and over \(\mathbb Q\) itself. For each rational prime \(p\), \(X\) can be chosen integral with \(\det M_t(X)\) a positive power of \(p\). In particular each input has integral left variables and a square block of unit determinant over every individual \(\mathbb Z_\ell\), and it passes simultaneous tests over every finite collection of completions and modulo every positive integer.
\end{itemize}

Here is a construction. By DPRM take a fixed integer polynomial \(F(T,X)\) whose existential integer zeros with \(T=t\) give a c.e.-complete set of nonnegative integers. Set
\[
q(T,X,Z)=1+F(T,X)^2+Z_1^2+Z_2^2+Z_3^2+Z_4^2.
\]
Construct a finite acyclic directed graph with source \(s\) and sink \(b\) whose source-to-sink path sum is \(q\). Give each monomial a separate chain with edge labels its integer coefficient and successive variable factors. Share just the source and sink, and add private intermediate vertices so even constant monomials can use a chain. In topological order its weighted adjacency matrix \(N\) is strictly upper triangular with affine entries, so \(U=I-N\) has determinant 1 and polynomial inverse \(I+N+\cdots+N^{L-1}\) for \(L=\dim U\). The \((s,b)\) entry of this inverse is the path sum \(q\).

Use the square block
\[
 M=\begin{pmatrix}U&e_b\\ -e_s^\mathsf T&0\end{pmatrix},
 \qquad e=\begin{pmatrix}0\\1\end{pmatrix}.
\]
It has determinant \(q\) by elimination using \(U^{-1}\). The same elimination is valid over every commutative ring and identifies \(M(u,w)^T=e\) with \(qw=1\) and \(u=-U^{-1}e_b w\). In particular \(M\) has the identically unit minor \(\det U\). Specialize \(T=t\) to get \(M_t\), whose dimensions are independent of \(t\), with coefficients affine in \(t\). Over \(\mathbb Z\) positivity implies that \(qw=1\) is equivalent to \(q=1\) and \(w=1\). This in turn is equivalent to \(F(t,X)=0\) and \(Z=0\). The two directions recover exact witnesses. C.e. membership is by enumeration, giving completeness.

For any prime \(p\) first choose any integral \(X\), then choose \(k\) sufficiently large that \(p^k-1-F(t,X)^2\ge0\). Lagrange's four-square theorem supplies integral \(Z\) with this sum of squares. This produces \(\det M_t=p^k\) and a solution over \(\mathbb Z[1/p]\). Every strict overring of \(\mathbb Z\) inside \(\mathbb Q\) contains \(1/p\) for some prime: writing a nonintegral element in coprime terms and applying B\'{e}zout gives the inverse of its denominator. For \(\mathbb Z_\ell\) use any \(p\ne\ell\), and for simultaneous tests use \(p\) avoiding the finite set of excluded primes. Taking \(p\) coprime to the modulus gives the modular assertion by reduction.

The same decision family can be presented in the constant-free Manin language for the scalar bilinear map \((x,y)\mapsto xy\). Homogenize each affine entry in the left variables using one extra left coordinate \(h\). Append a final homogeneous diagonal entry \(h\) and use the corresponding right-hand-side coordinate \(1\). The equation in that final row forces \(h\) to be a unit. Divide the left variables by \(h\) and multiply the original right variables by \(h\) to recover the affine system, while \(h=1\) extends any affine solution. The enlarged system is still one square block, and every solution has full rank over the fraction field in the characteristic-zero rings discussed here.

The two results give a decidable regime based on equality of the minor gcds and c.e.-complete behavior in the larger class allowing unequal gcds. For the square construction \(\det M_t=q\), but replacing the last column with \(e\) gives determinant \(\det U=1\), making the augmented gcd 1. The rank-drop mechanism occurs over the algebraic closure even though the pencil is nonsingular at all real specializations. This separates failure of the determinant-divisibility condition from ordinary rational or real rank failure.

\subsubsection{Comparison with determinantal equations}

Integral affine determinantal representations and zero-level undecidability are already used by Bilokon. The extra conclusions here are the fixed square-block shape with a common unit pivot minor, positive determinant everywhere over \(\mathbb R\), exact level-one encoding, and witnesses over all strict overrings of \(\mathbb Z\) in \(\mathbb Q\). The matrix exponent-equation result of Bell, Halava, Harju, Karhum\"{a}ki and Potapov concerns powers of fixed matrices rather than this bilinear linear-system shape.  \cite{Src26} \cite{Src12} \cite{Ganz}

\subsection{One-variable transfer from a number field to all its full-fraction subrings}

For every \(N\ge 1\) there is one explicit monic \(G_N\in\mathbb Z[X]\) of degree at most \(4N+1\), such that every positive integer divides an integer value of \(G_N\) and \(G_N\) has no zero in any number field of degree at most \(N\).

These properties give an effective transformation of polynomial systems over \(\mathbb Z\) with \(n\) existential variables to systems with \(n+1\) existential variables and the same number of equations. It preserves the entire projection onto the free parameter tuple. For every number field \(K\) of degree at most \(N\), unital subring \(R\subseteq K\) with fraction field \(K\), and tuple \(u\) in \(R\), the original system at \(u\) has a \(K\)-solution exactly when the transformed system at \(u\) has an \(R\)-solution. The transformation depends only on \(N\) and the input system, including when \(R\) has no given presentation.

Let \(p\) be the least prime greater than \(N+1\) and choose any prime \(a\equiv 1\pmod{p^3}\). Use
\[
G_N(X)=(X^p-a)\Phi_p(X),\qquad \Phi_p(X)=1+X+\cdots+X^{p-1}.
\]
Dirichlet's theorem and primality testing make the choice of \(a\) effective. Bertrand's postulate gives \(p<2(N+1)\), so \(\deg G_N=2p-1\le 4N+1\). Eisenstein at \(a\) proves irreducibility of \(X^p-a\), and Eisenstein at \(p\) applied to \(\Phi_p(X+1)\) proves irreducibility of \(\Phi_p\). Their degrees are \(p\) and \(p-1\), both greater than \(N\). A zero in \(K\) would generate a subfield of \(K\) of one of these degrees.

For a prime \(\ell\equiv1\pmod p\), a nonidentity \(p\)-th root of unity in \(\mathbb F_\ell^\times\) is a simple root of \(\Phi_p\). Indeed it is a simple root of \(X^p-1=(X-1)\Phi_p(X)\) with \(X-1\ne0\). This case includes \(\ell=a\). For \(\ell\ne p\) and \(\ell\not\equiv1\pmod p\), the \(p\)-th power map of \(\mathbb F_\ell^\times\) is bijective, and \(a\bmod \ell\) is nonzero. Its unique \(p\)-th root is simple as a root of \(X^p-a\). Hensel lifting handles all prime-power moduli in these two cases. At \(\ell=p\), apply the strong form of Hensel's lemma to \(X^p-a\) at \(1\), using \(v_p(1-a)\ge3>2v_p(p)\). Thus \(G_N\) has a root modulo every prime power. The Chinese remainder theorem gives a root modulo every positive integer.

The rational span of \(R\) in \(K\) is a finite-dimensional domain over \(\mathbb Q\). Multiplication by each nonzero element is injective and therefore surjective, so this span is a subfield which contains \(R\) and is consequently all of \(K\). Given a candidate field witness \(y=(y_i)\), choose a positive integer \(d\) with \(d y_i\in R\) for each \(i\). Choose \(x\in\mathbb Z\) with \(d\mid G_N(x)\), and set \(v_i=G_N(x)y_i\in R\).

For an input row \(F(u,Y)=\sum_\alpha c_\alpha(u)Y^\alpha\) of existential degree \(e\), output the row
\[
F^\sharp(u,V,X)=\sum_\alpha c_\alpha(u)V^\alpha G_N(X)^{\,e-|\alpha|}=0.
\]
A zero input row remains zero. The scaled witness solves the transformed system. Conversely, any solution \((v,x)\) over \(R\) gives \(G_N(x)\ne0\), even when \(x\) is not rational. Division by \(G_N(x)\) recovers a field witness. Every transformed row has degree at most \(e\deg G_N\) in its existential variables and no increase in the degree in its free variables. Alternatively, retain \(T=G_N(X)\) as one shared row of degree \(\deg G_N\) and homogenize in \(T,V\). That variant adds two variables and preserves the existential degree of the original rows. Both reductions preserve \(\operatorname{HTP}(K)\le_m\operatorname{HTP}(R)\) for the finite-system language, regardless of any integer-definability result over \(K\).

\subsubsection{The degree scale is optimal for monic guards of this type}

A monic polynomial with these two properties must contain at least two distinct irreducible factors over \(\mathbb Q\). Otherwise its squarefree part is irreducible of degree greater than \(N\), and its Galois action on the roots is transitive of degree greater than one. That action has a derangement. To see this, the mean fixed-point count is one by orbit counting, while the identity fixes more than one point. The corresponding conjugacy class has positive Chebotarev density. Outside the finitely many primes of bad reduction, a prime with this Frobenius has no root of the polynomial, a contradiction. Each irreducible factor has degree at least \(N+1\), since a root belongs to its own number field. Every such guard therefore has degree at least \(2(N+1)\). By the prime number theorem the least prime greater than \(N+1\) is \((1+o(1))N\), so the upper degree \(2p-1\) has the optimal leading coefficient two. This lower bound concerns monic value guards. It places no restriction on general existential encodings of denominators.

\subsubsection{Exact degree in the elementary abelian two-group class}

Let \(D=2^r\) be the least power of two greater than \(N\). Among monic guards with an elementary abelian two-group as splitting group the least possible degree is \(D(D+1)\).

For the lower bound let \(G\) be the splitting group and \(H_i\) the stabilizer of one root in each distinct irreducible factor. The Frobenius criterion shows that the \(H_i\) cover \(G\), since \(G\) is abelian. Each index is a power of two of size at least \(D\). Since \(1\) lies in every subgroup, at most \(D\) such subgroups cover at most \(D(|G|/D-1)+1<|G|\) elements. Thus at least \(D+1\) factors are required, each of degree at least \(D\).

For the upper bound, choose \(2r\) distinct rational primes \(q_i\equiv1\pmod8\) such that each is a square modulo every other. At each step choose a prime congruent to 1 modulo 8 and modulo all preceding primes. Quadratic reciprocity supplies the reverse direction. Disjoint prime support gives independent square classes. Then \(L=\mathbb Q(\sqrt{q_1},\ldots,\sqrt{q_{2r}})\) has Galois group \(\mathbb F_2^{2r}\), acting by the independent sign changes. At an odd prime outside the \(q_i\), all \(q_i\) are units, and their square classes span a space of dimension at most one in \(\mathbb Q_\ell^\times/\mathbb Q_\ell^{\times2}\). At \(q_i\), every other \(q_j\) has a simple square root already in \(\mathbb Q_{q_i}\). All \(q_i\) are squares in \(\mathbb Q_2\) and positive. Thus each decomposition group has order at most two.

Identify the additive group \(\mathbb F_2^{2r}\) with the additive group of \(\mathbb F_D^2\). Its \(D+1\) one-dimensional \(\mathbb F_D\)-subspaces \(H_i\) partition the nonzero vectors and each has index \(D\). For each \(i\) take an integral primitive element of \(L^{H_i}\), and multiply their monic minimal polynomials over \(\mathbb Q\). The fields and their primitive elements can be obtained by exact arithmetic in the multiquadratic basis. Every local decomposition group lies in some \(H_i\), because it is trivial or generated by one vector. Hence every finite completion contains the image of some integral primitive element, so the product has a root modulo every prime power and hence every positive integer. The factor degrees are all \(D\). Their splitting fields together generate \(L\) because their stabilizers have trivial intersection. This gives the upper bound.

Berend and Bilu give the general root-cover criterion and the degree-five example \((X^3-19)(X^2+X+1)\). The construction above uses the binomial-cyclotomic pattern uniformly to force the minimum factor degree above a prescribed field-degree bound. The one-variable transfer uses the entire intersective value set as denominators. The exact bound for the two-group class follows from the finite-field partition. \cite{Src11}.

\subsubsection{Exact field and ring scope}

The argument also applies to any characteristic-zero field \(K\) whose relative algebraic closure of \(\mathbb Q\) has degree at most \(N\), provided \(K=R[(\mathbb Z\setminus\{0\})^{-1}]\). The first condition rules out zeros of \(G_N\), which are algebraic over \(\mathbb Q\). The second clears denominators by integers. Over a number field with \(K=\operatorname{Frac}(R)\) this second condition follows from the rational-span argument. Over a general finitely generated field it must be checked separately. For example \(\operatorname{Frac}(\mathbb Z[t])=\mathbb Q(t)\), but rational integer denominators cannot clear \(1/t\).

The guard deliberately has a root in each \(\mathbb Q_\ell\), so it is not a nonzero-denominator guard over finite extensions of \(\mathbb Q_\ell\), even extensions of local degree one. The degree bound in the theorem is over \(\mathbb Q\). Similarly, the guard cannot be uniform over all number fields of unbounded degree, since it acquires a root in the number field generated by any of its roots.

\section{Smooth envelopes and arithmetic descent}\label{sec:descent}

\subsection{Rational-point programming in families smooth at every rational parameter}

\textbf{Theorem.} Let \(D\subseteq\mathbb Q\) be given by an existential polynomial system over \(\mathbb Q\), with one free parameter. One can effectively construct a projective morphism \(Y\to\mathbb A^1_{\mathbb Q}\) such that
\[
 Y_t(\mathbb Q)\ne\varnothing\quad\Longleftrightarrow\quad t\in D
 \qquad (t\in\mathbb Q).
\]
The total space \(Y\) is smooth. Every geometric fiber is integral and canonically polarized. Every rational fiber is smooth and has a nonempty \'{e}tale--Brauer--Manin set. The singular parameter set consists of the roots of one irreducible polynomial of degree at least two, and each corresponding geometric fiber has one ordinary double point. In particular the smooth parameter open contains all of \(\mathbb A^1(\mathbb Q)\) and its complex fibers are diffeomorphic.

Using the Diophantine definition of \(\mathbb Z\) in \(\mathbb Q\) of Bhargava and Burungale, any recursively enumerable subset of \(\mathbb Q\) is an admissible \(D\). Thus one may prescribe the rational-point pattern at every rational parameter, including all finite exceptional values that generic smoothness by itself would leave untreated. The geometric theorem applies to an input existential system regardless of that arithmetic result. \cite{BB}

\subsubsection{Projective input and a fixed source of adelic points}

Write \(D=\{t:\exists x\ f_i(t,x)=0\ \forall i\}\), with \(x\) an \(m\)-tuple. Over \(\mathbb Q\), compactify this encoding without losing or gaining parameter values. Introduce \(z\), set \(b=1-2z^2\) and use spatial coordinates \(a=b x\). Impose
\[
 b^{d_i}f_i(t,a/b)=0,\qquad
 \sum_{j=1}^m a_j^2+z^2+\sum_{i=1}^4 s_i^2=1,
\]
where \(d_i\) is the degree in the spatial variables and the first expression denotes the polynomial obtained by clearing powers of \(b\). Since \(b\ne0\) on \(\mathbb Q\), every solution decodes. Given \(x\), choose rational \(z\) sufficiently close to \(1/\sqrt2\), with \(b\ne0\), to have \(z^2+\|b x\|^2<1\). The positive rational difference from 1 is a sum of four rational squares by Lagrange's theorem applied after clearing denominators. Homogenize with one more spatial coordinate. At its vanishing the quadratic equation forces every remaining rational coordinate to vanish, so this projective system has exactly the required parameter values with rational points.

Take a fixed smooth projective \(\mathbb Q\)-surface \(W\) with empty rational point set and nonempty \'{e}tale--Brauer--Manin set. Put \(W\) and the compact input scheme in disjoint coordinate subspaces of a common \(\mathbb P^M\). Their union is a projective system with polynomial parameter dependence, still representing \(D\). Taking all pairwise products of defining equations cuts out this union on geometric points, including in every fiber. Make the homogeneous spatial equations equal in degree by multiplying each with all monomials of the missing degree. The common rational zeros are unchanged. Their sum of squares is a single homogeneous form \(G(t,X)\) of positive even spatial degree whose rational zeros are exactly the union. In particular \(G\) vanishes along the constant \(W\) after all base changes. \cite{Src42}

\subsubsection{Pin the rational slice by prescribing first jets}

Choose a smooth projective geometrically integral \(C/\mathbb Q\) with just one rational point \(P\), using Poonen's construction. Put \(B=C^{M+1}\), \(p=(P,\ldots,P)\), \(V=\mathbb P^M\times B\), and \(F=\mathbb P^M\times\{p\}\). Here \(V(\mathbb Q)=F(\mathbb Q)\). Let \(L_0\) be a very ample line bundle on \(B\), and set \(L=\mathcal O_{\mathbb P^M}(a)\boxtimes L_0^a\) for a sufficiently large multiple \(a\) of \(\deg_XG\).

Choose a section \(S_0(t)\) of \(L\), with polynomial coefficients in \(t\), restricting to \(G(t,X)^{a/\deg_XG}\) on \(F\). In a trivialization near \(p\) prescribe its first derivatives in the \(M+1\) base directions to be \(X_0^a,\ldots,X_M^a\). Very ampleness supplies a section nonzero at \(p\) and sections vanishing at \(p\) whose differentials form a basis. Taking products with powers of the nonvanishing section supplies the specified first jets in degree \(a\). In every geometric fiber, the derivatives have no common zero on \(F\). Thus any divisor with these same first jets is smooth at every point on \(F\) that it contains, for every \(t\). \cite{Poonen}

Let \(E=H^0(V,L\otimes I_F^2)\). Off \(F\), this space separates second jets at a single point and first jets at any two distinct points when \(a\) is sufficiently large. At a point off \(F\), choose a section of \(L_0\) vanishing at \(p\) and nonzero at the base of that point. Its square belongs to \(I_F^2\). For a pair of points, choose such a section nonzero at both bases. Over an infinite field the two nonvanishing conditions and the vanishing at \(p\) can be met simultaneously for geometric points. After multiplying by this square, the remaining bundle \(\mathcal O(a)\boxtimes L_0^{a-2}\) supplies the required jets. For example, factor out suitable nonvanishing sections to reduce to a large power of the very ample bundle \(\mathcal O(1)\boxtimes L_0\). Products of sections of a very ample bundle supply single-point second jets. For two first jets, multiply sections giving one jet by the square of a section vanishing at the other point and nonzero at the given point, and use the reverse construction for the other jet.

\subsubsection{The discriminant has a single orbit and no rational parameter value}

Vary the section over the affine coefficient space \(\mathcal A=E^4\) by
\[
 S(t)=S_0(t)+e_0+t e_1+t^2 e_2+t^3 e_3.
\]
Write \(d=\dim V\). The incidence \(I\) of \((S,t,x)\) where \(x\) is singular on the divisor at \(t\) is closed in \(\mathcal A\times\mathbb A^1\times V\). It has no points with \(x\in F\). Over \(\mathbb A^1\times(V\setminus F)\), the conditions are the vanishing of the value and \(d\) first derivatives in the \(V\)-directions. They give a surjective affine linear jet equation in \(\mathcal A\), so \(I\) is an affine bundle over a geometrically integral base, of dimension \(\dim\mathcal A\). The projection onto \(\mathcal A\times\mathbb A^1\) is proper and its image \(\Delta\) is closed and geometrically irreducible.

The projection to \(\mathcal A\) is dominant, and generically there are at least two distinct singular parameter values. To see both facts, choose distinct rational values \(t_0,t_1\) and a geometric point \(x\notin F\). Choose variations so that at each \((t_j,x)\) the \(V\)-jet vanishes, its \(V\)-Hessian is nondegenerate, and the derivative in the \(t\)-direction is nonzero. These conditions are achievable by the second-jet property of \(E\) and cubic Hermite interpolation of the \(E\)-valued variation and its \(t\)-derivative at the two values. The derivative, in the \(d+1\) variables \((x,t)\), of the \(d+1\) singular-incidence equations is invertible there. Indeed its determinant in local charts is the product of the nonzero \(t\)-derivative and the Hessian determinant, up to sign. Over \(\mathbb C\) the implicit function theorem gives two nearby singular solutions with distinct parameter values for all coefficient choices in an analytic open neighborhood. In particular \(\Delta\) has dimension \(\dim\mathcal A\) and its generic fiber over \(\mathcal A\) has at least two points.

Consequently \(\Delta\) is the zero set of one irreducible \(J(e_0,e_1,e_2,e_3,t)\), of degree at least two in \(t\) over the rational function field of \(\mathcal A\). Three proper closed subsets of \(\mathcal A\) can be avoided. The locus in \(I\) with degenerate Hessian has dimension at most \(\dim\mathcal A-1\) by second-jet separation. The locus in \(I\) with vanishing \(t\)-derivative has the same bound because the time jet is independent of the spatial jet. The incidence of two distinct singular points at the same \(t\) has dimension at most
\(\dim\mathcal A+(2d+1)-2(d+1)=\dim\mathcal A-1\)
by the two-point first-jet property. Take the closures of their projections to \(\mathcal A\), along with the zero set of the leading \(t\)-coefficient of \(J\).

Hilbert irreducibility gives rational coefficients outside this closed set for which \(J(t)\) is irreducible of its original degree. Such coefficients can be found by enumerating rational tuples and checking the algebraic conditions and univariate irreducibility. The discriminant then consists of a single closed point of degree at least two. Over its geometric points each fiber has exactly one singular point, a node, and the total space is smooth there because the \(t\)-derivative is nonzero. Elsewhere smoothness follows from the fiberwise smoothness and the flat family of nonzero sections. Nonzero sections in each fiber follow already from the prescribed nonzero base-direction jets on \(F\). \cite{Src36}

\subsubsection{Integral fibers, exact rational pattern and local tests}

For large \(a\), geometric connectedness of every divisor follows from the exact sequence for its ideal and \(H^1(V_{\bar{\mathbb Q}},L^{-1})=0\), by Serre duality and vanishing. The ambient dimension \(d=2M+1\) is at least three. If a connected divisor with isolated singularities had two distinct components, either some components would meet in dimension at least \(d-2\ge1\) by the dimension theorem, or the divisor would be disconnected. A nonreduced component likewise has a positive-dimensional singular set. Therefore all fibers are geometrically integral. Adjunction makes their dualizing line bundle ample for large \(a\). Over the smooth parameter open this is the relative canonical line bundle. Ehresmann's theorem gives the stated complex diffeomorphism type over the connected complement of the finitely many complex singular parameter values.

For rational \(t\), the only possible rational points are in \(F\), where the defining equation is \(G(t,X)^{a/\deg_XG}=0\). This gives exactly the prescribed existence predicate. The inclusion of the constant \(W\) in every rational fiber sends its \'{e}tale--Brauer--Manin adelic points to points surviving the same obstruction on the fiber, by pullback of each torsor and naturality of evaluation. Thus the rational pattern is arbitrary even under this promise.

\subsubsection{Consequence for closures of projected rational points}

Let \(D\) be any recursively enumerable set of rationals in a bounded interval, and close \(Y\) projectively over \(\mathbb P^1\). Resolve over \(\mathbb Q\), using a projective resolution which is an isomorphism over the smooth total space above \(\mathbb A^1\). Every rational point added by compactification projects to infinity. Over the bounded interval the real projection is proper, so the projection of the closure of rational points, restricted to that interval, equals the closure of \(D\) there. This yields arbitrary closures of computably enumerated rational sets as projected arithmetic closures of smooth projective varieties. For example, the rationals with finite ternary expansions using only 0 and 2 enumerate a dense subset of the ternary Cantor set. The projective variety then has that Cantor set as the projected rational-point closure in \([0,1]\).

\subsubsection{Consequences}

\subsection{Prescribing the small-degree points of smooth curves and varieties}

\textbf{Theorem.} Fix \(B\ge1\). Given a finite \'{e}tale scheme \(T/\mathbb Q\) all of whose closed points have degree at most \(B\), one can effectively construct a smooth projective geometrically integral curve \(C/\mathbb Q\) and a closed embedding \(T\hookrightarrow C\) inducing a bijection \(T(K)\simeq C(K)\) for every number field \(K\) of degree at most \(B\). In particular the closed points of \(C\) up to degree \(B\), with their residue fields and multiplicities as a collection of Galois orbits, are arbitrary.

More generally, given a projective scheme \(Z\subset\mathbb P^m_{\mathbb Q}\), one can effectively construct a smooth projective geometrically integral canonically polarized variety \(Y/\mathbb Q\) with a closed embedding \(Z\hookrightarrow Y\) inducing a bijection \(Z(K)\simeq Y(K)\) for all those fields at once. The bijections commute with field embeddings, and readout on points is the first projective coordinate projection \(Y\to\mathbb P^m\). In particular the construction preserves not only existence but the bounded-degree point functor of an arbitrary projective scheme. No bound on the cardinality of the input point sets is needed.

\subsubsection{Exact interpolation on a modular cover}

Choose a prime \(p\ge5\) above the effective bound for possible prime torsion on elliptic curves over number fields of degree at most \(B\). Write \(M=X_1(p)\). Its noncuspidal part is the fine moduli space of elliptic curves with a point of order \(p\). The torsion bound implies that every closed point of \(M\) of degree at most \(B\) is a cusp. The cusps over \(0\) of \(X_0(p)\) are rational, so fix a rational cusp \(P\). The smooth projective model and the cuspidal subscheme are effective, for instance from the normalization of the projective closure of the Tate normal-form equation for a point of order \(p\), using the pole locus of \(j\). The cusp fields needed below are obtained by factoring this finite subscheme. \cite{Src39} \cite{Src41}

Choose an integer \(n>\dim_{\mathbb Q}\mathcal O(T)+B\). Write \(T\) using a separable monic polynomial \(g\) of degree \(\dim_{\mathbb Q}\mathcal O(T)\). A finite product of number fields is monogenic over \(\mathbb Q\): take primitive elements with pairwise distinct minimal polynomials, translating by integers to distinguish repeated isomorphic factors. For the empty scheme use \(g=1\). Choose a rational prime \(q\) unramified in all cusp fields. Prescribe a monic polynomial of degree \(n\) for the fiber at each cusp. At \(P\) use
\[
g(Y)\bigl(Y^{n-\deg g}-q\bigr).
\]
It is squarefree, because its second factor is Eisenstein at \(q\) and has larger degree than \(B\), whereas every irreducible factor of \(g\) has degree at most \(B\). At each other cusp \(Q\), use \(Y^n-q\), Eisenstein at every prime of \(\kappa(Q)\) above \(q\).

Choose a closed point \(R\) away from the cusps and a local parameter \(u\) at \(R\). By Riemann--Roch choose functions \(a_0,\ldots,a_{n-1}\) on \(M\), regular at the cusps and at \(R\), with the prescribed coefficient specializations at the cusps and
\[
a_0\equiv u\pmod{\mathfrak m_R^2},\qquad a_i\equiv0\pmod{\mathfrak m_R}\quad(1\le i<n).
\]
For this interpolation allow poles in a sufficiently large effective divisor away from these finitely many points. Restriction from its space of sections to the stated finite subscheme is surjective by vanishing of \(H^1\) after subtracting the subscheme. The choices can be made by solving linear systems as the allowed pole order increases.

The polynomial \(Y^n+\sum_{i<n}a_iY^i\) is Eisenstein at a geometric point above \(R\). Indeed, the residue extension at \(R\) is separable, so \(u\) retains order one after geometric base change. The polynomial is irreducible over the geometric function field. Normalize \(M\) in the resulting extension. This gives a finite map from a smooth projective geometrically integral curve \(C\), by normality of curves over the perfect field \(\mathbb Q\). At the cusps the monic algebra is finite \'{e}tale since the specializations are squarefree. On a neighborhood of the cusps it is normal and agrees with the normalization. Thus above \(P\) the points of degree at most \(B\) form exactly \(T\), and the fibers above other cusps have none: their residue degrees over the cusp fields are \(n>B\). Any point of \(C\) of degree at most \(B\) maps to a point of \(M\) of degree at most \(B\), so these are all the claimed points. A \(K\)-point above a closed point is an embedding of its residue field into \(K\), which also proves naturality of the bijections.

\subsubsection{Represent arbitrary projective point functors by smooth ample divisors}

Apply the curve theorem with \(T=\operatorname{Spec}\mathbb Q\). Call its image \(P_C\). For the input \(Z\), enlarge \(m\) if needed by a linear closed embedding to ensure \(m\ge1\). Set \(V=\mathbb P^m\times C^{m+1}\), let \(p=(P_C,\ldots,P_C)\), and put \(F=\mathbb P^m\times\{p\}\). For every number field \(K\) of degree at most \(B\), \(V(K)=F(K)\).

Let \(g_1,\ldots,g_s\) be homogeneous defining equations of \(Z\) on \(\mathbb P^m\). One may choose them of a common positive degree by including all monomial multiples of the missing degree. This preserves the ideal sheaf, also for an equation of degree zero representing the empty scheme. For no equations use the zero polynomial below. Choose a prime \(\ell>B\) with \(\ell\ge s\) and let \(E=\mathbb Q(2^{1/\ell})\), of degree \(\ell\) by Eisenstein. For any such \(K\), \(E\otimes_{\mathbb Q}K\) is a field: the compositum degree over \(K\) is at most \(\ell\) and divisible by \(\ell\) since its total degree is divisible by \([E:\mathbb Q]\) and \(\ell\) does not divide \([K:\mathbb Q]\). For a basis \((e_i)_{i=1}^{\ell}\) of \(E\), the homogeneous norm form gives
\[
G(X)=N_{E/\mathbb Q}\!\left(\sum_{i=1}^s e_i g_i(X)\right).
\]
At any \(K\)-point the norm vanishes precisely when all the \(g_i\) vanish. As a polynomial \(G\) belongs to the ideal generated by the \(g_i\), so it also vanishes scheme-theoretically on \(Z\).

Take a very ample line bundle \(A\) on \(C^{m+1}\), and a large multiple \(a\) of \(\deg G\), or any large \(a\) if \(G=0\). For \(L=\mathcal O(a)\boxtimes A^a\), prescribe the value \(G^{a/\deg G}\) on \(F\) (value zero if \(G=0\)) and its derivatives in the \(m+1\) transverse directions at \(p\) to be \(X_0^a,\ldots,X_m^a\). These jets are realized by using a section of \(A\) nonzero at \(p\) and sections vanishing at \(p\) whose differentials form local coordinates, followed by multiplication by powers of the nonvanishing section. The derivatives guarantee smoothness on \(F\) over every geometric point. Vary the section by \(H^0(V,L I_F^2)\). At any geometric point away from \(F\), the square of an \(A\)-section vanishing at \(p\) but not at the base coordinate of that point lies in \(I_F^2\); multiplying by the remaining very ample powers gives every first jet there. If \(d=\dim V\), the affine incidence of singular points therefore has fibers of codimension \(d+1\) over a \(d\)-dimensional base. Its image in the affine parameter space has proper closure. There is a rational variation outside it, and enumeration with a geometric smoothness test finds one.

The resulting smooth divisor \(Y\) is geometrically connected for sufficiently large \(a\), from \(H^1(V_{\overline{\mathbb Q}},L^{-1})=0\) by Serre duality and vanishing. It is then geometrically integral, and its canonical bundle is ample by adjunction for large \(a\). These conditions can be ensured effectively, also without an explicit vanishing bound. For example one can check smoothness, geometric integrality and ampleness of \(K_V\otimes L\) by running the tests for successive choices in parallel, using a very-ampleness certificate for a positive tensor power of \(K_V\otimes L\). On \(F\), the divisor contains \(Z\) as a closed subscheme because its prescribed restriction belongs to the ideal sheaf of \(Z\). Over each \(K\) in the stated range, all points lie on \(F\) and the norm equation is exactly the original system on \(K\)-points.

\subsubsection{When every local field sees a point}

Both outputs can additionally be required to have points over every completion of every number field. To produce a fixed auxiliary zero-dimensional scheme for this purpose, choose an odd prime \(\ell>B\). Take a prime \(q_1\equiv1\bmod\ell\), and let \(L_1\) be the unique cyclic degree-\(\ell\) subfield of \(\mathbb Q(\zeta_{q_1})\). By Chebotarev choose a distinct prime \(q_2\) splitting completely in \(L_1\mathbb Q(\zeta_\ell,q_1^{1/\ell})\). It satisfies \(q_2\equiv1\bmod\ell\). The unique cyclic degree-\(\ell\) subfield \(L_2\) of \(\mathbb Q(\zeta_{q_2})\) is split at \(q_1\), since \(q_1\) is an \(\ell\)-th power modulo \(q_2\). Also \(L_1\) is split at \(q_2\). The two extensions are distinct by ramification, and the compositum has Galois group \((\mathbb Z/\ell)^2\).

At each finite prime other than \(q_1,q_2\), the compositum is unramified and the decomposition group is cyclic. At the two ramified primes the other field is split, so again it is cyclic. At the real place it is trivial since the Galois group has odd order. Every such decomposition group lies in some subgroup of index \(\ell\). Its fixed field therefore embeds into the corresponding completion of \(\mathbb Q\). The disjoint union \(U\) of the spectra of all index-\(\ell\) fixed fields has a point over every completion of \(\mathbb Q\), and hence over every number-field completion by base change. Each constituent has degree \(\ell>B\), so \(U(K)\) is empty for all the fields whose point sets are prescribed. The prime choices are effective by enumeration and splitting tests. \cite{Milne}

For the curve, prescribe at \(P\) the \'{e}tale scheme \(T\sqcup U\), using its squarefree polynomial and padding with a further Eisenstein factor of degree greater than \(\ell\) as before. This includes \(U\) as a closed subscheme of the resulting curve regardless of the other fibers. For the higher dimensional variety, place \(U\) and \(Z\) in disjoint projective coordinate subspaces and apply the divisor construction to their union. The inclusion of \(U\) gives all the local points, while the bounded-degree point functor is still exactly that of \(Z\).

\subsection{Prescribing the rational descent data of a smooth projective torsor}

\textbf{Theorem.} Let \(G\) be any finite constant group over \(\mathbb Q\), \(B\ge1\), and \(Z\) any projective \(\mathbb Q\)-scheme with a geometrically free \(G\)-action. There is an effective \(G\)-equivariant closed embedding \(Z\hookrightarrow Y\) into a smooth projective geometrically integral canonically polarized variety with a geometrically free \(G\)-action. For every number field \(K\) of degree at most \(B\), every \(G\)-torsor \(T/K\), and every subgroup \(H\le G\), it induces bijections
\[
  \operatorname{Hom}_{G,K}(T,Z_K)\simeq\operatorname{Hom}_{G,K}(T,Y_K),
  \qquad (Z/H)(K)\simeq(Y/H)(K).
\]
The quotient varieties \(Y/H\) are smooth, geometrically integral and canonically polarized. The first bijection identifies points on the twists, using the twist convention in which its points are equivariant maps out of \(T\). Both bijections respect field embeddings. In particular every finite multiset of classes in \(H^1(\mathbb Q,G)\) occurs as the list of torsor fibers above all the rational points of one smooth projective geometrically integral canonically polarized quotient. Equivalently, the finite support guaranteed by Chevalley--Weil can be an arbitrary finite set, with arbitrary specified multiplicities. \cite{Src47}

\subsubsection{One point over every small number field}

The construction uses a smooth projective geometrically integral curve \(C/\mathbb Q\) and a rational point \(p\) with \(C(L)=\{p\}\) for all number fields with \([L:\mathbb Q]\le D\), where \(D=B|G|\). Here is a construction. Choose a prime \(r\ge5\) above the effective uniform bound for prime torsion on elliptic curves over all fields of degree at most \(D\). Every point of degree at most \(D\) on \(X_1(r)\) is a cusp, since \(Y_1(r)\) is the fine moduli scheme of an elliptic curve with a point of exact order \(r\). Fix a rational cusp \(P\), which exists among the cusps over \(0\) on \(X_0(r)\). \cite{Src39} \cite{Src41}

Take a prime \(\ell>D\) and a rational prime \(q\) unramified in all cusp residue fields. Choose a function \(f\) on \(X_1(r)\) with a simple zero at \(P\) and value \(q\) at every other cusp. This is finite jet interpolation by Riemann--Roch, with poles permitted at some closed point outside the cusps. Normalize in \(u^\ell=f\). The extension is geometrically integral by Eisenstein at \(P\) and totally ramified there with unchanged residue field. At another cusp the equation is \'{e}tale and the fiber polynomial \(u^\ell-q\) is irreducible by Eisenstein in the cusp field at a prime above \(q\), so every point above that cusp has degree greater than \(D\). No other point can have degree at most \(D\). The normalization is smooth and projective over the perfect base field, and the unique point above \(P\) has the asserted property. The modular curve, cusps, interpolation and normalization are effective. In particular the pole locus of \(j\) on a normalized modular model recovers the finite cusp subscheme.

\subsubsection{Equivariant interpolation with avoidance of every fixed locus}

Put \(h=|G|\). Embed \(Z\) equivariantly in \(F=\mathbb P^m\) by a very ample \(G\)-linearized bundle. One obtains such a bundle by tensoring the translates of a very ample bundle, with its permutation linearization. Let \(N\) be a large multiple of \(h\) and let \(G\) act regularly by permutations within each successive block of \(h\) factors on \(C^N\). Set
\[
V=\mathbb P^m\times C^N,\qquad F=\mathbb P^m\times\{p^N\}\subset V
\]
with the diagonal action, using the same notation for the identified copy of projective space. For every nonidentity \(g\), a point of \((C^N)^g\) has equal coordinates along each cycle of the permutation. All cycles have length at least two, so \(\dim V^g\le m+\lfloor N/2\rfloor\). Take \(c=m+\lfloor N/2\rfloor+1\).

We will use \(c\) invariant sections of \(L_V=\mathcal O_{\mathbb P^m}(a)\boxtimes A^b\), for \(A\) a very ample linearized bundle on \(C^N\). Such an \(A\) can be chosen as the external product of identical very ample bundles on the curve factors. Choose \(a,b\) divisible by \(h\), so every stabilizer acts trivially on the fibers of this linearized line bundle. Take \(a=hd_0\) sufficiently large that the degree-\(d_0\) forms vanishing on \(Z\) generate its ideal sheaf and \(\mathcal O(a)\) separates the values at any orbit of at most \(h\) distinct geometric points. The invariant degree-\(a\) part of the ideal has base locus exactly \(Z\) on geometric points. Indeed, for any \(x\notin Z\), choose a degree-\(d_0\) form vanishing on \(Z\) and nonzero at all the points of its orbit, by avoiding finitely many linear hyperplanes. The product of its translates is invariant and nonzero at \(x\). The space of invariant forms is computed over \(\mathbb Q\) by linear equations and commutes with base change. Increase \(N\) so that \(c\) is at least its dimension, \(N-c+1>\dim Z\), and \(d-c\ge2\) for \(d=\dim V\). Prescribe that the restrictions of the \(c\) sections on \(F\) are the invariant forms from a basis, padding with zero restrictions.

Choose also invariant transverse first derivatives along \(F\). A nonvanishing invariant section at \(p^N\) of \(A^b\) supplies an equivariant trivialization there. The first-order jets of its sections vanishing at \(p^N\) surject onto the cotangent space tensored with the fiber, by very ampleness. The restrictions and normal derivatives thus can be prescribed independently using products with spatial sections and averaging over \(G\). At any geometric point of \(Z\) the orbit is free. Interpolation of spatial values on that orbit, followed by averaging, permits every normal covector at the chosen point. For \(c\) sections the rank-deficient \(c\times N\) normal matrices have codimension \(N-c+1\). As this exceeds \(\dim Z\), a general rational choice of equivariant normal derivatives is surjective everywhere on \(Z\). This yields smoothness at every point of the final zero scheme on \(F\). All sections vanish on \(Z\) scheme-theoretically, and their common support on \(F\) is exactly its support.

Vary each section independently by \(H^0(V,L_V I_F^2)^G\). For any orbit off \(F\) choose an \(A\)-section vanishing at \(p^N\) and nonzero at every base coordinate of that orbit. Its square vanishes doubly on \(F\). Products with sections of the remaining bundle supply all prescribed first jets on the finite orbit for sufficiently large degrees. For a uniform jet bound, separate one point from each other point by a very ample section, multiply their squares to kill all other jets, and supply the chosen jet by one additional very ample power. The total power is bounded in terms of \(h\); a nonvanishing section can fill a remaining degree. Averaging these products separates every first jet at a free point off \(F\). At a nonfree point it separates at least the value, because the stabilizer acts trivially on the line fiber.

For a free point off \(F\), failure of smoothness at the common zero locus has codimension \(c+(d-c+1)=d+1\) in the coefficient parameters, by first-jet separation. Its incidence therefore has non-dense image. For a nonfree point off \(F\), the common zero condition has codimension \(c\), and each of the finitely many fixed loci has dimension less than \(c\). Thus a general tuple has no zero at any nonfree point off \(F\); on \(F\) its zeros lie in the free input locus. A rational tuple gives a smooth, geometrically free complete intersection \(Y\). The Koszul resolution and Kodaira vanishing for negative powers of \(L_V\) below degree \(d\) give geometric connectedness since \(c<d\). Smoothness then gives geometric integrality. Adjunction makes \(K_Y=(K_V\otimes L_V^c)|_Y\) ample for the large chosen degrees. Polynomial smoothness, fixed-locus and rank tests make the search for this tuple effective. For the empty input the same construction uses sections on \(F\) with empty common zero locus.

This is a relative extension of the free-action complete-intersection method: the invariant tuple is constrained along an entire arithmetic slice while the fixed loci are still avoided. \cite{Src22}

\subsubsection{Exactness for every twist and quotient}

Every point of \(Y(L)\) for \([L:\mathbb Q]\le D\) lies on the slice \(F\), and the defining equations there give exactly \(Z(L)\). The scheme embedding is equivariant. A \(G\)-torsor over \(K\) splits over a field extension of degree at most \(h\): its Galois action on the geometric torsor is left multiplication by the image subgroup after a basepoint is chosen, and the kernel cuts out such an extension. After this extension, a \(G\)-equivariant map from the torsor to \(Y\) takes its entire split domain to \(Z\). It therefore factors through \(Z_K\) by faithfully flat descent of the factorization through a closed subscheme. This gives the first bijection.

Each quotient by a subgroup \(H\) is projective, and \(Y\to Y/H\) is finite \'{e}tale because the action is free. Its canonical bundle pulls back to \(K_Y\), so it is ample. For any point of \((Y/H)(K)\), its \(H\)-torsor fiber splits over an extension of \(K\) of degree at most \(|H|\). The lift belongs to \(Z\) by the degree bound and the quotient point thus belongs to \(Z/H\). The quotient of \(Z\) embeds as a closed subscheme: on affine quotients this follows from exactness of finite-group invariants in characteristic zero. This proves the second bijection. All constructions respect field extension in the asserted range.

For each desired fiber take \(Z\) to contain one copy of its representing torsor \(T_i\), by disjoint union, with the given action. Then \(Z/G\) is a disjoint union of one \(\mathbb Q\)-point for each copy. The rational points of \(Y/G\) are just these points and their torsor fibers are exactly the specified \(T_i\). More generally one can take \(Z=\bigsqcup_i T_i\times V_i\) with arbitrary projective schemes \(V_i/\mathbb Q\), to prescribe complete point sets for a finite list of distinct twists. A \(G\)-equivariant map from a torsor over a field to another torsor is an isomorphism, so each twist only sees the \(V_i\) whose torsor becomes isomorphic to it. This applies simultaneously across degrees at most \(B\).

For completeness, in the reverse direction the possible fiber classes of any fixed proper finite \'{e}tale \(G\)-torsor over a number field form a finite set. Spread the cover and its proper base outside a finite set of primes. Properness extends each rational point at every remaining prime, and finite \'{e}taleness makes its torsor unramified there. Hermite--Minkowski gives finitely many splitting fields of degree at most \(h\) with that ramification restriction, and each has finitely many homomorphisms to the finite group. Thus arbitrary finite support is the exact range.

\subsection{A canonically polarized envelope with one exceptional Albanese fibre}

Let \(Z\subset\mathbb P^m_{\mathbb Q}\) be nonempty, reduced and geometrically connected of positive dimension, with a rational point. For each integer \(r\), let \(Z_r\) be the locally closed stratum of \(Z_{\overline{\mathbb Q}}\) where the spatial Jacobian of the ideal of \(Z\) has rank \(r\). Its embedding dimension there is \(m-r\). Put
\[
D(Z)=\max\left(2,\ \dim Z+1,\
  \max_{Z_r\ne\varnothing}\{m-r+\dim Z_r\}\right).
\]

\textbf{Theorem.} For every \(D\ge D(Z)\) there is a smooth projective geometrically integral canonically polarized \(D\)-fold \(Y/\mathbb Q\) with a closed embedding of \(Z\). There is a normal projective geometrically integral \(D\)-fold \(S\), with one singular point \(s\) and one rational point, and a projective resolution \(h:Y\to S\) which is an isomorphism away from \(s\) and has \(h^{-1}(s)=Z\) scheme-theoretically. The variety \(S\) has no geometric rational curves. Every nonconstant rational curve in \(Y\), over every extension field, lies in \(Z\).

The variety \(Y\) has maximal Albanese dimension and precisely one positive-dimensional geometric Albanese fibre, which is \(Z\) with its given reduced scheme. For a fixed positive-genus singleton curve \(C/\mathbb Q\) and an integer \(N\),
\[
\operatorname{Alb}(Y)\cong \operatorname{Jac}(C)^N,\qquad
 \pi_1(Y(\mathbb C))\cong\prod_{i=1}^N\pi_1(C(\mathbb C)).
\]
Every rational point of \(Y\) belongs to \(Z\). For every \(K/\mathbb Q\), the restriction of \(R\)-equivalence from \(Y(K)\) to \(Z(K)\) equals \(R\)-equivalence on \(Z(K)\). The geometric points of positive-degree genus-zero stable-map spaces also have source image in \(Z\).

The uniform bound \(\max(2,m+\dim Z)\) suffices. Any embedding into a smooth variety requires dimension at least \(\max_r(m-r)\). The sharper displayed bound is sufficient.

\subsubsection{Constructing the isolated fibre}

Choose \(C/\mathbb Q\) of positive genus with \(C(\mathbb Q)=\{p\}\) using Poonen's construction, which starts from a curve of genus at least two. Fix \(a>m+1\) such that the degree-\(a\) forms in the ideal sheaf generate it. Choose a generating list and append zero forms until the number \(c\) of equations exceeds \(m+D\). Put \(N=c-m+D\), \(B=C^N\), \(b_0=p^N\), \(V=\mathbb P^m\times B\), and \(F=\mathbb P^m\times\{b_0\}\). With \(H\) very ample on \(B\), take \(b\) large and use \(L=\mathcal O(a)\boxtimes H^b\). Prescribe the restrictions on \(F\) of the \(c\) sections of \(L\) to be the chosen equations. \cite{Poonen}

Base jet interpolation with \(H^b\) independently prescribes the normal first derivatives along \(F\), with arbitrary spatial coefficients in \(H^0(\mathbb P^m,\mathcal O(a))\). On \(Z_r\), the spatial Jacobian has rank \(r\). The remaining condition for smoothness is surjectivity of a \((c-r)\)-by-\(N\) matrix given by the normal derivatives in the quotient by the spatial image. At each geometric point these entries range over the full matrix space by evaluation of degree-\(a\) forms. The rank-failure codimension is
\[
N-(c-r)+1=D-(m-r)+1>\dim Z_r.
\]
For each stratum the bad incidence has smaller dimension than the parameter space. Choose rational normal jets outside the closures of those incidences. They make the zero locus smooth at every geometric point over \(b_0\).

Away from \(F\), variations of each equation in \(H^0(V,L I_F^2)\) supply arbitrary first jets. Take the square of a section of \(H\) that vanishes at \(b_0\) and is nonzero at the point's base coordinate. Multiplying by sections of \(\mathcal O(a)\boxtimes H^{b-2}\) supplies the jets because that remaining bundle separates first jets. The same variations separate values at two distinct spatial points over a common base point outside \(b_0\), by independent evaluations of \(\mathcal O(a)\) at the two points.

At a fixed point off \(F\), failure of smoothness imposes \(c\) zero values and a rank failure of codimension \(m+N-c+1\) on the derivative matrix. The combined codimension exceeds the dimension of the point parameter. Two different spatial points over the same base point outside \(b_0\) require \(2c\) vanishing values, against a point-pair parameter space of dimension \(N+2m<2c\). Requiring a given spatial tangent direction at a point of the zero locus to survive imposes \(2c\) conditions, against a point-and-direction space of dimension \(N+2m-1\). The closures of all three bad incidence images are proper. The resulting open parameter space has a rational point. The incidences and admissible section tuples are checkable by polynomial elimination.

Thus \(Y\) is a smooth complete intersection of dimension \(D\) with scheme-theoretic fibre \(Z\) above \(b_0\). Kodaira vanishing and Serre duality give \(H^q(V_{\overline{\mathbb Q}},L^{-j})=0\) for \(q<\dim V\) and \(j>0\). In the Koszul resolution the inverse powers only contribute in total degrees at least \(\dim V-c=D>0\). It follows that \(H^0(Y_{\overline{\mathbb Q}},\mathcal O)=\overline{\mathbb Q}\), so smoothness and geometric connectedness give geometric integrality. Adjunction gives ample \(K_Y\), since \(ca-m-1>0\) on the spatial factor and \(K_B\otimes H^{bc}\) is ample on the product of positive-genus curves. Restricting \(\mathcal O(1)\boxtimes H\) to \(Y\) preserves the given spatial embedding and the degrees of all lines in \(Z\).

\subsubsection{Normality and the exact contraction}

The projection \(\pi:Y\to B\) off \(b_0\) is proper, universally injective and unramified. The pair incidence excluded two distinct geometric points in a fibre. The tangent incidence excluded every nonzero fibre tangent at a geometric point. Universal injectivity and the unramified condition follow from these geometric tests. Proper, unramified and universally injective morphisms are closed immersions. \cite{Src4}

Factor the proper map as \(Y\xrightarrow h S\xrightarrow i B\) by Stein factorization. The finite morphism \(i\) factors through the integral scheme-theoretic image of \(\pi\). On an affine open in \(B\) meeting the image, the corresponding ring of \(S\) is the ring of regular functions on an open of the normal integral \(Y\). That ring is integrally closed in its fraction field. Any rational function integral over it belongs to every local ring of the open, by normality, and is therefore regular throughout. Since \(\pi\) is a closed immersion off \(b_0\) and \(\dim Y>\dim Z\), \(S\) is the finite birational normalization of the image. The same reasoning over an algebraic closure gives geometric normality and integrality. The map \(h\) is an isomorphism off the special fibre.

The connectedness of the geometric \(\pi\)-fibre at \(b_0\) implies that \(i^{-1}(b_0)\) has exactly one geometric point, since the map \(h\) is surjective with geometrically connected fibres, and \(i\) is finite. That point \(s\) is rational in characteristic zero. The extra ideal on \(Z\) imposed by taking the \(h\)-fibre over \(s\) is nilpotent, since the Artinian \(i\)-fibre over \(b_0\) has support \(\{s\}\). The ideal vanishes by reducedness, proving \(h^{-1}(s)=Z\) as schemes. \cite{Src3}

The variety \(S\) is projective because it is finite over \(B\), and \(S(\mathbb Q)=\{s\}\) because \(B(\mathbb Q)=\{b_0\}\). It is smooth away from \(s\) by comparison with \(Y\). If smooth at \(s\), the determinant of \(dh\) would give a nonzero effective exceptional divisor \(K_Y-h^*K_S\). The Jacobian determinant vanishes on the positive-dimensional fibre and is generically a unit, so its vanishing has a divisor on the regular source. Since \(K_Y\) is ample, the exceptional divisor would be \(h\)-nef. The negativity lemma excludes a nonzero effective exceptional nef divisor. Thus \(s\) is singular. \cite{Src10}

Every geometric rational curve maps constantly to \(B\) by positive genus of its factors. It maps constantly to \(S\) because \(i\) is finite. For maps to \(Y\), nonconstancy forces the image to lie over \(b_0\), since elsewhere the fibres have at most one geometric point. The map then factors through the fibre \(Z\). A positive-degree genus-zero stable map has its nonconstant components in \(Z\), and its constant components there too by connectedness and agreement at the nodes. This last argument applies to geometric moduli points and makes no assertion about infinitesimal families.

\subsubsection{The Albanese map and fundamental group}

The defining sections span a linear system on \(V\) with base scheme \(Y\), and their differentials are independent along \(Y\). Choose a general ordered basis of the span. The successive zero loci of its initial segments are smooth along \(Y\) by the independence of the differentials. Away from \(Y\) the span is base-point-free. Successive Bertini applications make the initial segments define smooth ample sections off \(Y\) as well. The final dimension \(D\ge2\) gives connected sections by ample connectedness, or by the same Koszul and Kodaira argument for each initial segment. Each inclusion of a smooth ample section of dimension at least two induces an isomorphism on complex fundamental groups and on integral \(H^1\) by Lefschetz. Iterating gives
\[
\pi_1(Y(\mathbb C))\cong\pi_1(V(\mathbb C))
    \cong \prod_{i=1}^N\pi_1(C(\mathbb C)),\qquad
H^1(V(\mathbb C);\mathbb Z)\cong H^1(Y(\mathbb C);\mathbb Z).
\]
\cite{Src28}

The \(H^1\) isomorphism preserves Hodge structures by functoriality. It makes pullback on \(\operatorname{Pic}^0\) an isomorphism over \(\mathbb C\), and hence over \(\mathbb Q\). Duality identifies \(\operatorname{Alb}(Y)\) over \(\mathbb Q\) with \(\operatorname{Alb}(V)=\operatorname{Jac}(C)^N\). Choose a base point in \(Z(\mathbb Q)\). Under this identification the Albanese map is \(\pi\) followed by the product of Abel--Jacobi embeddings based at \(p\). These are closed immersions for curves of positive genus. The unique positive-dimensional Albanese fibre is therefore scheme-theoretically \(Z\), and the Albanese image has dimension \(D\). Its Stein factor is the normal contraction just constructed.

For the universal arithmetic graph, the reduced union of the two relative cones is geometrically connected: every geometric cone point lies on a ruling to its apex and the two cones share a nonempty equator. Its apex supplies a rational base point. All its prescribed equivalence classes and local ruling chains therefore occur in one fibre of the Albanese map of a canonically polarized variety of maximal Albanese dimension. Universality over \(\mathbb Q\) retains the arithmetic hypothesis that supplies the polynomially existential graph. The envelope and contraction apply to every reduced geometrically connected projective input of the stated kind.

\subsubsection{Abelian fundamental group and arithmetic covers}

One may take \(C\) to be the singleton elliptic curve
\[
y^2+y=x^3+x^2-12x-21 .
\]
With this choice \(\operatorname{Alb}(Y)=B=C^N\), the only rational point of the Albanese variety is its identity, and \(\pi_1(Y(\mathbb C))=\mathbb Z^{2N}\). This is the curve 67.a1 in the LMFDB. Here is a direct check of its singleton property using the analytic-rank-zero theorem. Its integral equation has discriminant \(-67\) and \(c_6=14408\), so it has conductor 67 and split multiplicative reduction there: \(-c_6\equiv-3\equiv8^2\bmod67\). The global root number is \(+1\). The counts in characteristics 2 and 17 are \(1\) and \(15\), respectively. In characteristic two there are no affine points, and in characteristic 17 precisely \(x=0,1,3,6,8,13,16\) have solutions, two for each \(x\). The prime-to-residue-characteristic injections at these good primes show that the rational torsion is trivial.

Let \(\rho=\exp(-2\pi/\sqrt{67})<1/2\). By modularity and the positive sign in the weight-two functional equation, splitting the Mellin integral at \(1/\sqrt{67}\) gives
\[
L(C,1)=2\sum_{n\ge1}(a_n/n)\rho^n .
\]
The first two terms of the inner sum are \(\rho+\rho^2\), since \(a_1=1\) and \(a_2=2\) by the point count. The Hasse bound and multiplicativity give \(|a_n|/n\le\tau(n)/\sqrt n\le2\), where the final bound pairs divisors. The absolute tail after the second term is at most \(2\rho^3/(1-\rho)<2\rho^2<\rho+\rho^2\). Hence the central value is positive. The analytic-rank-zero theorem for modular elliptic curves gives Mordell--Weil rank zero, proving \(C(\mathbb Q)=\{O\}\). \cite{Src29} \cite{Src40}

For either choice of singleton curve, \(\pi\) induces an isomorphism on geometric \'{e}tale fundamental groups by the complex comparison theorem and the topological isomorphism above. For the arithmetic \'{e}tale fundamental groups, compare the exact sequences over \(\operatorname{Gal}(\overline{\mathbb Q}/\mathbb Q)\) using the chosen rational point of \(Z\) and its image \(b_0\). The map on geometric kernels is an isomorphism and the map on the common Galois quotient is the identity, so the map on the arithmetic fundamental groups is an isomorphism. The resulting pullback equivalence of finite \'{e}tale covers of \(B\) and \(Y\) includes disconnected covers. In particular every finite \'{e}tale cover of \(Y\) restricts over \(Z\) to the product of \(Z\) with a finite \'{e}tale scheme over the ground field, obtained by taking the corresponding cover's fibre over \(b_0\). \cite{Src8}

\subsubsection{Topology of the contraction and numerical curve classes}

Over \(\mathbb C\), the underlying topological space of \(S\) is the quotient of \(Y\) collapsing \(Z\) to one point. This follows from the description of all fibres and the compact-to-Hausdorff quotient criterion. The projective pair is triangulable as a compact semialgebraic pair. Its closed inclusion is therefore a cofibration, and van Kampen gives
\[
\pi_1(S(\mathbb C))=\pi_1(Y(\mathbb C))/
   \langle\!\langle \operatorname{im}\pi_1(Z(\mathbb C))\rangle\!\rangle .
\]
The image of \(\pi_1(Z(\mathbb C))\) here is trivial: \(\pi_1(Y(\mathbb C))\to\pi_1(B(\mathbb C))\) is an isomorphism and \(Z\to B\) is constant. Thus \(S,Y,B\) have identical fundamental groups via the displayed maps. The same comparison and arithmetic exact sequence as for \(Y\) show that every finite \'{e}tale cover of \(S\) comes from \(B\).

If \(D\ge3\), the iterated Lefschetz isomorphisms in degrees one and two respect the Hodge filtrations. The exponential sequences identify \(\operatorname{Pic}(Y_{\mathbb C})\) with \(\operatorname{Pic}(V_{\mathbb C})=\mathbb Z[\mathcal O(1)]\oplus\operatorname{Pic}(B_{\mathbb C})\), by the projective bundle formula for the last equality. Every contracted curve lies in \(Z\), so the second summand pairs with it by zero and the first by its positive spatial degree. The numerical classes of all contracted curves are therefore positive multiples of one class, and their relative numerical space has rank one.

\subsection{Exact smooth hypersurface realizations over finitely generated fields}

\textbf{Theorem.} Given a finitely generated field \(K\), polynomial equations \(f_1=\cdots=f_s=0\) in \(m\ge1\) variables over \(K\), and a polynomial inequation \(h\ne0\), one algorithm produces a smooth geometrically integral affine hypersurface \(H\subset\mathbb A_K^{m+1}\). Projection to the \(m\) input coordinates gives a bijection from \(H(K)\) to the specified solution set, with an effective inverse. If \(K\) is infinite and the compressed equation is nonconstant, the projection is finite \'{e}tale onto an explicit principal open of \(\mathbb A^m_K\). If \(K\) is finite, the hypersurface can instead be chosen smooth projective with all its \(K\)-points in the affine chart. In the finite-field case, one construction works simultaneously over every extension of degree at most a prescribed bound, with no points at infinity over those extensions.

The field is given by finite generators and an explicit finitely generated field presentation, so equality and polynomial algebra are effective. The assertion is an exact witness-preserving reduction, with one additional coordinate. The infinite-field proof uses the existence of a singleton curve over global fields and an effective genus bound for curves dominated by the given coefficient field.

\subsubsection{Large-genus singleton curves and the coefficient field}

Over each global field \(k\), Poonen constructs a smooth projective geometrically integral curve \(C_0\) with one \(k\)-rational point \(P\). The point can be found by enumeration. There are such curves of arbitrarily large genus, effectively. Choose a prime \(\ell\) different from the characteristic, and an integer \(r\) coprime to \(\ell\), with \(r\ge2g(C_0)+1\). In \(|rP|\), choose an effective divisor of geometric multiplicity one disjoint from \(P\). This is possible because the linear system is very ample, the hyperplanes through \(P\) or tangent to the curve form proper closed loci, and an infinite field has a point in the complementary open. Equivalently choose a function \(a\) with \(r\) simple geometric zeros and a sole pole of order \(r\) at \(P\).

Normalize \(C_0\) in \(y^\ell=a\). The cover \(C\) is geometrically integral by the order-one valuation at a zero. Off the zeros and the pole it is \'{e}tale. At a zero the equation has the form \(y^\ell=t u\) with \(t\) a local parameter and \(u\) a unit, which is smooth. At the pole write \(a=t^{-r}u\) and choose integers \(b,c\) with \(b\ell-cr=1\). The field generator \(w=t^b y^c\) has equation \(w^\ell=t u^c\), which gives the smooth local model with exactly one \(k\)-point over \(P\). Here \(c\) is coprime to \(\ell\), so \(w\) does generate the extension. The same local calculations work geometrically, even if \(k\) is imperfect. Every \(k\)-point of \(C\) maps to \(P\), so the unique point above \(P\) is the entire \(C(k)\). By tame Riemann--Hurwitz,
\[
 2g(C)-2=\ell(2g(C_0)-2)+(r+1)(\ell-1).
\]
These operations are effective using spaces of sections on the curve, finite extensions and normalization. \cite{Poonen}

Now let \(K\) be infinite and finitely generated. It has a global subfield \(k\) over which it is regular. In characteristic zero take the relative algebraic closure of \(\mathbb Q\) in \(K\). In positive characteristic start with a separating transcendence basis over the prime field. With \(t\) its first member, take the relative algebraic closure of \(\mathbb F_p(t)\) in \(K\). It is a finite global field extension, \(k\) is algebraically closed in \(K\), and the remaining transcendence basis still makes \(K\) separably generated over \(k\). These conditions give a geometrically integral model of \(K/k\). Both cases admit an effective search that does not require a fixed algorithm for relative algebraic closure. Enumerate global-field presentations, tested embeddings and projective geometrically integral varieties over each whose function field is identified with \(K\) by rational expressions. Verify the two inverse presentations on generators and check geometric integrality by polynomial algebra. Existence guarantees termination.

Use a projective geometrically integral model \(X/k\) of dimension \(d\). If \(d=0\), then \(K=k\). For \(d>0\), a general complete intersection of \(d-1\) hyperplanes of a very ample embedding of \(X_{\bar k}\) is an integral curve. Let \(g_*\) be its arithmetic genus, given by the finite difference of the Hilbert polynomial. The normalization of this curve has genus at most \(g_*\). For every dominant rational map \(X_{\bar k}\dashrightarrow D\) to a smooth projective curve, the hyperplanes can be chosen so the map remains nonconstant on the section. Indeed, for two distinct general points of \(D\), the closures of the fibers have dimension \(d-1\), and the intersection with the indeterminacy complement in each closure has smaller dimension than the closure. A general section meets each fiber closure by projective dimension and degree, and misses the complementary subset in it. For \(d=1\) use \(X_{\bar k}\) itself. The induced map on the normalization is a nonconstant morphism of smooth projective curves, so \(g(D)\le g_*\) when \(g(D)\ge1\). In positive characteristic the purely inseparable part factors through a Frobenius twist, which does not change genus, before applying separable Riemann--Hurwitz.

Choose the preceding singleton curve \(C/k\) with \(g(C)>\max(1,g_*)\). A \(K\)-point of \(C\) is a rational map \(X\dashrightarrow C\). It has geometrically constant image by the genus bound. Its residue field is algebraic over \(k\) and contained in \(K\), hence equals \(k\) by regularity. Therefore \(C(K)=C(k)=\{P_C\}\), with \(P_C\) known. This makes the same curve available for every input system over \(K\).

\subsubsection{A plane equation for the singleton curve}

Over the infinite field \(k\), choose a finite morphism \(T\colon C\to\mathbb P^1\) so that \(T(P_C)=0\) and both fibers over zero and infinity are geometrically reduced. To construct it, choose sections of a high power of a very ample line bundle. A section vanishing at \(P_C\) can be chosen to have a simple zero there and distinct zeros elsewhere by the very ampleness of the line bundle after twisting by \(-P_C\). Choose a second section with distinct zeros, disjoint from the first. Their ratio has the required fibers and all its geometric poles are simple.

Over the affine \(T\)-line the coordinate ring \(B\) is finite free over \(k[T]\), because it is finite torsion free over a PID. Using Riemann--Roch and avoiding a finite union of proper linear subspaces, choose \(y\in B\) taking distinct values at the geometric points over zero. Its characteristic polynomial \(P_0(T,Y)\) is monic and specializes over zero to a squarefree polynomial of degree \(b=\deg T\). Hence \(y\) generates the generic field extension both over \(k\) and over \(\bar k\). Put \(\Delta(T)=\operatorname{disc}_Y P_0\). On \(\Delta\ne0\), \(P_0=0\) gives the original curve there: the monic algebra with invertible discriminant is finite \'{e}tale and normal, and the finite map to its normalization inside the same function field changes nothing. All section and polynomial choices are effective by enumeration and elimination.

\subsubsection{Compress, pull back, and encode the open condition}

For \(s\ge1\), take a finite separable extension \(M/k\) of degree \(s\) with basis \((e_i)\). Over a global field one can obtain it by lifting a monic irreducible of degree \(s\) at a finite prime. The extension remains a field over \(K\) by regularity. The norm polynomial
\[
 f(x)=N_{MK/K}\!\left(\sum_i e_i f_i(x)\right)
\]
vanishes exactly at the simultaneous solutions. For no equations set \(f=0\).

Assume \(f\) is nonconstant and \(h\) is nonzero as a polynomial. Write \(P_0=Y^b+\sum_{i<b}b_i(T)Y^i\) and \(D(x)=\Delta(f(x))h(x)\). Output
\[
 (D(x)Z+1)^b+\sum_{i<b}b_i(f(x))D(x)^{b-i}(D(x)Z+1)^i=0 .
\]
Its left-hand side is 1 modulo \(D\). Over \(D\ne0\) it is the pullback of \(P_0=0\) via \(T=f(x)\) and \(Y=Z+D(x)^{-1}\). It is therefore finite \'{e}tale over the principal open and smooth. A \(K\)-point must project to the unique point of \(C(K)\) with \(T=0\). Conversely \(f(x)=0\) and \(h(x)\ne0\) give one lift, with \(Z=y(P_C)-1/D(x)\).

For geometric integrality, after base change to \(\overline K\) and a linear coordinate change, view \(f\) as a polynomial in \(x_1\) of degree its total degree \(e\), with nonzero scalar leading coefficient \(a_e\). The coefficient ring of the curve is a domain over \(\overline K\). On its function field, extend the valuation at any simple geometric pole of \(T\) by a Gauss valuation in the other coordinates. The reversed polynomial \(T^{-1}U^e(f(U^{-1},x')-T)\) is Eisenstein. Its leading term has unit coefficient, every lower coefficient has positive valuation, and its constant term \(a_e/T\) has valuation one. Thus \(f(x_1,x')-T\) is irreducible in the fraction field. Its leading coefficient is a scalar unit, so the quotient before passing to the fraction field is free over the domain in the remaining coordinates, embeds in that field quotient, and is a domain. Removing \(h=0\) is a nonempty open because the original finite \'{e}tale cover dominates the spatial affine space. This proves geometric integrality, including positive characteristic.

If \(f=0\) identically and \(h\) is nonzero, use \(h(x)Z=1\), whose projection is an isomorphism to the required open. If the set is empty because \(h=0\) identically or \(f\) is a nonzero constant, use the nonconstant construction with \(h=1\) and a fixed irreducible quadratic over \(k\) in \(x_1\). It remains irreducible over \(K\), so the output is pointless. This completes the reduction for infinite finitely generated fields.

\subsubsection{A uniform degree bound and optimal coordinate overhead}

For a fixed infinite \(K\), one may use one fixed separable quadratic extension, obtained from \(k\) and still a field over \(K\). In the basis \(1,\theta\), its norm \(q(u,v)=N(u+v\theta)\) vanishes exactly when \(u=v=0\). Combine the input equations in a balanced binary tree using \(q\), padding with zero polynomials. For \(s\ge1\), a tree of \(\lceil\log_2 s\rceil\) levels produces a polynomial of degree at most \(2^{\lceil\log_2 s\rceil}\max_i\deg f_i\), with \(O(s)\) arithmetic gates beyond those of the input equations. The polynomial is identically zero exactly when every input equation is identically zero. If a nonzero compressed polynomial might be constant, multiply it by a fixed irreducible quadratic in \(x_1\) over \(k\). This preserves zeros and forces every nonzero result to be nonconstant. With expanded input polynomials over a fixed effective coefficient presentation with a polynomial-time zero test, detecting the all-zero input uses just the coefficient tests. The displayed output is then a polynomial-size arithmetic circuit of degree \(O_K(s\max(1,\max_i\deg f_i)+\deg h+1)\). The pointwise degree bound also holds without the complexity assumption on coefficient encoding.

For infinite \(K\) a uniform construction into \(m\) ambient coordinates with identity readout cannot have the same exactness, even on inputs consisting of one nonzero equation. The \(K\)-points of \(x_1(x_1-1)=0\) are Zariski dense in both parallel hyperplanes. A defining polynomial for a hypersurface preserving them would vanish along both hyperplanes, so it would have both distinct linear factors. This contradicts geometric integrality. Thus one extra coordinate is optimal for this coordinate-preserving format.

\subsubsection{Finite fields and simultaneous bounded extensions}

Let \(K=\mathbb F_q\) and fix an extension degree bound \(b_0\ge1\). Enumerate the closed points of \(\mathbb P^{m+1}\) of degree at most \(b_0\). This finite set is computable by listing points over \(\mathbb F_{q^j}\) and grouping Frobenius orbits. The desired closed points are precisely those in the affine chart \(X_0=1\) with last coordinate \(Z=0\) and spatial tuple satisfying the input. All other low degree points, including those at infinity, must be avoided. At desired points prescribe a vanishing value and a nonzero first derivative in the \(Z\)-direction in the first infinitesimal neighborhood; at each excluded point prescribe a nonzero value. Under local trivializations these are nonempty Taylor conditions on sections of \(\mathcal O(D)\). Poonen's Bertini theorem with Taylor conditions gives smooth projective hypersurfaces satisfying them for sufficiently large \(D\). Smoothness away from the chosen finite subscheme follows directly from the theorem and at its points from the prescribed jets. A smooth hypersurface in projective space of dimension at least two is geometrically integral: distinct geometric components would meet and make it singular, and nonreducedness is also excluded. A search over homogeneous equations with elimination tests finds a suitable hypersurface. Its affine chart has exactly one lift \((x,0)\) of each desired solution over every listed extension and no other points. \cite{Src20}

\section{Conic distance, witness height and adelic separation}\label{sec:distances}

\subsection{Direct R-equivalence and exact graph distance on one elliptic curve}

Given an existential polynomial undirected graph on affine rational points of a fixed elliptic curve \(A/\mathbb Q\), there is a smooth projective geometrically integral canonically polarized \(Y/\mathbb Q\) with one marked copy of \(A\). For distinct specified vertices, a single rational curve with rational endpoint parameters joins them exactly when they are adjacent. An adjacent pair lies on an embedded conic. The shortest rational-curve chain has length exactly graph distance, and the minimum total morphism degree is twice graph distance in a fixed embedding. Disconnected pairs have no chain. Without adding any rational edge one can make every pair of distinct specified vertices lie on a conic over every completion. Their minimum degree for a single local curve is also two.

In particular, using the existential rational integrality theorem and DPRM, direct incidence, ordinary \(R\)-equivalence and conic incidence coincide on one universally marked c.e. equivalence relation in one fixed \(Y\). The two endpoints here are on the same marked curve. \cite{BB}

\subsubsection{Elliptic coordinates and affine witnesses}

Use the quadratic Veronese embedding of a plane cubic model for \(A\), with matrix coordinates \(X_iX_j\) and distinguished coordinate \(\tau(X)=\sum_i X_i^2\). This model is cut out set-theoretically by quadratic equations and its linear coordinate conventions. Rank-one symmetric minors give the Veronese surface. The original cubic multiplied by each plane coordinate gives three quartics, hence three quadratic equations in Veronese coordinates imposing the cubic. On real or rational points the coordinate \(\tau\) never vanishes. Denote normalized endpoint vectors by \(f=(1,f_{ij})\) and \(g=(1,g_{ij})\). They satisfy \(\sum f_{ij}^2=\sum g_{ij}^2=1\), with the sums over all ordered matrix coordinates.

Include the normalized endpoint coordinates in the original affine witness \(x\). Take \(b=1-2z^2\), put \(a=bx\), and store \(w=(a,z,s_1,\ldots,s_4)\) with \(\|w\|^2=1\). Impose the cleared original equations for \(a/b\) and the cleared readout equations for \(f,g\). In the affine source of the conics require \(b\ne0\). Any rational original witness lifts by choosing rational \(z\) sufficiently close to \(1/\sqrt2\) and using four rational squares for the positive residual. Conversely \(b\ne0\) automatically at any rational point of the cleared equations, which still decodes the original witness.

Before bounding the witnesses, one can adjoin the disjoint alternatives \(q^2=13,17,221\), each times the two normalized elliptic charts. This adds no rational pairs, but gives a witness over every completion for every fixed pair of rational marked endpoints. At every odd prime outside \(13,17\) either one unit class is a square or their product is. At \(13\) the number \(17\) is a square, at \(17\) the number \(13\) is a square, at \(2\) the number \(17\) is a square, and all are positive. The marked endpoints have nonzero rational anchor, so remain in that chart over any completion. The bounded witness also lifts these inputs: at the real place choose \(z\) near \(1/\sqrt2\); over \(\mathbb Q_p\) take \(z=0\) and use four squares. Indeed for nonzero \(c\in\mathbb Q_p\) choose a positive rational in its open squareclass, represent that rational by four squares over \(\mathbb Q\), and scale by a \(p\)-adic square root. A positive rational in the class exists by \(p\)-adic density and adding a sufficiently large positive multiple of a sufficiently high power of \(p\).

\subsubsection{The conic family and its projective boundary}

For each bounded witness use the quadratic coordinates
\[
 V=s^2 f+t^2 g,\qquad H_0=st,\qquad
 H_W=st\,w,\qquad H_F=st(f_{ij}),\qquad H_G=st(g_{ij}).
\]
Both endpoints live in the one vertex block \(V\). The map has no basepoint. If \(f\ne g\), the coefficient vectors of \(s^2,st,t^2\) are independent, since the first and third are distinct normalized endpoint vectors and the middle has nonzero \(H_0\). Hence this is an embedded conic.

Let \(Z\) be the projective closure of the family together with the entire \(A\) in its vertex block. The identities
\[
 \|H_W\|^2=H_0^2,\qquad \|H_F\|^2=H_0^2,\qquad \|H_G\|^2=H_0^2
\]
hold on \(Z\). Thus for rational points \(H_0=0\) makes every extra block zero. For each defining quadratic \(F\) of the elliptic image,
\[
 F(V)=\operatorname{pol}_F((H_0,H_F),(H_0,H_G)),\qquad
 \operatorname{pol}_F(u,v)=F(u+v)-F(u)-F(v).
\]
This follows by expanding \(F(s^2 f+t^2 g)\), and holds on the closure. In particular the intersection with the common vertex linear subspace is the elliptic curve set-theoretically over every characteristic-zero field. Over \(\mathbb Q\), the whole boundary \(H_0=0\) is precisely that subspace intersection. On the complementary chart, dividing by \(H_0\) decodes the bounded witness and its two endpoints. The cleared witness and readout equations remain valid on that chart throughout the closure; at rational points \(b\ne0\) then gives an actual original witness. This rules out extra rational vertices and extra rational witnessed pairs at the two kinds of boundary.

\subsubsection{Controlling every rational-curve step}

Let \(\gamma:\mathbb P^1_{\mathbb Q}\to Z\). If \(H_0\) is identically zero on it, the sums of squares vanish over \(\mathbb Q(t)\), which is formally real. Thus all the extra blocks vanish identically and the image lies in \(A\). Such a map is constant. Otherwise its generic point is in the witnessed chart. The decoded endpoints, initially defined on this open part of the parameter line, extend to morphisms to \(A\) by properness. Those morphisms are constant, since \(A\) has positive genus. Denote the fixed normalized values by \(f,g\). The generic witness point is legitimate over \(\mathbb Q(t)\): \(1-2z^2\) never vanishes in this rational function field. Alternatively any rational parameter in the nonempty witnessed open supplies a rational witness for these constants.

On the witnessed chart one has \(V\in\operatorname{span}(f,g)\). The source conics also satisfy, for each coordinate \(i\),
\[
 (V_i-V_0 f_i)(V_i-V_0 g_i)=-H_0^2(f_i-g_i)^2
\]
where \(V_0\) is the anchor of \(V\). These are identities on the chart after clearing denominators, so with constant \(f,g\) they hold along the whole curve. At a vertex parameter, \(H_0=0\) and \(V_0\ne0\). If \(f=g\), the span condition gives that vertex. If \(f\ne g\), select a coordinate \(i\) where \(f_i\ne g_i\). The identity forces the normalized coordinate to equal \(f_i\) or \(g_i\), and the span condition then forces the entire normalized vector to be \(f\) or \(g\), respectively. Hence every nonconstant curve joins points belonging to a single witnessed edge, its endpoints included.

Assign each rational interior point of \(Z\) the midpoint of its witnessed edge in the metric realization of the graph with edge lengths one. Assign each vertex itself. For a loop the assigned point may be the vertex. The previous argument puts the two assigned points of every step in the same closed graph edge. Thus a step advances by at most one graph unit, giving the lower chain-length bound. For a step of degree one the image is a projective line. It cannot contain two distinct vertices: their spanned line lies in the vertex linear block, where \(Z\) intersects only the positive-genus curve \(A\). Such a step advances by at most one half of a graph unit, since its endpoints cannot be the two vertices of the edge. For degree at least two the ordinary bound of one applies. Each step therefore advances by at most half its degree, giving the lower total-degree bound. The conics along a shortest graph path attain both minima.

The same line obstruction holds locally, since the intersection of \(Z\) with the vertex linear block uses the quadratic elliptic equations over any characteristic-zero field. The constructed local conic is thus also of minimum degree for two distinct vertices inside \(Z\). The global metric proof uses positivity over \(\mathbb Q\) and \(\mathbb Q(t)\); no classification of extra local boundary points is needed.

\subsubsection{The smooth envelope and universality}

Use the rational-curve-preserving envelope of Section~\ref{sec:stable}. For completeness, one takes a smooth projective positive-genus curve \(C/\mathbb Q\) with \(C(\mathbb Q)=\{p\}\), puts \(Z\subset\mathbb P^m\) on the fiber \(\mathbb P^m\times\{p^N\}\) of \(\mathbb P^m\times C^N\), and prescribes \(c\) homogeneous generators of a sufficiently large common degree \(a>m+1\) as the restrictions of \(c\) ample sections. For \(N\ge c+m+2\) transverse first jets can be chosen of full rank along \(Z\), since the rank-drop locus has codimension \(N-c+1>\dim Z\). Large curve-factor powers give jet surjectivity away from the fiber even for variations vanishing twice along it. At a common zero away from the fiber, simultaneous zero values and rank failure impose codimension \(\dim(\mathbb P^m\times C^N)+1\) in the parameter space. A rational tuple outside the resulting proper closed locus gives the smooth complete intersection with scheme-theoretic fiber \(Z\). The Koszul resolution and Kodaira vanishing give geometric connectedness and hence geometric integrality; adjunction gives ample canonical bundle. Every rational point and every rational projective-line morphism lie on the specified fiber, the latter because each projection to \(C\) is constant. The projective embedding with \(\mathcal O(1)\) on \(\mathbb P^m\) and a very ample bundle on \(C^N\) preserves all degrees on \(Z\). The high cutting degree is independent of this embedding. \cite{Poonen}

Thus all rational metric assertions persist in the smooth \(Y\), and all local conics persist by the inclusion. For the local minimum degree, any parameter line in \(Y\) through a marked point also projects constantly to the positive-genus factors over the local field. That endpoint fixes its projection to \(p^N\), so this entire morphism lies in \(Z\) and the line obstruction applies. We only use this local necessity for a single curve through the marked pair. For universality take a rational point of infinite order on \(A\) and use its positive multiples as labels, coding a universal c.e. equivalence relation by the standard rational-coordinate enumeration and polynomial existential definition. The one-copy elliptic construction gives direct incidence of a single embedded conic for every distinct equivalent pair. On arbitrary c.e. undirected graphs it gives the exact path metric, including unbounded finite distances. Hence the result is a one-copy statement about chains and minimum degree, in addition to single-curve incidence.

\subsection{Exact chain lengths and witness-height growth for universal R-equivalence}

Let \(Y\) be the fixed smooth projective universal \(R\)-equivalence variety obtained from the two relative cones with ruling lines in its final projective embedding. The arithmetic assertions use the same existential definition of the integers in the rationals as that construction. Two additional conclusions hold.

\begin{enumerate}
\item For any bipartite arithmetic graph used in the construction, the shortest rational-curve chain between its apex vertices has exactly twice their graph distance. In a projective embedding in which the rulings have degree \(D\), the minimum sum of morphism degrees is \(2D\) times graph distance. On the universal marked left apex, distinct equivalent points require exactly four steps and total degree four in the ruling-line embedding.
\item One fixed marked rational point \(P_*\) has a computably enumerable complete \(R\)-class. Its four-line witness-height function is Turing equivalent to the halting problem and eventually strictly exceeds every total computable function of the endpoint height. This uses only chains of four projective lines, with no degree or chain-length optimization inside the height function.
\end{enumerate}

 \cite{BB}

\subsubsection{Exact metric in the two cones}

Denote the two maps of the projective witness scheme by \(f,g:W\to A\). A nonapex point in either cone projects to a well-defined point of \(W\). Assign it the midpoint of the bipartite edge labeled by that point's ordered endpoint pair \((f(w),g(w))\). Assign an apex point its graph vertex. The assignments agree on the common section \(W\). Use one midpoint per endpoint pair even if there are several witnesses for it.

A nonconstant morphism from the rational projective line is contained in one cone, because its domain is integral. It cannot lie entirely in an apex curve of positive genus. Projecting it to \(W\) away from any apex visits is a rational map from the smooth projective parameter line into the proper scheme \(W\), so extends at every missing point by the valuative criterion. The maps \(f,g\) of that extension are constant by the positive genus of \(A\). The curve's projection to the cone base also is constant. Hence both endpoints of a rational-curve step are assigned to the same graph midpoint or one incident apex and that midpoint. A step advances by at most one graph edge in the subdivided graph having one midpoint per original edge.

Every original graph edge has its two ruling steps. Thus the observed chain metric on apex vertices is exactly twice graph distance. The rational-curve-preserving envelope gives the same conclusion in \(Y\) over \(\mathbb Q\). On the universal left marked vertices the edge relation is a symmetric equivalence relation containing the diagonal. Distinct equivalent left vertices have bipartite graph distance two, so their minimum is exactly four steps. Over each completion the preserved cone subvariety still supplies the same four steps for any distinct left pair. The lower bound in the entire envelope is asserted here over the rationals.

Each nonconstant curve in a cone projects constantly to its elliptic base, so the degree of its product polarization \(B\boxtimes\mathcal O(1)\) equals its positive integral spatial degree. If embeddings multiply both polarizations by a common factor \(D\), every nonconstant step has degree a positive multiple of \(D\). The ruling steps have degree \(D\). Therefore the minimum total degree is \(2D\) times graph distance. More generally, for distinct connected apex vertices, exactly \(\ell\) nonconstant steps and a total degree \(Dm\) are possible precisely when
\[
 \ell\ge 2d_{\mathrm{graph}},\qquad m\ge\ell.
\]
To increase the number of steps at fixed individual degree, place distinct intermediate rational points along a ruling. To add any further degree multiple, reparameterize one ruling by a map of the corresponding degree fixing the two endpoint parameters after a linear change. This last degree assertion concerns degrees of parametrizations, including multiple covers. The degree-one ruling embedding gives \(D=1\).

\subsubsection{A single class with eventually dominating witness height}

Fix the projective embedding with line rulings. For a rational point \(Q\), write \(\mathrm H(Q)\) for the maximum absolute primitive homogeneous integer coordinate. For \(P,Q\in Y(\mathbb Q)\), use certificates consisting of exactly four lines in \(Y\) from \(P\) to \(Q\), with three rational junctions. Each line step has distinct endpoints. Let \(\mu(P,Q)\) be the least maximum height of its three junctions, defined when such a witness exists. The predicate \(\mu(P,Q)\le B\) is decidable uniformly in \(P,Q,B\). Enumerate the finitely many primitive coordinate vectors for the three points up to \(B\), test membership in \(Y\), and test containment of each spanned line by substituting its linear parametrization into the defining equations.

Use the computable indexed marking \(P_{e,n}\) from the universal construction. The program column of \(e\) will enumerate a star equivalence relation, whose center is \(0\). An enumerated star member is equivalent to the center and to each other member. Every remaining label is a singleton. Fix disjoint computable sets of leaf labels, one reserved for the halting predicate, and an infinite set for each index \(i\) of a partial computable integer function \(g_i\). All these labels are distinct from the center.

By Kleene's recursion theorem obtain one program \(e_*\) that may use its own index to calculate its marked coordinates. Let \(P_*=P_{e_*,0}\). On the halting leaves, activate marker \(j\) exactly when the corresponding machine halts. For each partial function index \(i\), run the following process in parallel. In its own leaf set computably choose a sequence of distinct endpoints \(Q_{i,n}\) whose heights
\[
 h_{i,n}=\max(\mathrm H(P_*),\mathrm H(Q_{i,n}))
\]
increase strictly. This is possible by scanning distinct unused leaves for a height beyond the previous one, because a bounded projective height gives only finitely many points and the marking is injective in the column. For each \(n\), if all computations of \(g_i(H)\) for \(h_{i,n}\le H<h_{i,n+1}\) halt, set
\[
 t_{i,n}=\max_{h_{i,n}\le H<h_{i,n+1}}g_i(H).
\]
Activate its leaf exactly when the bounded test says there is no four-line certificate from \(P_*\) to \(Q_{i,n}\) with junction height at most \(t_{i,n}\). Bounded testing involves the fixed rational equations and given coordinates; it requires no oracle for the enumerated relation. Everything is dovetailed, so a partial \(g_i\) does not stop unrelated computations. Enumerating the diagonal and all pairs of activated members makes this an actual c.e. equivalence relation. The recursion theorem is applied to this single effective enumerator template, including its ordinary bounded rational-line checks. \cite{Src27}

Whenever the threshold is defined, the test cannot find a certificate. A certificate would make the leaf inactive, and an inactive leaf is globally inequivalent to the center by the exact column theorem. Thus that bounded test returns negative, the leaf is activated, and there is a four-line certificate with \(\mu(P_*,Q_{i,n})>t_{i,n}\). This argument uses the semantic equivalence fixed by the universal construction and the decidability of each finite height search. It does not decide the general witness problem. The reserved halting leaves show that membership in the single \(R\)-class of \(P_*\) is c.e.-hard; it is c.e. by rational-curve enumeration.

Define
\[
 B_{P_*}(H)=
 \max\bigl(\{0\}\cup\{\mu(P_*,Q):
       \mathrm H(Q)\le H,\ \mu(P_*,Q)\text{ is defined}\}\bigr).
\]
If \(g_i\) is total, every threshold in its branch exists and for every \(H\ge h_{i,0}\) some \(n\) has \(h_{i,n}\le H<h_{i,n+1}\). Its activated leaf shows \(B_{P_*}(H)>g_i(H)\). Thus domination is eventual on the entire height axis for every computable rate, with the same fixed \(P_*\) and variety.

The halting oracle computes \(B_{P_*}\) by deciding for each of the finitely many rational \(Q\) up to height \(H\) whether the c.e. four-line search terminates, and computing the least witness height on positives. In the opposite direction, apply the geometric reduction to a reserved halting leaf \(Q\), query \(B_{P_*}\) at its height, and run the finite witness test at that bound. Positives have four-line certificates and negatives have no chain. This gives one-query reduction of halting to the height function. The bound measures junction heights only. The lines are uniquely specified by their two rational junctions, so there is no hidden dependence on a chosen presentation of a map.

\subsection{Effective inseparability in every adelic neighborhood}

Under the existential rational integrality input to the universal construction, there is one smooth projective geometrically integral canonically polarized \(Y/\mathbb Q\) with a computable sequence of rational points \(P_n\) on an elliptic apex and the following properties. Write \(K\) for the closure of those points in the product of local apex spaces.

\begin{itemize}
\item Every marked \(R\)-class is dense in the same compact space \(K\). The marked relation and its complement are both dense in \(K^2\).
\item For every basic open neighborhood meeting \(K\), the relation restricted to its marked points is universal for computably enumerable equivalence relations. Every two distinct marked classes restricted to that neighborhood are effectively inseparable, uniformly in the two class representatives and in the neighborhood.
\item No Baire-one map from \(K\) into any metric space can extend a complete class invariant on the marked locus. A Baire-two real-valued extension of a complete invariant does exist. The same two assertions hold for the real-valued \(0,1\) indicator of \(R\)-equivalence on the marked pairs, viewed as a partial function on \(K^2\).
\item The globally different marked classes remain equal under local \(R\)-equivalence at every completion. The two-cone construction gives four ruling lines for every distinct pair locally and every positive pair globally.
\end{itemize}

The arithmetic graph in this theorem is specified anew. The proof uses the unchanged geometric realization of a c.e. bipartite graph.

\subsubsection{A computable supply in every neighborhood}

Use the same elliptic group \(A\) and a rational point \(P\) of infinite order. Label its orbit by \(a_n=(n+1)P\). For each finite list of places, prescribe rational coordinate neighborhoods of one \(a_k\), in local projective charts. At the real place use rational bounds, and at finite places impose finite precision on the chart coordinates. Membership for another rational \(a_n\) is decidable. These neighborhoods, for all choices of marked centers and precisions, are a basis on the closure once empty opens are omitted: every open in the closure contains a marked point and one such smaller neighborhood.

There are arbitrarily large \(n\) in each prescribed neighborhood. In the finite product of the selected compact local groups, translate the neighborhood by \(-a_k\) to an identity neighborhood \(V\). Choose a smaller neighborhood \(V_0\) with \(V_0-V_0\subseteq V\). For any positive integer \(L\), finitely many translates of \(V_0\) cover that compact product. Two members of the sequence \(j LP\) lie in the same translate. Their difference gives a positive multiple of \(LP\) in \(V\), and adding it to \(a_k\) gives an admissible index exceeding \(L\). Hence search finds a new index in any prescribed neighborhood beyond any finite lower bound.

\subsubsection{An effectively inseparable graph with dense classes}

Fix a standard effective enumeration \(W_u\) of c.e. subsets of \(\mathbb N\). Also fix a universal c.e. equivalence relation \(E_0\) on \(\mathbb N\), as in the original universal construction. Allocate fresh orbit indices by processing an effective list of the following requests, each once. At each request take a fresh index above all indices already allocated and above the finitely many references of this request. For a location request, take the least such index in the indicated neighborhood. Every allocation is therefore computable by the preceding search.

\begin{itemize}
\item For each \(j\), allocate an anchor \(h(j)\), with no placement constraint.
\item For each index \(i\) and basic marked neighborhood \(U\), allocate a new clone in \(U\), and give it one edge to \(i\).
\item For each tuple \((i,j,u,v,U)\), allocate a new index \(z=z(i,j,u,v,U)\) in \(U\). If \(z\) enters \(W_u\) first, give it one edge to \(j\). If it enters \(W_v\) first, give it one edge to \(i\). Fix any tie convention. Leave it without a prescribed edge when neither event occurs.
\end{itemize}

Enumerate the anchor-to-anchor edges \(h(i),h(j)\) whenever \(i\,E_0\,j\). Let \(E\) be the equivalence relation generated by all the edges. It is c.e.; any connection uses a finite enumerated path. Apart from anchor-to-anchor edges, every vertex has at most one downward parent edge, and anchors have none. The downward forest has a unique terminal root for each vertex, since indices strictly decrease. Its undirected components are exactly the sets of vertices with the same terminal root. Hence adding the anchor edges preserves precisely \(E_0\) on the anchors; every passage between their forest components must use an anchor edge. No decisions of c.e. membership were needed for allocation, so \(h\), clones and \(z\) are total computable functions.

Every class enters every basic neighborhood by its clone. In each neighborhood the map that takes \(j\) to the clone of \(h(j)\) reduces \(E_0\) there. Given distinct classes of \(i,j\), suppose disjoint c.e. sets \(W_u,W_v\) contain respectively the restrictions of those classes to \(U\). The point \(z(i,j,u,v,U)\) is in \(U\). If it first enters \(W_u\), it is attached to \(j\), so it also lies in \(W_v\). The other event gives the opposite contradiction. Thus this one computable function produces an index in \(U\setminus(W_u\cup W_v)\), exactly the productive function for effective inseparability in \(U\). This proof treats also representatives originally outside \(U\). \cite{Src44}

\subsubsection{Realization and exact topological obstruction}

Apply the arithmetic edge realization to the symmetric graph \((a_i,a_j)\) with \(i\,E\,j\). Its predicate is c.e. on rational coordinate tuples, hence has the required polynomial existential definition over \(\mathbb Q\) under the rational integrality input. Use the two relative cones and the rational-curve-preserving smooth envelope. Their exact graph theorem gives \(P_i\sim_R P_j\) precisely when \(i\,E\,j\). The local witness component gives every edge at every completion. Taking the indicated left apex identifies its adelic closure with the compact orbit closure of \(A\). Topological and effective statements were proved for the same indexing used by these marked rational points.

There is also a finite-level form of the local assertion. Spread out the cone construction, projective embeddings and closed envelope inclusion outside a finite set of primes \(S\). For \(p\notin S\), the marked base points extend to \(\mathbb Z_p\) sections because the elliptic curve is proper. A chosen local root among \(\sqrt{13},\sqrt{17},\sqrt{221}\) is integral and supplies the witness section over any pair in the extra component. In the cone's projective coordinates the associated ruling is \([s:t]\mapsto[s\,\mathbf w:t]\) for primitive coordinates \(\mathbf w\) of that witness in the relevant fiber, and has no basepoint over \(\mathbb Z_p\). The gluing maps and inclusion preserve the four rulings. Thus the marked pair reductions are joined by the same length bound over every ring \(\mathbb Z/p^k\mathbb Z\), by reducing actual morphisms. Within any prescribed finite combination of these congruence neighborhoods that meets the marked locus, all the effective inseparability assertions still hold.

Fix two distinct marked classes. Both are dense in \(K\), so a map extending a complete invariant has two distinct values on two dense subsets. At every point all neighborhoods contain both values, precluding continuity there. A Baire-one map from a nonempty compact metric space to a metric space has a dense set of continuity points. Thus no such extension is Baire one. For sharpness, assign each marked point the positive integer \(1+\min\{j:P_j\sim_R P_n\}\) and put zero off the marked set. Approximate it pointwise by finite sums of scalar multiples of singleton indicators. Each finite sum is Baire one in the real-valued sense, and the sums converge pointwise, so the extension is Baire two.

For the relation itself, one class squared is dense in \(K^2\) and the product of two different classes is also dense there. Every extension of the indicator is nowhere continuous. Conversely the indicator of the countable set of positive marked pairs, taken to be zero elsewhere, is the pointwise limit of indicators of finite closed sets and therefore is Baire two. This establishes the exact extension regularity. It does not require any topology-induced obstruction on rational points away from the marked apex.

The effective graph construction includes uniform placement of both computable reductions and productive outputs in a prescribed neighborhood.

\subsubsection{Unconditional variant in bounded extension degree}

Program the deterministic register-recognizer construction with exactly the c.e. relation \(E\) constructed above. In that realization use the marked labels \(nP\) for \(n\ge0\); replacing the positive orbit by this nonnegative orbit gives the same compact closure and the neighborhood search works verbatim. The register computation cannot connect two marked labels unless their given \(E\)-pair is accepted, by the deterministic forward-orbit argument. The projective incidence and smooth envelope preserve this marked connectivity over all number fields of degree bounded by the chosen \(D\). Thus all the density, productive-function, universal reduction and Baire-class statements hold unconditionally for the marked rational points, with the same equivalence on those points even after such field extensions. Positive global pairs admit finite chains of ruling lines, whose total degree can vary. Choose distinct odd primes \(\ell,\ell^\prime>D\) as in Section~\ref{sec:local}. The local incidence component \(U_\ell\) still gives four steps at every completion and the finite-level ruling reductions hold after excluding the corresponding finite set of bad primes. The full deterministic geometric construction is given in Section~\ref{sec:local}.


\begin{thebibliography}{99}
\raggedright

\bibitem{Src50} Dan Abramovich, Angelo Vistoli, \href{https://arxiv.org/abs/math/9908167}{\emph{Compactifying the space of stable maps}}, arXiv:math/9908167.

\bibitem{Src44} U. Andrews, S. Lempp, J. S. Miller, K. M. Ng, L. San Mauro and A. Sorbi, \href{https://people.math.wisc.edu/~slempp/papers/ceers.pdf}{\emph{Universal computably enumerable equivalence relations}}, J. Symbolic Logic 79 (2014), 60--88.

\bibitem{Src19} Matthias Aschenbrenner, Stefan Friedl, Henry Wilton, \href{https://arxiv.org/abs/1405.6274}{\emph{Decision problems for 3-manifolds and their fundamental groups}}, arXiv:1405.6274.

\bibitem{AH} A. Asok and C. Haesemeyer, \href{https://arxiv.org/pdf/1108.3854}{\emph{The 0-th stable \(\mathbb A^1\)-homotopy sheaf and quadratic zero cycles}}, arXiv:1108.3854.

\bibitem{Src45} Dave Auckly, Martin Speight, \href{https://arxiv.org/abs/hep-th/0411010}{\emph{Fermionic quantization and configuration spaces for the Skyrme and Faddeev-Hopf models}}, arXiv:hep-th/0411010.

\bibitem{Src3} The Stacks Project Authors, \href{https://stacks.math.columbia.edu/tag/03H2}{\emph{The Stacks Project}}, Tag 03H2.

\bibitem{Src4} The Stacks Project Authors, \href{https://stacks.math.columbia.edu/tag/04XV}{\emph{The Stacks Project}}, Tag 04XV.

\bibitem{Src8} The Stacks Project Authors, \href{https://stacks.math.columbia.edu/tag/0BTX}{\emph{The Stacks Project}}, Tag 0BTX.

\bibitem{BPR} S. Basu, R. Pollack and M.-F. Roy, \href{https://doi.org/10.1007/3-540-33099-2}{\emph{Algorithms in Real Algebraic Geometry}}, second ed., Springer, 2006.

\bibitem{Src12} Paul Bell, Vesa Halava, Tero Harju, Juhani Karhum\"{a}ki, Igor Potapov, \href{https://doi.org/10.1142/S0218196708004925}{\emph{Matrix equations and Hilbert's tenth problem}}, 2008.

\bibitem{Src11} Daniel Berend, Yuri Bilu, \href{https://doi.org/10.1090/S0002-9939-96-03210-8}{\emph{Polynomials with roots modulo every integer}}, 1996.

\bibitem{BB} M. Bhargava and A. Burungale, \href{https://arxiv.org/abs/2611.16130v2}{\emph{A Diophantine definition of \(\mathbb Z\) in \(\mathbb Q\)}}, arXiv:2611.16130v2 (2026).

\bibitem{Src18} Manjul Bhargava, \href{https://arxiv.org/abs/1402.0031}{\emph{The geometric sieve and the density of squarefree values of invariant polynomials}}, arXiv:1402.0031.

\bibitem{Src26} P. Bilokon, \href{https://zenodo.org/records/21811796}{\emph{Determinantal Diophantine Linear Algebra}}, Zenodo.

\bibitem{Src48} Martin R. Bridson, \href{https://arxiv.org/abs/math/9810188}{\emph{Controlled embeddings into groups that have no non-trivial finite quotients}}, arXiv:math/9810188.

\bibitem{Brotbek} D. Brotbek, \href{https://arxiv.org/abs/1604.00311}{\emph{On the hyperbolicity of general hypersurfaces}}, Publ. Math. IH\'{E}S 126 (2017), 1--34.

\bibitem{CK} D.-C. Cisinski and B. Kahn, \href{https://arxiv.org/abs/2311.00092}{\emph{Homotopy theory of schemes and \(R\)-equivalence}}, arXiv:2311.00092.

\bibitem{Cardona} R. Cardona, E. Miranda, D. Peralta-Salas and F. Presas, \href{https://doi.org/10.1073/pnas.2026818118}{\emph{Constructing Turing complete Euler flows in dimension 3}}, Proc. Natl. Acad. Sci. USA 118 (2021), e2026818118.

\bibitem{Src9} Kiryong Chung, Jaehyun Hong, SangHyeon Lee, \href{https://doi.org/10.1016/j.jpaa.2017.05.011}{\emph{Geometry of moduli spaces of rational curves in linear sections of Grassmannian Gr(2,5)}}, 2018.

\bibitem{CDLM} R. Cluckers, J. Derakhshan, E. Leenknegt and A. Macintyre, \href{https://arxiv.org/abs/1306.1802}{\emph{Uniformly defining valuation rings in Henselian valued fields with finite or pseudo-finite residue fields}}, arXiv:1306.1802.

\bibitem{Src29} The LMFDB Collaboration, \href{https://www.lmfdb.org/EllipticCurve/Q/67/a/1}{\emph{Elliptic curve 67.a1}}, L-functions and Modular Forms Database.

\bibitem{Bondt} M. de Bondt, \href{https://arxiv.org/pdf/0707.0434}{\emph{Another generalization of Mason's ABC-theorem}}, arXiv:0707.0434.

\bibitem{Src15} Jan Denef, \href{https://arxiv.org/abs/1108.6237}{\emph{Monomialization of morphisms and p-adic quantifier elimination}}, arXiv:1108.6237.

\bibitem{Ax} J. Derakhshan and A. Macintyre, \href{https://doi.org/10.1017/fms.2023.62}{\emph{Decidability of the class of all the rings \(\mathbb Z/m\mathbb Z\): a problem of Ax}}, Forum Math. Sigma 11 (2023), e64.

\bibitem{DM} J. Derakhshan and A. Macintyre, \href{https://ora.ox.ac.uk/objects/uuid\%3A2e0a6fb2-9ba4-41a1-bb1a-f513de9d5cc9/files/m4c30074e95afdef027810cb774f8b0f0}{\emph{Model theory of adeles I}}, \S{}9.

\bibitem{Src41} M. Derickx, S. Kamienny, W. Stein and M. Stoll, \href{https://doi.org/10.2140/ant.2023.17.267}{\emph{Torsion points on elliptic curves over number fields of small degree}}, Algebra Number Theory 17 (2023), 267--308.

\bibitem{Src17} Cl\'{e}ment de Seguins Pazzis, \href{https://arxiv.org/abs/1306.5722}{\emph{Local linear dependence seen through duality II}}, arXiv:1306.5722.

\bibitem{Src6} Peter Gustav Lejeune Dirichlet, \href{https://arxiv.org/abs/0808.1408}{\emph{There are infinitely many prime numbers in all arithmetic progressions with first term and difference coprime}}, arXiv:0808.1408.

\bibitem{Ditt} P. Dittmann, \href{https://arxiv.org/pdf/1601.07829}{\emph{Irreducibility of polynomials over global fields is Diophantine}}, Compos. Math. 154 (2018), 761--772.

\bibitem{Src53} M. Duchin, H. Liang and M. Shapiro, \href{https://doi.org/10.1090/proc/12630}{\emph{Equations in nilpotent groups}}, Proc. Amer. Math. Soc. 143 (2015), 4723--4731.

\bibitem{Src31} D. Eisenbud, M. Green and J. Harris, \href{https://smf.emath.fr/sites/default/files/2024-09/AST_1993__218__187_0__sample.pdf}{\emph{Higher Castelnuovo theory}}, Ast\'{e}risque 218 (1993), 187--202.

\bibitem{Src7} Olivier Finkel, \href{https://arxiv.org/abs/0901.0373}{\emph{Highly Undecidable Problems For Infinite Computations}}, arXiv:0901.0373.

\bibitem{Src14} Olivier Finkel, \href{https://arxiv.org/abs/1101.3443}{\emph{Borel Hierarchy and Omega Context Free Languages}}, arXiv:1101.3443.

\bibitem{Src16} Olivier Finkel, \href{https://arxiv.org/abs/1209.5669}{\emph{Ambiguity of \(\omega\)-Languages of Turing Machines}}, arXiv:1209.5669.

\bibitem{Src46} C. Frougny and K. Klouda, \href{https://www.numdam.org/item/10.1051/ita/2011114.pdf}{\emph{Rational base number systems for p-adic numbers}}, RAIRO Theor. Inform. Appl. 46 (2012).

\bibitem{Src38} W. Fulton, R. Pandharipande, \href{https://arxiv.org/abs/alg-geom/9608011}{\emph{Notes on stable maps and quantum cohomology}}, arXiv:alg-geom/9608011.

\bibitem{Ganz} D. Ganz, \href{https://hexagonmath.org/2612.00484v2}{\emph{Manin's bilinear conjecture and the decidability of map extension}}, Hexagon 2612.00484v2 (2026).

\bibitem{GTZ} D. Ghioca, T. J. Tucker and M. E. Zieve, \href{https://arxiv.org/pdf/1310.1988}{\emph{The Mordell--Lang question for endomorphisms of semiabelian varieties}}, arXiv:1310.1988.

\bibitem{SGA} A. Grothendieck, \href{https://grothendiecksga.com/read/sga2/en/XII-3.html}{\emph{Cohomologie locale des faisceaux coh\'{e}rents et th\'{e}or\`{e}mes de Lefschetz locaux et globaux}}, SGA 2, Expos\'{e} XII.

\bibitem{GS} F. Grunewald and D. Segal, \href{https://www.cambridge.org/core/journals/mathematical-proceedings-of-the-cambridge-philosophical-society/article/abs/how-to-solve-a-quadratic-equation-in-integers/8A32C96D9C99FD9389B240556129893C}{\emph{How to solve a quadratic equation in integers}}, Math. Proc. Cambridge Philos. Soc. 89 (1981), 1--5.

\bibitem{Src13} Fritz Grunewald, Dan Segal, \href{https://doi.org/10.1515/crll.2004.023}{\emph{On the integer solutions of quadratic equations}}, 2004.

\bibitem{Src42} Y. Harpaz and A. N. Skorobogatov, \href{https://www.numdam.org/articles/10.24033/asens.2226/}{\emph{Singular curves and the \'{e}tale Brauer--Manin obstruction for surfaces}}, Ann. Sci. \'{E}c. Norm. Sup\'{e}r. 47 (2014).

\bibitem{Hatch} A. Hatcher, \href{https://pi.math.cornell.edu/~hatcher/AT/ATch5.pdf}{\emph{Spectral Sequences in Algebraic Topology}}, chapter on the EHP sequence.

\bibitem{HP} A. Henriques and I. Pak, \href{https://www.math.ucla.edu/~pak/papers/henri4.pdf}{\emph{Volume-preserving PL-maps between polyhedra}}, Lemma 4.2.

\bibitem{HT} P. Hieronymi and M. Tychonievich, \href{https://arxiv.org/abs/1203.6299}{\emph{Interpreting the projective hierarchy in expansions of the real line}}, Proc. Amer. Math. Soc. 142 (2014), 3259--3267.

\bibitem{Higman} G. Higman, \href{https://www.jstor.org/pss/2414348}{\emph{Subgroups of finitely presented groups}}, Proc. Roy. Soc. London Ser. A 262 (1961), 455--475.

\bibitem{Hus} D. Husem\"{o}ller, \href{https://link.springer.com/book/10.1007/b97292}{\emph{Elliptic Curves}}, Springer.

\bibitem{Src37} H. Kachi, J. Mukai, T. Nozaki, Y. Sumita and D. Tamaki, \href{https://www.math.okayama-u.ac.jp/mjou/mjou43/_Kachi.pdf}{\emph{Some cohomotopy groups of suspended projective planes}}, Math. J. Okayama Univ. 43 (2001), 105--121.

\bibitem{KSfew} B. Kahn and R. Sujatha, \href{https://arxiv.org/pdf/math/0610828}{\emph{A few localisation theorems}}, Homology Homotopy Appl. 9 (2007), 137--161.

\bibitem{KolLocal} J. Koll\'ar, \href{https://arxiv.org/abs/math/9901021}{\emph{Rationally connected varieties over local fields}}, Ann. of Math. 150 (1999), 357--367.

\bibitem{Kum} D. Kumallagov, \href{https://arxiv.org/abs/2606.29044}{\emph{Dimension filtrations in birational localisation}}, arXiv:2606.29044 (2026).

\bibitem{KS} B. Kahn and R. Sujatha, \href{https://ems.press/content/book-chapter-files/27443?nt=1}{\emph{Birational geometry and localisation of categories}}, Doc. Math., Extra Volume Merkurjev (2015), 277--334.

\bibitem{Kartas} K. Kartas, \href{https://arxiv.org/pdf/2105.03771}{\emph{An undecidability result for the asymptotic theory of \(p\)-adic fields}}, Ann. Pure Appl. Logic 174 (2023), 103203.

\bibitem{Kechris} A. S. Kechris, \href{https://doi.org/10.1007/978-1-4612-4190-4}{\emph{Classical Descriptive Set Theory}}, Springer, 1995.

\bibitem{Kleene} S. C. Kleene, \href{https://doi.org/10.1090/S0002-9947-1955-0070594-4}{\emph{Arithmetical predicates and function quantifiers}}, Trans. Amer. Math. Soc. 79 (1955), 312--340.

\bibitem{Src27} S. C. Kleene, \href{https://www.jstor.org/stable/2267778}{\emph{On notation for ordinal numbers}}, J. Symbolic Logic 3 (1938), 150--155.

\bibitem{Src10} Janos Koll\'{a}r, Shigefumi Mori, \href{https://doi.org/10.1017/CBO9780511662560}{\emph{Birational Geometry of Algebraic Varieties}}, 1998.

\bibitem{Src23} Johan Kopra, \href{https://arxiv.org/abs/2005.05112}{\emph{On the Trace Subshifts of Fractional Multiplication Automata}}, arXiv:2005.05112.

\bibitem{Src25} Alex Levine, \href{https://arxiv.org/abs/2009.10651}{\emph{Equations in virtually class 2 nilpotent groups}}, arXiv:2009.10651.

\bibitem{Src52} M. Lupini, \href{https://arxiv.org/abs/2202.01965}{\emph{Complexity classes of Polish subgroups}}, Proc. London Math. Soc..

\bibitem{MW} F. Manin and S. Weinberger, \href{https://doi.org/10.1093/imrn/rnae170}{\emph{Algorithmic aspects of immersibility and embeddability}}, Int. Math. Res. Not. (2024), 12433--12454.

\bibitem{Src24} Fedor Manin, \href{https://arxiv.org/abs/2007.10632}{\emph{Rational homotopy type and computability}}, arXiv:2007.10632.

\bibitem{Src30} Yu. I. Manin, \emph{Cubic Forms: Algebra, Geometry, Arithmetic}, second ed., North-Holland, 1986.

\bibitem{Mat} Yu. V. Matiyasevich, \href{https://www.mathnet.ru/eng/im1910}{\emph{Diophantine representation of enumerable predicates}}, Math. USSR-Izv. 5 (1971), 1--28.

\bibitem{Mih} K. A. Mikhailova, \href{https://www.mathnet.ru/eng/sm4223}{\emph{The occurrence problem for direct products of groups}}, Mat. Sb. 70 (1966), 241--251.

\bibitem{Milne} J. S. Milne, \href{https://www.math.mcgill.ca/darmon/courses/18-19/cft/refs/milne.pdf}{\emph{Class Field Theory}}, notes on the Chebotarev density theorem.

\bibitem{Minsky} M. L. Minsky, \href{https://cba.mit.edu/events/03.11.ASE/docs/Minsky.pdf}{\emph{Computation: Finite and Infinite Machines}}, Prentice-Hall, 1967.

\bibitem{Morita} K. Morita, A. Shirasaki and Y. Gono, \href{https://globals.ieice.org/en_transactions/transactions/10.1587/e72-e_3_223/_p}{\emph{A 1-tape 2-symbol reversible Turing machine}}, Trans. IEICE E72 (1989), 223--228.

\bibitem{Src2} Robert Myers, \href{https://doi.org/10.1016/0166-8641(93)90038-F}{\emph{Excellent 1-manifolds in compact 3-manifolds}}, 1993.

\bibitem{NS} A. Nies and A. Sorbi, \href{https://arxiv.org/abs/1609.03371}{\emph{Calibrating word problems of groups via the complexity of equivalence relations}}, arXiv:1609.03371.

\bibitem{Src49} A. Yu. Olshanskii, M. Sapir, \href{https://arxiv.org/abs/math/9811107}{\emph{Length and Area Functions on Groups and Quasi-Isometric Higman Embeddings}}, arXiv:math/9811107.

\bibitem{Src39} Pierre Parent, \href{https://arxiv.org/abs/alg-geom/9611022}{\emph{Bornes effectives pour la torsion des courbes elliptiques sur les corps de nombres}}, arXiv:alg-geom/9611022.

\bibitem{Src51} B. Poonen and M. Stoll, \href{https://math.mit.edu/~poonen/papers/pennstate.pdf}{\emph{A local-global principle for densities}}, Topics in Number Theory, 1999.

\bibitem{Src20} B. Poonen, \href{https://annals.math.princeton.edu/2004/160-3/p06}{\emph{Bertini theorems over finite fields}}, Ann. of Math. 160 (2004), 1099--1127.

\bibitem{PoonenBM} B. Poonen, \href{https://annals.math.princeton.edu/2010/171-3/p17}{\emph{Insufficiency of the Brauer--Manin obstruction applied to \'{e}tale covers}}, Ann. of Math. 171 (2010), 2157--2169.

\bibitem{CTZero} J.-L. Colliot-Th\'el\`ene, \href{https://doi.org/10.24033/bsmf.2590}{\emph{Z\'ero-cycles de degr\'e 1 sur les solides de Poonen}}, Bull. Soc. Math. France 138 (2010), 249--257.

\bibitem{Pir} A. Pirutka, \href{https://cims.nyu.edu/~pirutka/rsc2.pdf}{\emph{\(R\)-equivalence on low degree complete intersections}}, \S 2, arXiv:0907.1971.

\bibitem{Poonen} B. Poonen, \href{https://arxiv.org/abs/0902.3965}{\emph{Curves over every global field violating the local-global principle}}, J. Math. Sci. 171 (2010), 782--785.

\bibitem{Src28} M. Popa, \href{https://people.math.harvard.edu/~mpopa/571/chapter1.pdf}{\emph{Lefschetz theorems}}, Harvard course notes.

\bibitem{Rabin} M. O. Rabin, \href{https://doi.org/10.1090/S0002-9947-1960-0113807-4}{\emph{Computable algebra, general theory and theory of computable fields}}, Trans. Amer. Math. Soc. 95 (1960), 341--360.

\bibitem{Src22} Nithi Rungtanapirom, \href{https://arxiv.org/abs/1709.01835}{\emph{Godeaux-Serre Varieties with Prescribed Arithmetic Fundamental Group}}, arXiv:1709.01835.

\bibitem{SY} T. Scanlon and Y. Yasufuku, \href{https://math.berkeley.edu/~scanlon/papers/exppolydynreturn.pdf}{\emph{Exponential-polynomial equations and dynamical return sets}}.

\bibitem{Src32} W. M. Schmidt, \href{https://www.numdam.org/article/CM_1992__81_1_33_0.pdf}{\emph{Integer points on curves of genus 1}}, Compositio Math. 81 (1992), 33--59.

\bibitem{Src35} P. Scott, \href{https://www.maths.gla.ac.uk/~mpowell/Scott\%20-\%20Geometries_of_three-manifolds.pdf}{\emph{The geometries of 3-manifolds}}, Bull. London Math. Soc. 15 (1983), 401--487.

\bibitem{Serre} J.-P. Serre, \href{https://doi.org/10.2307/1969789}{\emph{Groupes d'homotopie et classes de groupes ab\'{e}liens}}, Ann. of Math. 58 (1953), 258--294.

\bibitem{Src36} J.-P. Serre, \href{https://indico.math.cnrs.fr/event/11410/attachments/4760/7351/SerreTopicsGaloisTheory.pdf}{\emph{Topics in Galois Theory}}, Jones and Bartlett, 1992.

\bibitem{Shimizu} Y. Shimizu, \href{https://arxiv.org/pdf/2002.05918}{\emph{Universal birational invariants and \(\mathbb A^1\)-homology}}, arXiv:2002.05918.

\bibitem{Sil} J. H. Silverman, \href{https://doi.org/10.1016/0022-314X\%2888\%2990019-4}{\emph{Wieferich's criterion and the abc-conjecture}}, J. Number Theory 30 (1988), 226--237, Prop. 10.

\bibitem{Height} J. H. Silverman, \href{https://doi.org/10.1090/S0025-5718-97-00812-0}{\emph{Computing canonical heights with little (or no) factorization}}, Math. Comp. 66 (1997), 787--805.

\bibitem{Src40} C. Skinner, \href{https://annals.math.princeton.edu/wp-content/uploads/annals-v191-n2-p01-s.pdf}{\emph{A converse to a theorem of Gross, Zagier, and Kolyvagin}}, Ann. of Math. 191 (2020), 329--354.

\bibitem{Src21} Tse Leung So, \href{https://arxiv.org/abs/1609.02486}{\emph{Homotopy types of gauge groups over non-simply-connected closed 4-manifolds}}, arXiv:1609.02486.

\bibitem{Src47} Michael Stoll, \href{https://arxiv.org/abs/math/0606465}{\emph{Finite descent obstructions and rational points on curves}}, arXiv:math/0606465.

\bibitem{Src33} D. Sullivan, \href{https://www.math.stonybrook.edu/~dennis/publications/PDF/DS-pub-0019.pdf}{\emph{On the intersection ring of compact three manifolds}}, Topology 14 (1975), 275--277.

\bibitem{Teix} P. Teixeira, \href{https://doi.org/10.3934/dcds.2017173}{\emph{Dacorogna--Moser theorem on the Jacobian determinant equation with control of support}}, Discrete Contin. Dyn. Syst. 37 (2017), 4071--4089.

\bibitem{Src43} W. P. Thurston, \href{https://library.slmath.org/books/gt3m/}{\emph{The Geometry and Topology of Three-Manifolds}}, Princeton lecture notes.

\bibitem{Src1} N. Tzanakis and B. M. M. de Weger, \href{https://doi.org/10.1016/0022-314X(89)90014-0}{\emph{On the practical solution of the Thue equation}}, J. Number Theory 31 (1989), 99--132.

\bibitem{CM} M. \v{C}adek, M. Kr\v{c}\'{a}l, J. Matou\v{s}ek, L. Vok\v{r}\'{i}nek and U. Wagner, \href{https://arxiv.org/abs/1302.2370}{\emph{Extendability of continuous maps is undecidable}}, Discrete Comput. Geom. 51 (2014), 24--66.

\bibitem{Vok} L. Vok\v{r}\'{i}nek, \href{https://arxiv.org/pdf/1401.3758}{\emph{Decidability of the extension problem for maps into odd-dimensional spheres}}, arXiv:1401.3758.

\bibitem{Wall} C. T. C. Wall, \href{https://math.uchicago.edu/~shmuel/tom-readings/Wall\%2C\%20Surgery\%20on\%20Compact\%20Manifolds.pdf}{\emph{Surgery on Compact Manifolds}}, second ed., American Mathematical Society, 1999.
\end{thebibliography}
\end{document}